\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=2.15cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\usepackage{fancyhdr}
\usepackage{array}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2em}}
\makeatother
\hypersetup{
  pdftitle={Finite time singularities for the generalized surface quasi-geostrophic equations between Euler and SQG},
  pdfauthor={Jianuo Xu},
  pdfsubject={Finite time singularities for inviscid active scalar equations on the torus and on the plane},
  pdfkeywords={generalized surface quasi-geostrophic equation, singularity formation, hydrodynamic instability}
}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks
\title{Finite time singularities for the generalized\\
  surface quasi-geostrophic equations\\
  between Euler and SQG}
\author{Jianuo Xu\thanks{Jianuo Xu directed the research. AI systems wrote the manuscript and developed and checked the proofs. See the contribution statement at the end of the paper.}}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{center}
\footnotesize\textcopyright\ 2026 Jianuo Xu. Licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}.
\end{center}
\begin{abstract}
For each $0<\alpha<1$ we study the inviscid transport equation
\[
 \partial_t\theta+u\cdot\nabla\theta=0,\qquad
 u=J\nabla(-\Delta)^{-1+\alpha/2}\theta,\qquad J(a,b)=(-b,a).
\]
On the plane and on the square torus, smooth real data whose maximal
smooth lifetime is less than $\tau$ are dense in real $H^s$ for every
$\tau>0$ and every $s<1+\alpha$. Near any real Schwartz function on the
plane the perturbation can be supported in an arbitrarily small disk and
have vanishing moments through any given order. Alternatively, it can
preserve the Fourier transform on a prescribed ball. In both cases all singular
points lie in a prescribed neighborhood. For every finite planar lifespan,
one point has divergent local gradient integral at all powers $q\ge\alpha$. On the
torus one can preserve all Fourier coefficients on finitely many lines
through zero while keeping the perturbation local. These constructions
also work within the centrally even class.

At zero background we obtain centrally even data with any prescribed
positive lifespan and a unique strict maximum flat to all orders.
The planar datum is nonnegative and compactly supported. The periodic
datum has mean zero. We follow Silvestre's strategy of successive
unstable strips for SQG. A decreasing indefinite quadratic form controls
the linear evolution through the instability threshold. To dispense with
symmetry we follow one material point and solve for its displacement
relative to each wave, with one component prescribed at each time face.
\end{abstract}

\begingroup
\small
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{in:sec}

We ask how short a smooth solution of an unforced active scalar equation
can be if much of its initial datum has already been specified. One can
always speed up a finite-time singularity by multiplying the initial
scalar by a large constant. This also changes the low frequencies and
the size of the datum. Our aim is to make the lifetime arbitrarily short
by changing a given smooth function by an arbitrarily small amount, with
control of what is changed and where the solution loses regularity.

The relevant scale is easy to see on the plane. Write
$\Lambda=(-\Delta)^{1/2}$. For the velocity $J\nabla\Lambda^{\alpha-2}$
a scalar of amplitude $A$ varying on a length $\lambda$ produces strain
of order $A\lambda^{-\alpha}$. For a fixed smooth compact profile the
homogeneous Sobolev norm of order $s\ge0$ is proportional to
$A\lambda^{1-s}$. With $A=N\lambda^\alpha$ the strain scale is $N$,
whereas the norm tends to zero for fixed $N$ if $s<1+\alpha$.
The inhomogeneous estimate for negative $s$ follows from the $L^2$
bound. The difficulty is to construct a whole family of profiles for
which the background, the exterior corrections and the evolution at
every smaller length are compatible with this order of choices.

\subsection{The periodic starting point}
Let $\mathbb T^2=(\mathbb R/2\pi\mathbb Z)^2$ and $J(a,b)=(-b,a)$. For $0<\alpha<1$ we consider the initial value problem
\begin{equation}\label{in:eq}
\theta_t+u\cdot\nabla\theta=0,\qquad u=\mathcal U\theta:=J\nabla(-\Delta)^{-1+\alpha/2}\theta,\qquad\theta(0,\cdot)=\theta_0\qquad\text{on }\mathbb T^2,
\end{equation}
where the multiplier of $(-\Delta)^{-1+\alpha/2}$ is set equal to zero at the zero frequency. For $\theta_0\in C^\infty(\mathbb T^2)$ there is a unique smooth solution on a maximal interval $[0,T_*)$, see Lemma \ref{ou:local}.

\begin{theorem}\label{in:main}
Let $0<\alpha<1$. There is a function $\theta_0\in C^\infty(\mathbb T^2)$ with zero average for which $T_*<\infty$. In particular $\int_0^{T_*}|\nabla\theta(t)|_{L^\infty}dt=\infty$. Moreover $\theta_0$ can be chosen such that
\[
\theta_0(-z)=\theta_0(z)<\theta_0(0)\quad\text{for }z\ne0,\qquad\partial^\beta\theta_0(0)=0\quad\text{for all }|\beta|>0 .
\]
\end{theorem}

If $\theta$ is a solution, then so is $A\theta(At,z)$ for every $A>0$. So every number in $(0,\infty)$ is the maximal time of existence for some smooth initial datum with the same additional properties. See \eqref{co:scaling} and its proof.

Theorem~\ref{in:main} and its prescribed-time consequence appeared
in the first version of this paper~\cite{JXuV1}. Sections~\ref{fr:sec}--\ref{co:sec}
retain that proof. Its first strip winds around the torus. Its use of
central symmetry pins the origin throughout the construction. Neither
property is available for insertion near an arbitrary function on the plane.

\subsection{The new results}
The precise statements and the table of simultaneous conditions are in
Section~\ref{pl:sec}. On $\mathbb R^2$, Theorem~\ref{pl:A} gives a
nonnegative compactly supported analogue of the prescribed-time example.
For this datum positivity and a nonzero integral are compatible with the
velocity law. The zero-mode convention in \eqref{in:eq} belongs to the torus.

Fix a Schwartz function $f$, a point $x_0$, an open neighborhood $U$ of
$x_0$ and two positive numbers $\epsilon,\tau$. Theorems~\ref{pl:B}--\ref{pl:D}
give a perturbation $b$ such that
\[
 \|b\|_{H^s}+\|b\|_{C^\beta}<\epsilon,\qquad
 0<T_*(f+b)<\min\{\tau,T_*(f)\},\qquad s<1+\alpha,\quad 0<\beta<\alpha .
\]
The orders $s,\beta$ are fixed before choosing $b$. In the compact case we
may require support in $U$ and vanishing moments through a prescribed
order. At the same time we may either annihilate finitely many analytic
tests or preserve all Fourier values on finitely many lines through zero.
In the spectral case the initial Fourier transform agrees with that of $f$
on any prescribed ball. The same $U$ can confine all points approached by
unbounded gradients at the first singular time. The perturbation in the
spectral case necessarily has unbounded support. Central symmetry about
$x_0$ can be preserved whenever it is present.

Corollary~\ref{pl:density} treats both the whole real Sobolev space and
the affine subspace with a fixed low-frequency part. In the latter problem
the prescribed part must have a Schwartz representative on the ball.
The target of approximation need only belong to $H^s$. On the torus,
Corollary~\ref{pl:torus} gives local perturbations preserving any finite
set of modes and, in fact, every lattice point on the lines through
these modes and zero. For a rough target, rapid decay on the retained
set is necessary and sufficient for this last approximation. The spatial and spectral
constraints all concern the initial data. The equation can transfer energy
between modes immediately. We prove no stability under unrestricted
perturbations in a stronger topology and make no assertion at $s=1+\alpha$.

\subsection{Related results}
Equation~\eqref{in:eq} interpolates between the vorticity equation for
two-dimensional Euler at $\alpha=0$ and surface quasi-geostrophic flow
(SQG) at $\alpha=1$. We use the exponent in \eqref{in:eq} throughout.
The parameter in \cite{HK,HQSW,JZ,KRYZ,YZ,Zlatos} equals $\alpha/2$.
A change in the sign convention for the rotated gradient can be absorbed
by reflecting one spatial coordinate, since $R^TJR=-J$ for a reflection $R$.
A constant positive factor in the multiplier amounts to a change of time.

\paragraph{Continuation and the regularity scale.}
For SQG, Constantin, Majda and Tabak~\cite[Theorem~2.1]{CMT} related
smooth continuation to the time integral of the gradient supremum.
For the planar family in this paper, Chae, Constantin and
Wu~\cite[Theorem~1.5]{CCW} gave a criterion involving
$\int_0^T\|\theta(t)\|_{C^\alpha}\,dt$ for data in $C^\sigma\cap L^q$,
$\sigma>1$, $q>1$. With $M=\|\theta_0\|_\infty$, transport gives
\[
 [\theta(t)]_{C^\alpha}\le
 (2M)^{1-\alpha}\|\nabla\theta(t)\|_\infty^\alpha .
\]
Our direct argument in Lemma~\ref{pl:local} treats the maximal
Schwartz solution and gives the quantitative lower bound
\eqref{pl:rate} at every time before a finite endpoint.

Yu and Zhang~\cite[Theorem~1.1]{YZ} prove local existence and uniqueness
in $H^s(\mathbb R^2)$ for $s>1+\alpha$. At the critical H\"older exponent,
Choi, Jung and Kim~\cite[Theorem~1.2]{CJK} construct smooth compactly
supported functions with arbitrarily small $C^\alpha$ norm for which
either the solution breaks down in a prescribed short interval or its
$C^\alpha$ norm exceeds a prescribed bound during that interval.
Here the lifetime itself is short and we obtain simultaneous smallness
in $H^s$ and $C^\beta$ in the strict ranges $s<1+\alpha$, $\beta<\alpha$,
with $\beta>0$. In the opposite strict ranges a uniform norm bound
gives a positive lower bound on the lifespan of smooth planar data,
as we recall in Remark~\ref{pl:upper}. Our argument leaves both
critical exponents open.

\paragraph{Growth of derivatives.}
Large gradients can occur in solutions that remain smooth for all time.
For Euler flow in a disk, Kiselev and \v{S}ver\'ak~\cite{KS} obtained
double exponential growth of the vorticity gradient. For smooth periodic
Euler data, Zlato\v{s}~\cite[Theorem~1.1(ii)]{ZE} obtained an exponential
lower bound on the running supremum of the vorticity Hessian.
For periodic SQG, Kiselev and Nazarov~\cite{KN} obtained arbitrarily
large amplification in high Sobolev norms, with the datum chosen
according to the desired amplification. For $0<\alpha<2$, He and
Kiselev~\cite{HK} constructed smooth periodic data for which
$\sup_{0\le t\le T}\|\nabla^2\theta(t)\|_{L^\infty}\ge e^{\gamma T}$
for some $\gamma>0$ whenever the solution remains smooth through $T$.

\paragraph{Successive strips and insertion.}
Silvestre~\cite[Theorem 1.1]{Silvestre} obtained a finite maximal
smooth lifetime for periodic SQG data with a unique flat maximum. The
construction uses a sequence of thinner and thinner unstable strips.
We use this idea for the multiplier $iJ\xi|\xi|^{\alpha-2}$.
Sections~\ref{fr:sec}--\ref{st:sec} establish the spectral estimates,
the nonautonomous selection and the nonlinear estimates for this range
of exponents. The parameter controlling the growth of a long wave and
the time spent near the instability threshold both depend on the
order of the operator.

For SQG on the plane, Xinyao Xu~\cite[Theorem 1]{Xu} and Ziming
Wang~\cite[Theorem 1.1]{Wang} obtain finite-time breakdown for compact,
nonnegative, centrally even data using strip constructions from
\cite{Silvestre}. Wang's Theorem~1.2 also gives rapid insertion into an
even Schwartz background, with separate alternatives for compact support
with vanishing moments and for a spectral gap. The perturbation there has
the form $N\lambda d_{N,\lambda}(\cdot/\lambda)$, with uniform Sobolev
bounds on the profiles at each integer order. In this normalization
a fixed gap for the profile gives a physical frequency ball of radius
proportional to $1/\lambda$. A further compact alternative retains the
sign of the total datum on a nonnegative background.

The distinction between the strip input and its use in a global flow is
important here. The SQG arguments of \cite{Xu,Wang} start from strip
estimates at $\alpha=1$. Wang records the strip hypotheses and their
correspondence with Silvestre's Lean development~\cite{SqgLean} in the
appendix of \cite{Wang}. From these planar arguments we take the ideas
of localizing the first wave and contracting the remaining strips.
We also follow Wang in using a projected fixed point and in correcting
every candidate before selection, in particular by an exterior inverse
for the low frequencies~\cite{Wang,WangSource}. No SQG strip theorem or
insertion result is assumed for the exponent considered here.

For $0<\alpha<1$ the multiplier is unbounded at zero. In particular
there is no uniform $L^2$ velocity estimate of the kind furnished by
the Riesz transforms at $\alpha=1$. Our planar estimates use absolute
integrability on a horizontal strip, cancellation in the difference of
two translates of the kernel, and dynamical separation of the transported
exterior data from the core. The contraction of the later widths by $\sigma$ now requires the
amplitude factor $\sigma^\alpha$ to preserve the strain. The selective
linear evolution in Section~\ref{ev:sec} requires a strictly decreasing
quadratic form along the prescribed frequency and shear history. We
use it only on the intervals on which this is verified. The first wave
with zero exterior shear instead comes from the fixed-coefficient
construction in Section~\ref{sec:nl}.

There is a related question about growth or loss of a Sobolev norm.
In the notation of C\'ordoba, Lucas-Manch\'on and
Mart\'inez-Zoroa~\cite[Theorems 1 and 2]{CLM}, $\gamma=\alpha-1$.
Their choice of perpendicular gradient has the opposite orientation and
their stream function includes a minus sign, so the velocity agrees
with ours. In the range
\[
 s\in[1,1+\alpha)\cap(1/2+\alpha,1+\alpha)
\]
they prove norm inflation along smooth solutions and construct rough
initial data for which the solution leaves $H^s$ instantaneously.
A large norm at a regular time is consistent with continued smooth
evolution. Our bound on $T_*$ concerns the end of the interval of
smooth existence of each individual approximant.

\paragraph{A moving particle in another equation.}
For the three-dimensional Euler equations on the torus, Jaswal's
preprint~\cite[Definition~1.2 and Theorem~1.3]{Jaswal} gives
approximation of smooth divergence-free velocities in $L^\infty$,
$H^1$ and $C^\gamma$, $0<\gamma<5/6$, by data of arbitrarily short
lifespan. There the vorticity diverges along the trajectory starting at
a prescribed point. For the active scalar here the moving particle has
a different role. Its limit is the center of a disk containing the
singular set. We obtain local divergence at some point of this disk
and leave open whether the center itself is singular.

\paragraph{Patches, boundaries and forcing.}
For patches the scalar jumps across a moving curve. In the half-plane,
Kiselev, Ryzhik, Yao and Zlato\v{s}~\cite{KRYZ} proved finite-time
singularity formation for patches with $H^3$ boundaries when
$0<\alpha<1/12$. Gancedo and Patel~\cite{GP} extended the range
to $0<\alpha<1/3$ with $H^2$ boundaries. On the plane,
Jeon and Zlato\v{s}~\cite[Theorems~1.6--1.7]{JZ} proved that the
$L^2$ norm of curvature becomes unbounded for examples with initially
touching pairs of opposite signs when $0<\alpha\le1/3$.
For a single bounded simply connected patch with uniform $H^2$ and
arc--chord bounds, Chen and Sun~\cite[Definition~1.1 and
Theorems~1.1--1.2]{ChenSun} proved uniqueness for $0<\alpha<1$
and local well-posedness for $\alpha=1$. For $7/4<\alpha<2$,
G\'omez-Serrano and Pasquariello~\cite{GSP} constructed self-similar
fronts whose unbounded graphs develop a corner.

For the half-plane equation with smooth initial data, Zlato\v{s} \cite{Zlatos} obtained finite-time breakdown for $0<\alpha\le1/2$ in spaces allowing growth of the normal derivative near the boundary. On the plane, one-dimensional reductions yield infinite-energy solutions for SQG \cite{CastroCordoba} and self-similar blow-up for $0<\alpha<2$ \cite{HQSW}. In the latter construction the scalar is linear in the transverse variable and hence unbounded. For $1<\alpha<2$, C\'ordoba, Dom\'inguez, Lucas-Manch\'on and Mart\'inez-Zoroa \cite{CDLM} proved loss of Sobolev regularity with time-dependent forcing.

\subsection{The mechanism}
Let $b$ be an even bump function of one variable which is equal to $1$ near the origin. The strip $\theta=b(y)$ is a steady state, and its velocity near the origin is the shear flow $\beta_0(y,0)+O(|y|^{3})$ with $\beta_0>0$. The strip is unstable for long horizontal waves. A wave
of small amplitude $r$, whose horizontal frequency is slightly below the end point of the band of unstable frequencies, grows at a small rate $h$. If its phase is chosen such that the strip becomes narrower at the origin, then the velocity gradient at the origin is approximately
\begin{equation}\label{in:matrix}
\begin{pmatrix}0&\beta_0\\c\,r&0\end{pmatrix},\qquad c>0 .
\end{equation}
So the origin is a hyperbolic stagnation point. A horizontal line element turns into the expanding direction of this matrix, whose slope $\sqrt{cr/\beta_0}$ is small, and from then on it is stretched at the rate $\sqrt{c\beta_0r}$. This is made precise in Lemma \ref{ou:stretch}, see \eqref{ou:z} and \eqref{ou:zz}. The amplitude $r$ is proportional to $e^{hs}$, where $s\leq 0$ is the time, and thus the logarithm of the total stretching up to the time $0$ is comparable to $\sqrt{r_0}/h$, where $r_0$ is the final
amplitude. It is large if $h\ll\sqrt{r_0}\ll1$. At the time $-S$ the wave has the amplitude $r_0e^{-hS}$, and we take $hS=c_0L$ with a large number $L$. This small factor compensates the large derivatives which the wave has at the initial time, before it is deformed by the preceding strips.

Now a second, much thinner strip of width $w$ and amplitude $a$ is placed in the region where the first function is constant. If line elements at the origin are stretched by the factor $R$, then the width of the second strip near the origin becomes $w/R$, because the flow is incompressible, and the velocity gradient
of this strip is of size $H=a(R/w)^\alpha$. We take
\begin{equation}\label{in:scales}
w=\exp(-\sqrt l),\qquad R\approx e^{cl},\qquad a=H(w/R)^\alpha,
\end{equation}
with a large number $l$ and $H\ll e^{\sqrt l}$. Then $a\,w^{-m}\approx He^{(m-\alpha)\sqrt l-c\alpha l}$ is small for every fixed $m$, although $H$ is large. Here $\alpha>0$ is essential. The second strip carries a wave which stretches a third one, and so on. The time during which the strip $j$
is used is of the order $L_j^{41}/H_j$, where $L_j=L_{j-1}^{5/4}$ and $H_j$ grows faster than every power of $L_j$. So infinitely many strips can be used in a bounded time, and the initial value $\sum_ja_jq_j^0$ is smooth.

A strip is also unstable for perturbations which grow much faster than the wave that we want, and the time during which it is used is long compared with the inverse of the fastest growth rate. Therefore certain components of the solution have to be prescribed at the final time, and the initial values of all strips are found
simultaneously by a fixed point theorem on a compact convex set $\mathcal X$ of initial data. This is done under the assumption that all these data have smooth solutions on $[0,T]$. At the fixed point the first $j$ strips together have a velocity gradient of size $H_j$ at the origin at the time $T$. But all the partial sums $\sum_{i\le j}a_iq_i$
are transported by the same flow, they are even, and their initial values are bounded in $C^2$. A smooth flow would bound their velocity gradients at the origin. This contradiction shows that at least one element of $\mathcal X$ has a solution which is not smooth on $[0,T]$. All this is as in \cite{Silvestre}.

\subsection{What is different for \texorpdfstring{$\alpha<1$}{alpha<1}}\label{in:diff}
The kernel of $\mathcal U$ is of size $|z|^{-1-\alpha}$, which is locally integrable. This simplifies some parts, but the arguments of \cite{Silvestre} for one strip cannot be repeated with other exponents. The main points are the following.

(1) \emph{Long waves.} The kernel $G_\kappa$ of $(\kappa^2-\partial_y^2)^{-1+\alpha/2}$ is bounded for fixed $\kappa>0$, with $G_\kappa(0)\asymp\kappa^{-(1-\alpha)}$ as $\kappa\to0$. If $\alpha=1$, then it is unbounded near $y=0$, and $G_\kappa(y)$ diverges only logarithmically as $\kappa\to0$ for fixed $y\ne0$. In the presence of an exterior shear $B\ge0$ the growth rate of long waves is of the size
$\sigma^2\asymp\kappa^{1+\alpha}(B+\kappa^{1+\alpha})$, and it is not monotone in $B$. The linear theory with frozen coefficients is developed from the beginning in Section \ref{fr:sec}.

(2) \emph{Time dependent coefficients.} The preceding strips stretch and shear the strip under consideration, and so the horizontal frequencies decrease with time and pass through the threshold of instability. For each frequency the linear equation with frozen coefficients conserves an indefinite quadratic form
with at most one negative direction. In our situation this form is strictly decreasing along the solutions, at a rate which is given by the decrease of the exterior shear. This alone allows us to select for each frequency a solution on the given finite time interval, and to estimate it in weighted norms with constants which are powers of $Q=\exp((\log L)^2)$. No analysis of the crossing is
necessary (Section \ref{ev:sec}).

(3) \emph{The nonlinear equation for one strip.} The strip is much longer than the wave. We consider it on the whole line and solve the equation for its level sets by a contraction in weighted norms of Wiener type in the horizontal frequency. These norms do not see the length of the strip. The loss of one
horizontal derivative is compensated by a radius of analyticity in the horizontal variable which decreases slowly in time (Sections \ref{sec:nl} and \ref{st:sec}).

(4) \emph{Comparison.} The solution of \eqref{in:eq} is compared with the approximate solutions for single strips in $L^1$ and $L^\infty$. For this we need to know that a strip does not spread in the vertical direction far from the origin. This is proved by a recursion over the scales (Lemma \ref{ou:spread}).

(5) \emph{The first strip.} The first strip closes up around the torus. We admit all frequencies $n/N$, where $N$ is the number of the wavelengths, and treat the first strip in the same way as the others. Its initial value is one of the unknowns of the fixed point argument.

\subsection{How to insert a singularity}\label{in:insert}
The planar argument needs three further changes. The first concerns
the starting wave. We use the solution of Proposition~\ref{nl:N6} on
an infinite horizontal strip. Its horizontal periodicity is useful for
computing the wave, but the planar initial datum vanishes outside a
long finite interval. We estimate the evolution from these initial data
against the infinite wave in Section~\ref{se:sec}. The estimate is
possible because $|z|^{-1-\alpha}$ is integrable both near zero in
two dimensions and at infinity on a strip of bounded width. These two
integrals use opposite ends of the range $0<\alpha<1$.

Second, the perturbation must evolve with the background. After passing
to coordinates of length $\lambda$ and time $1/N$, the local variation
of the background on a fixed disk is $O_f(\lambda^{1-\alpha}/N)$.
We subtract that variation on a smaller disk. The remaining background
is constant there but can be very large elsewhere in the new units.
The size of the exterior velocity gradient is controlled by
$\|G\|_\infty^{1-\alpha}\|\nabla G\|_\infty^\alpha$ for the exterior
scalar $G$, after subtraction of a constant. For the rescaled background
this product is $O_f(1/N)$. Section~\ref{ex:sec} propagates this bound
along the common flow. We impose the integral or spectral constraints
by a continuous correction supported away from the core. In particular
the constraints hold even for the unknown candidate that fails to
survive the comparison interval.

Third, a single translation removes the constant velocity at a material
point. It does not keep the narrower parts of successive waves centered
on that point. The natural unit for this error at generation $j$ is the
current width of strip $j$. A displacement small at a preceding scale
can be large in these units. We therefore include one relative position
in the unknowns at each scale. Section~\ref{rs:sec} compares two graph
solutions selected with the same linear evolution and obtains the small
velocity at the center in \eqref{rs:center}. In
Section~\ref{pl:cores} the prescribed transverse position at the initial
time and longitudinal position at the terminal time yield a bounded
solution of a triangular system. The new strain is evaluated at the
moving point. Section~\ref{rc:sec} justifies that evaluation and recovers
the plateau on which the next, thinner strip can be placed.

The contradiction now has a precise quantifier. If all admissible data
survived a common time, the resulting family of flows would produce a
fixed point with unbounded strain in its transported partial sums.
Thus at least one candidate fails to survive. The estimates locating
gradient growth in Section~\ref{ex:sec} hold on every shorter smooth
interval for the candidate that fails. They use no information about
which candidate the fixed point construction would select.

\subsection{Organization and notation}\label{in:org}
Section \ref{fr:sec} contains the spectral theory of the linearised operator with frozen coefficients. Section \ref{sec:nl} contains the estimates for the nonlinear terms of the equation for the level sets, and the construction of an exact nonlinear wave which grows at the rate $h$. Section \ref{ev:sec} treats the linear equation with
time dependent coefficients. In Section \ref{st:sec} we solve the nonlinear equation for one strip in the exterior field of the other ones. The results are Proposition \ref{st:S} for the strips $j\ge2$ and Proposition \ref{st:S1} for the first strip. Section \ref{ou:sec} contains the outer argument. It is written
as a conditional theorem, with the statements of Propositions \ref{st:S} and \ref{st:S1} as hypotheses, and it can be read independently of Sections \ref{fr:sec}--\ref{st:sec}, from which only the bounds $c_\lambda\le\lambda_f\le C_\lambda$ of Lemma \ref{fr:lambda} are used. In Section \ref{co:sec} we check that the hypotheses are what
has been proved, and conclude the first argument.
Sections~\ref{pl:sec}--\ref{se:sec} give the planar local theory,
the ordinary strip without imposed parity and a new first strip.
Sections~\ref{pl:cores} and~\ref{rc:sec} prove an obstruction to a
common interval of smooth transport for a family of compactly supported
profiles. Sections~\ref{ex:sec}--\ref{pl:finish} apply it to prescribed
backgrounds and prove the approximation assertions.

The following parameters are used throughout. For the strip $j\ge2$ we write $l=L_{j-1}$, $L=L_j$, $Q=Q_j$, $H=H_j$, $H_p=H_{j-1}$ and $w=w_j$.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}l@{\quad}p{.4\textwidth}@{}}
$L_j=L_{j-1}^{5/4}$, \quad$Q_j=\exp((\log L_j)^2)$, \quad$H_1=1$, \quad$H_j=Q_jH_{j-1}$ &sizes, \eqref{ou:seq}\\
$w_j=\exp(-\sqrt{L_{j-1}})$, \quad$a_j=H_j(w_j/R_{j-1})^\alpha$ &width and amplitude of the strip $j\ge2$ (the formula for $a_j$ holds at the fixed point)\\
$T=L_1^{40}$ &final time\\
$\mu=L^{-40}$, \quad$\lambda_f=\lambda_f(\mu)$, \quad$h=\lambda_f\mu$ &frequency and growth rate of the wave, Lemma \ref{fr:lambda}\\
$r_0=L^{-78}$, \quad$r(s)=r_0e^{hs}$ &amplitude of the wave at the time $s\le0$\\
$S=c_0L/h$, \quad$s_e=-S$ &the wave is used for $s_e\le s\le0$\\
$D=\exp(\frac\alpha{100}\sqrt l)$, \quad$R_b=DQ^{1000}$ &regions in which the strips are compared, in units of the width\\
$M_a=Q^{C_M}$, \quad$d=D/(100M_a)$ &size $e^{-M_a}$ of the error; scale at which the kernel is cut off
\end{tabular}
\end{center}
Every section has its own conventions for constants, which are stated at its beginning. In general $C,c>0$ are constants which do not depend on $j$ and which may change from line to line, and $x\asymp y$ means $cx\le y\le Cx$. If a statement involves a number $m$ of derivatives, then the lower bound for $L_j$ may depend on $m$.

\section{The linearised operator with frozen coefficients}\label{fr:sec}

\subsection{Setting and conventions}\label{fr:setting}

\emph{Kernels.} Fix $0<\alpha<1$ and put $A_\alpha=(2\sqrt\pi\,\Gamma(1-\frac\alpha2))^{-1}$. For $v\in\mathbb R$ let
\begin{equation}\label{fr:G}
\begin{aligned}
G_\kappa(v)&=A_\alpha\int_0^\infty t^{-\frac{1+\alpha}2}\,e^{-\kappa^2t-\frac{v^2}{4t}}\,dt\qquad(\kappa>0),\\
G_0(v)&=-A_\alpha\int_0^\infty t^{-\frac{1+\alpha}2}\Bigl(1-e^{-\frac{v^2}{4t}}\Bigr)dt=-C_\alpha|v|^{1-\alpha}.
\end{aligned}
\end{equation}
The integrals converge because $\frac12<\frac{1+\alpha}2<1$. The last equality is the substitution $t\mapsto v^2t$,
and $C_\alpha>0$. Since $\lambda^{-1+\alpha/2}=\Gamma(1-\frac\alpha2)^{-1}\int_0^\infty t^{-\alpha/2}e^{-\lambda t}dt$
for $\lambda>0$, the formulas for the heat kernels show that $G_\kappa$ is the convolution kernel of
$(\kappa^2-\partial_y^2)^{-1+\alpha/2}$ on $\mathbb R$, and that $G(z)=\Gamma(1-\frac\alpha2)^{-1}\int_0^\infty
t^{-\alpha/2}(4\pi t)^{-1}e^{-|z|^2/(4t)}dt=c_\alpha|z|^{-\alpha}$ is the kernel of $(-\Delta)^{-1+\alpha/2}$ on
$\mathbb R^2$. Substitution of $|z|^2/(4t)$ for the integration variable gives
$c_\alpha=4^{\alpha/2-1}\Gamma(\alpha/2)/(\pi\Gamma(1-\alpha/2))$. This is the normalization used for the
plane kernel in Sections \ref{sec:nl} and \ref{ou:sec}. At horizontal frequency zero we subtract the constant
before integration. In fact, by Tonelli's theorem applied to the nonnegative difference of the heat kernels,
\[
\int_{\mathbb R}\bigl(G(r,0)-G(r,v)\bigr)\,dr
=A_\alpha\int_0^\infty t^{-(1+\alpha)/2}(1-e^{-v^2/(4t)})\,dt=-G_0(v).
\]
Thus $C_\alpha$ is precisely $g_0$ in \eqref{nl:Uform}. This renormalization of a one-dimensional kernel is distinct
from setting the constant Fourier coefficient on the torus to zero. Moreover
\[
G_\kappa(v)=\lim_{\rho\to\infty}\int_{-\rho}^{\rho}G(r,v)\cos(\kappa r)\,dr\qquad(\kappa>0).
\]
Indeed $J_\rho(t)=\int_{-\rho}^{\rho}e^{-r^2/(4t)}\cos(\kappa r)\,dr$ satisfies $|J_\rho(t)|\le\min\{2/\kappa,(4\pi
t)^{1/2}\}$ by the second mean value theorem, it converges to $(4\pi t)^{1/2}e^{-\kappa^2t}$ as $\rho\to\infty$, and
$t^{-1-\alpha/2}\min\{1,t^{1/2}\}$ is integrable on $(0,\infty)$, so that dominated convergence applies.
At finite $\rho$ Fubini's theorem follows from local integrability of $|r|^{-\alpha}$, which also dominates
$|G(r,v)|/c_\alpha$.

\emph{Profile.} Let $0<\varepsilon_0\le\frac14$, $E_+=[1-\varepsilon_0,1+\varepsilon_0]$, $E=E_+\cup(-E_+)$ and
$j(y)=\operatorname{sign}y$. Let $\varphi\in C_c^\infty(\mathbb R)$ be even, positive in the interior of $E$, zero
outside $E$, with $\int_{E_+}\varphi^2=1$. Put $p=j\varphi^2$ and $b(y)=\int_y^\infty p$. Then $p\in
C_c^\infty(\mathbb R)$ is odd, $b$ is even, $b'=-p$, $b=1$ for $|y|\le1-\varepsilon_0$ and $b=0$ for
$|y|\ge1+\varepsilon_0$. Let $U=G_0*p$, which is odd and smooth, and
\[
U_B(y)=U(y)+By\qquad(B\ge0).
\]
In particular, differentiation at a distance from $\operatorname{supp}p$ gives
$U'(0)=2(1-\alpha)C_\alpha\int_{E_+}y^{-\alpha}\varphi(y)^2\,dy>0$.

\emph{Operators.} $L^2$ denotes $L^2(E_+)$ with complex values, $\langle f,g\rangle=\int_{E_+}\bar f\,g\,dy$. We write
$\|\cdot\|$ for the norm of $L^2$, for the norm of $L^2\times L^2$ and for the corresponding operator norms. Let
$u=\varphi|_{E_+}$, so that $\|u\|=1$, and let $\Pi f=\langle u,f\rangle u$. For $\kappa\ge0$ and $y,y'\in E_+$ put
\[
G_\kappa^\pm(y,y')=G_\kappa(y-y')\pm G_\kappa(y+y'),\qquad
(T_\kappa^\pm f)(y)=\varphi(y)\int_{E_+}G_\kappa^\pm(y,y')\varphi(y')f(y')\,dy'.
\]
For $\kappa>0$ and $B\ge0$ let
\[
D_{\kappa,B}=U_B-T_\kappa^+,\qquad K_{\kappa,B}=U_B-T_\kappa^-,\qquad
\mathcal A_{\kappa,B}(P,Q)=(-i\kappa K_{\kappa,B}Q,\,-i\kappa D_{\kappa,B}P),\qquad S_{\kappa,B}(t)=e^{t\mathcal
A_{\kappa,B}} .
\]
$D_{\kappa,B}$ and $K_{\kappa,B}$ are bounded, self-adjoint and have real coefficients. The function
$(P,Q)(t)=S_{\kappa,B}(t)(P,Q)(0)$ is the solution of $P_t=-i\kappa KQ$, $Q_t=-i\kappa DP$. This is the equation
$f_t=i\kappa(-U_Bf+G_\kappa*(pf))$ in $L^2(E,\varphi^2dy)$ for the class $f$ with $j\varphi f=P+jQ$, that is,
$f=(jP+Q)/\varphi$ almost everywhere, where $P,Q$ are extended to $E$ as even functions.
Indeed $\varphi f=jP+Q$, so one recovers $P,Q$ on $E_+$ as the odd and even parts, respectively, of $\varphi f$.
Moreover $pf=\varphi(P+jQ)$ is in $L^1(E)$, with zero extension off $E$. Taking the odd and even parts of
$\varphi f_t$ gives precisely the two equations above.
We omit the indices $\kappa,B$ if no confusion is possible. For a negative horizontal frequency $-\kappa$ the system is $P_t=i\kappa KQ$,
$Q_t=i\kappa DP$ with the same $K,D$. Its solutions are the complex conjugates of the solutions considered here, and
we do not discuss it any further. If $M$ is a bounded measurable function on $E_+\times E_+$, then
\begin{equation}\label{fr:sup}
\Bigl|\iint_{E_+^2}\overline{f(y)}\varphi(y)M(y,y')\varphi(y')g(y')\,dy\,dy'\Bigr|\le\sup|M|\;\|f\|\,\|g\| ,
\end{equation}
because $\int_{E_+}\varphi|f|\le\|f\|$. If $P,Q$ are extended to $E$ as even functions and $v=P+jQ$, then
$\|\varphi f\|_{L^2(E)}^2=\|v\|_{L^2(E)}^2=2\|(P,Q)\|^2$. Thus the correspondence preserves operator norms under
conjugation. Quotients by $\varphi$ of general energy vectors are weighted $L^2$ classes. For instance
$P=1,\ Q=0$ gives $1/\varphi$ on the interior of $E_+$, which is unbounded at either endpoint. We use pointwise
values on a closed interval only after obtaining a continuous representative. It is unique because $\varphi>0$
on the interior. For the eigenfunctions see Lemmas \ref{fr:D}(iii) and \ref{fr:smooth}.

\emph{Constants.} $C,c>0$ depend only on $\alpha$; they do not depend on $\kappa$, $B$, $\varepsilon_0$ or the shape
of $\varphi$. The constants $C_n$ may depend also on the integer $n$ and on the profile $\varphi$, but not on
$\kappa,B$. Generic constants may change between successive inequalities, even on the same line. This convention excludes constants fixed explicitly. We write $x\asymp y$ if $cx\le y\le Cx$. We put
\[
\vartheta=\vartheta(\kappa,B)=B+\min\{1,\kappa^{1+\alpha}\},\qquad \delta_0=C_0\,\varepsilon_0^{1-\alpha},
\]
where $C_0\ge1$ depends only on $\alpha$ and is chosen in the proof of Lemma \ref{fr:elem}. A finite number of times
we shall assume that $\delta_0$ is smaller than a constant depending only on $\alpha$. This fixes
$\varepsilon_0=\varepsilon_0(\alpha)$ once and for all. \emph{There is no upper restriction on $B\ge0$ unless this is
stated.}

\subsection{Kernels}

\begin{lemma}\label{fr:kernels}
Let $\kappa>0$.
\begin{itemize}
\item[(i)] $G_\kappa$ is even, continuous and positive, it is decreasing in $|v|$ and in $\kappa$, and
$G_\kappa(0)=g_\alpha\kappa^{-(1-\alpha)}$ with $g_\alpha=A_\alpha\Gamma(\frac{1-\alpha}2)$.
\item[(ii)] For fixed $v>0$ the number $-G_\kappa'(v)$ is positive and nonincreasing in $\kappa\in[0,\infty)$, and
$-G_0'(v)=(1-\alpha)C_\alpha v^{-\alpha}$. Consequently
\[
|G_\kappa(v)-G_\kappa(v')|\le C_\alpha|v-v'|^{1-\alpha}\qquad(\kappa\ge0,\ v,v'\in\mathbb R).
\]
\item[(iii)] $R_\kappa(v)=G_0(v)-G_\kappa(v)+G_\kappa(0)$ is even and of class $C^1$. For fixed $v>0$ the number
$-R_\kappa'(v)$ is positive and nondecreasing in $\kappa\in(0,\infty)$, and
\[
-R_\kappa'(v)\le\min\{C\kappa^{1+\alpha}v,\,(1-\alpha)C_\alpha v^{-\alpha}\},\qquad
-R_\kappa'(v)\ge c\,\kappa^{1+\alpha}v\quad\text{if }\kappa\le1\text{ and }v\le3 .
\]
\item[(iv)] $\kappa\mapsto G_\kappa$ is a real analytic map from $(0,\infty)$ into the bounded continuous functions on
$\mathbb R$, $0<-\partial_\kappa G_\kappa(v)\le C\kappa^{-(2-\alpha)}$, and for every $\rho>0$ there is $c_\rho>0$,
depending only on $\rho$ and $\alpha$, such that $-\partial_\kappa G_\kappa(v)\ge c_\rho\,\kappa^{-(2-\alpha)}$ if
$\kappa|v|\le\rho$.
\item[(v)] If $0<\kappa<\kappa'$ and $0\ne F\in L^2(\mathbb R)$ has compact support, then
\[
\iint\overline{F(y)}\,G_\kappa(y-y')F(y')\,dy\,dy'>\iint\overline{F(y)}\,G_{\kappa'}(y-y')F(y')\,dy\,dy'>0 .
\]
\end{itemize}
\end{lemma}

\begin{proof}
(i) This is clear from \eqref{fr:G}; $G_\kappa(0)$ is a Gamma integral.

(ii) Differentiating \eqref{fr:G} we get, for $v>0$ and $\kappa\ge0$,
\[
-G_\kappa'(v)=A_\alpha\frac v2\int_0^\infty t^{-\frac{3+\alpha}2}e^{-\kappa^2t-\frac{v^2}{4t}}\,dt ,
\]
which proves the first sentence. Hence, for $0\le v<v'$, $0\le G_\kappa(v)-G_\kappa(v')\le
G_0(v)-G_0(v')=C_\alpha(v'^{1-\alpha}-v^{1-\alpha})\le C_\alpha(v'-v)^{1-\alpha}$. The general case follows because
$G_\kappa$ is even and $||v|-|v'||\le|v-v'|$.

(iii) By \eqref{fr:G}, $R_\kappa(v)=-A_\alpha\int_0^\infty
t^{-\frac{1+\alpha}2}(1-e^{-\kappa^2t})(1-e^{-v^2/(4t)})\,dt$. Therefore, for $v>0$,
\[
-R_\kappa'(v)=A_\alpha\frac v2\int_0^\infty t^{-\frac{3+\alpha}2}(1-e^{-\kappa^2t})\,e^{-\frac{v^2}{4t}}\,dt
=A_\alpha\frac v2\,\kappa^{1+\alpha}\int_0^\infty r^{-\frac{3+\alpha}2}(1-e^{-r})\,e^{-\frac{\kappa^2v^2}{4r}}\,dr .
\]
The first expression is positive, nondecreasing in $\kappa$ and at most $-G_0'(v)$. In the second one we drop the last
exponential for the upper bound; $\int_0^\infty r^{-(3+\alpha)/2}(1-e^{-r})dr$ is finite. If $\kappa v\le3$ the last
exponential is at least $e^{-9/(4r)}$, which gives the lower bound. Since $R_\kappa'(v)\to0$ as $v\to0$, $R_\kappa$ is
of class $C^1$.

(iv) For $\kappa$ in a compact subset of $(0,\infty)$ the derivatives of order $n$ in $\kappa$ of the integrand in
\eqref{fr:G} are bounded by a constant times $t^{-(1+\alpha)/2}(1+t)^ne^{-ct}$ with some $c>0$, uniformly in $v$. This
is integrable. In a small complex disc about any fixed $\kappa>0$ we still have
$\operatorname{Re}(\kappa^2)\ge c>0$, so the same domination gives complex differentiability in the supremum
norm by differentiation under the integral. Restriction to the positive axis proves real analyticity. The other
assertions follow from
\[
-\partial_\kappa G_\kappa(v)=2\kappa A_\alpha\int_0^\infty t^{\frac{1-\alpha}2}e^{-\kappa^2t-\frac{v^2}{4t}}dt
=2A_\alpha\,\kappa^{-(2-\alpha)}\int_0^\infty r^{\frac{1-\alpha}2}e^{-r-\frac{\kappa^2v^2}{4r}}\,dr .
\]

(v) Let $\widehat F(\omega)=\int e^{-i\omega y}F(y)\,dy$. From $e^{-v^2/(4t)}=(t/\pi)^{1/2}\int
e^{-t\omega^2+iv\omega}d\omega$ we get
\[
\iint\overline{F(y)}\,e^{-\frac{(y-y')^2}{4t}}F(y')\,dy\,dy'=(t/\pi)^{1/2}\int e^{-t\omega^2}|\widehat
F(\omega)|^2d\omega>0 .
\]
Strict positivity follows from Plancherel's theorem and $F\ne0$. Multiply by
$A_\alpha t^{-(1+\alpha)/2}(e^{-\kappa^2t}-e^{-\kappa'^2t})>0$, respectively by $A_\alpha
t^{-(1+\alpha)/2}e^{-\kappa'^2t}$, and integrate in $t$. All integrals converge absolutely since $F\in L^1(\mathbb
R)$.
\end{proof}

\begin{lemma}\label{fr:elem}
Let $\kappa>0$, $B\ge0$ and $y,y'\in E_+$.
\begin{itemize}
\item[(i)] $0<G^-_\kappa(y,y')\le G^-_0(y,y')\le C$, and $G_\kappa^-(y,y')\ge c$ if $\kappa\le1$. Moreover
$U(y)=\int_{E_+}G_0^-(y,y')p(y')dy'$ and
\[
c(1+B)\le U_B(y)\le C(1+B),\qquad |U_B(y)-U_B(1)|\le\delta_0(1+B).
\]
\item[(ii)] $|G^\pm_{\kappa}(y,y')-G^\pm_{\kappa}(1,y')|\le\delta_0$, and $\|(1-\Pi)T^\pm_\kappa\|\le\delta_0$.
\item[(iii)] Put $\gamma_{\kappa,B}(y)=By+\int_{E_+}(G_0^--G_\kappa^-)(y,y')\,p(y')\,dy'$. Then
$K_{\kappa,B}u=\gamma_{\kappa,B}\,u$ and
\[
c\,\vartheta\le\gamma_{\kappa,B}(y)\le C\vartheta,\qquad
|\gamma_{\kappa,B}(y)-\gamma_{\kappa,B}(1)|\le\delta_0\vartheta .
\]
\end{itemize}
\end{lemma}

\begin{proof}
We have $|y-y'|\le2\varepsilon_0\le\frac12$, $\frac32\le y+y'\le\frac52$ and $\frac34\le y\le\frac54$.

(i) For $\kappa\ge0$ we have $G_\kappa^-(y,y')=\int_{|y-y'|}^{y+y'}(-G_\kappa'(v))\,dv$. By Lemma \ref{fr:kernels}(ii)
this is positive and nonincreasing in $\kappa$. It is therefore at most $G_0^-(y,y')\le C$, and for $\kappa\le1$ it is
at least $\int_{1/2}^{3/2}(-G_1'(v))\,dv=c$; the lower bound holds also for $\kappa=0$. Since $p$ is odd,
$U(y)=\int_{\mathbb R}G_0(y-y')p(y')dy'=\int_{E_+}G_0^-(y,y')p(y')dy'$. As $\int_{E_+}p=1$ we get $c\le U\le C$, and
the bounds for $U_B$ follow. By Lemma \ref{fr:kernels}(ii),
\begin{equation}\label{fr:osc}
|G_\kappa^\pm(y,y')-G_\kappa^\pm(1,y')|\le2C_\alpha|y-1|^{1-\alpha}\le2C_\alpha\varepsilon_0^{1-\alpha}\qquad(\kappa\ge0).
\end{equation}
With $\kappa=0$ this gives
$|U_B(y)-U_B(1)|\le2C_\alpha\varepsilon_0^{1-\alpha}+B\varepsilon_0\le(2C_\alpha+1)\varepsilon_0^{1-\alpha}(1+B)$.

(ii) The first inequality is \eqref{fr:osc}. If $f\perp u$, then $\int_{E_+}\bar f\varphi=0$ and therefore
\[
\langle f,T_\kappa^\pm
g\rangle=\iint_{E_+^2}\overline{f(y)}\varphi(y)\bigl(G^\pm_\kappa(y,y')-G^\pm_\kappa(1,y')\bigr)\varphi(y')g(y')\,dy\,dy' .
\]
By \eqref{fr:sup} this is at most $2C_\alpha\varepsilon_0^{1-\alpha}\|f\|\|g\|$ in absolute value.

(iii) $K_{\kappa,B}u=\varphi\,\bigl(U_B-\int_{E_+}G_\kappa^-(\cdot,y')p(y')dy'\bigr)=\gamma_{\kappa,B}u$ by (i). Next
\[
(G_0^--G_\kappa^-)(y,y')=R_\kappa(y-y')-R_\kappa(y+y')=\int_{|y-y'|}^{y+y'}(-R_\kappa'(v))\,dv .
\]
For $\kappa\le1$ this lies between $c\kappa^{1+\alpha}$ and $C\kappa^{1+\alpha}$ by Lemma \ref{fr:kernels}(iii),
because $\int_{|y-y'|}^{y+y'}v\,dv=2yy'$. It is nondecreasing in $\kappa$ and at most $G_0^-\le C$. Hence it is
comparable to $\min\{1,\kappa^{1+\alpha}\}$ for all $\kappa>0$, and $\gamma_{\kappa,B}\asymp\vartheta$. For
$\kappa\le1$ the derivative in $y$ of $R_\kappa(y-y')-R_\kappa(y+y')$ is at most $C\kappa^{1+\alpha}$ in absolute
value, so that its oscillation is at most $C\varepsilon_0\kappa^{1+\alpha}$. For $\kappa\ge1$ we use \eqref{fr:osc}
for $\kappa$ and for $0$. Together with $|By-B|\le B\varepsilon_0$ this gives
$|\gamma_{\kappa,B}(y)-\gamma_{\kappa,B}(1)|\le C\varepsilon_0^{1-\alpha}\vartheta$. We choose $C_0$ so large that all
the constants in front of $\varepsilon_0^{1-\alpha}$ in this proof are at most $C_0$.
\end{proof}

\subsection{The operator \texorpdfstring{$K$}{K}}

\begin{lemma}\label{fr:K}
Let $\kappa>0$, $B\ge0$, $K=K_{\kappa,B}$ and $\gamma=\gamma_{\kappa,B}$.
\begin{itemize}
\item[(i)] For $f=\varphi g\in L^2$,
\[
\langle
f,Kf\rangle=\frac12\iint_{E_+^2}p(y)p(y')\,G_\kappa^-(y,y')\,|g(y)-g(y')|^2\,dy\,dy'+\int_{E_+}\gamma\,|f|^2\,dy .
\]
\item[(ii)] $c\bigl[(1+B)(1-\Pi)+B+\min\{1,\kappa^{1+\alpha}\}\bigr]\le K\le C(1+B)$ as quadratic forms.
\item[(iii)] $c\vartheta\le\langle u,Ku\rangle\le C\vartheta$,\quad $\|(1-\Pi)Ku\|\le\delta_0\vartheta$,\quad
$\|(1-\Pi)K^{-1}u\|\le C\delta_0/(1+B)$.
\item[(iv)] If $f\in L^2$ and $f\ge0$, then $K^{-1}f\ge f/U_B\ge0$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) Here $g\in L^2(E_+,p\,dy)$ and the kernel is bounded and symmetric. Expanding the square, the first term on the
right is
\[
\int_{E_+}p|g|^2\Bigl(\int_{E_+}G_\kappa^-(y,y')p(y')\,dy'\Bigr)dy-\iint_{E_+^2}p(y)p(y')G_\kappa^-(y,y')\overline{g(y)}g(y')\,dy\,dy' .
\]
The inner integral equals $U_B-\gamma$ by the definition of $\gamma$ and Lemma \ref{fr:elem}(i), and the double
integral is $\langle f,T_\kappa^-f\rangle$. So the expression is $\langle f,(U_B-\gamma)f\rangle-\langle
f,T_\kappa^-f\rangle=\langle f,Kf\rangle-\int\gamma|f|^2$.

(ii) The upper bound follows from Lemma \ref{fr:elem}(i) and \eqref{fr:sup}. For the lower bound note that
\[
\frac12\iint_{E_+^2}p(y)p(y')|g(y)-g(y')|^2dy\,dy'=\int_{E_+}p|g|^2-\Bigl|\int_{E_+}pg\Bigr|^2=\langle
f,(1-\Pi)f\rangle .
\]
If $\kappa\le1$, then (i) and Lemma \ref{fr:elem}(i),(iii) give $K\ge c(1-\Pi)+c\vartheta$, and $\vartheta\ge B\ge
B(1-\Pi)$. If $\kappa\ge1$, then $\vartheta=1+B$ and (i) gives $K\ge\gamma\ge c(1+B)$.

(iii) The first two statements follow from $Ku=\gamma u$ and Lemma \ref{fr:elem}(iii), since
$(1-\Pi)Ku=(1-\Pi)(\gamma-\gamma(1))u$. Let $K^{-1}u=z_0u+z_1$ with $z_1\perp u$. By (ii), $0<z_0=\langle
u,K^{-1}u\rangle\le C/\vartheta$. The scalar product of $K(z_0u+z_1)=u$ with $z_1$ is $\langle
z_1,Kz_1\rangle=-z_0\langle z_1,Ku\rangle$. Hence $c(1+B)\|z_1\|^2\le(C/\vartheta)\,\delta_0\vartheta\,\|z_1\|$.

(iv) Write $K=U_B^{1/2}(1-\widetilde T)U_B^{1/2}$ with $\widetilde T=U_B^{-1/2}T_\kappa^-U_B^{-1/2}$. The operator
$\widetilde T$ is self-adjoint and has a nonnegative kernel, and by (ii) there is $c'\in(0,1)$, depending on
$\kappa,B$, with $1-\widetilde T\ge c'$. Hence $|\langle f,\widetilde Tf\rangle|\le\langle|f|,\widetilde
T|f|\rangle\le(1-c')\|f\|^2$ for all $f$, that is $\|\widetilde T\|\le1-c'$. So
$K^{-1}=U_B^{-1/2}\sum_{n\ge0}\widetilde T^n\,U_B^{-1/2}$. All terms of the series preserve nonnegative functions, and
the term with $n=0$ is $f\mapsto f/U_B$.
\end{proof}

\subsection{The operator \texorpdfstring{$D$}{D}}

\begin{lemma}\label{fr:D}
There is $c_*>0$, depending only on $\alpha$, such that the following holds for $\kappa>0$ and $B\ge0$, if
$\varepsilon_0$ is small.
\begin{itemize}
\item[(i)] $D_{\kappa,B}\le U_B\le C(1+B)$ and $\|D_{\kappa,B}\|\le C(1+B+\kappa^{-(1-\alpha)})$. If
$\kappa\le\kappa'$, $B\le B'$ and $(\kappa,B)\neq(\kappa',B')$, then $\langle f,D_{\kappa,B}f\rangle<\langle
f,D_{\kappa',B'}f\rangle$ for all $f\ne0$. The same monotonicity holds for $K$.
\item[(ii)] $\langle f,D_{\kappa,B}f\rangle\ge3c_*(1+B)\|f\|^2$ for $f\perp u$, and
$\|(1-\Pi)D_{\kappa,B}u\|\le2\delta_0(1+B)$.
\item[(iii)] The spectrum of $D_{\kappa,B}$ in $(-\infty,3c_*(1+B))$ is empty or consists of one simple eigenvalue.
Let $m(\kappa,B)=\inf\operatorname{spec}D_{\kappa,B}$ and $\Omega=\{(\kappa,B):\kappa>0,\ B\ge0,\
m(\kappa,B)<2c_*(1+B)\}$. For $(\kappa,B)\in\Omega$ the eigenvalue $m(\kappa,B)$ has a unique eigenfunction
$v_{\kappa,B}$ with $\|v_{\kappa,B}\|=1$ which is positive in the interior of $E_+$. We have $\langle
f,D_{\kappa,B}f\rangle\ge3c_*(1+B)\|f\|^2$ for $f\perp v_{\kappa,B}$, and
\[
\Bigl|\frac{v_{\kappa,B}}{\varphi}-1\Bigr|\le C\delta_0\le\frac12\qquad\text{on }E_+ .
\]
On $\Omega$ the function $m$ is $C^\infty$ and $\frac34\le\partial_Bm\le\frac54$. For every $\rho>0$ there is
$c_\rho>0$, depending on $\rho,\alpha$ only, with
\[
c_\rho\,\kappa^{-(2-\alpha)}\le\partial_\kappa m\le C\kappa^{-(2-\alpha)}\qquad\text{on }\Omega\cap\{\kappa\le\rho\}.
\]
\item[(iv)] For every $B\ge0$ there is exactly one $\kappa_c(B)>0$ with $0\in\operatorname{spec}D_{\kappa_c(B),B}$. We
have $m(\kappa,B)<0$ for $\kappa<\kappa_c(B)$ and $m(\kappa,B)>0$ for $\kappa>\kappa_c(B)$. The function $\kappa_c$ is
$C^\infty$ and strictly decreasing on $[0,\infty)$. With $\kappa_0:=\kappa_c(0)$,
\[
c(1+B)\le\kappa_c(B)^{-(1-\alpha)}\le C(1+B),\qquad cB\le\kappa_c(B)^{-(1-\alpha)}-\kappa_0^{-(1-\alpha)}\le CB .
\]
In particular $\kappa_0\asymp1$, and $1+B\le C\kappa^{-(1-\alpha)}$ if $\kappa\le\kappa_c(B)$.
\item[(v)] For all $B\ge0$,
\[
\begin{aligned}
|m(\kappa,B)|&\asymp\kappa^{-(1-\alpha)}-\kappa_c(B)^{-(1-\alpha)}\asymp\kappa^{-(1-\alpha)}\Bigl(1-\frac{\kappa}{\kappa_c(B)}\Bigr)&&(0<\kappa\le\kappa_c(B)),\\
m(\kappa,B)&\ge c\bigl(\kappa_c(B)^{-(1-\alpha)}-\kappa^{-(1-\alpha)}\bigr)\ge
c\,(\kappa-\kappa_c(B))&&(\kappa_c(B)\le\kappa\le\kappa_0+1).
\end{aligned}
\]
In particular $m(\kappa,B)\le-c\,\kappa^{-(1-\alpha)}$ for all $B\ge0$ and $\kappa\le\frac23\kappa_c(B)$;
$c|\kappa-\kappa_0|\le|m(\kappa,0)|\le C|\kappa-\kappa_0|$ for $\frac12\kappa_0\le\kappa\le\kappa_0+1$; and
$D_{\kappa,B}\ge c\,\delta(1+B)$ for all $B\ge0$, $0<\delta\le1$ and $\kappa\ge\kappa_0+\delta$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) For $f\in L^2$ let $F$ be the even (for $T^+_\kappa$) or odd (for $T_\kappa^-$) extension of $\varphi f$ to
$\mathbb R$, which vanishes outside $E$. Then $\langle f,T_\kappa^\pm
f\rangle=\frac12\iint\overline{F(y)}G_\kappa(y-y')F(y')\,dy\,dy'$, and $F\ne0$ if $f\neq0$. By Lemma
\ref{fr:kernels}(v) the operators $T_\kappa^\pm$ are nonnegative, and their forms are strictly decreasing in $\kappa$.
This, $y\ge\frac34$ and $\|T_\kappa^+\|\le2G_\kappa(0)$ give (i).

(ii) Choose $c_*$ with $U_B\ge4c_*(1+B)$ on $E_+$, and let $\delta_0\le c_*$. For $f\perp u$ Lemma \ref{fr:elem}(ii)
gives $\langle f,Df\rangle\ge4c_*(1+B)\|f\|^2-\delta_0\|f\|^2$. Moreover
$(1-\Pi)Du=(1-\Pi)(U_B-U_B(1))u-(1-\Pi)T_\kappa^+u$ has norm at most $\delta_0(1+B)+\delta_0$.

(iii) If the spectral projection of $D$ for $(-\infty,3c_*(1+B))$ had rank at least two, its range would contain some
$f\neq0$ with $f\perp u$, and then $\langle f,Df\rangle<3c_*(1+B)\|f\|^2$, which contradicts (ii). This proves the
first sentence, and by the spectral theorem also the bound for $f\perp v_{\kappa,B}$. Let $(\kappa,B)\in\Omega$, and
let $v$ be a real normalized eigenfunction for $m=m(\kappa,B)$. Since the kernel of $T_\kappa^+$ is nonnegative,
$\langle|v|,(D-m)|v|\rangle\le\langle v,(D-m)v\rangle=0$. As $D-m\ge0$, this implies $(D-m)|v|=0$, that is
\[
(U_B-m)|v|=\varphi\int_{E_+}G_\kappa^+(\cdot,y')\varphi(y')|v(y')|\,dy' .
\]
The integral is continuous by dominated convergence and positive since $\varphi|v|$ is nonzero and nonnegative.
As $U_B-m\ge2c_*(1+B)>0$, division gives a continuous representative of $|v|/\varphi$ on $E_+$.
In particular $|v|>0$ in the interior of $E_+$, and by simplicity
$v=\pm|v|$. We take $v=|v|=v_{\kappa,B}$. Let $v=a_vu+v_1$ with $v_1\perp u$. The scalar product of $(D-m)v=0$ with
$v_1$ and (ii) give $c_*(1+B)\|v_1\|^2\le\langle v_1,(D-m)v_1\rangle=-a_v\langle
v_1,Du\rangle\le2\delta_0(1+B)\|v_1\|$. Hence $\|v_1\|\le C\delta_0$, and $1\ge a_v\ge1-C\delta_0$ because
$a_v=\int\varphi v>0$. Let $X(y)=\int_{E_+}G_\kappa^+(y,y')\varphi(y')v(y')dy'$. Then $v/\varphi=X/(U_B-m)$,
$|X(y)-X(1)|\le\delta_0$ by Lemma \ref{fr:elem}(ii), and $|U_B(y)-U_B(1)|\le C\delta_0(U_B(1)-m)$. With
$\Lambda=X(1)/(U_B(1)-m)$ we obtain $|v/\varphi-\Lambda|\le C\delta_0(\Lambda+1)$. Integrating against $\varphi^2$
gives $|a_v-\Lambda|\le C\delta_0(\Lambda+1)$, so that $|\Lambda-1|\le C\delta_0$ and $|v/\varphi-1|\le C\delta_0$, if
$\varepsilon_0$ is small.

By Lemma \ref{fr:kernels}(iv) and \eqref{fr:sup}, $D_{\kappa,B}$ and $K_{\kappa,B}$ are real analytic functions of
$(\kappa,B)$ in the operator norm. They are affine in $B$ and defined also for $B$ slightly negative. In particular
$m$ is continuous and $\Omega$ is relatively open. To see the local dependence of an isolated simple
eigenvalue, surround it by a circle $\mathcal C$ in the resolvent set enclosing no other spectrum.
For nearby parameters the spectral projection
$(2\pi i)^{-1}\int_{\mathcal C}(z-D)^{-1}\,dz$ is real analytic, by the uniformly convergent Neumann
expansion of the resolvent on the circle. For the spectral theorem and the dependence of the projection on parameters, see \cite[Ch.~VI, \S5.3 and Ch.~VII, \S1.3, Thm.~1.7]{Kato}. Its rank stays one since the projection changes by less than one in
norm. Projecting the original real eigenvector and normalizing gives a real analytic unit eigenvector with
positive overlap with $u$, hence the chosen $v_{\kappa,B}$. The eigenvalue $m=\langle v,Dv\rangle$ is real
analytic there and differentiation using $\|v\|=1$ gives $\partial m=\langle v,(\partial D)v\rangle$.
For $\partial=\partial_B$
this is $\int y\,v^2\in[\frac34,\frac54]$. For $\partial=\partial_\kappa$ it is
\[
\partial_\kappa m=\iint_{E_+^2}\varphi(y)v(y)\bigl(-\partial_\kappa G_\kappa^+(y,y')\bigr)\varphi(y')v(y')\,dy\,dy' .
\]
Here $v\ge0$, $\frac14\le(\int\varphi v)^2=a_v^2\le1$, and $-\partial_\kappa G^+_\kappa(y,y')$ is bounded above and,
for $\kappa\le\rho$, below by constants times $\kappa^{-(2-\alpha)}$ according to Lemma \ref{fr:kernels}(iv).

(iv) Fix $B$. Since $|G_\kappa(v)-G_\kappa(0)|\le C$ for $|v|\le\frac52$, we have
$G_\kappa^+\ge2g_\alpha\kappa^{-(1-\alpha)}-C$ on $E_+^2$, and $G_\kappa^+\le2g_\alpha\kappa^{-(1-\alpha)}$. Therefore
\begin{equation}\label{fr:mbounds}
4c_*(1+B)-2g_\alpha\kappa^{-(1-\alpha)}\le m(\kappa,B)\le\langle u,D_{\kappa,B}u\rangle\le
C(1+B)-2g_\alpha\kappa^{-(1-\alpha)} .
\end{equation}
So the continuous nondecreasing function $m(\cdot,B)$ is negative for small $\kappa$ and positive for large $\kappa$.
At a zero we are in $\Omega$, where $\partial_\kappa m>0$. Hence there is exactly one zero $\kappa_c(B)$. By (iii),
$0\in\operatorname{spec}D_{\kappa,B}$ implies $m(\kappa,B)=0$ or that $m(\kappa,B)<0$ and $0$ is a second point of the
spectrum below $3c_*(1+B)$; the latter is impossible. Inserting $\kappa=\kappa_c(B)$ in \eqref{fr:mbounds} gives
$\kappa_c(B)^{-(1-\alpha)}\asymp1+B$, in particular $\kappa_c(B)\le C$. By the implicit function theorem $\kappa_c$ is
$C^\infty$ and $\kappa_c'=-\partial_Bm/\partial_\kappa m<0$, and by (iii)
\[
\frac{d}{dB}\,\kappa_c(B)^{-(1-\alpha)}=(1-\alpha)\,\kappa_c(B)^{-(2-\alpha)}\,\frac{\partial_Bm}{\partial_\kappa
m}(\kappa_c(B),B)\in[c,C].
\]
Integration in $B$ proves the last bounds.

(v) If $\kappa\le\kappa_c(B)$, then $(\kappa',B)\in\Omega$ for all $\kappa'\in[\kappa,\kappa_c(B)]$, and
$\kappa_c(B)\le\kappa_0\le C$. So $|m(\kappa,B)|=\int_\kappa^{\kappa_c(B)}\partial_\kappa
m\,d\kappa'\asymp\int_\kappa^{\kappa_c(B)}\kappa'^{-(2-\alpha)}d\kappa'$, which is the first relation. The second one
follows from $(1-\alpha)(1-x)\le1-x^{1-\alpha}\le1-x$ for $0\le x\le1$. Let $\kappa_c(B)\le\kappa\le\kappa_0+1$. If
$(\kappa,B)\in\Omega$, then $(\kappa',B)\in\Omega$ for $\kappa_c(B)\le\kappa'\le\kappa$ by monotonicity, and
integration of $\partial_\kappa m$ gives the lower bound. If $(\kappa,B)\notin\Omega$, then
$m(\kappa,B)\ge2c_*(1+B)\ge c\,\kappa_c(B)^{-(1-\alpha)}$. The last inequality in the second line is the mean value
theorem, since $\kappa_0+1\le C$. Of the particular cases, only two need an explanation. The bound $|m(\kappa,0)|\le
C|\kappa-\kappa_0|$ for $\kappa\ge\frac12\kappa_0$ follows from
$|m(\kappa,0)-m(\kappa_0,0)|\le\|D_{\kappa,0}-D_{\kappa_0,0}\|$ and Lemma \ref{fr:kernels}(iv). If
$\kappa\ge\kappa_0+\delta$, then by (i) $D_{\kappa,B}\ge D_{\kappa_0+\delta,0}+By\ge m(\kappa_0+\delta,0)+\frac34B\ge
c\,\delta+\frac34B$.
\end{proof}

\subsection{The unstable region: real eigenvalues}

For all $\kappa>0$, $B\ge0$ set $H=H_{\kappa,B}=K^{1/2}DK^{1/2}$. We first study the unstable region
$0<\kappa<\kappa_c(B)$, where $m=m(\kappa,B)<0$. We recall that $\vartheta\le1+B$.

\begin{lemma}\label{fr:spec}
Let $B\ge0$ and $0<\kappa<\kappa_c(B)$.
\begin{itemize}
\item[(i)] The spectrum of $H$ in $(-\infty,c(1+B)\vartheta)$ is one simple eigenvalue $-\tau^2$,
$\tau=\tau(\kappa,B)>0$. Put $\sigma=\sigma(\kappa,B)=\kappa\tau$. Then
\[
\operatorname{spec}\mathcal A_{\kappa,B}=\{\sigma,-\sigma\}\cup\{\pm i\kappa\sqrt h:\ h\in\operatorname{spec}H,\
h>0\},
\]
and $\sigma,-\sigma$ are algebraically simple. They are the only real points of the spectrum.
\item[(ii)] $c\,|m|\,\vartheta\le\tau^2\le C\,|m|\,\vartheta$.
\item[(iii)] There is exactly one pair of real functions $\xi,\eta\in L^2$ with
\begin{equation}\label{fr:xieta}
K\eta=\xi,\qquad D\xi=-\tau^2\eta,\qquad\langle\xi,\eta\rangle=1,\qquad a:=\langle u,\xi\rangle>0 .
\end{equation}
Let $\xi=au+\xi_1$ and $\eta=\beta u+\eta_1$ with $\xi_1,\eta_1\perp u$. Then $a\asymp\|\xi\|\asymp\vartheta^{1/2}$,
$\beta\asymp\|\eta\|\asymp\vartheta^{-1/2}$, and
\[
\|\xi_1\|\le C\delta_0\,a,\qquad \|\eta_1\|\le C\delta_0\min\Bigl\{\frac{\vartheta^{1/2}}{1+B},\
\frac{1+B}{|m|\,\vartheta^{1/2}}\Bigr\}.
\]
\item[(iv)] If $\langle\eta,e\rangle=0$ and $\langle\xi,f\rangle=0$, then
\[
c(1+B)\|e\|^2\le\langle e,De\rangle\le C(1+B)\|e\|^2,\qquad c(1+B)\|f\|^2\le\langle f,Kf\rangle\le C(1+B)\|f\|^2 .
\]
\end{itemize}
\end{lemma}

\begin{proof}
(i) By Lemma \ref{fr:K}(ii), $K\ge c\vartheta>0$. With $g=K^{-1/2}v_{\kappa,B}$ we have $\langle g,Hg\rangle=m<0$, so
$\inf\operatorname{spec}H<0$. If $K^{1/2}g\perp u$, then Lemma \ref{fr:D}(ii) gives $\langle
g,Hg\rangle\ge3c_*(1+B)\langle g,Kg\rangle\ge c(1+B)\vartheta\|g\|^2$. This condition defines a subspace of
codimension one. As in the proof of Lemma \ref{fr:D}(iii), the spectral projection of $H$ for
$(-\infty,c(1+B)\vartheta)$ has rank one. This proves the statement on $H$.

In the variables $e=K^{-1/2}P$, $f=K^{1/2}Q$ the operator $\mathcal A$ becomes $\widetilde{\mathcal A}(e,f)=(-i\kappa
f,-i\kappa He)$. The equation $(\widetilde{\mathcal A}-\zeta)(e,f)=(g_1,g_2)$ is equivalent to
\[
f=\frac i\kappa(g_1+\zeta e),\qquad -i\kappa\Bigl(H+\frac{\zeta^2}{\kappa^2}\Bigr)e=g_2+\frac{i\zeta}\kappa g_1 .
\]
Hence $\zeta\in\operatorname{spec}\mathcal A$ if and only if $-\zeta^2/\kappa^2\in\operatorname{spec}H$, which is the
formula for the spectrum. Let $w$ be a unit eigenvector of $H$ for $-\tau^2$. The space $w^\perp\times w^\perp$ is
invariant under $\widetilde{\mathcal A}$, and there the spectrum is contained in $i\mathbb R$, by the same computation
with $H|_{w^\perp}\geq c(1+B)\vartheta$. On the complementary space $\mathbb Cw\times\mathbb Cw$ the operator has the
two distinct eigenvalues $\pm\kappa\tau$. So these are algebraically simple.

(ii) With $f=K^{1/2}g$ we have
\begin{equation}\label{fr:quot}
-\tau^2=\inf_{f\ne0}\frac{\langle f,Df\rangle}{\langle f,K^{-1}f\rangle}.
\end{equation}
Taking $f=v_{\kappa,B}$ and using $K^{-1}\le C/\vartheta$ we get $-\tau^2\le-c\,|m|\,\vartheta$. For the other bound
let $r=(1-\Pi)Du$ and let $D_1$ be the operator $(1-\Pi)D$ on $u^\perp$. By Lemma \ref{fr:D}(ii), $D_1\ge3c_*(1+B)$
and $\|r\|\le2\delta_0(1+B)$. Let $e_*=u-D_1^{-1}r$. For $f=f_0u+f_1$, $f_1\perp u$, completing the square gives
\[
\langle f,Df\rangle=\langle f_1+f_0D_1^{-1}r,\,D_1(f_1+f_0D_1^{-1}r)\rangle+|f_0|^2s,\qquad s=\langle
u,Du\rangle-\langle r,D_1^{-1}r\rangle=\langle e_*,De_*\rangle .
\]
Since $\|e_*\|^2=1+\|D_1^{-1}r\|^2\le2$ and $m<0$, we have $s\ge m\|e_*\|^2\ge-2|m|$, and so $\langle
f,Df\rangle\ge-2|m||f_0|^2$. On the other hand $|f_0|^2=|\langle K^{1/2}u,K^{-1/2}f\rangle|^2\le\langle
u,Ku\rangle\langle f,K^{-1}f\rangle\le C\vartheta\langle f,K^{-1}f\rangle$. Now \eqref{fr:quot} gives $\tau^2\le
C|m|\vartheta$.

(iii) Let $w$ be a real unit eigenvector of $H$ for $-\tau^2$, $\xi=K^{1/2}w$ and $\eta=K^{-1/2}w$. Then $K\eta=\xi$,
$D\xi=K^{-1/2}Hw=-\tau^2\eta$ and
\begin{equation}\label{fr:norms}
\langle\xi,\eta\rangle=\langle\xi,K^{-1}\xi\rangle=\langle\eta,K\eta\rangle=1,\qquad\langle\xi,D\xi\rangle=-\tau^2 .
\end{equation}
Conversely \eqref{fr:xieta} implies that $w=K^{-1/2}\xi=K^{1/2}\eta$ is a unit eigenvector of $H$ for $-\tau^2$, so
that the pair is unique up to a common sign, which is fixed by $a>0$ once we know that $a\neq0$. The scalar product of
$D\xi+\tau^2K^{-1}\xi=0$ with $\xi_1$ is
\[
\langle\xi_1,D\xi_1\rangle+\tau^2\langle\xi_1,K^{-1}\xi_1\rangle=-a\langle\xi_1,Du\rangle-a\tau^2\langle\xi_1,K^{-1}u\rangle .
\]
By Lemma \ref{fr:D}(ii) and $K\le C(1+B)$ the left side is at least $c\bigl(1+B+\frac{\tau^2}{1+B}\bigr)\|\xi_1\|^2$.
By Lemmas \ref{fr:D}(ii) and \ref{fr:K}(iii) the right side is at most
$C\delta_0\bigl(1+B+\frac{\tau^2}{1+B}\bigr)|a|\|\xi_1\|$. Hence $\|\xi_1\|\le C\delta_0|a|$. In particular $a\ne0$,
and $\|\xi\|\asymp a$. By \eqref{fr:norms} and Lemma \ref{fr:K},
\[
a^2=\langle K^{1/2}u,K^{-1/2}\xi\rangle^2\le\langle u,Ku\rangle\le
C\vartheta,\qquad1=\langle\xi,K^{-1}\xi\rangle\le\frac C\vartheta\|\xi\|^2\le\frac C\vartheta a^2 ,
\]
\[
\|\eta\|^2\le\frac C\vartheta\langle\eta,K\eta\rangle=\frac C\vartheta,\qquad\|\eta\|\ge\|\xi\|^{-1}\ge
c\,\vartheta^{-1/2}.
\]
The scalar product of $K\eta=\xi$ with $\eta_1$ is
$\langle\eta_1,K\eta_1\rangle=\langle\eta_1,\xi_1\rangle-\beta\langle\eta_1,Ku\rangle$. By Lemma \ref{fr:K}(ii),(iii),
\[
c(1+B)\|\eta_1\|\le\|\xi_1\|+|\beta|\,\delta_0\vartheta\le C\delta_0\vartheta^{1/2},
\]
which is the first bound for $\eta_1$. Next $\tau^2\eta_1=-(1-\Pi)D\xi=-a(1-\Pi)Du-(1-\Pi)D\xi_1$, and
$\|(1-\Pi)D(1-\Pi)\|\le\sup U_B+\delta_0\le C(1+B)$ by Lemma \ref{fr:elem}. So $\tau^2\|\eta_1\|\le
C\delta_0(1+B)\vartheta^{1/2}$, and (ii) gives the second bound. Finally
$a\beta=\langle\xi,\eta\rangle-\langle\xi_1,\eta_1\rangle=1+O\bigl(\delta_0^2\frac{\vartheta}{1+B}\bigr)=1+O(\delta_0^2)$,
so that $\beta\asymp a^{-1}$ if $\varepsilon_0$ is small.

(iv) Let $e=e_0u+e_1$ with $e_1\perp u$ and $\langle\eta,e\rangle=0$. Then $\beta e_0=-\langle\eta_1,e_1\rangle$, so
$|e_0|\le\beta^{-1}\|\eta_1\|\|e_1\|$. With the first bound for $\eta_1$ in (iii), and with the product of the two
bounds, we get
\[
|e_0|\le C\delta_0\frac{\vartheta}{1+B}\|e_1\|\le C\delta_0\|e_1\|,\qquad |m||e_0|^2\le
C\delta_0^2\,\vartheta\,\|e_1\|^2\le C\delta_0^2(1+B)\|e_1\|^2 .
\]
Since $\langle u,Du\rangle\ge-|m|$, Lemma \ref{fr:D}(ii) implies
\[
\langle e,De\rangle\ge3c_*(1+B)\|e_1\|^2-4\delta_0(1+B)|e_0|\|e_1\|-|m||e_0|^2\ge2c_*(1+B)\|e_1\|^2\ge c_*(1+B)\|e\|^2 ,
\]
if $\varepsilon_0$ is small. The upper bound is $D\le U_B$. Let $f=f_0u+f_1$ with $\langle\xi,f\rangle=0$. Then
$af_0=-\langle\xi_1,f_1\rangle$, so $|f_0|\le C\delta_0\|f_1\|$ and $\langle f,Kf\rangle\ge c(1+B)\|f_1\|^2\ge\frac
c2(1+B)\|f\|^2$ by Lemma \ref{fr:K}(ii).
\end{proof}

\subsection{The eigenfunctions: signs and smoothness}

Let $B\ge0$ and $0<\kappa<\kappa_c(B)$, and let $\xi,\eta,\tau,a,\beta$ be as in Lemma \ref{fr:spec}. Put
\begin{equation}\label{fr:npm}
n_\pm=(\xi,\pm i\tau\eta),\qquad\text{so that}\qquad\mathcal A_{\kappa,B}n_\pm=\pm\sigma\,n_\pm ,
\end{equation}
because $-i\kappa K(\pm i\tau\eta)=\pm\kappa\tau\xi$ and $-i\kappa D\xi=i\kappa\tau^2\eta=\pm\sigma(\pm i\tau\eta)$.
By Lemma \ref{fr:spec}(iii),(ii),
\begin{equation}\label{fr:nnorm}
\|n_\pm\|^2=\|\xi\|^2+\tau^2\|\eta\|^2\asymp\vartheta+|m| .
\end{equation}

\begin{lemma}\label{fr:smooth}
Let $B\ge0$ and $0<\kappa<\kappa_c(B)$.
\begin{itemize}
\item[(i)] $|\xi/\varphi-a|\le C\delta_0a\le\frac12a$ on $E_+$. In particular $\xi>0$, and
$\eta=K^{-1}\xi\ge\xi/U_B>0$ in the interior of $E_+$.
\item[(ii)] $\|\xi/\varphi\|_{C^n(E_+)}\le C_n\|\xi\|$ and $\|\eta/\varphi\|_{C^n(E_+)}\le C_n\|\eta\|$ for all
$n\ge0$. Also $\|v_{\kappa,B}/\varphi\|_{C^n(E_+)}\le C_n$ for $(\kappa,B)\in\Omega$.
\item[(iii)] If $(P,Q)$ is an eigenvector of $\mathcal A_{\kappa,B}$ for the growing rate $+\sigma$ and $P$ is real
and $\langle u,P\rangle>0$, then $P>0$ in the interior of $E_+$ and
\[
Q=i\,\tau K^{-1}P,\qquad\text{that is, } Q=i\times\text{(positive function)}.
\]
For the decaying rate $-\sigma$, $Q=-i\tau K^{-1}P$. Extend $\xi,\eta$ to $E$ as even functions. The graph functions
$f_\pm=(j\xi\pm i\tau\eta)/\varphi$ extend smoothly to the closed set $E$ and satisfy
\begin{equation}\label{fr:graph}
\pm\sigma f_\pm=i\kappa\bigl(-U_Bf_\pm+G_\kappa*(pf_\pm)\bigr),\quad\text{i.e.}\quad
f_\pm=\frac{G_\kappa*(pf_\pm)}{U_B\mp i\tau}\quad\text{on }E,
\end{equation}
\[
\|f_\pm\|_{C^n(E)}\le C_n\|n_\pm\|\le C_n\Bigl(1+\frac{|m|}{\vartheta}\Bigr)^{1/2}\|\xi\|\le
C_n\,\kappa^{-1}\,\|\xi\|,
\qquad (G_\kappa*(pf_\pm))(0)=2\int_{E_+}G_\kappa\varphi\,\xi\,dy>0 .
\]
\item[(iv)] Let $v_0=v_{\kappa_0,0}$ be the positive normalized null function of $D_{\kappa_0,0}$, let $0\le B\le1$
and $\frac12\kappa_0\le\kappa<\kappa_c(B)$, and normalize the growing eigenvector by $P=\xi/\|\xi\|$, $Q=i\tau
K^{-1}P$. Then for all $n\ge0$
\[
\Bigl\|\frac{P-v_0}{\varphi}\Bigr\|_{C^n(E_+)}\le C_n(\kappa_0-\kappa+B),\qquad
\Bigl\|\frac{Q}{\varphi}\Bigr\|_{C^n(E_+)}\le C_n\,\tau\le
C'_n(\kappa_c(B)-\kappa)^{1/2},\qquad\frac{v_0}\varphi\ge\frac12 .
\]
\end{itemize}
\end{lemma}

So, if the eigenvector is normalized by $\|P\|=1$, all functions $P/\varphi$ and $Q/\varphi$ are bounded in $C^n(E_+)$
by $C_n$ and $C_n\|Q\|\le C_n\kappa^{-1}$ respectively, uniformly for all $\kappa\in(0,\kappa_c(B))$ and $B\ge0$. For
$\kappa=\kappa_0$, $B=0$ the corresponding statements hold for $(P,Q)=(v_0,0)$.

\begin{proof}
Initially in $L^2(E_+,p\,dy)$ put $g=\xi/\varphi$ and $g_1=\eta_1/\varphi=\eta/\varphi-\beta$. By Lemma \ref{fr:elem}(iii)
and (i), $\int_{E_+}G_\kappa^-(\cdot,y')\varphi(y')u(y')dy'=U_B-\gamma$. Dividing $D\xi=-\tau^2\eta$ and $K\eta=\xi$
by $\varphi$ almost everywhere we get
\begin{equation}\label{fr:E}
U_B\,g+\tau^2g_1=X-\tau^2\beta,\qquad U_B\,g_1-g=-\beta\gamma+Y,
\end{equation}
\[
X(y)=\int_{E_+}G_\kappa^+(y,y')\varphi(y')\xi(y')\,dy',\qquad
Y(y)=\int_{E_+}G_\kappa^-(y,y')\varphi(y')\eta_1(y')\,dy' .
\]
The right sides are continuous on $E_+$ by dominated convergence, since $\varphi\xi,\varphi\eta_1\in L^1(E_+)$
and the kernels are bounded and continuous for fixed $\kappa>0$. The determinant $U_B^2+\tau^2$ is positive.
Solving this system therefore defines continuous representatives of $g$ and $g_1$ on the closed interval $E_+$.
We use these representatives from now on.

(i) Eliminating $g_1$ from \eqref{fr:E} we find
\begin{equation}\label{fr:g}
(U_B^2+\tau^2)\,g=U_B(X-\tau^2\beta)+\tau^2(\beta\gamma-Y).
\end{equation}
Let $\Lambda_1=X(1)-\tau^2\beta$, $\Lambda=U_B(1)\Lambda_1+\tau^2\beta\gamma(1)$ and $N=U_B(1)^2+\tau^2$. By Lemma
\ref{fr:elem} and Lemma \ref{fr:spec}(iii) we have on $E_+$
\begin{gather*}
|X-X(1)|\le\delta_0\|\xi\|\le C\delta_0a,\qquad |\beta\gamma-\beta\gamma(1)|\le\beta\delta_0\vartheta\le C\delta_0a,\\
|Y|\le C\|\eta_1\|\le C\delta_0a,\qquad|U_B-U_B(1)|\le C\delta_0U_B(1).
\end{gather*}
Moreover $\beta\gamma(1)\le C\vartheta^{1/2}\le Ca$, so that $U_B(1)|\Lambda_1|\le|\Lambda|+C\tau^2a$. Hence the right
side of \eqref{fr:g} differs from $\Lambda$ by at most
\[
C\delta_0U_B(1)|\Lambda_1|+C\delta_0(1+B)a+C\delta_0\tau^2a\le C\delta_0\bigl(|\Lambda|+Na\bigr).
\]
Also $|U_B^2+\tau^2-N|\le C\delta_0N$. Therefore $|g-\Lambda/N|\le C\delta_0(|\Lambda|/N+a)$ on $E_+$. We integrate
against $\varphi^2$. Since $\int\varphi^2g=\langle u,\xi\rangle=a$, this gives $|a-\Lambda/N|\le
C\delta_0(|\Lambda|/N+a)$. For small $\varepsilon_0$ it follows that $|\Lambda/N-a|\le C\delta_0a$, and then $|g-a|\le
C\delta_0a$. The assertion on $\eta$ follows almost everywhere from Lemma \ref{fr:K}(iv) and then throughout
the interior by continuity.

(ii) We need two remarks. First, $U^{(n)}$ is bounded by $C_n$ on $E_+$, since $U'=G_0'*p$ and $|G_0'(v)|\le
C|v|^{-\alpha}$ is locally integrable. Since $p$ is odd, $\gamma(y)=By+(R_\kappa*p)(y)$ on $E_+$, and for $n\ge1$
Lemma \ref{fr:kernels}(iii) gives
\begin{equation}\label{fr:dgamma}
|\gamma^{(n)}|\le B+\sup_{E_+}|R_\kappa'*p^{(n-1)}|\le C_n\vartheta .
\end{equation}
Secondly, let $n\ge1$ and $h\in C^{n-1}(E_+)$. The even and the odd extension $F$ of $\varphi^2h$ to $E$, extended by
zero to $\mathbb R$, belong to $C_c^{n-1}(\mathbb R)$, because $\varphi$ vanishes to infinite order at the endpoints
of $E_+$. For $y\in E_+$ we have $\int_{E_+}G_\kappa^\pm(y,y')\varphi(y')^2h(y')dy'=(G_\kappa*F)(y)$, and
$(G_\kappa*F)^{(n)}=G_\kappa'*F^{(n-1)}$. Since $|G_\kappa'(v)|\le C|v|^{-\alpha}$, it follows that
\begin{equation}\label{fr:gain}
\sup_{y\in E_+}\Bigl|\partial_y^n\int_{E_+}G_\kappa^\pm(y,y')\varphi(y')^2h(y')\,dy'\Bigr|\le
C_n\|h\|_{C^{n-1}(E_+)},\qquad\kappa>0,\ n\ge1 .
\end{equation}
We claim that $\|g\|_{C^n(E_+)}\le C_na$ and $\|g_1\|_{C^n(E_+)}\le C_na/(1+B)$. For $n=0$ the first bound is (i), and
the second one follows from the second equation in \eqref{fr:E}, whose right side is bounded by
$C\vartheta^{1/2}+C\|\eta_1\|\le Ca$. Let $n\ge1$ and suppose that the claim holds for $n-1$. By \eqref{fr:gain} the
right sides of \eqref{fr:E} are in $C^n(E_+)$, hence so are $g$ and $g_1$. Differentiating \eqref{fr:E} $n$ times we
get
\[
U_B\,g^{(n)}+\tau^2g_1^{(n)}=\rho_1,\qquad U_B\,g_1^{(n)}-g^{(n)}=\rho_2 ,
\]
\[
\rho_1=X^{(n)}-\sum_{i=1}^n\binom niU_B^{(i)}g^{(n-i)},\qquad\rho_2=-\beta\gamma^{(n)}+Y^{(n)}-\sum_{i=1}^n\binom
niU_B^{(i)}g_1^{(n-i)} .
\]
Here $X$ and $Y$ are the integrals in \eqref{fr:gain} with $h=g$ and $h=g_1$. Since $|U_B^{(i)}|\le C_i(1+B)$, the
induction hypothesis and \eqref{fr:dgamma} give $|\rho_1|\le C_n(1+B)a$ and $|\rho_2|\le C_na$. Hence
\[
|g^{(n)}|=\frac{|U_B\rho_1-\tau^2\rho_2|}{U_B^2+\tau^2}\le
C_na,\qquad|g_1^{(n)}|=\frac{|\rho_1+U_B\rho_2|}{U_B^2+\tau^2}\le\frac{C_na}{1+B}.
\]
This proves the claim. Since $a\le\|\xi\|$ and $\beta+a/(1+B)\le C\vartheta^{-1/2}\le C\|\eta\|$, the first two bounds
in (ii) follow. For $v=v_{\kappa,B}$ the function $g_v=v/\varphi$ satisfies
$(U_B-m)g_v=\int_{E_+}G_\kappa^+(\cdot,y')\varphi(y')^2g_v(y')dy'$ with $U_B-m\ge2c_*(1+B)$. The case $n=0$ is Lemma
\ref{fr:D}(iii), and the induction step is the same.

(iii) Since $\pm\sigma$ are simple, $(P,Q)$ is a multiple of $n_+$, respectively of $n_-$, and $\eta=K^{-1}\xi$. This
and (i) give the assertions on signs. Let $v_\pm=j\varphi f_\pm=\xi\pm i\tau j\eta$ on $E$, so that $pf_\pm=\varphi
v_\pm$. On $E_+$ we have $G_\kappa*(pf_\pm)=\int_{E_+}G_\kappa^+(\cdot,y')\varphi\xi\,dy'\pm
i\tau\int_{E_+}G_\kappa^-(\cdot,y')\varphi\eta\,dy'$, and dividing $D\xi=-\tau^2\eta$, $K\eta=\xi$ by $\varphi$ we see
that this equals
\[
U_B\frac\xi\varphi+\tau^2\frac\eta\varphi\pm i\tau\Bigl(U_B\frac\eta\varphi-\frac\xi\varphi\Bigr)=(U_B\mp
i\tau)\frac{\xi\pm i\tau\eta}\varphi=(U_B\mp i\tau)f_\pm .
\]
This is \eqref{fr:graph} on $E_+$. On $-E_+$ it follows by symmetry: the real part of $f_\pm$ is odd and the imaginary
part is even, $p$ and $U_B$ are odd. The first bound for $f_\pm$ is (ii), and \eqref{fr:nnorm} and
$\|\xi\|^2\asymp\vartheta$ give the second one. For the third one use $|m|\le C\kappa^{-(1-\alpha)}$ and $\vartheta\ge
c\kappa^{1+\alpha}$, which hold by Lemma \ref{fr:D}(v) and because $\kappa\le\kappa_0\le C$. Finally
$(G_\kappa*(pf_\pm))(0)=\int_EG_\kappa(y)\varphi(y)(\xi\pm i\tau j\eta)(y)\,dy$, and the part with $j$ vanishes.

(iv) In the range considered $\vartheta\asymp1$, $G_\kappa(0)\le C$ and, by Lemma \ref{fr:D}(v) and Lemma
\ref{fr:spec}(ii), $\tau^2\asymp|m|\asymp\kappa_c(B)-\kappa\le\kappa_0-\kappa$. Put $\epsilon=\kappa_0-\kappa+B$ and
$\hat\eta=\eta/\|\xi\|=K^{-1}P$. By (ii), $\|\hat\eta/\varphi\|_{C^n}\le C_n$, and this gives the bound for
$Q=i\tau\hat\eta$. We have $D_{\kappa,B}P=-\tau^2\hat\eta$, and $\|D_{\kappa,B}-D_{\kappa_0,0}\|\le C\epsilon$ by
Lemma \ref{fr:kernels}(iv) and \eqref{fr:sup}. Hence $\|D_{\kappa_0,0}P\|\le C\epsilon$. Write $P=\cos\theta\,v_0+q$
with $q\perp v_0$ and $\cos\theta=\langle v_0,P\rangle>0$. By Lemma \ref{fr:D}(iii) the operator $D_{\kappa_0,0}$ is
bounded below by $3c_*$ on $v_0^\perp$, so $\|q\|\le C\epsilon$. Since $\cos\theta=(1-\|q\|^2)^{1/2}\ge1-\|q\|$, we
get $\|P-v_0\|\le2\|q\|\le C\epsilon$. Let $\psi=(P-v_0)/\varphi$. Subtracting the equations
$U_BP-T_\kappa^+P=-\tau^2\hat\eta$ and $Uv_0-T_{\kappa_0}^+v_0=0$ and dividing by $\varphi$ we obtain
\[
U\psi=\int_{E_+}G_\kappa^+(\cdot,y')\varphi(y')^2\psi(y')\,dy'+\int_{E_+}(G_\kappa^+-G_{\kappa_0}^+)(\cdot,y')\varphi(y')v_0(y')\,dy'-By\frac
P\varphi-\tau^2\frac{\hat\eta}\varphi .
\]
The last two terms are bounded by $C_n\epsilon$ in $C^n(E_+)$. The same is true for the second one: it is the
convolution of $G_\kappa-G_{\kappa_0}$ with the even extension of $\varphi v_0=\varphi^2(v_0/\varphi)$, which is
smooth with compact support, so that all derivatives can be put on this function, and $|G_\kappa-G_{\kappa_0}|\le
C|\kappa-\kappa_0|$. The first term is at most $C\|P-v_0\|\le C\epsilon$ in absolute value by the Cauchy--Schwarz
inequality, and by \eqref{fr:gain} its derivative of order $n\ge1$ is at most $C_n\|\psi\|_{C^{n-1}}$. Since $U\ge c$
on $E_+$, induction on $n$ gives $\|\psi\|_{C^n(E_+)}\le C_n\epsilon$. The last inequality in (iv) is in Lemma
\ref{fr:D}(iii).
\end{proof}

\subsection{Size of the growth rate and its dependence on \texorpdfstring{$B$}{B}}

We extend $\tau$ and $\sigma=\kappa\tau$ by $\tau(\kappa,B)=\sigma(\kappa,B)=0$ for $\kappa\ge\kappa_c(B)$.

\begin{lemma}\label{fr:rate}\leavevmode
\begin{itemize}
\item[(i)] For all $B\ge0$ and $0<\kappa<\kappa_c(B)$,
\[
\tau(\kappa,B)^2\asymp\Bigl(1-\frac\kappa{\kappa_c(B)}\Bigr)\bigl(\kappa^{2\alpha}+B\kappa^{-(1-\alpha)}\bigr),\qquad
\sigma(\kappa,B)^2\asymp\Bigl(1-\frac\kappa{\kappa_c(B)}\Bigr)\bigl(\kappa^{2+2\alpha}+B\kappa^{1+\alpha}\bigr).
\]
In particular, for $B=0$, $\tau(\kappa,0)^2\asymp\kappa^{2\alpha}(\kappa_0-\kappa)$ on $(0,\kappa_0)$. For
$\kappa\le\frac23\kappa_c(B)$ we have $\tau^2\asymp\kappa^{2\alpha}+B\kappa^{-(1-\alpha)}$, and
$\sigma\asymp\kappa^{1+\alpha}$ if moreover $B\le\kappa^{1+\alpha}$, but $\sigma\asymp(B\kappa^{1+\alpha})^{1/2}$ if
$B\ge\kappa^{1+\alpha}$.
\item[(ii)] In the region $\{B\ge0,\ 0<\kappa<\kappa_c(B)\}$ the quantities $\tau^2,\xi,\eta$ are $C^\infty$ functions
of $(\kappa,B)$, and for $\partial\in\{\partial_\kappa,\partial_B\}$
\[
\partial(\tau^2)=\tau^2\langle\eta,(\partial K)\eta\rangle-\langle\xi,(\partial D)\xi\rangle .
\]
In particular $\partial_B(\tau^2)=\tau^2\int y\,\eta^2-\int y\,\xi^2$, and
\[
c\,|m|-C\vartheta\le\partial_B(\tau^2)\le C|m|-c\,\vartheta .
\]
\item[(iii)] There are $\kappa_1,r,B_1\in(0,1]$, depending only on $\alpha$, such that $\kappa_2:=\kappa_0-r$ satisfies
$\kappa_1<\kappa_2$ and $\kappa_c(B_1)>\kappa_2\ge\frac34\kappa_0$, and such that for $0\le B\le B_1$
\[
\begin{aligned}
\partial_B(\tau^2)&\ge c\,\kappa^{-(1-\alpha)}&&\text{for }0<\kappa\le\kappa_1,\\
-C\le\partial_B(\tau^2)&\le-c\quad\text{and}\quad-C\le\partial_\kappa(\tau^2)\le-c&&\text{for
}\kappa_2\le\kappa<\kappa_c(B).
\end{aligned}
\]
Thus $\sigma(\kappa,B)$ is strictly increasing in $B$ at low frequencies. For $0\le B<B'\le B_1$ and $\kappa\ge\kappa_2$ we have $\sigma(\kappa,B')\le\sigma(\kappa,B)$, strictly if $\kappa<\kappa_c(B)$. Indeed the derivative has the indicated sign while the rate is positive. Once the decreasing threshold reaches $\kappa$, the rate stays zero.
\item[(iv)] For all $\kappa>0$ and $B\ge0$
\begin{equation}\label{fr:sigmaB}
|\sigma(\kappa,B)^2-\sigma(\kappa,0)^2|\le CB\kappa^{1+\alpha}.
\end{equation}
Consequently $|\sigma(\kappa,B)-\sigma(\kappa,0)|\le CB\kappa^{1+\alpha}/\sigma(\kappa,0)\le
CB(\kappa_0-\kappa)^{-1/2}$ for $0<\kappa<\kappa_0$, and
\[
\sigma(\kappa,B)\le\sigma(\kappa,0)+C\min\bigl\{B,\,(B\kappa^{1+\alpha})^{1/2}\bigr\}\qquad(\kappa>0,\ B\ge0),
\]
while $\sigma(\kappa,B)\le\sigma(\kappa,0)$ if $\kappa\ge\kappa_2$ and $B\le B_1$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) Combine Lemma \ref{fr:spec}(ii) with Lemma \ref{fr:D}(v), and note that $\vartheta\asymp\kappa^{1+\alpha}+B$
because $\kappa\le\kappa_0\le C$.

(ii) Since $K\ge c\vartheta>0$, the operators $K^{\pm1/2}$ are real analytic locally in $(\kappa,B)$, also
near each point with $B=0$. Indeed choose $M>\|K\|$ at the given point. In a neighbourhood the norm of
$1-K/M$ stays strictly below one, so the binomial series for the two powers converge in operator norm.
Thus $H$ is real analytic. Its eigenvalue $-\tau^2$ is simple and isolated, so the projection argument
of Lemma \ref{fr:D}(iii) applies, with sign fixed by $\langle u,K^{1/2}w\rangle>0$.
Hence $\tau^2$, $w$, $\xi=K^{1/2}w$ and $\eta=K^{-1/2}w$ are real analytic on the unstable region.
We differentiate $\langle\xi,(D+\tau^2K^{-1})\xi\rangle=0$. Since
$(D+\tau^2K^{-1})\xi=0$, the terms with $\partial\xi$ vanish, and
\[
\langle\xi,(\partial D)\xi\rangle+\partial(\tau^2)\langle\xi,K^{-1}\xi\rangle-\tau^2\langle K^{-1}\xi,(\partial
K)K^{-1}\xi\rangle=0 .
\]
Now use $\langle\xi,K^{-1}\xi\rangle=1$ and $K^{-1}\xi=\eta$. For $\partial_B$ we have
$\partial_BD=\partial_BK=y\in[\frac34,\frac54]$, $\tau^2\|\eta\|^2\asymp|m|$ and $\|\xi\|^2\asymp\vartheta$.

(iii) If $\kappa\le\frac23\kappa_c(B)$ and $B\le1$, then $|m|\ge c\kappa^{-(1-\alpha)}$ and $\vartheta\le2$. So (ii)
gives the first inequality if $\kappa_1\le\frac23\kappa_c(1)$ is small; here $\kappa_c(1)\ge c$ by Lemma
\ref{fr:D}(iv). Let $\frac12\kappa_0\le\kappa<\kappa_c(B)$ and
$B\le1$. Then $\vartheta\asymp1$ and $|m|\le C(\kappa_c(B)-\kappa)\le C(\kappa_0-\kappa)$. Hence
$C|m|-c\vartheta\le-c'$ if $\kappa_0-\kappa$ is small enough. For the derivative in $\kappa$, $\partial_\kappa D$ is
the operator $f\mapsto\varphi\int_{E_+}(-\partial_\kappa G_\kappa^+)(\cdot,y')\varphi f\,dy'$. Since $\xi\ge0$ by
Lemma \ref{fr:smooth}(i), Lemma \ref{fr:kernels}(iv) shows that $\langle\xi,(\partial_\kappa
D)\xi\rangle\asymp(\int\varphi\xi)^2=a^2\asymp1$, while $\|\partial_\kappa K\|\le C$ and $\tau^2\|\eta\|^2\le C|m|\le
C(\kappa_0-\kappa)$. Thus both derivatives have the indicated bounds if
$\kappa_0-r\le\kappa<\kappa_c(B)$ and $B\le1$, with a single sufficiently small $r>0$ depending only on $\alpha$.
We can take $r\le\min\{1,\kappa_0/4\}$ uniformly because $\kappa_0\ge c$, and put $\kappa_2=\kappa_0-r$.
Lemma \ref{fr:D}(iv) and the mean value theorem applied to $x\mapsto x^{-(1-\alpha)}$ on
$[\kappa_c(B),\kappa_0]$ give $\kappa_0-\kappa_c(B)\le C B$. Take $0<B_1\le1$ with $CB_1<r$.
The width $r$ and $B_1$ are independent of the profile, although the centre $\kappa_0$ can vary with it.

(iv) Let $\kappa<\kappa_c(B)$. Then $\kappa<\kappa_c(B')$ for $0\le B'\le B$. By (ii), Lemma \ref{fr:D}(v) and Lemma
\ref{fr:D}(iv), at $(\kappa,B')$ we have $|\partial_B(\tau^2)|\le C(|m|+\vartheta)\le C(\kappa^{-(1-\alpha)}+1+B)\le
C\kappa^{-(1-\alpha)}$. Integrating over $[0,B]$ and multiplying by $\kappa^2$ we get \eqref{fr:sigmaB}. Let
$\kappa_c(B)\le\kappa<\kappa_0$. Then $\sigma(\kappa,B)=0$, and by Lemma \ref{fr:spec}(ii) and Lemma
\ref{fr:D}(iv),(v)
\[
\sigma(\kappa,0)^2\le C\kappa^2\,|m(\kappa,0)|\,\kappa^{1+\alpha}\le
C\kappa^{3+\alpha}\bigl(\kappa_c(B)^{-(1-\alpha)}-\kappa_0^{-(1-\alpha)}\bigr)\le CB\kappa^{1+\alpha} .
\]
For $\kappa\ge\kappa_0$ both terms vanish. This proves \eqref{fr:sigmaB}. Dividing by
$\sigma(\kappa,B)+\sigma(\kappa,0)\ge\sigma(\kappa,0)\ge c\kappa^{1+\alpha}(\kappa_0-\kappa)^{1/2}$ gives the first
consequence. The bound with $(B\kappa^{1+\alpha})^{1/2}$ follows from $|x-y|\le|x^2-y^2|^{1/2}$ for $x,y\ge0$. The
last assertion follows from (iii) by integration in $B$ if $\kappa_2\le\kappa<\kappa_c(B)$, and it is trivial for
$\kappa\geq\kappa_c(B)$. It remains to prove $\sigma(\kappa,B)\le\sigma(\kappa,0)+CB$. For $\kappa\ge\kappa_0$ this is
trivial. For $\kappa<\kappa_0$ and $B\ge B_1$ it follows from the bound with the square root, since
$(B\kappa^{1+\alpha})^{1/2}\le CB_1^{-1/2}B$. For $B\le B_1$ it follows from the last assertion if $\kappa\ge\kappa_2$
and from the first consequence if $\kappa\le\kappa_2$.
\end{proof}

\noindent\emph{Remark (no monotonicity in $B$).} Both $D$ and $K$ increase with $B$. The first effect stabilizes, the
second one destabilizes, and none of them dominates in general. By Lemma \ref{fr:rate}(i),(iii) one has
$\sigma(\kappa,B)^2\ge\sigma(\kappa,0)^2+cB\kappa^{1+\alpha}$ for $\kappa\le\kappa_1$, $B\le B_1$, and
$\sigma(\kappa,B)/\sigma(\kappa,0)\to\infty$ as $\kappa\to0$ for every fixed $B>0$. So
$\sigma(\kappa,B)\le\sigma(\kappa,0)$ is false at low frequencies.

For completeness consider the limit of two fronts, $\varepsilon_0\to0$ with $\kappa>0$ and $B\ge0$ fixed.
Put $a_0=C_\alpha2^{1-\alpha}$, $d_\kappa=a_0-G_\kappa(0)-G_\kappa(2)$ and
$k_\kappa=a_0-G_\kappa(0)+G_\kappa(2)$. On each of the varying spaces $L^2(E_+)$, compare $D,K$ with
\[
D^{\rm app}=(a_0+B)(1-\Pi)+(d_\kappa+B)\Pi,\qquad
K^{\rm app}=(a_0+B)(1-\Pi)+(k_\kappa+B)\Pi .
\]
The norm differences are $O((1+B)\varepsilon_0^{1-\alpha})$ by \eqref{fr:sup} and \eqref{fr:osc} applied in
both arguments, since $G_0^-(1,1)=a_0$ and $\int_{E_+}p=1$. Also $k_\kappa>0$ by Lemma \ref{fr:kernels}(iii)
integrated from $0$ to $2$. By uniform polynomial approximation of the square root on a common bounded
spectral interval, $H$ differs in norm by $o(1)$ from $K^{\rm app}D^{\rm app}$. Taking the negative part
of the spectral infimum gives
$\tau^2\to\max\{0,-(d_\kappa+B)(k_\kappa+B)\}$.
The function $d_\kappa$ increases strictly from $-\infty$ to $a_0$, so its unique zero is the limiting
threshold at $B=0$, by comparison of the signs of $\inf\operatorname{spec}D$ on either side.
When $d_\kappa<0$, the derivative of the limit with respect to $B$ at $B=0$ is
$2(G_\kappa(0)-a_0)$. Its sign changes at the unique $\kappa$ with $G_\kappa(0)=a_0$.
There $d_\kappa=-G_\kappa(2)<0$, placing this point strictly below the limiting threshold and below
$\kappa_0$ for all sufficiently small $\varepsilon_0$. This limit is not needed in the construction.

\subsection{Projections and the group in the unstable region}

Let $B\ge0$ and $0<\kappa<\kappa_c(B)$. For $X=(P,Q)$ and $X'=(P',Q')$ in $L^2\times L^2$ put
\[
\mathcal E(X)=\langle P,DP\rangle+\langle Q,KQ\rangle,\qquad[X,X']=\langle P,Q'\rangle+\langle Q,P'\rangle ,
\]
\begin{equation}\label{fr:proj}
P_\pm X=c_\pm(X)\,n_\pm,\qquad c_\pm(X)=\frac12\Bigl(\langle\eta,P\rangle\mp\frac
i\tau\langle\xi,Q\rangle\Bigr),\qquad P_0=1-P_+-P_- .
\end{equation}

\begin{lemma}\label{fr:group}
Let $B\ge0$ and $0<\kappa<\kappa_c(B)$.
\begin{itemize}
\item[(i)] $P_+,P_-,P_0$ are the spectral projections of $\mathcal A_{\kappa,B}$ for $\{\sigma\}$, $\{-\sigma\}$ and
the rest of the spectrum. We have $P_0X=(P-\langle\eta,P\rangle\xi,\ Q-\langle\xi,Q\rangle\eta)$, the range of $P_0$
is $\mathcal X_0=\{(e,f):\langle\eta,e\rangle=0,\ \langle\xi,f\rangle=0\}$, $c_+(X)=[n_-,X]/(2i\tau)$ and
$c_-(X)=-[n_+,X]/(2i\tau)$. The projections are $C^\infty$ functions of $(\kappa,B)$ in the operator norm.
\item[(ii)] $\mathcal E(S(t)X)=\mathcal E(X)$ and $[S(t)X,S(t)X']=[X,X']$ for all $t\in\mathbb R$. Moreover
\[
\mathcal E(X)=\mathcal E(P_0X)-4\tau^2\operatorname{Re}\bigl(\overline{c_+(X)}\,c_-(X)\bigr),\qquad
c(1+B)\|P_0X\|^2\le\mathcal E(P_0X)\le C(1+B)\|P_0X\|^2 .
\]
In particular $\mathcal E(X)\ge c(1+B)\|P_0X\|^2\ge0$ if $P_+X=0$, that is, if $[n_-,X]=0$, and also if $P_-X=0$.
\item[(iii)] $\|P_++P_-\|\le C$, $\|P_0\|\le C$, and
\[
\|P_\pm\|=\frac{\|\xi\|^2+\tau^2\|\eta\|^2}{2\tau}\asymp\Bigl(\frac{|m|}\vartheta\Bigr)^{1/2}+\Bigl(\frac\vartheta{|m|}\Bigr)^{1/2}.
\]
\item[(iv)] For all $t\in\mathbb R$, $\|S_{\kappa,B}(t)P_0\|\le C$ and
\[
\|S_{\kappa,B}(t)\|\le C\,e^{\sigma|t|}\Bigl(1+\min\Bigl\{\kappa(|m|+\vartheta)|t|,\
\Bigl(\frac{|m|}\vartheta\Bigr)^{1/2}+\Bigl(\frac\vartheta{|m|}\Bigr)^{1/2}\Bigr\}\Bigr).
\]
For $t\ge0$, $\|S_{\kappa,B}(t)(1-P_+)\|\le C+e^{-\sigma t}\|P_-\|$ and $\|S_{\kappa,B}(-t)(1-P_-)\|\le C+e^{-\sigma
t}\|P_+\|$.
\item[(v)] Let $F=(\kappa F_1,\kappa F_2)$ with $F_1,F_2\in L^2$. Then $P_\pm F=c_\pm(F)(\xi,\pm i\tau\eta)$ with
\[
\|c_\pm(F)\xi\|\le C\kappa\Bigl(\|F_1\|+\Bigl(\frac\vartheta{|m|}\Bigr)^{1/2}\|F_2\|\Bigr),\qquad
\|c_\pm(F)\tau\eta\|\le C\kappa\Bigl(\Bigl(\frac{|m|}\vartheta\Bigr)^{1/2}\|F_1\|+\|F_2\|\Bigr).
\]
\end{itemize}
\end{lemma}

\begin{proof}
(i) Since $\langle\eta,\xi\rangle=1$, the map $\Pi_1X=(\langle\eta,P\rangle\xi,\langle\xi,Q\rangle\eta)$ is a
projection with kernel $\mathcal X_0$. Its range is spanned by $n_+$ and $n_-$, and $(x\xi,y\eta)=c_+n_++c_-n_-$ holds
if and only if $c_++c_-=x$ and $i\tau(c_+-c_-)=y$, that is $c_\pm=\frac12(x\mp\frac i\tau y)$. So $P_++P_-=\Pi_1$, and
$P_+,P_-,P_0$ are projections with sum $1$ whose mutual products vanish. The space $\mathcal X_0$ is invariant under
$\mathcal A$: if $(e,f)\in\mathcal X_0$, then $\langle\eta,Kf\rangle=\langle\xi,f\rangle=0$ and
$\langle\xi,De\rangle=-\tau^2\langle\eta,e\rangle=0$. Hence the three projections commute with $\mathcal A$. In the
variables of the proof of Lemma \ref{fr:spec}(i), $\mathcal X_0$ is the space $w^\perp\times w^\perp$, on which the
spectrum does not contain $\pm\sigma$. This proves the first assertion. The formulas for $c_\pm$ follow from
$[n_-,X]=\langle\xi,Q\rangle+i\tau\langle\eta,P\rangle$ and $[n_+,X]=\langle\xi,Q\rangle-i\tau\langle\eta,P\rangle$.
The smoothness is Lemma \ref{fr:rate}(ii).

(ii) The scalar product is antilinear in the first argument. For $X(t)=S(t)X$,
\[
\frac d{dt}\mathcal E(X)=2\operatorname{Re}\langle DP,-i\kappa KQ\rangle+2\operatorname{Re}\langle KQ,-i\kappa
DP\rangle=2\operatorname{Re}\bigl(-i\kappa\cdot2\operatorname{Re}\langle DP,KQ\rangle\bigr)=0,
\]
\[
\frac d{dt}[X,X']=i\kappa\langle KQ,Q'\rangle-i\kappa\langle P,DP'\rangle+i\kappa\langle DP,P'\rangle-i\kappa\langle
Q,KQ'\rangle=0 .
\]
Let $\mathcal E(\cdot,\cdot)$ be the sesquilinear form of $\mathcal E$. For $(e,f)\in\mathcal X_0$ we have $\mathcal
E(n_\pm,(e,f))=\langle D\xi,e\rangle\mp i\tau\langle K\eta,f\rangle=-\tau^2\langle\eta,e\rangle\mp
i\tau\langle\xi,f\rangle=0$. By \eqref{fr:norms}, $\mathcal E(n_\pm)=-\tau^2+\tau^2=0$ and $\mathcal
E(n_+,n_-)=-\tau^2+(-i\tau)(-i\tau)=-2\tau^2$. This gives the formula for $\mathcal E(X)$. The bounds for $\mathcal
E(P_0X)$ are Lemma \ref{fr:spec}(iv).

(iii) $\Pi_1$ acts separately on the two components, by operators of rank one with norm $\|\xi\|\|\eta\|\le C$.
$P_\pm$ has rank one, and its norm is the product of $\|n_\pm\|=(\|\xi\|^2+\tau^2\|\eta\|^2)^{1/2}$ and of the norm
$\frac12(\|\eta\|^2+\tau^{-2}\|\xi\|^2)^{1/2}$ of $c_\pm$. By Lemma \ref{fr:spec}(ii),(iii) this is comparable to
$(\vartheta+|m|)/(|m|\vartheta)^{1/2}$.

(iv) By (ii), $\mathcal E(S(t)P_0X)=\mathcal E(P_0X)$, and $S(t)P_0X\in\mathcal X_0$. So $\|S(t)P_0X\|\le C\|P_0X\|\le
C\|X\|$. Let $x=\langle\eta,P\rangle$ and $y=\langle\xi,Q\rangle$. Then $S(t)\Pi_1X=(x(t)\xi,y(t)\eta)$ with
$x'=-i\kappa y$, $y'=i\kappa\tau^2x$, that is
\[
x(t)=x\cosh\sigma t-\frac i\tau\,y\sinh\sigma t,\qquad y(t)=y\cosh\sigma t+i\tau\,x\sinh\sigma t .
\]
Since $|x|\le\|\eta\|\|X\|$ and $|y|\le\|\xi\|\|X\|$,
\[
\|S(t)\Pi_1\|\le2\|\xi\|\|\eta\|\cosh\sigma t+|\sinh\sigma t|\Bigl(\frac{\|\xi\|^2}\tau+\tau\|\eta\|^2\Bigr)\le
C\cosh\sigma t+C|\sinh\sigma
t|\Bigl(\Bigl(\frac\vartheta{|m|}\Bigr)^{1/2}+\Bigl(\frac{|m|}\vartheta\Bigr)^{1/2}\Bigr).
\]
Now $|\sinh\sigma t|\le\min\{1,\sigma|t|\}e^{\sigma|t|}$, and $\sigma=\kappa\tau\le C\kappa(|m|\vartheta)^{1/2}$ gives
$\sigma\bigl((\vartheta/|m|)^{1/2}+(|m|/\vartheta)^{1/2}\bigr)\le C\kappa(\vartheta+|m|)$. The remaining assertions
follow from $S(t)(1-P_+)=e^{-\sigma t}P_-+S(t)P_0$ and $S(-t)(1-P_-)=e^{-\sigma t}P_++S(-t)P_0$.

(v) $|c_\pm(F)|\le\frac\kappa2(\|\eta\|\|F_1\|+\tau^{-1}\|\xi\|\|F_2\|)$. Multiply by $\|\xi\|$ and by $\tau\|\eta\|$,
respectively, and use Lemma \ref{fr:spec}(ii),(iii).
\end{proof}

\subsection{The group in the stable region}

\begin{lemma}\label{fr:stable}
Let $B\ge0$ and $\kappa\ge\kappa_c(B)$. Then $m(\kappa,B)\ge0$ and, for all $t\in\mathbb R$,
\[
\|S_{\kappa,B}(t)\|\le C\Bigl(1+\min\Bigl\{\kappa(1+B)|t|,\ \Bigl(\frac{1+B}{m(\kappa,B)}\Bigr)^{1/2}\Bigr\}\Bigr),
\]
where the second entry is $+\infty$ if $m(\kappa,B)=0$. If $0<\delta\le1$ and $\kappa\ge\kappa_0+\delta$, then
$\|S_{\kappa,B}(t)\|\le C\delta^{-1/2}$ for all $B\ge0$ and $t\in\mathbb R$.
\end{lemma}

\begin{proof}
We have $\vartheta\asymp1+B$. This is clear for $B\ge1$, and for $B\le1$ it follows from $\kappa\ge\kappa_c(1)\ge c$.
Hence $c(1+B)\le K\le C(1+B)$ by Lemma \ref{fr:K}(ii), and $0\le D\le C(1+B)$. So $H=K^{1/2}DK^{1/2}\ge0$, $\|H\|\le
C(1+B)^2$ and $H\ge m(\kappa,B)K\ge c\,m(\kappa,B)(1+B)$. In the variables $e=K^{-1/2}P$, $f=K^{1/2}Q$ the system is
$e'=-i\kappa f$, $f'=-i\kappa He$, and so
\[
\begin{aligned}
P(t)&=K^{1/2}\cos(\kappa tH^{1/2})K^{-1/2}P(0)-iK^{1/2}\,\frac{\sin(\kappa tH^{1/2})}{H^{1/2}}\,K^{1/2}Q(0),\\
Q(t)&=K^{-1/2}\cos(\kappa tH^{1/2})K^{1/2}Q(0)-iK^{-1/2}H^{1/2}\sin(\kappa tH^{1/2})K^{-1/2}P(0),
\end{aligned}
\]
where $\sin(\kappa t\sqrt h)/\sqrt h:=\kappa t$ for $h=0$. The operators with the cosine are bounded by
$\|K^{1/2}\|\|K^{-1/2}\|\le C$, and the last one by $C(1+B)^{-1}\|H\|^{1/2}\le C$. Since $|\sin(\kappa t\sqrt h)/\sqrt
h|\le\min\{\kappa|t|,h^{-1/2}\}$, the remaining one is bounded by $C(1+B)\min\{\kappa|t|,(m(\kappa,B)(1+B))^{-1/2}\}$.
This is the first assertion. If $\kappa\ge\kappa_0+\delta$, then $m(\kappa,B)\ge c\delta(1+B)$ by Lemma \ref{fr:D}(v).
\end{proof}

\subsection{Summary in the form used later}

Let $B_1$ be as in Lemma \ref{fr:rate}(iii), so that $B_1\le1$ and $\kappa_c(B_1)\ge\frac34\kappa_0$. We recall that
all constants depend only on $\alpha$ and that $S=S_{\kappa,B}$, $P_\pm$, $P_0$, $\sigma=\sigma(\kappa,B)$.

\begin{lemma}\label{fr:small}\leavevmode
\begin{itemize}
\item[(I)] \emph{Low frequencies.} Let $B\ge0$ and $0<\kappa\le\frac23\kappa_c(B)$. This includes all $0\le B\le B_1$,
$0<\kappa\le\frac12\kappa_0$. Then
\[
\kappa\|P_\pm\|\asymp(1+B\kappa^{-1-\alpha})^{-1/2}\le1,\qquad\|P_0\|\le C,\qquad\|S(t)P_0\|\le C,
\]
\[
\kappa\|S(t)\|\le C\bigl(\kappa+\min\{1,\kappa^{1+\alpha}|t|\}\bigr)e^{\sigma|t|}\qquad(t\in\mathbb R),
\]
where $\sigma^2\asymp\kappa^{2+2\alpha}+B\kappa^{1+\alpha}$. If $F=(\kappa F_1,\kappa F_2)$ then the first component
of $P_\pm F$ is at most $C\kappa(\|F_1\|+\|F_2\|)$ and the second one at most $C\|F_1\|+C\kappa\|F_2\|$, in the norm
of $L^2$. In particular
\[
\|S(t)P_\pm F\|=e^{\pm\sigma t}\|P_\pm F\|\le C\,e^{\pm\sigma t}\,(\|F_1\|+\kappa\|F_2\|),\qquad\|S(t)F\|\le
C\,e^{\sigma|t|}(\|F_1\|+\|F_2\|).
\]
\item[(II)] \emph{Below the threshold.} Let $0\le B\le B_1$ and $\frac12\kappa_0\le\kappa<\kappa_c(B)$. Then
$\tau(\kappa,B)^2\asymp\kappa_c(B)-\kappa$, $\|P_0\|\le C$, $\|S(t)P_0\|\le C$ and
\[
\|P_\pm\|\asymp(\kappa_c(B)-\kappa)^{-1/2},\qquad\|S(t)\|\le
C\bigl(1+\min\{|t|,(\kappa_c(B)-\kappa)^{-1/2}\}\bigr)e^{\sigma|t|}\quad(t\in\mathbb R),
\]
\[
\|S(t)(1-P_+)\|\le C(\kappa_c(B)-\kappa)^{-1/2}\quad(t\ge0).
\]
\item[(III)] \emph{Above the threshold.} Let $0\le B\le B_1$ and $\kappa_c(B)\le\kappa\le\kappa_0+1$. Then
\[
\|S(t)\|\le C\bigl(1+\min\{|t|,(\kappa-\kappa_c(B))^{-1/2}\}\bigr)\qquad(t\in\mathbb R).
\]
\item[(IV)] \emph{High frequencies.} Let $B\ge0$, $0<\delta\le1$ and $\kappa\ge\kappa_0+\delta$. Then $\|S(t)\|\le
C\delta^{-1/2}$ for all $t\in\mathbb R$.
\end{itemize}
For $B=0$ one has to put $\kappa_c(B)=\kappa_0$. Furthermore $0\le\kappa_0-\kappa_c(B)\le CB$ for $0\le B\le1$.
\end{lemma}

\begin{proof}
(I) If $B\le B_1$ then $\frac23\kappa_c(B)\ge\frac12\kappa_0$. By Lemma \ref{fr:D}(v) and (iv),
$|m|\asymp\kappa^{-(1-\alpha)}$, and $\vartheta\le1+B\le C\kappa^{-(1-\alpha)}\le C|m|$. Also
$\vartheta\asymp\kappa^{1+\alpha}+B$. Hence $(\vartheta/|m|)^{1/2}\le C$, and
$\kappa(|m|/\vartheta)^{1/2}\asymp\kappa\bigl(\kappa^{-(1-\alpha)}/(\kappa^{1+\alpha}+B)\bigr)^{1/2}=(1+B\kappa^{-1-\alpha})^{-1/2}$,
while $\kappa(|m|+\vartheta)\le C\kappa^\alpha$. Now everything follows from Lemma \ref{fr:group} and Lemma
\ref{fr:rate}(i), since $\kappa\le C$.

(II) Here $\vartheta\asymp1$, $\kappa\asymp1$ and $|m|\asymp\kappa_c(B)-\kappa\le C$ by Lemma \ref{fr:D}(v). Use Lemma
\ref{fr:spec}(ii) and Lemma \ref{fr:group}(iii),(iv).

(III) By Lemma \ref{fr:D}(v), $m(\kappa,B)\ge c(\kappa-\kappa_c(B))$. Use Lemma \ref{fr:stable}. (IV) is contained in
Lemma \ref{fr:stable}. The last assertion follows from Lemma \ref{fr:D}(iv) and $\kappa_0\le C$.
\end{proof}

For $B>B_1$ the ranges (I)--(IV) do not cover all frequencies between $\frac23\kappa_c(B)$ and $\kappa_0$. There Lemma
\ref{fr:group} and Lemma \ref{fr:stable} have to be used directly.

\noindent\emph{Remark (very low frequencies).} In (I) no smallness of $B$ compared with $\kappa$ is required. If
$B\le\kappa^{1+\alpha}$, then $\sigma\asymp\kappa^{1+\alpha}$. If $B\ge\kappa^{1+\alpha}$, then
$\sigma\asymp(B\kappa^{1+\alpha})^{1/2}$, with $c\kappa^{1+\alpha}\le\sigma\le CB$. The upper bounds for
$\kappa\|P_\pm\|$, $\|P_0\|$, $\|S(t)P_0\|$ and $\kappa e^{-\sigma|t|}\|S(t)\|$ hold in both cases.
For bounded $F_1,F_2$ a forcing of the form $(\kappa F_1,\kappa F_2)$ has bounded growing and decaying
projections at low frequencies because $\|P_\pm\|\le C\kappa^{-1}$. Up to terms
of size $O(\kappa)$ only $F_1$ matters, and only in the second component.

\subsection{The frequency of the wave}

\begin{lemma}\label{fr:lambda}
There are $\mu_0\in(0,1]$ and $0<c_\lambda\le C_\lambda$, depending only on $\alpha$, such that for
$0<\mu\le\mu_0$ there is exactly one
$\lambda_f=\lambda_f(\mu)\in[\kappa_2,\kappa_0)$ with $\tau(\lambda_f,0)=\mu$. It satisfies
\[
c_\lambda\le\tfrac34\kappa_0\le\lambda_f<\kappa_0\le C_\lambda,\qquad
c\mu^2\le\kappa_0-\lambda_f\le C\mu^2,\qquad\sigma(\lambda_f,0)=\lambda_f\mu .
\]
Every other $\kappa\in(0,\kappa_0)$ with $\tau(\kappa,0)=\mu$ satisfies $c\mu^{1/\alpha}\le\kappa\le C\mu^{1/\alpha}$,
and there is at least one such $\kappa$. Moreover $\lambda_f=\kappa_0-c_\sharp^{-1}\mu^2+O(\mu^4)$ with
$c_\sharp=\lim_{\kappa\uparrow\kappa_0}(-\partial_\kappa\tau^2)(\kappa,0)\in[c,C]$, where the constant in $O(\mu^4)$
depends on $\alpha$ and $\varphi$.
\end{lemma}

\begin{proof}
By Lemma \ref{fr:rate}(i),(iii) the function $\theta(\kappa)=\tau(\kappa,0)^2$ is continuous on $[\kappa_2,\kappa_0]$
with $\theta(\kappa_0)=0$, and $-C\le\theta'\le-c$ on $[\kappa_2,\kappa_0)$. As $\kappa_0-\kappa_2=r$ is uniform,
we may take $\mu_0^2=\min\{1,cr/2\}$, so $2\mu_0^2\le\theta(\kappa_2)$. Then for $0<\mu\le\mu_0$ there is
exactly one zero of $\theta-\mu^2$ in $[\kappa_2,\kappa_0)$, and the bounds for $\kappa_0-\lambda_f$ follow by
integrating $\theta'$. Lemma \ref{fr:D}(iv) gives uniform positive lower and upper bounds for $\kappa_0$,
and $\kappa_2\ge3\kappa_0/4$. This proves the asserted bounds with $c_\lambda,C_\lambda$.
If $\kappa<\kappa_2$
and $\tau(\kappa,0)=\mu$, then Lemma \ref{fr:rate}(i) gives $\mu^2\asymp\kappa^{2\alpha}$. There is such a $\kappa$
because $\theta$ is continuous on $(0,\kappa_2]$, tends to $0$ as $\kappa\to0$ and satisfies $\theta(\kappa_2)>\mu^2$.
Near $\kappa_0$ the operator $H_{\kappa,0}$ is a $C^\infty$ function of $\kappa$, and its lowest eigenvalue is simple
and isolated, because $\langle g,H_{\kappa,0}\,g\rangle\ge c\|g\|^2$ if $K^{1/2}g\perp u$, as in the proof of Lemma
\ref{fr:spec}(i), and the lowest eigenvalue vanishes at $\kappa_0$. This eigenvalue equals $-\theta(\kappa)$ for
$\kappa\le\kappa_0$. Its negative gives a smooth continuation from the left, distinct on the right from the
zero extension of the growth rate. Applying Taylor's theorem to this continuation gives
$\mu^2=c_\sharp(\kappa_0-\lambda_f)+O((\kappa_0-\lambda_f)^2)$ with
$c_\sharp=-\theta'(\kappa_0-)\in[c,C]$. The bound $\kappa_0-\lambda_f\le C\mu^2$ yields the expansion.
\end{proof}

\subsection{An additional estimate: the resolvent at real points}

The following estimate is used when the nonlinear wave is constructed.

\begin{lemma}\label{fr:res}
Let $\zeta\in\mathbb R$.
\begin{itemize}
\item[(i)] Let $B\ge0$, $0<\kappa<\kappa_c(B)$ and $\zeta\ne\pm\sigma$. Then $(\zeta-\mathcal
A)^{-1}P_\pm=(\zeta\mp\sigma)^{-1}P_\pm$ and $\|(\zeta-\mathcal A)^{-1}P_0\|\le
C\bigl(\zeta^2+\kappa^2(1+B)\vartheta\bigr)^{-1/2}$.
\item[(ii)] Let $B\ge0$, $0<\delta\le1$ and $\kappa\ge\kappa_0+\delta$. Then $\|(\zeta-\mathcal A)^{-1}\|\le
C\delta^{-1/2}\bigl(\zeta^2+\delta\kappa^2(1+B)^2\bigr)^{-1/2}$.
\item[(iii)] Let $0<\mu\le\mu_0$, $\kappa=\lambda_f(\mu)$, $B=0$, $h=\lambda_f\mu$ and let $n\ge2$ be an integer. Then $\|(nh-\mathcal
A)^{-1}\|\le Cn^{-1}\mu^{-2}$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) The first formula is clear. On $\mathcal X_0$ the scalar product $\mathcal E(\cdot,\cdot)$ defines a norm
equivalent to $(1+B)^{1/2}\|\cdot\|$, with constants depending only on $\alpha$, by Lemma \ref{fr:spec}(iv). By Lemma
\ref{fr:group}(ii) the group is unitary for this scalar product, so that $\mathcal A|_{\mathcal X_0}$ is skew-adjoint,
and the norm of its resolvent at $\zeta$ is the inverse of the distance of $\zeta$ to its spectrum. By the proof of
Lemma \ref{fr:spec}(i) this spectrum is contained in $\{\pm i\kappa\sqrt h:h\ge c(1+B)\vartheta\}$. (ii) Now $\mathcal
E(\cdot,\cdot)$ is a scalar product on $L^2\times L^2$ with $c\delta(1+B)\|X\|^2\le\mathcal E(X)\le C(1+B)\|X\|^2$, by
Lemma \ref{fr:D}(v) and Lemma \ref{fr:K}(ii). The spectrum of $\mathcal A$ is $\{\pm i\kappa\sqrt
h:h\in\operatorname{spec}H\}$, and $H\ge c\,\delta(1+B)K\ge c\,\delta(1+B)^2$, because $\vartheta\asymp1+B$ for
$\kappa\ge\kappa_0$, see the proof of Lemma \ref{fr:stable}. (iii) Here $\vartheta\asymp1$,
$\sigma=h$, $\|P_\pm\|\le C\mu^{-1}$ by Lemma \ref{fr:small}(II), and $nh\mp\sigma\ge(n-1)h\ge cn\mu$. So the parts
with $P_\pm$ contribute at most $Cn^{-1}\mu^{-2}$, and by (i) the part with $P_0$ contributes at most $C(nh)^{-1}\le
Cn^{-1}\mu^{-1}$.
\end{proof}

In particular, for $|k|\ge2$ and $\kappa=\lambda_f|k|$ one can use (ii) with
$\delta=\min\{1,\kappa_0/2\}$, since $\kappa\ge3\kappa_0/2$. Both $\delta$ and $\kappa$ are bounded below
by positive constants depending only on $\alpha$. With $B=0$ this gives a uniform bound at $\zeta=nh$ for
$n\ge1$. Together with (iii) and complex conjugation at negative frequencies this gives (H2) and (H3) in
Section \ref{nl:s:wave} on the weighted space, by the norm identity in Section \ref{fr:setting}.
For (H1) the growing graph in Lemma \ref{fr:smooth}(iii) is continuous and nonzero, and the embedding
of $C^0(E)$ into $L^2(E,\varphi^2dy)$ is injective for our profile. Simplicity in Lemma \ref{fr:spec}(i)
therefore implies one-dimensionality in $C^0(E)$ as well.

\section{The nonlinear terms of the level set equation, and the nonlinear wave}\label{sec:nl}

In this section the operator $\mathcal D$ of the level set equation is expanded in powers of the unknown, all the
terms are estimated in norms of Wiener type in the horizontal variable, and the nonlinear wave of the frozen problem is
constructed. The operator estimates use the assumptions below. For the frozen wave we use the profile of Section \ref{fr:setting}. The kernel of the term of order $n$ has the size $|z|^{-\alpha-n+1}$. Since
$|z|^{-1-\alpha}$ is locally integrable in the plane, two of the $n$ factors of this term can be estimated by their supremum and only
the other $n-2$ by a Lipschitz norm. Therefore $\mathcal D$ itself loses no derivative.

\subsection{Notation}\label{nl:s:not}

\subsubsection*{Kernels and weights}
Let $0<\alpha<1$ and $G(z)=c_\alpha|z|^{-\alpha}$ for $z=(r,v)\in\mathbb R^2\setminus\{0\}$, with $c_\alpha=\Gamma(\alpha/2)/(2^{2-\alpha}\pi\Gamma(1-\alpha/2))$ as in Section \ref{fr:setting}. The estimates also hold for a fixed positive multiple, with constants adjusted accordingly. Let
$\varrho$ be an even smooth function with values in $[0,1]$, equal to $1$ on $[-\frac12,\frac12]$ and to $0$ outside $(-1,1)$.
For $8\le d<\infty$ let
\[
G_d(r,v)=\varrho(r/d)\varrho(v/d)G(r,v),\qquad \Gamma_d(r,v)=\int_0^vG_d(r,t)\,dt,
\]
and let $G_\infty=G$, $\Gamma=\Gamma_\infty$. Let $0<\varepsilon_0\le\frac1{10}$, $E_\pm=\pm[1-\varepsilon_0,1+\varepsilon_0]$ and
$E=E_+\cup E_-$. Let $p\in C^\infty(\mathbb R)$ be odd, $p=0$ outside $E$, $p\ge0$ on $E_+$, $\int_{E_+}p=1$. All the
derivatives of $p$ vanish on $\partial E$. With $j=\operatorname{sgn}y$ and $\phi=|p|^{1/2}$ we have
$p=j\phi^2$, $\int_Ep=0$ and $\int_E\phi^2=2$. Moreover
\begin{equation}\label{nl:pprime}
|p|\le C\phi,\qquad |p'|\le C\phi ;
\end{equation}
the second inequality follows by applying $f'^2\le2\sup|f''|\,f$ to each nonnegative half of $|p|$ extended by zero. This inequality follows from Taylor's upper bound for $f(y+h)$, minimized over $h$.
For $g\in C^m(E)$ let $|g|_{C^m}=\sum_{i=0}^m\sup_E|g^{(i)}|$, and let $\langle p,g\rangle=\int_Epg\,dy$. For $\lambda>0$, $8\le d<\infty$ and a bounded measurable real function
$Z(x,y)$, $x\in\mathbb R$, $y\in E$, we put
\begin{equation}\label{nl:D}
\mathcal D_d(Z)(x,y)=-\int_{\mathbb R}dr\int_Ep(y')\,\Gamma_d\bigl(r,\;y-y'+Z(x,y)-Z(x-\lambda r,y')\bigr)\,dy' .
\end{equation}
The meaning of $\mathcal D=\mathcal D_\infty$ is explained in Section \ref{nl:s:exp}.

$C,c>0$ denote constants which depend only on $\alpha,\varrho,p$, and $C_m$ may in addition depend on an integer $m$. They may change from line to
line. They never depend on $\lambda>0$, on $d\in[8,\infty]$, on frequencies, on the number $n$ of factors of a multilinear term, or on the functions involved,
and \emph{a constant denoted by $C$ does not depend on the order $m$ of differentiation}. No lower bound for $\lambda$ is needed before Section \ref{nl:s:wave}.

\subsubsection*{The algebra of the horizontal variable}
Let $\mathfrak m$ be the sum of the Lebesgue measure on $\mathbb R$ and of the counting measure on $\mathbb Z$. We consider functions
\[
f(x,y)=\int_{\mathbb R}e^{ikx}\hat f(k,y)\,d\mathfrak m(k)
\]
with strongly measurable $\hat f:\mathbb R\to C^m(E)$, where $\int|\hat f(k)|_{C^m}d\mathfrak m(k)<\infty$ for some $m\ge0$. The measures
$g\,\mathfrak m$ with $g\in L^1(\mathfrak m)$ are the sums of an absolutely continuous finite measure and a finite measure carried by $\mathbb Z$. This class is closed
under convolution, because the convolution of an absolutely continuous measure with any finite measure is absolutely continuous and
$\delta_i*\delta_{i'}=\delta_{i+i'}$. So for $g,h\in L^1(\mathfrak m)$ there is a unique $g\star h\in L^1(\mathfrak m)$ with
$(g\mathfrak m)*(h\mathfrak m)=(g\star h)\mathfrak m$, the space $L^1(\mathfrak m)$ is a commutative Banach algebra for $\star$, and $\widehat{fg}=\hat f\star\hat g$. In this convention a Lebesgue density contributes zero at \emph{every} integer, including zero. At these points the values record the atomic masses alone. Explicitly, for almost every $k$,
\begin{equation}\label{nl:star}
(g\star h)(k)=
\begin{cases}
\displaystyle\int_{\mathbb R}g(k-k')h(k')\,dk'+\sum_{i\in\mathbb Z}\bigl(g(k-i)h(i)+g(i)h(k-i)\bigr),&k\notin\mathbb Z,\\[3mm]
\displaystyle\sum_{i\in\mathbb Z}g(k-i)h(i),&k\in\mathbb Z.
\end{cases}
\end{equation}
Integrals written as $\int g(k-k')h(k')\,d\mathfrak m(k')$ have to be read as $(g\star h)(k)$. Read literally, they would omit the terms $g(i)h(k-i)$ for
$k\notin\mathbb Z$ and contain an integral which does not belong there for $k\in\mathbb Z$. The function $1_{\{0\}}$ is the unit of the algebra, and $g^{\star0}=1_{\{0\}}$. For $\rho\ge0$ let
$[g]_\rho=\int e^{\rho|k|}|g(k)|\,d\mathfrak m(k)$. From \eqref{nl:star} we read off: if $g,h\ge0$ and $w,w_1,w_2\ge0$ are measurable functions on $\mathbb R$, then (with $\star$ defined by \eqref{nl:star}, with values in $[0,\infty]$)
\begin{equation}\label{nl:weight}
w(k+k')\le w_1(k)w_2(k')\ \text{ for all }k,k'\quad\Longrightarrow\quad w\cdot(g\star h)\le(w_1g)\star(w_2h) .
\end{equation}
In particular $[g\star h]_\rho\le[g]_\rho[h]_\rho$. For $g\ge0$ with $[g]_\rho\le\frac1{32}$ we put
\begin{equation}\label{nl:EE}
\mathfrak E(g)=\sum_{q=0}^\infty16^q\,g^{\star q},\qquad\text{so that}\quad[\mathfrak E(g)]_\rho\le2 .
\end{equation}
Since $n^a8^n\le C_a16^{n-2}$ for $n\geq 2$, we have for every fixed $a\ge0$
\begin{equation}\label{nl:sum}
\sum_{n\ge2}n^a8^n\,g^{\star(n-2)}\le C_a\,\mathfrak E(g).
\end{equation}

To a function $f$ we attach the functions of $k$
\[
\sigma_m(f)(k)=|\hat f(k)|_{C^m},\qquad \ell_m(f)(k)=(1+\lambda|k|)\,|\hat f(k)|_{C^m},\qquad
\tau(f)(k)=|\phi\hat f(k)|_{L^2(E)},
\]
where $\tau(f)\le\sqrt2\,\sigma_0(f)$, and the norms (the weighted one taken on equivalence classes modulo $\phi^2dy$)
\[
|f|_{(a,m),\rho}=\bigl[(1+\lambda|\cdot|)^a\sigma_m(f)\bigr]_\rho,\qquad |f|_{v,\rho}=[\tau(f)]_\rho ,
\]
so that $|f|_{(0,m),\rho}=[\sigma_m(f)]_\rho$, $|f|_{(1,m),\rho}=[\ell_m(f)]_\rho$, and $|f|_{0,\rho}=|f|_{(0,0),\rho}$. We shall use without comment that
\[
\sigma_0(\partial_y^if)\le\sigma_i(f),\quad\ell_1(\partial_y^if)\le\ell_{i+1}(f),\quad\sigma_0(\lambda\partial_x\partial_y^if)\le\ell_i(f),\quad
\sigma_m\le\ell_m,\quad \ell_m\le\ell_{m+1} .
\]
A product of functions of $k$ with respect to $\star$ is written $\prod^\star$. All inequalities between functions of $k$ are understood for $\mathfrak m$-almost every $k$.

\begin{lemma}\label{nl:push}
Let $X$ be a complex Banach space and let $M:\mathbb R^n\to X$ be strongly $\mathfrak m^{\otimes n}$-measurable with
$|M(k_1,\dots,k_n)|_X\le\prod_lg_l(k_l)$, $0\le g_l\in L^1(\mathfrak m)$. There is $M^\sharp\in L^1(\mathfrak m;X)$ such that
\[
\int_{\mathbb R^n}e^{i(k_1+\dots+k_n)x}M\,d\mathfrak m^{\otimes n}=\int_{\mathbb R}e^{ikx}M^\sharp(k)\,d\mathfrak m(k)\qquad(x\in\mathbb R).
\]
If $N$ is a continuous seminorm on $X$ and $N(M(k_1,\dots,k_n))\le\prod_lh_l(k_l)$ with measurable $h_l\ge0$, then
$N(M^\sharp)\le h_1\star\dots\star h_n$ almost everywhere (the right-hand side is defined by \eqref{nl:star} with values in $[0,\infty]$).
\end{lemma}
\begin{proof}
We have $\mathfrak m^{\otimes n}=\sum_S\mathfrak m_S$, where $S$ runs over the subsets of $\{1,\dots,n\}$ and where under $\mathfrak m_S$ the variables
$k_l$, $l\in S$, run over $\mathbb Z$ with the counting measure and the other ones over $\mathbb R$ with the Lebesgue measure. If $S\neq\{1,\dots,n\}$, use
$k=k_1+\dots+k_n$ as a new variable in place of the first $k_l$ with $l\notin S$. By Fubini's theorem the contribution of $\mathfrak m_S$ is
$\int e^{ikx}M_S(k)\,dk$, where $M_S(k)$ is the integral of $M$ over the remaining $n-1$ variables, which is absolutely convergent for almost every $k$. If
$S=\{1,\dots,n\}$, the contribution is $\sum_{k\in\mathbb Z}e^{ikx}M_S(k)$ with $M_S(k)$ equal to the sum of $M$ over the integers with $k_1+\dots+k_n=k$.
Let $M^\sharp=\sum_{S\ne\{1,\dots,n\}}M_S$ on $\mathbb R\setminus\mathbb Z$ and $M^\sharp=M_{\{1,\dots,n\}}$ on $\mathbb Z$. For the scalar function $\prod_lh_l$ in place of $M$ the same
formulas give the density $h_1\star\dots\star h_n$, compare \eqref{nl:star}. The last assertion follows from $N(\int M)\le\int N(M)$.
\end{proof}

\begin{remark}[Parameters]\label{nl:param}
All functions may depend in addition on a parameter $s$ in an interval $J$, and so may $\lambda=\lambda(s)$, if $\lambda$ is continuous and
$\hat f\in L^1(\mathfrak m;C_b(J;C^m(E)))$, that is, if $\sup_s$ is taken inside the integral over $k$, also in the smallness assumptions. Wherever $\sigma_i(f)$ or $\ell_i(f)$ occurs below, it is then assumed that
this function of $k$ belongs to $L^1(\mathfrak m)$ after the supremum over $s$ has been taken. The multilinear expressions below depend continuously on $\lambda$ and
on the values $\hat f_l(k_l)$, so Lemma \ref{nl:push} can be applied with $X=C(J_0;C^m(E))$ for every compact interval $J_0\subset J$. The functions $M^\sharp$ belonging to different $J_0$ are compatible, and they are bounded by
the same function of $k$. The function $M^\sharp(k)$ is then given, for all $k$ outside a null set which does not
depend on $s$, by absolutely convergent integrals, and all the inequalities of this section hold for these $k$ \emph{and for every $s\in J$}, with all quantities taken at the same $s$.
Weights can be inserted afterwards by means of \eqref{nl:weight} and of
$\sup_s\,(g(s,\cdot)\star h(s,\cdot))\le(\sup_sg)\star(\sup_sh)$ for $g,h\ge0$. For instance, if $\tau(f)\le m\star\tau(z)$ for every $s$, then for all functions $W(s)>0$ and $\rho(s)\ge0$
\[
\sup_sW^{-1}e^{\rho|k|}\tau(f)\le\Bigl(\sup_se^{\rho|\cdot|}m\Bigr)\star\Bigl(\sup_sW^{-1}e^{\rho|\cdot|}\tau(z)\Bigr).
\]
To justify measurability even for arbitrary weights of time, take a countable dense subset of the graph
$\{(s,W(s)^{-1},\rho(s)):s\in J\}$ in $J\times\mathbb R^2$. At each frequency where the underlying coefficients depend continuously on time, the weighted quantities are continuous on this graph. Their suprema over its countable subset are therefore the full suprema. In particular one can intersect the corresponding countably many full-measure frequency sets before taking the supremum.
A further weight $\varpi(k)$ which is not submultiplicative can be applied to this inequality directly.
\end{remark}

\subsection{Kernels}\label{nl:s:ker}

\begin{lemma}\label{nl:ker}
Let $z=(r,v)\ne0$ and let $i\ge0$ be an integer.
\begin{itemize}
\item[(a)] $G(r,\cdot)$ extends to a holomorphic function in a neighbourhood of $\{\zeta\in\mathbb C:|\zeta-v|\le\frac14|z|\}$, and
$|\partial_v^iG(r,v)|\le2c_\alpha\,i!\,4^i|z|^{-\alpha-i}$.
\item[(b)] If $|r|\ge4$ and $|v|\le3$, then $|\partial_v^iG(r,v)|\le C\,i!\,4^i|r|^{-\alpha-2}$ for $i\ge1$, and $|G(r,v)-G(r,0)|\le C|r|^{-\alpha-2}$.
\item[(c)] If $8\le d<\infty$ and $|v|\le4$, then $G_d(r,v)=\varrho(r/d)G(r,v)$ and $\Gamma_d(r,v)=\varrho(r/d)\Gamma(r,v)$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) If $h\in\mathbb C$ and $|h|\le\frac14|z|$, then $|r^2+(v+h)^2-|z|^2|\le2|v||h|+|h|^2\le\frac9{16}|z|^2$. So the real part of $r^2+(v+h)^2$ is at
least $\frac7{16}|z|^2$, and $|c_\alpha(r^2+(v+h)^2)^{-\alpha/2}|\le c_\alpha(\frac{16}7)^{\alpha/2}|z|^{-\alpha}\le2c_\alpha|z|^{-\alpha}$. Use Cauchy's inequality on the circle
$|h|=\frac14|z|$. (b) For $i\ge2$ this follows from (a), since $|z|\ge|r|\ge4$. For $i=1$ we have
$|\partial_vG|=\alpha c_\alpha|v||z|^{-\alpha-2}\le3\alpha c_\alpha|r|^{-\alpha-2}$, and this also gives the last inequality. (c) Here $|v/d|\le\frac12$.
\end{proof}

For $\kappa\in\mathbb R\setminus\{0\}$ and $v\in\mathbb R$ let
\[
G_\kappa(v)=G_{\kappa,\infty}(v)=\lim_{R\to\infty}\int_{-R}^Re^{-i\kappa r}G(r,v)\,dr ,
\]
and for $8\le d<\infty$, $\kappa\in\mathbb R$, $|v|\le4$ let $G_{\kappa,d}(v)=\int_{\mathbb R}e^{-i\kappa r}G_d(r,v)\,dr$. Put $\gamma_d(\kappa)=G_{\kappa,d}(0)$ and $\gamma=\gamma_\infty$.

\begin{lemma}\label{nl:Gk}\leavevmode
\begin{itemize}
\item[(a)] Let $\kappa\neq0$. The limit exists, and with a constant $c'_\alpha>0$
\begin{equation}\label{nl:subord}
G_\kappa(v)=c_\alpha'\sqrt\pi\int_0^\infty t^{\frac{\alpha-3}2}\,e^{-\kappa^2/(4t)-tv^2}\,dt .
\end{equation}
Hence $G_\kappa$ is continuous, even in $\kappa$ and in $v$, positive, nonincreasing in $|v|$, and
$\gamma(\kappa)=g_\alpha|\kappa|^{-(1-\alpha)}$, $\int_{\mathbb R}G_\kappa\,dv=g_\alpha'|\kappa|^{-(2-\alpha)}$ with constants $g_\alpha,g_\alpha'\in(0,\infty)$.
\item[(b)] For $8\le d\le\infty$, $\kappa\ne0$ and $0<|v|\le3$ we have $|\partial_vG_{\kappa,d}(v)|\le C|v|^{-\alpha}$, and therefore $|G_{\kappa,d}(v)-\gamma_d(\kappa)|\le C|v|^{1-\alpha}$.
\item[(c)] For $8\le d<\infty$, $\kappa\ne0$, $|v|\le3$ and integers $i,N\ge0$
\begin{align}
\bigl|\partial_v^i\bigl(G_{\kappa,d}(v)-G_\kappa(v)-\gamma_d(\kappa)+\gamma(\kappa)\bigr)\bigr|&\le C_i\,d^{-1-\alpha},\label{nl:Gdiff}\\
|\gamma_d(\kappa)-\gamma(\kappa)|&\le C_N|\kappa|^{-(1-\alpha)}(1+|\kappa|d)^{-N}.\label{nl:gdiff}
\end{align}
\end{itemize}
\end{lemma}
\begin{proof}
(a) Write $c_\alpha|z|^{-\alpha}=c'_\alpha\int_0^\infty t^{\alpha/2-1}e^{-t|z|^2}dt$. For $\eta>0$ Fubini's theorem gives
\[
I_\eta:=\int_{\mathbb R}e^{-i\kappa r-\eta r^2}G(r,v)\,dr=c'_\alpha\sqrt\pi\int_0^\infty t^{\alpha/2-1}e^{-tv^2}b(t+\eta)\,dt,\qquad b(u)=u^{-1/2}e^{-\kappa^2/(4u)} .
\]
Since $b(t+\eta)\le\min(C_\kappa,t^{-1/2})$ and $t^{\alpha/2-1}\min(C_\kappa,t^{-1/2})$ is integrable on $(0,\infty)$, the right-hand side tends to the right-hand side of
\eqref{nl:subord} as $\eta\to0$. For $\eta\ge0$ the function $r\mapsto e^{-\eta r^2}G(r,v)$ is positive and nonincreasing on $(0,\infty)$. By the second mean value theorem
\[
\Bigl|\int_{R<|r|<R'}e^{-i\kappa r-\eta r^2}G(r,v)\,dr\Bigr|\le\frac{4c_\alpha R^{-\alpha}}{|\kappa|}\qquad(0<R<R').
\]
So the limit defining $G_\kappa(v)$ exists, and it is equal to $\lim_{\eta\to0}I_\eta$. The remaining statements follow from \eqref{nl:subord}; for the last two substitute $t=\kappa^2u$ and use
$\int e^{-tv^2}dv=\sqrt{\pi/t}$. With $c_\alpha'=c_\alpha/\Gamma(\alpha/2)$ the change $t=1/(4u)$ in \eqref{nl:subord} gives exactly \eqref{fr:G} for $|\kappa|$.

(b) For $d=\infty$ differentiate \eqref{nl:subord}: $|\partial_vG_\kappa(v)|\le C|v|\int_0^\infty t^{(\alpha-1)/2}e^{-tv^2}dt=C|v|^{-\alpha}$. For $d<\infty$ use Lemma \ref{nl:ker}(c) and
$\int|\partial_vG(r,v)|\,dr=\alpha c_\alpha|v|\int(r^2+v^2)^{-(\alpha+2)/2}dr=C|v|^{-\alpha}$. Since $G_{\kappa,d}$ is continuous at $v=0$, the second claim follows by integration.

(c) By Lemma \ref{nl:ker}(c) the function in \eqref{nl:Gdiff} is $-\int e^{-i\kappa r}(1-\varrho(r/d))(G(r,v)-G(r,0))\,dr$. Here $|r|\ge d/2\ge4$, so by Lemma
\ref{nl:ker}(b) the integral and its derivatives with respect to $v$ converge absolutely and are at most $C_i\int_{d/2}^\infty r^{-\alpha-2}dr$. Next,
$\gamma_d(\kappa)-\gamma(\kappa)=-\lim_R\int_{-R}^Re^{-i\kappa r}(1-\varrho(r/d))c_\alpha|r|^{-\alpha}dr$. If $|\kappa|d\ge1$ we integrate by parts $N+1$ times. The derivative of order $N+1$ of
$(1-\varrho(r/d))|r|^{-\alpha}$ vanishes for $|r|\le d/2$ and is at most $C_N|r|^{-\alpha-N-1}$. So the difference is at most
$C_N|\kappa|^{-N-1}d^{-\alpha-N}=C_N|\kappa|^{-(1-\alpha)}(|\kappa|d)^{-N-\alpha}$. If $|\kappa|d\le1$, then $|\gamma_d(\kappa)|\le2\int_0^dc_\alpha r^{-\alpha}dr\le Cd^{1-\alpha}\le C|\kappa|^{-(1-\alpha)}$, and
$\gamma(\kappa)$ satisfies the same bound.
\end{proof}

\begin{lemma}\label{nl:U}\leavevmode
\begin{itemize}
\item[(a)] For $y\in\mathbb R$ the integral $U(y)=\int_{\mathbb R}dr\int_Ep(y')\bigl(G(r,y-y')-G(r,0)\bigr)dy'$ converges absolutely, and
\begin{equation}\label{nl:Uform}
U(y)=-g_0\int_Ep(y')|y-y'|^{1-\alpha}dy',\qquad g_0=c_\alpha\int_{\mathbb R}\bigl(|u|^{-\alpha}-(1+u^2)^{-\alpha/2}\bigr)du\in(0,\infty).
\end{equation}
$U$ is smooth and odd, and $jU\ge c_U:=g_0(1.8^{1-\alpha}-0.2^{1-\alpha})>0$ on $E$.
\item[(b)] For $8\le d<\infty$ let $U_d(y)=\int_{\mathbb R}dr\int_Ep(y')G_d(r,y-y')\,dy'$, $y\in E$, and let $U_\infty=U$. Then $|U_d-U|_{C^m(E)}\le C_md^{-1-\alpha}$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) For fixed $w\ne0$ we have $\int(G(r,w)-G(r,0))dr=-g_0|w|^{1-\alpha}$ by scaling, and the integrand does not change sign. The integral is finite by the local integrability of $|r|^{-\alpha}$ and the $O_w(|r|^{-\alpha-2})$ bound at infinity. This gives absolute convergence and \eqref{nl:Uform}, with $g_0=C_\alpha$ by the heat kernel computation in Section \ref{fr:setting}. Since
$p\in C^\infty_c(\mathbb R)$ is odd, $U$ is smooth and odd. For $y\in E_+$ the oddness of $p$ gives
$U(y)=g_0\int_{E_+}p(y')(|y+y'|^{1-\alpha}-|y-y'|^{1-\alpha})dy'$, where $y+y'\ge2-2\varepsilon_0\ge1.8$ and $|y-y'|\le2\varepsilon_0\le0.2$.
(b) Since $\int p=0$ and $|y-y'|\le2.2$, Lemma \ref{nl:ker}(c) gives
\[
U_d(y)-U(y)=-\int_{\mathbb R}dr\,(1-\varrho(r/d))\int_Ep(y')\bigl(G(r,y-y')-G(r,0)\bigr)dy' .
\]
The integrand vanishes for $|r|<d/2$. Use Lemma \ref{nl:ker}(b) for the integrand and its derivatives in $y$.
\end{proof}

\subsection{Multilinear forms}\label{nl:s:mult}
Fix $8\le d\le\infty$ and $n\ge2$. Let $q$ be a continuous function on $\mathbb R$ with $q=0$ outside $E$. For $k_1,\dots,k_n\in\mathbb R$ and functions $a_1,\dots,a_n$ on $E$ satisfying the regularity hypotheses of Lemma \ref{nl:mult}, put
\begin{equation}\label{nl:M}
\begin{gathered}
M_n[q;a_1,\dots,a_n](y)=-\frac1{n!}\int_{\mathbb R}dr\int_Eq(y')\,\partial_v^{n-1}G_d(r,y-y')\prod_{l=1}^n\Delta_l\;dy',\\
\Delta_l=\Delta_l(r,y,y')=a_l(y)-e^{-i\lambda k_lr}a_l(y') .
\end{gathered}
\end{equation}
The dependence on $k_1,\dots,k_n$, $\lambda$ and $d$ is not displayed.

\begin{lemma}\label{nl:mult}
Let $l_1\ne l_2$ be two of the indices $1,\dots,n$. Let $a_{l_1},a_{l_2}\in C^0(E)$, $a_l\in C^1(E)$ for the other indices, and
$\Pi=\prod_{l\ne l_1,l_2}(1+\lambda|k_l|)|a_l|_{C^1}$. The integral \eqref{nl:M} converges absolutely, $M_n[q;a_1,\dots,a_n]$ is an element of $C^0(E)$ which depends continuously on
the $a_l$, on the $k_l$ and on $\lambda$, and
\begin{align}
\bigl|M_n[q;a_1,\dots,a_n]\bigr|_{C^0}&\le C8^n\,|q|_{C^0}\,|a_{l_1}|_{C^0}|a_{l_2}|_{C^0}\,\Pi,\label{nl:Msup}\\
\bigl|\phi M_n[q;a_1,\dots,a_n]\bigr|_{L^2(E)}&\le C8^nB\,|\phi a_{l_1}|_{L^2(E)}|a_{l_2}|_{C^0}\,\Pi\qquad\text{if }|q|\le B\phi.\label{nl:ML2}
\end{align}
If $d<\infty$ and $M_n^\infty$ is defined with $G$ instead of $G_d$, then
\begin{align}
\bigl|M_n[q;a_1,\dots,a_n]-M_n^\infty[q;a_1,\dots,a_n]\bigr|_{C^0}&\le C8^nd^{-1-\alpha}\,|q|_{C^0}\prod_l|a_l|_{C^0},\label{nl:Mdsup}\\
\bigl|\phi(M_n-M_n^\infty)[q;a_1,\dots,a_n]\bigr|_{L^2(E)}&\le C8^nd^{-1-\alpha}B\,|\phi a_{l_1}|_{L^2(E)}\prod_{l\ne l_1}|a_l|_{C^0}\qquad\text{if }|q|\le B\phi.\label{nl:MdL2}
\end{align}
\end{lemma}
\begin{proof}
Let $y,y'\in E$ and $z=(r,y-y')$. Then
\begin{equation}\label{nl:Delta}
|\Delta_l|\le|a_l(y)|+|a_l(y')|\le2|a_l|_{C^0},\qquad|\Delta_l|\le2|z|\,(1+\lambda|k_l|)\,|a_l|_{C^1}.
\end{equation}
To see the second inequality write $|\Delta_l|\le|a_l(y)-a_l(y')|+|1-e^{-i\lambda k_lr}||a_l(y')|$. The last term is at most $\lambda|k_l||r||a_l|_{C^0}$. The first one is at most
$|y-y'||a_l'|_{C^0}$ if $y,y'$ belong to the same component of $E$. Otherwise $|y-y'|\ge1.8$ and it is at most
$2|a_l|_{C^0}\le\frac{10}9|y-y'||a_l|_{C^0}$.

Since $|y-y'|\le2.2$, Lemma \ref{nl:ker}(c) shows that $\partial_v^{n-1}G_d(r,y-y')=\varrho(r/d)\,\partial_v^{n-1}G(r,y-y')$. We use the first inequality in \eqref{nl:Delta} for $l=l_1,l_2$, the second one for the other
indices, and Lemma \ref{nl:ker}(a). The integrand of \eqref{nl:M}, including the factor $1/n!$, is therefore at most
\[
\frac{2c_\alpha4^{n-1}}n|z|^{-\alpha-n+1}\cdot2^n|z|^{n-2}\,|q(y')||a_{l_1}|_{C^0}|a_{l_2}|_{C^0}\Pi\le c_\alpha8^n|z|^{-1-\alpha}\,|q(y')||a_{l_1}|_{C^0}|a_{l_2}|_{C^0}\Pi .
\]
Because $\alpha>0$ and $\alpha<1$,
\begin{equation}\label{nl:om}
\int_{\mathbb R}|(r,v)|^{-1-\alpha}dr=C|v|^{-\alpha},\qquad\int_{|v|\le3}|v|^{-\alpha}dv<\infty .
\end{equation}
This proves the absolute convergence and \eqref{nl:Msup}. For \eqref{nl:ML2} we use $|\Delta_{l_1}|\le|a_{l_1}(y)|+|a_{l_1}(y')|$ instead. Since $|q|\le B\phi$ and $\phi\le C$ we have
$\phi(y)|q(y')|\,(|a_{l_1}(y)|+|a_{l_1}(y')|)\le CB\,(\phi(y)|a_{l_1}(y)|+\phi(y')|a_{l_1}(y')|)$, so that
\[
\phi(y)|M_n(y)|\le C8^nB\,|a_{l_2}|_{C^0}\Pi\int_E|y-y'|^{-\alpha}\bigl(\phi(y)|a_{l_1}(y)|+\phi(y')|a_{l_1}(y')|\bigr)dy',
\]
and \eqref{nl:ML2} follows from Schur's test. For the continuity in $y$ substitute $y'=y-v$. The integrand becomes a function of $(r,v)$, $|v|\le2.2$, which for fixed $(r,v)$, $v\ne0$, is continuous in $y$ because $q$ vanishes outside
$E$, and it is dominated by a multiple of $|(r,v)|^{-1-\alpha}$. The continuity in the $a_l$ follows from the multilinearity and from \eqref{nl:Msup}. If $\lambda$ and the $k_l$ are replaced by $\lambda'$ and $k_l'$, we write the difference of the products $\prod_l\Delta_l$ as a telescoping sum. In each term one of the factors is
$(e^{-i\lambda'k_l'r}-e^{-i\lambda k_lr})a_l(y')$. This is at most $\min(2,|\lambda'k'_l-\lambda k_l||r|)\,|a_l|_{C^0}$, so that it satisfies bounds as in \eqref{nl:Delta} and tends to zero for every $r$, uniformly in $y,y'$. The claim follows by dominated
convergence, where the majorant depends on $(r,v)$ only.

In \eqref{nl:Mdsup}, \eqref{nl:MdL2} the kernel is $-(1-\varrho(r/d))\,\partial_v^{n-1}G(r,y-y')$. It vanishes for $|r|\le d/2$, and for $|r|\ge d/2\ge4$ it is at most $C(n-1)!\,4^n|r|^{-\alpha-2}$ by Lemma \ref{nl:ker}(b), since
$n-1\ge1$. We use the first bound in \eqref{nl:Delta} for all $l$ and $\int_{|r|\ge d/2}|r|^{-\alpha-2}dr\le Cd^{-1-\alpha}$.
\end{proof}

\begin{lemma}\label{nl:leib}
Let $m\ge1$, let $q\in C^m(\mathbb R)$ vanish outside $E$, and let $a_1,\dots,a_n\in C^m(E)$. Then $M_n[q;a_1,\dots,a_n]\in C^m(E)$ and
\begin{equation}\label{nl:leibeq}
\partial_y^mM_n[q;a_1,\dots,a_n]=\sum_{m_0+\dots+m_n=m}\frac{m!}{m_0!\cdots m_n!}\,M_n\bigl[q^{(m_0)};a_1^{(m_1)},\dots,a_n^{(m_n)}\bigr].
\end{equation}
Moreover $\lambda(k_1+\dots+k_n)M_n[q;a_1,\dots,a_n]=\sum_{l=1}^nM_n[q;a_1,\dots,\lambda k_la_l,\dots,a_n]$.
\end{lemma}
\begin{proof}
The last statement is clear. For \eqref{nl:leibeq} it is enough to treat $m=1$ and to iterate. Indeed, a term of order $m_0+\dots+m_n<m$ contains only functions $q^{(m_0)}\in C^1(\mathbb R)$ and $a_l^{(m_l)}\in C^1(E)$. Let $m=1$.
With $y'=y-v$,
\[
M_n[q;a_1,\dots,a_n](y)=-\frac1{n!}\int_{\mathbb R}dr\int_{|v|\le2.2}\partial_v^{n-1}G_d(r,v)\,Q(y;r,v)\,dv ,
\]
where $Q(y;r,v)=q(y-v)\prod_l\bigl(a_l(y)-e^{-i\lambda k_lr}a_l(y-v)\bigr)$ if $y-v\in E$, and $Q=0$ otherwise. Since $q$ and $q'$ vanish on $\mathbb R\setminus E$ and on $\partial E$, the function $Q$ is of class $C^1$ in $y\in E$, and
\[
\partial_yQ=q'(y-v)\prod_l\Delta_l+q(y-v)\sum_{l}\bigl(a_l'(y)-e^{-i\lambda k_lr}a_l'(y-v)\bigr)\prod_{l'\ne l}\Delta_{l'} .
\]
Here $|\Delta_l|\le K\min(1,|z|)$, $z=(r,v)$, by \eqref{nl:Delta}, with $K$ depending on the $a_l$ and on $\lambda k_l$. Hence
$|\partial_v^{n-1}G_d\,\partial_yQ|\le K'|z|^{-\alpha-n+1}\min(1,|z|)^{n-1}\le K'\min(|z|^{-\alpha},|z|^{-1-\alpha})$, which is integrable on $\mathbb R\times[-2.2,2.2]$. So we may
differentiate under the integral sign, and the result is \eqref{nl:leibeq} with $m=1$.
\end{proof}

\paragraph{Domain of the multilinear expressions.}
For \eqref{nl:Dn} and \eqref{nl:Dnx} we assume throughout that for some distinct $l_1,l_2$ the coefficients of $f_{l_1},f_{l_2}$ are strongly measurable with values in $C^0(E)$, those of the other factors with values in $C^1(E)$, and that
\[
 \sigma_0(f_{l_1}),\ \sigma_0(f_{l_2}),\ \ell_1(f_l)\ (l\ne l_1,l_2)
 \quad\text{belong to }L^1(\mathfrak m).
\]
These hypotheses include the full atoms of $\mathfrak m$. Write
\[
 H(k_1,\ldots,k_n)=\sigma_0(f_{l_1})(k_{l_1})\sigma_0(f_{l_2})(k_{l_2})
       \prod_{l\ne l_1,l_2}\ell_1(f_l)(k_l).
\]
At fixed $x,y$, the absolute value of the full integrand, including $1/n!$, after $v=y-y'$ and extension by zero outside $y-v\in E$, is bounded by
\[
 c_\alpha 8^n |q|_{C^0}\,1_{\{|v|\le 3\}} |(r,v)|^{-1-\alpha}\,H(k_1,\ldots,k_n)
\]
by the proof of Lemma \ref{nl:mult}. Its integral in $r,v,k_1,\ldots,k_n$ is finite by \eqref{nl:om} and Tonelli's theorem, since the integral of $H$ is the product of the indicated $L^1$ norms. This bound is uniform in $x,y$. Continuity in Lemma \ref{nl:mult} also gives strong measurability and absolute Bochner integrability of the resulting $C^0(E)$-valued coefficient. We may therefore set
\begin{equation}\label{nl:Dn}
\mathcal D_n[q](f_1,\dots,f_n)(x,y)=\int_{\mathbb R^n}e^{i(k_1+\dots+k_n)x}M_n[q;\hat f_1(k_1),\dots,\hat f_n(k_n)](y)\,d\mathfrak m^{\otimes n},\qquad \mathcal D_n=\mathcal D_n[p].
\end{equation}
Fubini's theorem now gives the equivalent formula
\begin{equation}\label{nl:Dnx}
-\frac1{n!}\int_{\mathbb R}dr\int_Eq(y')\,\partial_v^{n-1}G_d(r,y-y')\prod_{l=1}^n\bigl(f_l(x,y)-f_l(x-\lambda r,y')\bigr)dy' .
\end{equation}
The form $\mathcal D_n[q]$ is symmetric. By Lemmas \ref{nl:push} and \ref{nl:mult}, with \eqref{nl:pprime} for the second line,
\begin{align}
\sigma_0\bigl(\mathcal D_n[q](f_1,\dots,f_n)\bigr)&\le C8^n|q|_{C^0}\,\sigma_0(f_{l_1})\star\sigma_0(f_{l_2})\star\prod_{l\ne l_1,l_2}^\star\ell_1(f_l),\label{nl:sup}\\
\tau\bigl(\mathcal D_n[q](f_1,\dots,f_n)\bigr)&\le C8^n\,\tau(f_{l_1})\star\sigma_0(f_{l_2})\star\prod_{l\ne l_1,l_2}^\star\ell_1(f_l)\qquad(q=p\text{ or }q=p')\label{nl:L2}
\end{align}
for every pair satisfying the domain conditions above. The output measure is carried by sums $k_1+\dots+k_n$ with $k_l\in\operatorname{supp}\hat f_l$, so its closed support lies in the closure of this sum set.

\emph{Test of the domain.} For $n=3$, $d=8$, $q=p$ choose $a\in\operatorname{int}E_+$ with $p(a)>0$. Take the three factors equal to $j(y)\bigl||y|-a\bigr|^{\alpha/3}$. These are continuous on $E$ and supported at horizontal frequency zero. At $y=a$ and $v=a-y'$ small the product of the differences is $-|v|^\alpha$. Near $(0,0)$,
\[
 \partial_v^2G_d(r,v)
 =c_\alpha\alpha\,\frac{(1+\alpha)v^2-r^2}{(r^2+v^2)^{2+\alpha/2}} .
\]
For $0<r<\delta$, $r/4<v<r/2$ and $\delta$ small, the numerator in absolute value is at least $r^2/2$ before multiplication by $c_\alpha\alpha$, and $p(a-v)\ge p(a)/2$. The absolute integral in \eqref{nl:Dnx} dominates $c\int_0^\delta r^{-1}\,dr$. Multiplying each input by $\cos x$ leaves only the two frequencies $\pm1$. At $x=0$ the product acquires the factor $\cos^3(\lambda r)$, bounded below by $1/8$ on a smaller cone. Thus the failure for unrestricted continuous inputs persists with zero horizontal mean.

\emph{Differentiated expressions.} For the first identity below suppose $m\ge1$, $q\in C^m(\mathbb R)$ and the coefficients are strongly measurable in $C^m(E)$. For the second, the derivative acts on a factor by multiplication of its coefficient by $i\lambda k_l$. In each identity assume the domain conditions for the original term and for \emph{every} term on the right, allowing the pair of indices to change from term to term. Lemma \ref{nl:leib} then gives
\begin{equation}\label{nl:leibf}
\begin{aligned}
\partial_y^m\mathcal D_n[q](f_1,\dots,f_n)&=\sum_{m_0+\dots+m_n=m}\frac{m!}{m_0!\cdots m_n!}\,\mathcal D_n[q^{(m_0)}](\partial_y^{m_1}f_1,\dots,\partial_y^{m_n}f_n),\\
\lambda\partial_x\mathcal D_n[q](f_1,\dots,f_n)&=\sum_l\mathcal D_n[q](f_1,\dots,\lambda\partial_xf_l,\dots,f_n).
\end{aligned}
\end{equation}
Indeed each term with indices $m_0,\ldots,m_n$ has the same majorant with $q^{(m_0)}$ and $\partial_y^{m_l}f_l$ in place of $q$ and $f_l$. The finite sum of these integrable bounds controls the top derivative. Since $|g|_{C^m}\le C_m(|g|_{C^0}+|\partial_y^mg|_{C^0})$ on $E$, the original coefficient is Bochner integrable in $C^m(E)$, with strong measurability given by \eqref{nl:leibeq} and Lemma \ref{nl:mult}. For the horizontal derivative use $|\lambda\sum_l k_l|\le\sum_l\lambda|k_l|$ and the bound for the term with $\lambda\partial_x f_l$ at position $l$. These bounds justify differentiation under the frequency integral. The same checks apply successively to mixed derivatives.
A factor may have more derivatives than its neighbors. In particular, a term with $m_l=m$ may use a weighted slot if that factor has one further derivative with the required bound. This extra regularity is needed only for the factor in question. There is no measurability loss in using it. For each finite $r$, $C^r(E)$ is a closed space of compatible jets in $C(E)^{r+1}$, hence Polish. The continuous injection into $C(E)$ has Borel image and a Borel inverse on that image by the Lusin--Souslin theorem \cite[Thm.~15.1 and Cor.~15.2]{Kechris}. Thus a measurable coefficient with the extra regularity almost everywhere has a strongly measurable lift, defined as zero on the exceptional set. At each fixed order take the union of the finitely many exceptional sets and set every jet of each affected input to zero there, including its value. This common null set contains no integer atom. By $\sigma$-finiteness the change leaves all product integrals unchanged.

\begin{lemma}\label{nl:tame}
Let $n\ge2$, $m\ge1$ and $m'=\max(1,m-1)$. In the following sums $S$ runs over the subsets of $\{1,\dots,n\}$ with at most $m$ elements.
\begin{align}
\text{\rm(a)}\quad&\ell_1(\mathcal D_n(f_1,\dots,f_n))\le Cn^28^n\,\ell_1(f_1)\star\dots\star\ell_1(f_n).\notag\\
\text{\rm(b)}\quad&\sigma_0(\partial_y^m\mathcal D_n(f_1,\dots,f_n))\le C8^n\sum_l\sigma_0(\partial_y^mf_l)\star\prod_{l'\ne l}^\star\ell_1(f_{l'})
+C_m8^n\sum_S\prod_{l\in S}^\star\ell_{m'}(f_l)\star\prod_{l\notin S}^\star\ell_1(f_l).\notag\\
\text{\rm(c)}\quad&\text{If $m\ge2$, then}\notag\\
&\ell_m(\mathcal D_n(f_1,\dots,f_n))\le Cn^28^n\sum_l\ell_m(f_l)\star\prod_{l'\ne l}^\star\ell_1(f_{l'})
+C_mn8^n\sum_S\prod_{l\in S}^\star\ell_{m-1}(f_l)\star\prod_{l\notin S}^\star\ell_1(f_l).\notag
\end{align}
The constants $C$ do not depend on $m$ and $n$. Assume the individual factors on the right belong to $L^1(\mathfrak m)$, with the corresponding strong measurability in $C^i(E)$ at each derivative order $i$ used. Thus (a) requires $\ell_1(f_l)$, (b) requires $\ell_{m'}(f_l)$ and $\sigma_m(f_l)$, and (c) requires $\ell_m(f_l)$ for each $l$.
\end{lemma}
\begin{proof}
We expand by \eqref{nl:leibf} and apply \eqref{nl:sup} to every term, with a choice of $l_1,l_2$ which depends on the term. The two factors with the indices $l_1,l_2$ are called the free factors.

(a) The terms of $\mathcal D_n$, $\partial_y\mathcal D_n$, $\lambda\partial_x\mathcal D_n$ and $\lambda\partial_x\partial_y\mathcal D_n$ have the form
$\mathcal D_n[q](g_1,\dots,g_n)$ with $q\in\{p,p'\}$, where at most two of the $g_l$ differ from $f_l$. If there is one such index, then $g_l\in\{\partial_yf_l,\lambda\partial_xf_l,\lambda\partial_x\partial_yf_l\}$. If there are two of
them, then one $g_l$ is $\lambda\partial_xf_l$ and the other one is $\partial_yf_l$. We let these factors be free. As $\sigma_0(g_l)\le\ell_1(f_l)$ for them, every term is at most
$C8^n\prod^\star_l\ell_1(f_l)$, and there are at most $2+3n+n^2$ terms.

(b) Consider the term with the orders $m_0,\dots,m_n$. If $m_l=m$ for some $l\ge1$, then $m_0=0$ and the other orders vanish. We choose $l$ and any other index as free, and get the first sum. The coefficient of this term is one and $q=p$, so $C$ does not depend on $m$. In all other terms $m_l\le m-1$ for
$l\ge1$. Let $S=\{l\ge1:m_l\ge1\}$, and let the free indices be those of the two largest numbers among $m_1,\dots,m_n$. For these $\sigma_0(\partial_y^{m_l}f_l)\le\ell_{m'}(f_l)$ if $l\in S$, and
$\sigma_0(f_l)\le\ell_1(f_l)$ if $l\notin S$. If $l\in S$ is not free, then $1\le m_l\le m/3$. Thus $m\ge3$, $m_l+1\le m-1$ and $\ell_1(\partial_y^{m_l}f_l)\le\ell_{m'}(f_l)$. For given $S$ there are at most $C_m$ terms, and the
coefficients are at most $m!$.

(c) Let $0\le i\le m$. The terms of $\partial_y^i\mathcal D_n$ are covered by (b), applied with $i$ in place of $m$ (and by \eqref{nl:sup} for $i=0$), because $\sigma_0(\partial_y^if_l)\le\ell_m(f_l)$ for $i=m$ and $\le\ell_{m-1}(f_l)$ for $i<m$. The terms of
$\lambda\partial_x\partial_y^i\mathcal D_n$ are $\mathcal D_n[p^{(m_0)}](\dots)$, where the factor with some index $l_0$ is $\lambda\partial_x\partial_y^{m_{l_0}}f_{l_0}$ and the others are $\partial_y^{m_l}f_l$, $m_0+\dots+m_n=i$. Let
$l_0$ be free, and as the second free index take $l_1\neq l_0$ with the largest $m_l$, $l\ne l_0$. The free factors are bounded by $\ell_{m_{l_0}}(f_{l_0})$ and $\sigma_0(\partial_y^{m_{l_1}}f_{l_1})$, and the other ones by $\ell_{m_l+1}(f_l)$ with $m_l\le i/2$.
A function $\ell_m(f_l)$ is needed in the following cases only: $m_{l_0}=m$; $m_{l_1}=m$; $m=2$ and $m_{l_1}=m_l=1$ for a third index $l$. (If $m\ge3$ then $m_l\leq m/2$ implies $m_l+1\le m-1$; if $m=2$, $i=1$ the nonfree factors have order zero.) In all these cases the other factors are bounded by
$\ell_1$, we have $m_0=0$, and the coefficient is at most $2$. For a given index which carries $\ell_m$ there are at most $1+n+n^2$ such terms. This gives the first sum. In all the remaining terms the factors with $l\in S=\{l\ge1:m_l\ge1\}$ are bounded by $\ell_{m-1}(f_l)$ and the
other ones by $\ell_1(f_l)$. For given $S$ there are at most $C_mn$ such terms.
\end{proof}

\subsection{The expansion of the operator}\label{nl:s:exp}

\subsubsection*{The meaning of $\mathcal D$ for $d=\infty$}
Let $V=y-y'+Z(x,y)-Z(x-\lambda r,y')$ and let $|Z|_{(0,0),0}\le\frac14$, so that $|V|\le3$. Since $\int p=0$, we have $\int_Ep(y')V\,dy'=-c_p-\langle p,Z(x-\lambda r,\cdot)\rangle$ with
$c_p=\int_Ey'p(y')dy'$. So for $8\le d<\infty$
\begin{equation}\label{nl:Dreg}
\mathcal D_d(Z)(x,y)=c_p\gamma_d(0)-\int_{\mathbb R}dr\int_Ep(y')\bigl\{\Gamma_d(r,V)-VG_d(r,0)\bigr\}dy'+\int_{\mathbb R}e^{ikx}\gamma_d(\lambda k)\langle p,\hat Z(k)\rangle\,d\mathfrak m(k).
\end{equation}
By Lemma \ref{nl:ker}(b) and $0\le G(r,t)\le G(r,0)$,
\begin{equation}\label{nl:Gammareg}
|\Gamma(r,V)-VG(r,0)|\le\Bigl|\int_0^V(G(r,t)-G(r,0))\,dt\Bigr|\le C\min(|r|^{-\alpha},|r|^{-\alpha-2}).
\end{equation}
Our low-frequency hypothesis, abbreviated below by $\int|\lambda k|^{-(1-\alpha)}|\hat Z(k)|_{C^0}\,d\mathfrak m(k)<\infty$, means
\[
 \hat Z(0)=0,\qquad
 \int_{k\ne0}|\lambda k|^{-(1-\alpha)}|\hat Z(k)|_{C^0}\,d\mathfrak m(k)<\infty .
\]
Under this hypothesis only the constant $c_p\gamma_d(0)$ diverges as $d\to\infty$, by \eqref{nl:Gammareg} and \eqref{nl:gdiff}. For such real $Z$ with $|Z|_{(0,0),0}\le\frac14$ we define $\mathcal D(Z)$ by \eqref{nl:Dreg} with $d=\infty$, omitting that constant and integrating the last term over $k\ne0$.
Only $\lambda\partial_x\mathcal D$ enters the level set equation. For real $Z$ with $|Z|_{(0,0),0}\le\frac14$ and $|Z|_{(1,0),0}<\infty$ we define this operator without the low-frequency hypothesis. Differentiate the regularized integral, whose derivative is dominated, up to a constant, by
$|Z|_{(1,0),0}|p(y')|\min(|r|^{-\alpha},|r|^{-2-\alpha})$ by Lemma \ref{nl:ker}(b) and $|V|\le3$. In the last term use the multiplier $i\kappa\gamma(\kappa)$, $\kappa=\lambda k$, extended by zero at $\kappa=0$ since its modulus is $g_\alpha|\kappa|^\alpha$. This agrees with differentiation of $\mathcal D(Z)$ whenever the latter is defined.

\begin{proposition}[Expansion]\label{nl:N0}
Let $Z$ be real and $|Z|_{(1,1),0}\le\frac1{32}$. Let $8\le d\le\infty$, and if $d=\infty$ let also $\int|\lambda k|^{-(1-\alpha)}|\hat Z(k)|_{C^0}d\mathfrak m<\infty$. The integral \eqref{nl:D}, or its substitute for $d=\infty$, converges absolutely, and
\begin{equation}\label{nl:exp}
\mathcal D_d(Z)=\mathcal D_d(0)+\mathcal D_d'(0)Z+\sum_{n\ge2}\mathcal D_n(Z,\dots,Z),
\end{equation}
where the series converges absolutely in the norm $|\cdot|_{(1,1),0}$. Here:
\begin{itemize}
\item[(a)] $\mathcal D_d(0)$ is a function of $y$ only, and $\partial_y\mathcal D_d(0)=-U_d$. For $d=\infty$
\[
\mathcal D(0)(y)=\frac{g_0}{2-\alpha}\int_Ep(y')\,(y-y')|y-y'|^{1-\alpha}\,dy' .
\]
\item[(b)] For almost every $k$ (and $k\ne0$ if $d=\infty$)
\begin{equation}\label{nl:symbol}
(\mathcal D_d'(0)f)^\wedge(k,y)=-U_d(y)\hat f(k,y)+\int_EG_{\lambda k,d}(y-y')\,p(y')\hat f(k,y')\,dy' .
\end{equation}
\end{itemize}
If $d=\infty$ and nothing is assumed at low frequencies, then
\[
\lambda\partial_x\mathcal D(Z)=\lambda\partial_x\mathcal D'(0)Z+\lambda\partial_x\sum_{n\ge2}\mathcal D_n(Z,\dots,Z),
\]
where $(\lambda\partial_x\mathcal D'(0)f)^\wedge(k)$ is $i\lambda k$ times \eqref{nl:symbol} for $k\ne0$, and $0$ for $k=0$.
\end{proposition}
\noindent In the last statement $\mathcal D'(0)f$ itself is in general not a function of $x$, because \eqref{nl:symbol} contains the term $\gamma(\lambda k)\langle p,\hat f(k)\rangle$, which need not be integrable near $k=0$. In all that follows
$\mathcal D'(0)f$ stands for the family of the functions \eqref{nl:symbol}, $k\ne0$, if the condition at low frequencies is not known, and only $\lambda\partial_x\mathcal D'(0)f$ is regarded as a function of $x$.
\begin{proof}
Let $w=y-y'$, $\delta=Z(x,y)-Z(x-\lambda r,y')$, $V=w+\delta$, and $\varrho_d(r)=\varrho(r/d)$, $\varrho_\infty=1$. Integrating \eqref{nl:Delta} over $k$ we get $|\delta|\le\frac1{16}$ and $|\delta|\le\frac1{16}|z|$, $z=(r,w)$. For
$r\ne0$ Lemma \ref{nl:ker} yields
\[
\Gamma_d(r,w+\delta)=\varrho_d(r)\Bigl(\Gamma(r,w)+G(r,w)\delta+\sum_{n\ge2}\frac1{n!}\partial_v^{n-1}G(r,w)\,\delta^n\Bigr),
\]
and the $n$-th term of the sum is at most $C4^n|z|^{-\alpha-n+1}|\delta|^n\le C4^n16^{-(n-2)}|z|^{-1-\alpha}$. By \eqref{nl:om} we can integrate the sum term by term against $-p(y')\,dy'dr$, and we get
$\sum_{n\ge2}\mathcal D_n(Z,\dots,Z)$, by \eqref{nl:Dnx}. The series converges in $|\cdot|_{(1,1),0}$ by Lemma \ref{nl:tame}(a).

Let $d<\infty$. The first two terms are absolutely integrable, since $G_d(r,\cdot)=0$ for $|r|\ge d$ and $0\le G_d(r,w)\le c_\alpha|r|^{-\alpha}$. The first one gives $\mathcal D_d(0)(y)=-\int dr\int p\,\Gamma_d(r,y-y')dy'$, whose derivative is $-U_d$. In
the second one insert $\delta=\int e^{ikx}(\hat Z(k,y)-e^{-i\lambda kr}\hat Z(k,y'))d\mathfrak m(k)$ and use Fubini's theorem. This gives \eqref{nl:symbol}.

Let $d=\infty$. We have to subtract $(w+\delta)G(r,0)$ in the bracket. The term of order zero is then $\Gamma(r,w)-wG(r,0)$, it is absolutely integrable by \eqref{nl:Gammareg}, and by the proof of Lemma \ref{nl:U}
\[
-\int_Ep(y')\int_0^{y-y'}\int_{\mathbb R}(G(r,t)-G(r,0))\,dr\,dt\,dy'=g_0\int_Ep(y')\int_0^{y-y'}|t|^{1-\alpha}dt\,dy'.
\]
This is $\mathcal D(0)$, and its derivative is $-U$ by \eqref{nl:Uform}. The linear term is $(G(r,w)-G(r,0))\delta$, and $|G(r,w)-G(r,0)|\le C\min(|r|^{-\alpha},|r|^{-\alpha-2})$. By Fubini's theorem it contributes
\[
-U(y)\hat Z(k,y)+\int_E\bigl(G_{\lambda k}(y-y')-\gamma(\lambda k)\bigr)p(y')\hat Z(k,y')\,dy'
\]
to the transform at $k\ne0$. The last term in the definition of $\mathcal D(Z)$ adds $\gamma(\lambda k)\langle p,\hat Z(k)\rangle$, and the sum is \eqref{nl:symbol}. After an application of $\lambda\partial_x$ the same computation needs no condition at $k=0$.
\end{proof}

The signs in \eqref{nl:symbol} are such that the linearisation of $Z_s=\lambda\partial_x\mathcal D(Z)$ at $Z=0$ is $f_s=i\kappa(-Uf+G_\kappa*(pf))$, $\kappa=\lambda k$, for the mode $e^{ikx}$. By (a) and Lemma~\ref{nl:U}, $\mathcal D(0)$ is not constant, but it does not depend on $x$ and is annihilated by $\partial_x$.

\subsection{Linear coupling with a background}\label{nl:s:N1}

\begin{proposition}\label{nl:N1}
Let $8\le d\le\infty$, $\rho\ge0$, and let $Z_0$ be real with $|Z_0|_{(1,1),\rho}\le\frac1{32}$. For $z$ with $[\sigma_0(z)]_0<\infty$ put
\begin{equation}\label{nl:T}
\mathcal Tz=\sum_{n\ge2}n\,\mathcal D_n(Z_0,\dots,Z_0,z),\qquad\mathcal T_1z=2\mathcal D_2(Z_0,z),\qquad\mathcal T_{\ge2}=\mathcal T-\mathcal T_1 .
\end{equation}
For real directions $z$, if $|Z_0|_{(1,1),0}<\frac1{32}$, $|z|_{(1,1),0}<\infty$, and if for $d=\infty$ also $\int|\lambda k|^{-(1-\alpha)}(|\hat Z_0(k)|_{C^0}+|\hat z(k)|_{C^0})\,d\mathfrak m(k)<\infty$, then
$\mathcal Tz=\mathcal D_d'(Z_0)z-\mathcal D_d'(0)z$. In the other cases \eqref{nl:T} is the definition of $\mathcal T$. Let $\mathfrak n=\sigma_0(Z_0)\star\mathfrak E(\ell_1(Z_0))$, $\mathfrak n_1=\sigma_1(Z_0)\star\mathfrak E(\ell_1(Z_0))$, so that $[\mathfrak n]_\rho\le2|Z_0|_{(0,0),\rho}$ and $[\mathfrak n_1]_\rho\le2|Z_0|_{(0,1),\rho}$. The following holds for almost every $k$. Assume also $\sigma_1(z)\in L^1(\mathfrak m)$ for (b) and $\ell_1(z)\in L^1(\mathfrak m)$ for (c) and the $\ell_1$ estimate in (d).
\begin{itemize}
\item[(a)] $|\phi(\mathcal Tz)^\wedge(k)|_{L^2(E)}\le C\bigl(\mathfrak n\star|\phi\hat z|_{L^2(E)}\bigr)(k)$. For $\mathcal T_1$ one can replace $\mathfrak n$ by $\sigma_0(Z_0)$, and for
$\mathcal T_{\ge2}$ by $\sigma_0(Z_0)\star\ell_1(Z_0)\star\mathfrak E(\ell_1(Z_0))$. All this is also true with $|\cdot|_{C^0}$ in place of $|\phi\,\cdot|_{L^2(E)}$ on both sides.
\item[(b)] $|\partial_y(\mathcal Tz)^\wedge(k)|_{C^0}\le C\bigl(\mathfrak n\star|\partial_y\hat z|_{C^0}\bigr)(k)+C\bigl(\mathfrak n_1\star|\hat z|_{C^0}\bigr)(k)$, and the same is true with $|\phi\,\cdot|_{L^2(E)}$ in place of $|\cdot|_{C^0}$.
\item[(c)] $\ell_1(\mathcal Tz)\le C\,\ell_1(Z_0)\star\mathfrak E(\ell_1(Z_0))\star\ell_1(z)$.
\item[(d)] Let $\tilde{\mathcal T}$ belong to $\tilde Z_0$, where $|Z_0|_{(1,1),\rho}+|\tilde Z_0|_{(1,1),\rho}\le\frac1{32}$, and let $\mathfrak g=\ell_1(Z_0)+\ell_1(\tilde Z_0)$. Then
$\tau((\mathcal T-\tilde{\mathcal T})z)\le C\sigma_0(Z_0-\tilde Z_0)\star\mathfrak E(\mathfrak g)\star\tau(z)$, the same with $\sigma_0$ instead of $\tau$, and
$\ell_1((\mathcal T-\tilde{\mathcal T})z)\le C\ell_1(Z_0-\tilde Z_0)\star\mathfrak E(\mathfrak g)\star\ell_1(z)$.
\end{itemize}
\end{proposition}
In the form in which this will be used: $|\phi(\mathcal Tz)^\wedge(k)|_{L^2}\le\int m(k-k')|\phi\hat z(k')|_{L^2}d\mathfrak m(k')$, read as in \eqref{nl:star}, with $m=C\mathfrak n$ and
$\int e^{\rho|k|}m\,d\mathfrak m\le2C|Z_0|_{(0,0),\rho}\le2C|Z_0|_{(1,1),\rho}$, and for $\mathcal T_1$ with $m(k)=C|\hat Z_0(k)|_{C^0}\le C(1+\lambda|k|)|\hat Z_0(k)|_{C^1}$. No derivative of $z$ is lost, the constants do not depend on $\lambda$ and $d$, and $\mathcal T_1$ maps
the frequency $k'$ to $k'+\operatorname{supp}\hat Z_0$. By (a) and by density, $\mathcal T$ extends to all $z$ with $\hat z\in L^1(\mathfrak m;L^2(E;\phi^2dy))$.
\begin{proof}
By the multilinearity, the part of $\sum_n\mathcal D_n(Z_0+z,\dots,Z_0+z)$ which is linear in $z$ is the series in \eqref{nl:T}. That $(\mathcal D_d'(0)+\mathcal T)z$ is the derivative of $\mathcal D_d$ at $Z_0$ in the direction $z$, under the conditions stated above, follows from this, from \eqref{nl:exp} and from the quadratic bound for the remainder
in Proposition \ref{nl:N2}(c), applied to $tz$ with small $t$.

(a) In \eqref{nl:L2} and \eqref{nl:sup} take $q=p$, $l_1$ the index of $z$, and $l_2$ the index of one factor $Z_0$. The $n$-th term is at most $Cn8^n\sigma_0(Z_0)\star\ell_1(Z_0)^{\star(n-2)}\star\tau(z)$, and similarly with $\sigma_0(z)$. Sum by
\eqref{nl:sum}. For $\mathcal T_1$ only $n=2$ occurs, and for $\mathcal T_{\ge2}$ only $n\ge3$.

(b) By \eqref{nl:leibf}
\begin{align*}
\partial_y\mathcal D_n(Z_0,\dots,Z_0,z)={}&\mathcal D_n[p'](Z_0,\dots,Z_0,z)+(n-1)\mathcal D_n(\partial_yZ_0,Z_0,\dots,Z_0,z)\\
&+\mathcal D_n(Z_0,\dots,Z_0,\partial_yz).
\end{align*}
In the first and in the third term proceed as in (a). In the second one take as $l_1,l_2$ the indices of $z$ and of $\partial_yZ_0$. (c) This is Lemma \ref{nl:tame}(a). (d) $\mathcal D_n(Z_0,\dots,Z_0,z)-\mathcal D_n(\tilde Z_0,\dots,\tilde Z_0,z)$ is a sum of
$n-1$ terms which contain $Z_0-\tilde Z_0$ and $z$ once, and otherwise $Z_0$ or $\tilde Z_0$. Use \eqref{nl:sup}, \eqref{nl:L2} with the indices of $Z_0-\tilde Z_0$ and $z$, and Lemma \ref{nl:tame}(a).
\end{proof}

\subsection{The quadratic remainder}\label{nl:s:N2}
For real $Z_0,z$ with $|Z_0|_{(1,1),0}+|z|_{(1,1),0}\le1/32$ let
\begin{equation}\label{nl:NN}
\mathcal N(Z_0,z)=\sum_{n\ge2}\sum_{i=2}^n\binom ni\mathcal D_n(\underbrace{Z_0,\dots,Z_0}_{n-i},\underbrace{z,\dots,z}_i).
\end{equation}
Absolute convergence follows from Lemma \ref{nl:tame}(a) and the binomial theorem. The $n$-th term of this series is $\mathcal D_n(Z_0+z,\dots,Z_0+z)-\mathcal D_n(Z_0,\dots,Z_0)-n\,\mathcal D_n(Z_0,\dots,Z_0,z)$. So, if the conditions for
$\mathcal T=\mathcal D_d'(Z_0)-\mathcal D_d'(0)$ in Proposition \ref{nl:N1} are satisfied, then
\[
\mathcal N(Z_0,z)=\mathcal D_d(Z_0+z)-\mathcal D_d(Z_0)-\mathcal D_d'(Z_0)z .
\]
For $d=\infty$ the series define $\mathcal N$ and $\mathcal T$ without any condition at low frequencies.

\begin{proposition}\label{nl:N2}
Let $8\le d\le\infty$, $\rho\ge0$, let $Z_0,z_1,z_2$ be real with $|Z_0|_{(1,1),\rho}+|z_1|_{(1,1),\rho}+|z_2|_{(1,1),\rho}\le\frac1{32}$, and put
$\zeta=z_1-z_2$, $\mathfrak g=\ell_1(Z_0)+\ell_1(z_1)+\ell_1(z_2)$, $\mathcal R=\mathcal N(Z_0,z_1)-\mathcal N(Z_0,z_2)$. For almost every $k$
\begin{itemize}
\item[(a)] $\tau(\mathcal R)\le C\bigl(\sigma_0(z_1)+\sigma_0(z_2)\bigr)\star\mathfrak E(\mathfrak g)\star\tau(\zeta)$, and the same is true with $\sigma_0(\mathcal R)$ and $\sigma_0(\zeta)$ in place of $\tau(\mathcal R)$ and $\tau(\zeta)$;
\item[(b)] $\sigma_1(\mathcal R)\le C\bigl(\ell_1(z_1)+\ell_1(z_2)\bigr)\star\mathfrak E(\mathfrak g)\star\sigma_1(\zeta)$;
\item[(c)] $\ell_1(\mathcal R)\le C\bigl(\ell_1(z_1)+\ell_1(z_2)\bigr)\star\mathfrak E(\mathfrak g)\star\ell_1(\zeta)$.
\end{itemize}
In particular, with $z_1=z$, $z_2=0$ and with constants which do not depend on $\lambda$ and $d$,
\begin{equation}\label{nl:N2norm}
|\mathcal N(Z_0,z)|_{v,\rho}\le C|z|_{(0,0),\rho}|z|_{v,\rho},\qquad|\mathcal N(Z_0,z)|_{(1,1),\rho}\le C|z|_{(1,1),\rho}^2 ,
\end{equation}
\begin{equation}\label{nl:N2lip}
\begin{aligned}
|\mathcal N(Z_0,z_1)-\mathcal N(Z_0,z_2)|_{v,\rho}&\le C\bigl(|z_1|_{(0,0),\rho}+|z_2|_{(0,0),\rho}\bigr)|z_1-z_2|_{v,\rho},\\
|\mathcal N(Z_0,z_1)-\mathcal N(Z_0,z_2)|_{(1,1),\rho}&\le C\bigl(|z_1|_{(1,1),\rho}+|z_2|_{(1,1),\rho}\bigr)|z_1-z_2|_{(1,1),\rho}.
\end{aligned}
\end{equation}
\begin{itemize}
\item[(d)] If also $|\tilde Z_0|_{(1,1),\rho}+|Z_0|_{(1,1),\rho}+|z|_{(1,1),\rho}\le\frac1{32}$ and $\tilde{\mathfrak g}=\ell_1(Z_0)+\ell_1(\tilde Z_0)+\ell_1(z)$, then
\begin{align*}
\tau\bigl(\mathcal N(Z_0,z)-\mathcal N(\tilde Z_0,z)\bigr)&\le C\sigma_0(Z_0-\tilde Z_0)\star\ell_1(z)\star\mathfrak E(\tilde{\mathfrak g})\star\tau(z),\\
\ell_1\bigl(\mathcal N(Z_0,z)-\mathcal N(\tilde Z_0,z)\bigr)&\le C\ell_1(Z_0-\tilde Z_0)\star\ell_1(z)\star\ell_1(z)\star\mathfrak E(\tilde{\mathfrak g}).
\end{align*}
\end{itemize}
\end{proposition}
\begin{proof}
Let $a=Z_0+z_1$, $b=Z_0+z_2$. The $n$-th term of \eqref{nl:NN} is $\mathcal D_n(Z_0+z,\dots,Z_0+z)-\mathcal D_n(Z_0,\dots,Z_0)-n\,\mathcal D_n(Z_0,\dots,Z_0,z)$. Hence
\begin{align*}
\mathcal R&=\sum_{n\ge2}\Bigl(\mathcal D_n(a,\dots,a)-\mathcal D_n(b,\dots,b)-n\,\mathcal D_n(Z_0,\dots,Z_0,\zeta)\Bigr)\\
&=\sum_{n\ge2}\sum_{i=0}^{n-1}\Bigl(\mathcal D_n(\underbrace{a,\dots,a}_i,\underbrace{b,\dots,b}_{n-1-i},\zeta)-\mathcal D_n(Z_0,\dots,Z_0,\zeta)\Bigr).
\end{align*}
In the difference in the bracket we replace the factors $a$, $b$ one after the other by $Z_0$. So $\mathcal R$ is the sum over $n\ge2$ of $n(n-1)$ terms of the form
\begin{equation}\label{nl:teles}
\mathcal D_n(w_1,\dots,w_{n-2},z_\nu,\zeta),\qquad w_1,\dots,w_{n-2}\in\{a,b,Z_0\},\quad\nu\in\{1,2\},
\end{equation}
where $\ell_1(w_l)\le\mathfrak g$.

(a) In \eqref{nl:L2} and \eqref{nl:sup} let $l_1$ be the index of $\zeta$ and $l_2$ that of $z_\nu$. Then \eqref{nl:teles} is at most $C8^n\sigma_0(z_\nu)\star\mathfrak g^{\star(n-2)}\star\tau(\zeta)$. Sum by \eqref{nl:sum}.

(b) The term $\sigma_0(\mathcal R)$ was treated in (a). The derivative $\partial_y$ of \eqref{nl:teles} consists of the term with $p'$ in place of $p$, for which we argue as in (a), and of terms in which $\partial_y$ falls on a factor. If it falls on $\zeta$ or on $z_\nu$, then these two
factors are taken as the free ones. If it falls on $w_l$, then the free factors are $\partial_yw_l$ and $\zeta$, and $z_\nu$ is estimated by $\ell_1(z_\nu)$. Hence all the terms are at most $C8^n\ell_1(z_\nu)\star\mathfrak g^{\star(n-2)}\star\sigma_1(\zeta)$, and their number is at most
$(n+1)n^2$.

(c) follows from Lemma \ref{nl:tame}(a) applied to \eqref{nl:teles}, and \eqref{nl:N2norm}, \eqref{nl:N2lip} from $[\mathfrak E(\mathfrak g)]_\rho\le2$.

(d) Repeat the two successive replacements leading to \eqref{nl:teles} with $z_1=z$, $z_2=0$, first at $Z_0$ and then at $\tilde Z_0$. Match the terms by the positions of these replacements. Terms with $z_\nu=0$ vanish in both sums. Each surviving term has two fixed entries $z$ and the remaining entries are either $Z_0+z$ or $Z_0$. At the other background these entries are respectively $\tilde Z_0+z$ or $\tilde Z_0$. Thus the quadratic terms cancel. For $n\ge3$ telescope once more over the remaining $n-2$ positions. Each replacement gives the same difference $h=Z_0-\tilde Z_0$, and the unchanged entries have $\ell_1$ bounded by $\tilde{\mathfrak g}$. There are at most $n(n-1)(n-2)$ terms, counted with multiplicity.

In \eqref{nl:L2} take one $z$ and $h$ free, in that order. The other $z$ contributes $\ell_1(z)$. The degree $n$ contribution to the first estimate is therefore bounded by
\[
 Cn^3\,8^n\,\sigma_0(h)\star\ell_1(z)\star
 \tilde{\mathfrak g}^{\star(n-3)}\star\tau(z).
\]
Lemma \ref{nl:tame}(a) gives the second bound with $n^5$ in place of $n^3$ and $\ell_1$ in place of both $\sigma_0$ and $\tau$. For $a=3,5$ we have $n^a8^n\le16C_a16^{n-3}$ by the coefficient estimate preceding \eqref{nl:sum}. Summing gives the two asserted convolutions. The second majorant is integrable with weight $e^{\rho|k|}$ since $[\tilde{\mathfrak g}]_\rho\le1/32$. Thus the telescoped series converges absolutely in $|\cdot|_{(1,1),\rho}$. Its sum equals the difference of the two series by the finite identities at each degree.
\end{proof}

\begin{remark}\label{nl:lambdaw}
The norm $|\cdot|_{(1,1),\rho}$ contains the weight $1+\lambda|k|$. This is why no power of $\lambda$ occurs. If one prefers the norm $|f|'_\rho=\int(1+|k|)e^{\rho|k|}|\hat f(k)|_{C^1}d\mathfrak m$, then
$\min(1,\lambda)|f|'_\rho\le|f|_{(1,1),\rho}\le\max(1,\lambda)|f|'_\rho$ and \eqref{nl:N2norm} gives $|\mathcal N(Z_0,z)|'_\rho\le C\max(1,\lambda^{-1})\max(1,\lambda)^2|z|'^2_\rho$, provided $|Z_0|_{(1,1),\rho}+|z|_{(1,1),\rho}\le\frac1{32}$.
Higher powers of the weight can be distributed by means of $(1+\lambda|k_1+\dots+k_n|)^a\le n^a\sum_l(1+\lambda|k_l|)^a$, $a\ge0$, that is,
$(1+\lambda|\cdot|)^a(g_1\star\dots\star g_n)\le n^a\sum_l\bigl((1+\lambda|\cdot|)^ag_l\bigr)\star\prod^\star_{l'\ne l}g_{l'}$ for $g_l\ge0$. The derivative $\lambda\partial_x$ in front of $\mathcal D$ is not included in the estimates of this section.
\end{remark}

\subsection{Higher derivatives with respect to \texorpdfstring{$y$}{y}}\label{nl:s:N3}

\begin{proposition}\label{nl:N3}
Let $m\ge1$, $m'=\max(1,m-1)$.
\begin{itemize}
\item[(a)] In the situation of Proposition \ref{nl:N1}, with $A=|Z_0|_{(1,m),\rho}<\infty$ and $|z|_{(0,m),0}<\infty$,
\begin{gather*}
|\partial_y^m(\mathcal Tz)^\wedge(k)|_{C^0}\le C\bigl(\mathfrak n\star|\partial_y^m\hat z|_{C^0}\bigr)(k)+\bigl(\mathfrak p_m\star|\hat z|_{C^{m-1}}\bigr)(k),\\
\mathfrak p_m=C_m\sum_{s=1}^m\ell_m(Z_0)^{\star s}\star\mathfrak E(\ell_1(Z_0)),\qquad[\mathfrak p_m]_\rho\le C_mA(1+A)^{m-1}.
\end{gather*}
If $m\ge2$ and $|z|_{(1,m),0}<\infty$, then $\ell_m(\mathcal Tz)\le C\,\ell_1(Z_0)\star\mathfrak E(\ell_1(Z_0))\star\ell_m(z)+\mathfrak p_m\star\ell_{m-1}(z)$.
\item[(b)] Let $|Z_0|_{(1,1),\rho}+|z|_{(1,1),\rho}\le\frac1{32}$, $|Z_0|_{(1,m),\rho}<\infty$, $|z|_{(1,m),0}<\infty$, $\mathfrak g=\ell_1(Z_0)+\ell_1(z)$, $\mathfrak h=\ell_m(Z_0)+\ell_{m'}(z)$. Then
\begin{gather*}
|\partial_y^m\mathcal N(Z_0,z)^\wedge(k)|_{C^0}\le C\bigl(\ell_1(z)\star\mathfrak E(\mathfrak g)\star|\partial_y^m\hat z|_{C^0}\bigr)(k)+\bigl(\mathfrak q_m\star\ell_{m'}(z)\star\ell_{m'}(z)\bigr)(k),\\
\mathfrak q_m=C_m\sum_{s=0}^m\mathfrak h^{\star s}\star\mathfrak E(\mathfrak g),\qquad[\mathfrak q_m]_\rho\le C_m\bigl(1+|Z_0|_{(1,m),\rho}+|z|_{(1,m'),\rho}\bigr)^m.
\end{gather*}
If $m\ge2$, then $\ell_m(\mathcal N(Z_0,z))\le C\,\ell_1(z)\star\mathfrak E(\mathfrak g)\star\ell_m(z)+\mathfrak q_m\star\ell_{m-1}(z)\star\ell_{m-1}(z)$.
\end{itemize}
The constant $C$ does not depend on $m$.
\end{proposition}
For $m\ge2$ these bounds are linear in the highest derivative of $z$. Its coefficient is, in the norm $[\cdot]_\rho$, at most $C|Z_0|_{(0,0),\rho}$ in the first estimate of (a), $C|Z_0|_{(1,1),\rho}$ in the second one, and $C|z|_{(1,1),\rho}$ in (b). The rest contains
at most $m-1$ vertical derivatives of $z$ and at most $m$ vertical derivatives of the background. For $m=1$ the first estimate in (a) still separates the highest derivative, but $m'=1$ in (b), so the remainder there may itself involve $\partial_yz$. Use Proposition \ref{nl:N2}(b) for first derivative differences. The weighted bound on $\mathfrak q_m$ gives a finite estimate when $|z|_{(1,m'),\rho}<\infty$. Its unweighted version follows in all cases here by taking $\rho=0$.
\begin{proof}
(a) By \eqref{nl:leibf} the function $\partial_y^m\mathcal D_n(Z_0,\dots,Z_0,z)$ is the sum of $\mathcal D_n(Z_0,\dots,Z_0,\partial_y^mz)$ and of terms $\mathcal D_n[p^{(m_0)}](\partial_y^{m_1}Z_0,\dots,\partial_y^{m_{n-1}}Z_0,\partial_y^{m_n}z)$ with $m_n\le m-1$. The first
one leads to $\mathcal T\partial_y^mz$, to which Proposition \ref{nl:N1}(a) applies. In the other ones the free factors are $\partial_y^{m_n}z$ and the factor with the largest number among $m_1,\dots,m_{n-1}$. The first of them is bounded by $\sigma_{m-1}(z)$. The factors $\partial_y^{m_l}Z_0$, $l\leq n-1$, with
$m_l=0$ are bounded by $\ell_1(Z_0)$. Let $s\le\min(m,n-1)$ be the number of the $l\le n-1$ with $m_l\ge1$. The corresponding factors are bounded by $\ell_m(Z_0)$. This is clear for the free one. For the others $1\le m_l\le m/2$, so $m\ge2$ and $m_l+1\le m$. So these terms are at most
\[
C_m8^n\sum_{s=0}^{\min(m,n-1)}\binom{n-1}s\ell_m(Z_0)^{\star s}\star\ell_1(Z_0)^{\star(n-1-s)}\star\sigma_{m-1}(z).
\]
For $s=0$ replace one factor $\ell_1(Z_0)$ by $\ell_m(Z_0)$. Multiply by $n$, sum over $n$, and use $n^{m+1}8^n\le C_m16^{n-1-\max(s,1)}$ for $s\le m$. The bound for $[\mathfrak p_m]_\rho$ follows from $\sum_{s=1}^mA^s\le mA(1+A)^{m-1}$.
The estimate of $\ell_m(\mathcal Tz)$ follows in the same way from Lemma \ref{nl:tame}(c): the term with $\ell_m(z)$ is the first one on the right, and in all other terms $z$ is estimated by $\ell_{m-1}(z)$ and at least one factor $Z_0$ is present.

(b) Write $\mathcal N(Z_0,z)=\sum_{n\ge2}\sum_\chi\mathcal D_n(\chi_1,\dots,\chi_n)$, where $\chi$ runs over the elements of $\{Z_0,z\}^n$ with at least two entries $z$. Apply Lemma \ref{nl:tame}(b) to each term.
In the terms with $\sigma_0(\partial_y^mz)$ at the position $l$ there is at least one further entry $z$. We choose its position and sum over the other $n-2$ positions. This gives at most
$Cn^28^n\sigma_0(\partial_y^mz)\star\ell_1(z)\star\mathfrak g^{\star(n-2)}$. The terms with $\sigma_0(\partial_y^mZ_0)$ give in the same way at most $Cn^38^n\ell_m(Z_0)\star\ell_1(z)\star\ell_1(z)\star\mathfrak g^{\star(n-3)}$ with $n\ge3$. In the terms belonging to a set $S$ we choose two
positions with entry $z$ and estimate the two factors by $\ell_{m'}(z)$. The sum over the other $n-2$ entries is at most $\mathfrak h^{\star s}\star\mathfrak g^{\star(n-2-s)}$, where $s\le\min(m,n-2)$ is the number of the other positions which belong to $S$. There are at
most $C_mn^m$ sets $S$ and $n^2$ pairs of positions, and $n^{m+2}8^n\le C_m16^{n-2-s}$ for $s\le m$. The last statement is proved in the same way with Lemma \ref{nl:tame}(c).
\end{proof}

\subsection{The exterior field}\label{nl:s:N4}
Let $D_\pm=\{Y\in\mathbb C:|Y\mp1|\le\frac14\}$ and
\[
\Psi(x,Y)=\int_{\mathbb R}e^{ikx}\hat\Psi(k,Y)\,d\mathfrak m(k),\qquad\psi(k)=\sup_{Y\in D_+\cup D_-}|\hat\Psi(k,Y)| ,
\]
where $\hat\Psi(k,\cdot)$ is continuous on $D_+\cup D_-$, holomorphic in the interior, and strongly measurable in $k$, and $\Psi$ is real for real $Y$. Let
\[
\epsilon=[\psi]_\rho=\int e^{\rho|k|}\psi\,d\mathfrak m,\qquad\epsilon_1=[(1+\lambda|\cdot|)\psi]_\rho=\int(1+\lambda|k|)e^{\rho|k|}\psi\,d\mathfrak m .
\]
For $f(x,y)$ with values $y+f\in D_+\cup D_-$ we write $(\Psi\circ f)(x,y)=\Psi(x,y+f(x,y))$.

\begin{proposition}\label{nl:N4}
Let $\epsilon<\infty$ and let $Z,Z_1,Z_2$ be real with $|\cdot|_{(0,0),\rho}\le\frac1{32}$.
\begin{itemize}
\item[(a)] $\Psi\circ Z$ is well defined for $x\in\mathbb R$, $y\in E$, $\sigma_0(\Psi\circ Z)\le\psi\star\sum_{q\ge0}(\frac{20}3)^q\sigma_0(Z)^{\star q}$ and $|\Psi\circ Z|_{(0,0),\rho}\le2\epsilon$.
\item[(b)] There is a function $\mathfrak w\ge0$ with $[\mathfrak w]_\rho\le11\epsilon$ such that for almost all $k$ and \emph{all} $y\in E$
\[
|(\Psi\circ Z_1-\Psi\circ Z_2)^\wedge(k,y)|\le\bigl(\mathfrak w\star|(\hat Z_1-\hat Z_2)(\cdot,y)|\bigr)(k).
\]
Hence $|\Psi\circ Z_1-\Psi\circ Z_2|\le11\epsilon|Z_1-Z_2|$ in each of the norms $|\cdot|_{v,\rho}$ and $|\cdot|_{(0,0),\rho}$.
\item[(c)] For $m\ge1$ and $|Z|_{(0,m),0}<\infty$ there is a function $\mathfrak w\ge0$, $[\mathfrak w]_\rho\le11\epsilon$, with
$\sigma_0\bigl(\partial_y^m(\Psi\circ Z)\bigr)\le\mathfrak w\star\sigma_0(\partial_y^mZ)+\mathfrak r_m$ and $[\mathfrak r_m]_\rho\le C_m\epsilon\,(1+|Z|_{(0,m-1),\rho})^m$ whenever $|Z|_{(0,m-1),\rho}<\infty$. In particular $|\Psi\circ Z|_{(0,m),\rho}\le C_m\epsilon(1+|Z|_{(0,m),\rho})^m$ if $|Z|_{(0,m),\rho}<\infty$.
\item[(d)] Assume $\epsilon_1<\infty$ and that each graph function on the right of the estimate being used has finite $|\cdot|_{(1,1),\rho}$ norm. Then $|\Psi\circ Z|_{(1,1),\rho}\le C\epsilon_1(1+|Z|_{(1,1),\rho})^2$ and
\[
|\Psi\circ Z_1-\Psi\circ Z_2|_{(1,1),\rho}\le C\epsilon_1\bigl(1+|Z_1|_{(1,1),\rho}+|Z_2|_{(1,1),\rho}\bigr)^2|Z_1-Z_2|_{(1,1),\rho}.
\]
\end{itemize}
\end{proposition}
\begin{proof}
If $y\in E$, the closed disc of radius $\frac3{20}$ around $y$ is contained in $D_+\cup D_-$, because $\varepsilon_0+\frac3{20}\le\frac14$. Applying Cauchy's inequality first at smaller radii and then taking the limit gives
\begin{equation}\label{nl:cau}
|\partial_Y^q\hat\Psi(k,y)|\le q!\,\bigl(\tfrac{20}3\bigr)^q\psi(k)\qquad(y\in E,\ q\ge0),
\end{equation}
and $\Psi(x,y+t)=\sum_q\partial_Y^q\Psi(x,y)t^q/q!$ for real $|t|<\frac3{20}$. Note that $\frac{20}3\cdot\frac1{32}=\frac5{24}$.

(a) Insert $t=Z(x,y)$ and apply Lemma \ref{nl:push} to each term. The sum of the geometric series is $(1-\frac5{24})^{-1}\le2$. (b) Use $Z_1^q-Z_2^q=(Z_1-Z_2)\sum_{i=0}^{q-1}Z_1^iZ_2^{q-1-i}$ and Lemma \ref{nl:push} with the seminorm $g\mapsto|g(y)|$ for fixed $y$; the exceptional null set does not depend on $y$, because by the proof of Lemma \ref{nl:push} it is the set where the integrals of the majorants $\prod_lg_l$ diverge. This gives the claim with
\[
\mathfrak w=\psi\star\sum_{q\ge1}\bigl(\tfrac{20}3\bigr)^q\sum_{i=0}^{q-1}\sigma_0(Z_1)^{\star i}\star\sigma_0(Z_2)^{\star(q-1-i)},\qquad[\mathfrak w]_\rho\le\tfrac{20}3\bigl(1-\tfrac5{24}\bigr)^{-2}\epsilon\le11\epsilon .
\]
For the norm $|\cdot|_{v,\rho}$ multiply by $\phi(y)$, take the $L^2(E)$ norm, and use Minkowski's inequality.

(c) Put $\Psi_i=\partial_Y^i\Psi$ and $U_i=\Psi_i\circ Z$. On compact subsets of the open discs the derivatives of the integrand defining $\Psi$ are dominated by constants times $\psi(k)$ by Cauchy's inequality. We can thus differentiate in $Y$ under the integral there. Expanding $\Psi_i$ at $y$, using \eqref{nl:cau} and $(i+q)!/q!=i!\binom{i+q}{q}$, gives as in (a)
\begin{equation}\label{nl:Psii}
\begin{aligned}
\sigma_0(U_i)&\le i!\bigl(\tfrac{20}3\bigr)^i\psi\star
 \sum_{q\ge0}\tbinom{i+q}q\bigl(\tfrac{20}3\bigr)^q\sigma_0(Z)^{\star q},\\
|U_i|_{(0,0),\rho}&\le i!\bigl(\tfrac{20}3\bigr)^i
 \bigl(1-\tfrac5{24}\bigr)^{-i-1}\epsilon .
\end{aligned}
\end{equation}
Write $D_{r,i}=\partial_y^r U_i$. The unweighted assumption on $Z$ allows $m$ vertical derivatives in physical space on each closed component of $E$, with one-sided derivatives at the endpoints. Applying Leibniz's rule to $\partial_y U_i=U_{i+1}(1+\partial_y Z)$ gives, for $0\le r<m$,
\[
 D_{r+1,i}=D_{r,i+1}
 +\sum_{a=0}^r\binom ra D_{a,i+1}\,\partial_y^{r+1-a}Z .
\]
By induction and Lemma \ref{nl:push} each $D_{r,i}$ has an integrable $C^0(E)$-valued Fourier coefficient. If $s\le m$ and $M=|Z|_{(0,s),\rho}<\infty$, the same induction gives
$|D_{r,i}|_{(0,0),\rho}\le C_m\epsilon(1+M)^r$ for $r\le s$, $r+i\le m$. Indeed \eqref{nl:Psii} starts the induction, and each product at the next step is bounded by $C_m\epsilon(1+M)^a M$ by \eqref{nl:weight}.

These coefficients for $D_{0,0},\ldots,D_{m,0}$ are the successive derivatives of a single Fourier coefficient. To see this, take their tuple modulo the closed subspace of $C^0(E)^{m+1}$ consisting of $(g,g',\ldots,g^{(m)})$ for $g\in C^m(E)$. Closedness follows by integrating consecutive coordinates along each interval. The quotient map commutes with the Fourier integral and the resulting transform vanishes for every $x$ by the physical derivative identities. Uniqueness of the Fourier transform of finite measures gives zero in the quotient almost everywhere, including at every atom. Here one can test against a countable separating family of continuous linear functionals since the quotient is separable. The sum of the coordinate norms is the $C^m$ norm, so this also proves the last assertion of (c) by taking $s=m$.

In the recurrence for $D_{m,0}$ separate the summand $a=0$, namely $U_1\partial_y^m Z$. In the remainder $R_m$ every derivative of $Z$ has order at most $m-1$. When $m=1$ we have $R_1=U_1$. Take $\mathfrak w=\sigma_0(U_1)$ and $\mathfrak r_m=\sigma_0(R_m)$. Equation \eqref{nl:Psii} gives $[\mathfrak w]_\rho\le11\epsilon$, and the induction with $s=m-1$ gives the stated remainder bound whenever the lower norm is finite. Lemma \ref{nl:push} gives the convolution with $\sigma_0(\partial_y^m Z)$ without requiring the top derivative to be integrable at radius $\rho$.

(d) Write $N(f)=|f|_{(1,1),\rho}$. To sum the Taylor series when only the zeroth-order norm is small, use for $0<r\le1$ the norm
\[
 N_r(f)=\bigl[(1+r\lambda|\cdot|)
    \bigl(\sigma_0(f)+r\sigma_0(\partial_y f)\bigr)\bigr]_\rho .
\]
By the product rule and \eqref{nl:weight}, $N_r(fg)\le N_r(f)N_r(g)$. Expanding the weights gives
\[
 r^2N(f)\le N_r(f)\le N(f),\qquad
 N_r(f)\le |f|_{(0,0),\rho}+rN(f).
\]
Choose $r^{-1}=256(1+N(Z_1)+N(Z_2))$. Then $N_r(Z_i)\le1/32+1/256\le1/28$ for both inputs. For $A_q(x,y)=\partial_Y^q\Psi(x,y)/q!$, the identity $\partial_y A_q=(q+1)A_{q+1}$, \eqref{nl:cau} and $q+1\le2^q$ give $N(A_q)\le8\epsilon_1(40/3)^q$. The Fourier coefficients of $A_q$ and $\partial_y A_q$ are strongly measurable by Cauchy's formula. Hence
\[
 N_r(A_q Z_i^q)\le8\epsilon_1(10/21)^q .
\]
For $q\ge1$ the difference of powers in (b) has $N_r$ norm at most $q\,28^{1-q}N_r(Z_1-Z_2)$. Using $q\le2^q$ gives
\[
 N_r\bigl(A_q(Z_1^q-Z_2^q)\bigr)
 \le 8\cdot28\epsilon_1(20/21)^q N(Z_1-Z_2).
\]
The term $q=0$ cancels in the difference. Both series converge absolutely in $N$ after multiplication of the bounds by $r^{-2}$. Taylor's formula identifies their sums, and summing the geometric bounds proves the difference estimate. Taking $Z_1=Z_2=Z$ in the individual estimate gives the first claim.

For fixed $i$, replacing $\Psi$ by $\Psi_i$ in the individual estimate only changes the constant. Indeed the $C^1$ coefficient bound then involves a factor at most $C_i(1+q)^{i+1}$ times $(20/3)^q$, and $(1+q)^{i+1}\le C_i2^q$. For the horizontal derivative alone, the chain rule gives the sharper bound
\[
 |\lambda\partial_x U_i|_{(0,0),\rho}
 \le C_i\epsilon_1(1+|Z|_{(1,0),\rho})
\]
by applying \eqref{nl:Psii} to $(\lambda\partial_x\Psi_i)\circ Z$ and to $U_{i+1}$ in the product $U_{i+1}\lambda\partial_x Z$.
\end{proof}

\begin{remark}\label{nl:N4rem}
(i) In (d) the number $\epsilon_1$ cannot be replaced by $\epsilon$. Take $\Psi(x,Y)=Y\theta(x)$, where $\hat\theta\ge0$ is an even Lebesgue density, set to zero at each integer, with $\int e^{\rho|k|}\hat\theta\,dk<\infty=\int|k|e^{\rho|k|}\hat\theta\,dk$, and $Z_1=\eta\cos x$, $Z_2=0$, $0<\eta\le e^{-\rho}/32$. Then
$\Psi\circ Z_1-\Psi\circ Z_2=\eta\,\theta(x)\cos x$ has the transform $\frac\eta2(\hat\theta(k-1)+\hat\theta(k+1))$ and infinite norm $|\cdot|_{(1,0),\rho}$. For instance, take $\hat\theta(k)=|k|^{-2}e^{-\rho|k|}$ on $|k|>1$, $k\notin\mathbb Z$, and zero elsewhere. For $0\le\rho_1<\rho$ the field hypothesis of (d) at radius $\rho_1$ follows from $\epsilon<\infty$ since
$[(1+\lambda|\cdot|)\psi]_{\rho_1}\le\bigl(1+\frac\lambda{e(\rho-\rho_1)}\bigr)\epsilon$. If $\psi$ vanishes for $\lambda|k|\ge1$, then $\epsilon_1\le2\epsilon$.
(ii) The term $-\frac12\hat B(y+Z)^2$ of the level set equation is of the form $\Psi\circ Z$ with $\psi=1_{\{0\}}\cdot\frac{25}{32}|\hat B|$, and here $\epsilon_1=\epsilon\le|\hat B|$.
\end{remark}

\subsection{The cut-off kernel and the full kernel}\label{nl:s:N5}
We compare $\mathcal D_d$, $8\le d<\infty$, with $\mathcal D=\mathcal D_\infty$. Let $\mathcal D_n^{(d)},\mathcal T^{(d)},\mathcal N^{(d)}$ and $\mathcal D_n^{(\infty)},\mathcal T^{(\infty)},\mathcal N^{(\infty)}$ be the forms \eqref{nl:Dn} and the operators of Propositions \ref{nl:N1} and \ref{nl:N2} for $G_d$ and $G$.
In the following statement $|\cdot|_\diamond$ denotes either $|\cdot|_{C^0(E)}$ or the weighted seminorm $|\phi\,\cdot|_{L^2(E)}$, a norm on the weighted equivalence classes. Write $\sigma_\diamond(f)(k)=|\hat f(k)|_\diamond$.

\begin{proposition}\label{nl:N5}
Let $8\le d<\infty$.
\begin{itemize}
\item[(a)] $|\partial_y(\mathcal D_d(0)-\mathcal D(0))|_{C^m(E)}=|U_d-U|_{C^m(E)}\le C_md^{-1-\alpha}$. Also $|\mathcal D_d(0)-c_p\gamma_d(0)-\mathcal D(0)|_{C^0(E)}\le Cd^{-1-\alpha}$.
\item[(b)] For $k\neq0$ and $\kappa=\lambda k$
\begin{equation}\label{nl:N5lin}
\bigl((\mathcal D_d'(0)-\mathcal D'(0))f\bigr)^\wedge(k)=\bigl(\gamma_d(\kappa)-\gamma(\kappa)\bigr)\langle p,\hat f(k)\rangle+R_d(k)\hat f(k),
\end{equation}
where $|R_d(k)g|_\diamond\le Cd^{-1-\alpha}|g|_\diamond$ and $|R_d(k)g|_{C^m}\le C_md^{-1-\alpha}|g|_{C^m}$ for all $k\ne0$. The first term does not depend on $y$ and satisfies \eqref{nl:gdiff}. Consequently
\begin{align}
\bigl|\bigl((\mathcal D_d'(0)-\mathcal D'(0))f\bigr)^\wedge(k)\bigr|_\diamond&\le Cd^{-1-\alpha}|\hat f(k)|_\diamond\qquad\text{if }\lambda|k|d\ge d^{1/2},\label{nl:N5high}\\
\bigl|\bigl(\lambda\partial_x(\mathcal D_d'(0)-\mathcal D'(0))f\bigr)^\wedge(k)\bigr|_\diamond&\le C\bigl(d^{-\alpha}+\lambda|k|d^{-1-\alpha}\bigr)|\hat f(k)|_\diamond\qquad\text{for all }k,\label{nl:N5all}
\end{align}
and the same inequalities hold with $|\cdot|_{C^m}$ and $C_m$. At low frequencies each of the two operators is small by itself:
\begin{equation}\label{nl:N5low}
\bigl|\bigl(\lambda\partial_x\mathcal D_{d}'(0)f\bigr)^\wedge(k)\bigr|_{C^m}\le C_m(\lambda|k|)^\alpha|\hat f(k)|_{C^m}\qquad(\lambda|k|\le1,\ 8\le d\le\infty).
\end{equation}
\item[(c)] In the terms of order $n\ge2$ there is no restriction on the frequencies. Under the hypotheses of Propositions \ref{nl:N1}, \ref{nl:N2}
\begin{align*}
\sigma_\diamond\bigl((\mathcal T^{(d)}-\mathcal T^{(\infty)})z\bigr)&\le Cd^{-1-\alpha}\sigma_0(Z_0)\star\mathfrak E(\sigma_0(Z_0))\star\sigma_\diamond(z),\\
\sigma_\diamond\bigl(\mathcal N^{(d)}(Z_0,z)-\mathcal N^{(\infty)}(Z_0,z)\bigr)&\le Cd^{-1-\alpha}\sigma_0(z)\star\mathfrak E(\sigma_0(Z_0)+\sigma_0(z))\star\sigma_\diamond(z),
\end{align*}
and the same inequalities hold if $\sigma_\diamond$ and $\sigma_0$ are replaced by $\ell_1$ everywhere, assuming $\ell_1(z)\in L^1(\mathfrak m)$.
\item[(d)] If $Z$ is real and $|Z|_{(1,1),0}\le\frac1{32}$, then $|\lambda\partial_x(\mathcal D_d(Z)-\mathcal D(Z))|_{(0,0),0}\le Cd^{-\alpha}|Z|_{(1,1),0}$. So $\lambda\partial_x\mathcal D(Z)$ is the limit of
$\lambda\partial_x\mathcal D_d(Z)$ as $d\to\infty$.
\end{itemize}
\end{proposition}
\begin{proof}
(a) The derivative bound is Lemma \ref{nl:U}(b). In \eqref{nl:Dreg} at $Z=0$, after subtraction of $c_p\gamma_d(0)$, the difference from the full expression involves only $|r|\ge d/2$, and is at most $C\int_{d/2}^\infty r^{-2-\alpha}\,dr$ by \eqref{nl:Gammareg}. (b) By \eqref{nl:symbol} we have \eqref{nl:N5lin} with
\[
R_d(k)g(y)=-(U_d-U)(y)g(y)+\int_E\bigl(G_{\kappa,d}-G_\kappa-\gamma_d(\kappa)+\gamma(\kappa)\bigr)(y-y')\,p(y')g(y')\,dy' .
\]
The bounds for $R_d(k)$ follow from Lemma \ref{nl:U}(b) and \eqref{nl:Gdiff}, where the derivatives with respect to $y$ fall on the kernel. Use $\int_E|pg|\,dy\le\sqrt2|\phi g|_{L^2(E)}$ and $\|\phi\|_2=\sqrt2$ for the weighted estimate, and $\int_E|pg|\,dy\le2|g|_{C^0}$ for the supremum estimate. Thus the first term in \eqref{nl:N5lin} is at most
$2|\gamma_d(\kappa)-\gamma(\kappa)||\hat f(k)|_\diamond$. If $|\kappa|d\ge d^{1/2}$, then \eqref{nl:gdiff} with $N=4$ gives
$|\gamma_d-\gamma|\le Cd^{(1-\alpha)/2-2}\le Cd^{-1-\alpha}$. For $\kappa\ne0$ we have, by \eqref{nl:gdiff} with $N=1$, $|\kappa||\gamma_d-\gamma|\le C|\kappa|^\alpha(1+|\kappa|d)^{-1}\le Cd^{-\alpha}$. At zero the differentiated multipliers in \eqref{nl:N5all} and \eqref{nl:N5low} vanish by definition. For $0<|\kappa|\le1$ in \eqref{nl:N5low} we use that $|U_d|_{C^m(E)}\le C_m$, that
the derivatives of $G_{\kappa,d}*(pg)$ are $G_{\kappa,d}*\partial_y^i(pg)$, and that $|\kappa||G_{\kappa,d}(v)|\le|\kappa|(|\gamma_d(\kappa)|+C)\le C|\kappa|^\alpha$ for $|\kappa|\le1$, $|v|\le2.2$, by Lemma \ref{nl:Gk}.

(c) Repeat the proofs of Propositions \ref{nl:N1}(a), \ref{nl:N2}(a) with \eqref{nl:Mdsup}, \eqref{nl:MdL2} in place of \eqref{nl:Msup}, \eqref{nl:ML2}. For the last statement note that the formulas \eqref{nl:leibf} hold for the differences, and that in all their terms every factor is estimated in $C^0$. (d) The terms of order $n\ge2$ are
$n(\mathcal D_n^{(d)}-\mathcal D_n^{(\infty)})(\lambda\partial_xZ,Z,\dots,Z)$, to which \eqref{nl:Mdsup} applies. For the linear term use \eqref{nl:N5all}.
\end{proof}

Thus after subtraction of $c_p\gamma_d(0)$ in \eqref{nl:Dreg}, the preceding estimates give $O(d^{-1-\alpha})$ for the difference on the domain of the undifferentiated operator, except for the scalar multiplier $(\gamma_d-\gamma)(\lambda k)\langle p,\hat f(k)\rangle$ at $0<\lambda|k|<d^{-1/2}$. Without the low-frequency hypothesis the linear comparison is made separately at each nonzero frequency. After multiplication by $\lambda k$ the scalar multiplier has uniform operator bound $O(d^{-\alpha})$, with value zero at the origin. The exponent is sharp since scaling gives
\[
 \kappa(\gamma_d(\kappa)-\gamma(\kappa))=d^{-\alpha}\chi(\kappa d),\qquad
 \chi(t)=t\Bigl(c_\alpha\int_{\mathbb R}e^{-itu}\varrho(u)|u|^{-\alpha}\,du-g_\alpha|t|^{\alpha-1}\Bigr)
 \quad(t\ne0).
\]
The integral stays bounded near zero, so $\chi(t)\ne0$ for sufficiently small $t>0$.

\subsection{The nonlinear wave of the frozen problem}\label{nl:s:wave}
For the rest of this section specialize the weight to $p=j\varphi^2$ from Section \ref{fr:setting}, with $\varepsilon_0\le1/10$, and use the heat kernel normalization there. Thus $\phi=\varphi$ is smooth and strictly positive on the two open bands. This gives the odd, normalized weight required in Section \ref{nl:s:not}. It also makes multiplication by $\phi$ injective on continuous representatives, since their values on the open bands determine the endpoint values. We use this identification only for continuous functions. General vectors in the weighted space remain equivalence classes. This is the profile used for both strip constructions.
In this subsection $d=\infty$ and $\lambda=\lambda_f$, where $0<\lambda_*\le\lambda_f\le\lambda^*<\infty$. For $k\in\mathbb Z\setminus\{0\}$ let $\kappa=\lambda_fk$ and
\[
\mathcal L_kg=i\kappa\bigl(-Ug+G_\kappa*(pg)\bigr),\qquad g:E\to\mathbb C .
\]
$\mathcal L_k$ is a bounded operator in $C^0(E)$ and in $L^2(E;\phi^2dy)$, and $\mathcal L_{-k}\bar g=\overline{\mathcal L_kg}$. We assume that there are $0<\mu\le\mu_0\le1$, $h=\lambda_f\mu$ and a constant $C_v$ such that
\begin{itemize}
\item[(H1)] $h$ is an eigenvalue of $\mathcal L_1$, its eigenspace in $C^0(E)$ is spanned by a function $e_+$, and $|e_+|_{C^0}=1$;
\item[(H2)] if $|k|\ge2$ and $n\ge1$, then $nh-\mathcal L_k$ is invertible in $L^2(E;\phi^2dy)$ and the norm of its inverse is at most $C_v$;
\item[(H3)] if $k=\pm1$ and $n\ge2$, then $nh-\mathcal L_k$ is invertible in $L^2(E;\phi^2dy)$ or in $C^0(E)$, and the norm of its inverse is at most $C_v\mu^{-2}$.
\end{itemize}
For (H1) it is enough that the eigenspace of $\mathcal L_1$ for $h$ in $L^2(E;\phi^2dy)$ is one-dimensional: if $\mathcal L_1g=hg$ in this space, then $g=(U-i\mu)^{-1}\,G_{\lambda_f}*(pg)$ $\phi^2dy$-almost everywhere, and by Lemmas \ref{nl:Gk} and \ref{nl:U} the right-hand side is a continuous function on $E$ which depends only on $\phi g$.

In this subsection $C$, $C_m$ and $c_*$ may also depend on $\lambda_*,\lambda^*,C_v$, but not on $\mu,k,n$. For $k\ne0$ and $n\geq1$, $(n,k)\neq(1,\pm1)$, let
\[
\mathcal R_{n,k}=i\kappa\,(nh-\mathcal L_k)^{-1},\qquad\Theta_k=1\ \text{ if }|k|\ge2,\qquad\Theta_{\pm1}=\mu^{-2}.
\]

\begin{lemma}\label{nl:res}
$nh-\mathcal L_k$ is a bijection of $C^m(E)$ for all $m\ge0$, all integers $k\ne0$ and all $n\ge1$ with $(n,k)\ne(1,\pm1)$, and
\begin{equation}\label{nl:reseq}
|\mathcal R_{n,k}F|_{C^0}\le C\Theta_k|F|_{C^0},\qquad|\partial_y^m\mathcal R_{n,k}F|_{C^0}\le C|\partial_y^mF|_{C^0}+C_m\Theta_k|F|_{C^{m-1}}\quad(m\ge1),
\end{equation}
where $C$ does not depend on $m$. Hence $|\mathcal R_{n,k}F|_{C^m}\le C_m\Theta_k|F|_{C^m}$. In particular $|(nh-\mathcal L_k)^{-1}F|_{C^m}\le C_m|k|^{-1}|F|_{C^m}$ for $|k|\ge2$ and all $n\ge1$. Moreover $e_+\in C^\infty(E)$ and $|e_+|_{C^m}\le C_m$.
\end{lemma}
\begin{proof}
Let $q=nh/\kappa\in\mathbb R$. Dividing $(nh-\mathcal L_k)g=i\kappa F$ by $i\kappa$ we see that $g=\mathcal R_{n,k}F$ is equivalent to
\begin{equation}\label{nl:ellip}
(U-iq)\,g=F+G_\kappa*(pg)\qquad\text{on }E .
\end{equation}
By Lemma \ref{nl:U}, $|U-iq|\ge|U|\ge c_U$ on $E$.

\emph{Bounds in $C^0$, $|k|\ge2$.} By Lemma \ref{nl:Gk}(a) there is $k_2$ such that $c_U^{-1}|p|_{C^0}\int G_\kappa\,dv\le\frac12$ for $|k|\ge k_2$. For these $k$ the map
$g\mapsto(U-iq)^{-1}(F+G_\kappa*(pg))$ is a contraction of $C^0(E)$ with constant $\frac12$, so that \eqref{nl:ellip} has a unique solution in $C^0(E)$, and $|g|_{C^0}\le2c_U^{-1}|F|_{C^0}$. Let $2\le|k|<k_2$ and $F\in C^0(E)$. By (H2) there is $g\in L^2(E;\phi^2dy)$ with
\eqref{nl:ellip} $\phi^2dy$-almost everywhere and $|\phi g|_{L^2}\le|\kappa|C_v|\phi F|_{L^2}\le C|F|_{C^0}$. Since $pg=j\phi\cdot\phi g$, the function $G_\kappa*(pg)$ is continuous and
$|G_\kappa*(pg)|\le\gamma(\kappa)\int\phi|\phi g|\le C|F|_{C^0}$. Therefore \eqref{nl:ellip} defines a representative $g\in C^0(E)$ which satisfies \eqref{nl:ellip} everywhere on $E$, and $|g|_{C^0}\le C|F|_{C^0}$. If $g\in C^0(E)$ satisfies \eqref{nl:ellip} with $F=0$, then $\phi g=0$ by (H2), hence
$pg=0$ and $g=0$.

\emph{Bounds in $C^0$, $k=\pm1$, $n\ge2$.} If (H3) is known in $C^0(E)$, there is nothing to prove. If it is known in $L^2(E;\phi^2dy)$, repeat the argument used for $2\le|k|<k_2$. Now $|\phi g|_{L^2}\le C\mu^{-2}|F|_{C^0}$, hence $|g|_{C^0}\le C(1+\mu^{-2})|F|_{C^0}\le C\mu^{-2}|F|_{C^0}$.

\emph{Derivatives.} Let $F\in C^m(E)$, $m\ge1$, and let $g\in C^0(E)$ satisfy \eqref{nl:ellip}. If $g\in C^i(E)$ for some $i<m$, then $pg$, extended by zero, belongs to $C^i(\mathbb R)$, because $p$ is flat on $\partial E$. By Lemma \ref{nl:Gk}(b), $\partial_vG_\kappa$ is
integrable on $[-3,3]$ with a norm which does not depend on $\kappa$. So $\partial_y^{i+1}(G_\kappa*(pg))=(\partial_vG_\kappa)*\partial_y^i(pg)$ is continuous on $E$ and at most $C_i|g|_{C^i}$. As $U$ is smooth, \eqref{nl:ellip} shows that $g\in C^{i+1}(E)$. After $m$ steps $g\in C^m(E)$. We differentiate
\eqref{nl:ellip} $m$ times,
\[
(U-iq)\,\partial_y^mg=\partial_y^mF+\partial_y^m\bigl(G_\kappa*(pg)\bigr)-\sum_{i<m}\tbinom mi\,\partial_y^{m-i}U\,\partial_y^ig ,
\]
and get
\begin{equation}\label{nl:gain}
|\partial_y^mg|_{C^0}\le c_U^{-1}|\partial_y^mF|_{C^0}+C_m|g|_{C^{m-1}} .
\end{equation}
Induction on $m$ gives first $|g|_{C^m}\le C_m\Theta_k|F|_{C^m}$ and then \eqref{nl:reseq}. The function $e_+$ satisfies \eqref{nl:ellip} with $F=0$, $n=k=1$, and \eqref{nl:gain} yields the last claim.
\end{proof}

\subsubsection*{Symmetry}
Let $(\mathcal Sg)(y)=-\overline{g(-y)}$. Since $U$ and $p$ are odd and $G_\kappa$ is even and real, $\mathcal S\mathcal L_k=\mathcal L_k\mathcal S$. As $h$ is real, (H1) shows that $\mathcal Se_+=\vartheta e_+$ with $|\vartheta|=1$. If $e^{2i\beta}=\vartheta$, then
$\mathcal S(e^{i\beta}e_+)=e^{i\beta}e_+$. So we can and will assume that
\begin{equation}\label{nl:Se}
\mathcal Se_+=e_+ ,\qquad\text{and we put}\qquad Z_1(x,y)=-\bigl(e_+(y)e^{ix}+\overline{e_+(y)}e^{-ix}\bigr).
\end{equation}
Then $Z_1$ is real and $Z_1(-x,-y)=-Z_1(x,y)$. (The change of the phase of $e_+$ is a translation in $x$. Condition \eqref{nl:Se} determines $e_+$ up to its sign, which plays no role in this section.)

\subsubsection*{The formal problem}
We look for $Z=\sum_{n\ge1}r^nZ_n$ with functions $Z_n$ which are $2\pi$-periodic in $x$, $|Z_n|_{(1,1),0}<\infty$, and
\begin{equation}\label{nl:wave}
h\,r\,\partial_rZ=\lambda_f\partial_x\mathcal D(Z).
\end{equation}
Let $\mathcal Q(Z)=\sum_{i\ge2}\mathcal D_i(Z,\dots,Z)$. This is the formal power series $\sum_{n\geq2}r^n\mathcal Q(Z)_n$ with
\[
\mathcal Q(Z)_n=\sum_{i=2}^n\ \sum_{n_1+\dots+n_i=n}\mathcal D_i(Z_{n_1},\dots,Z_{n_i}),
\]
and $\mathcal Q(Z)_n$ depends only on $Z_1,\dots,Z_{n-1}$. By Proposition \ref{nl:N0} equation \eqref{nl:wave} means, order by order,
\begin{equation}\label{nl:rec}
(nh-\mathcal L_k)\hat Z_n(k)=i\lambda_fk\,\widehat{\mathcal Q(Z)_n}(k)\quad(k\in\mathbb Z\setminus\{0\}),\qquad nh\,\hat Z_n(0)=0 .
\end{equation}
Let $P_1$ be the projection onto the frequencies $k=\pm1$ and $P_2$ the projection onto the frequencies $|k|\ge2$.

\begin{proposition}[Nonlinear wave]\label{nl:N6}
Assume (H1)--(H3) and \eqref{nl:Se}. There are $c_*\in(0,1]$ and $C_m$ with the following properties.
\begin{itemize}
\item[(a)] There is exactly one formal solution $\sum_{n\ge1}r^nZ_n$ of \eqref{nl:wave} with the given $Z_1$. The functions $Z_n$ are real and smooth, $Z_n(-x,-y)=-Z_n(x,y)$, and $\hat Z_n(k)=0$ unless $1\le|k|\le n$ and $k\equiv n\bmod2$.
\item[(b)] For all $m\ge1$ and $0\le r\le c_*\mu$
\begin{equation}\label{nl:N6b}
\sum_{n\ge2}r^n|P_2Z_n|_{(1,m),0}\le C_mr^2,\qquad\sum_{n\ge3}r^n|P_1Z_n|_{(1,m),0}\le C_m\mu^{-2}r^3 .
\end{equation}
For $a\ge0$, $m\ge1$, $\rho\ge0$ and $0\le2e^\rho r\le c_*\mu$
\begin{equation}\label{nl:N6c}
\sum_{n\ge2}r^n|Z_n|_{(a,m),\rho}\le C_{a,m}\bigl(e^{2\rho}r^2+e^{3\rho}\mu^{-2}r^3\bigr).
\end{equation}
\item[(c)] For $0\le r\le c_*\mu$ we have $\sum_{n\ge1}r^n|Z_n|_{(1,1),0}\le\frac1{32}$, and the sum $Z(r)=\sum r^nZ_n$ solves \eqref{nl:wave}. In particular $s\mapsto Z(r_0e^{hs})$ solves $Z_s=\lambda_f\partial_x\mathcal D(Z)$ as long as $r_0e^{hs}\le c_*\mu$.
\end{itemize}
\end{proposition}
\begin{proof}
\emph{Step 1: formal solution.} For $n=1$ equation \eqref{nl:rec} holds by (H1) and complex conjugation. For $n\ge2$ it determines $\hat Z_n(k)=\mathcal R_{n,k}\widehat{\mathcal Q(Z)_n}(k)$, $k\neq0$, and $\hat Z_n(0)=0$, by Lemma \ref{nl:res}.
The statement on the frequencies follows by induction, since the frequencies of $\mathcal D_i(Z_{n_1},\dots,Z_{n_i})$ are sums of frequencies of the factors. The $Z_n$ are smooth by Lemmas \ref{nl:leib} and \ref{nl:res}. The forms $\mathcal D_i$ and the operator $\mathcal D'(0)$ are real, so the
functions $\overline{Z_n}$ solve the same recursion, and $\overline{Z_n}=Z_n$. Let $(\Sigma f)(x,y)=-f(-x,-y)$. Substitute $(r,y')\to(-r,-y')$ in \eqref{nl:Dnx}. As $p$ is odd and $\partial_v^{i-1}G$ is even in $r$ and has the parity $(-1)^{i-1}$ in $v$, we obtain
\[
\mathcal D_i(\Sigma f_1,\dots,\Sigma f_i)(x,y)=(-1)^i(-1)(-1)^{i-1}\mathcal D_i(f_1,\dots,f_i)(-x,-y)=\mathcal D_i(f_1,\dots,f_i)(-x,-y).
\]
So $\partial_x\mathcal D_i(\Sigma f_1,\dots,\Sigma f_i)=\Sigma\,\partial_x\mathcal D_i(f_1,\dots,f_i)$. The operator $\partial_x\mathcal D'(0)$ commutes with $\Sigma$ in the same way. Hence $\Sigma Z_n$ solves the same recursion with $\Sigma Z_1=Z_1$, and $\Sigma Z_n=Z_n$.

\emph{Step 2: notation for the estimates.} For a formal power series $X=\sum_{n\ge1}r^nX_n$ and a number $r\ge0$ let
\[
\|X\|_m=\sum_nr^n|X_n|_{(1,m),0}\in[0,\infty] .
\]
Lemma \ref{nl:tame}(a) yields
\[
\|\mathcal D_i(X^1,\dots,X^i)\|_1\le Ci^28^i\|X^1\|_1\cdots\|X^i\|_1 .
\]
For $0\le X\le\frac1{32}$ the sums $\sum_{i\ge2}i^28^iX^i$ and $\sum_{i\ge3}i^28^iX^i$ are at most $CX^2$ and $CX^3$. Let $A=P_1Z$, $B=P_2Z$. The product of two functions with frequencies $\pm1$ has the frequencies $0,\pm2$, so that $P_1\mathcal D_2(A,A)=0$ and
\begin{equation}\label{nl:P1Q}
P_1\mathcal Q(Z)=P_1\Bigl(2\mathcal D_2(A,B)+\mathcal D_2(B,B)+\sum_{i\ge3}\mathcal D_i(Z,\dots,Z)\Bigr).
\end{equation}
For $N\ge1$ let $Z^{(N)}=\sum_{n\le N}r^nZ_n$ be the partial sums, $A^{(N)}=P_1Z^{(N)}$, $B^{(N)}=P_2Z^{(N)}$. For $n\le N$ the coefficient $\mathcal Q(Z)_n$ involves only $Z^{(N-1)}$.

\emph{Step 3: the case $m=1$.} Let $a_1=|Z_1|_{(1,1),0}$. We have $a_1\ge1$, because $|e_+|_{C^0}=1$, and $a_1\le C$ by Lemma \ref{nl:res}. By \eqref{nl:reseq} with $m\le1$ and by Step 2 there is a constant $C_2$ which does not depend on $N\ge2$, $r$ and $\mu$, with
\[
\|B^{(N)}\|_1\le C_2\sum_{i\ge2}i^28^i\,\|Z^{(N-1)}\|_1^i .
\]
Since $a_1\le C$, there is a number $b_1\ge1$, independent of $N$, $r$ and $\mu$, such that $C_2\sum_{i\ge2}i^28^i(3a_1r)^i\le b_1r^2$ whenever $0\le3a_1r\le\frac1{32}$. We claim that there is $c_*\in(0,1]$ such that for $0\le r\le c_*\mu$ and all $N\ge1$
\begin{equation}\label{nl:claim}
\eta_N:=\|A^{(N)}-rZ_1\|_1\le a_1r,\qquad\beta_N:=\|B^{(N)}\|_1\le b_1r^2 .
\end{equation}
This is trivial for $N=1$. Suppose that it is true for $N-1$, and let $c_*$ be so small that $b_1c_*\le a_1$ and $3a_1c_*\le\frac1{32}$. Then $\|Z^{(N-1)}\|_1\le2a_1r+b_1r^2\le3a_1r\le\frac1{32}$. Hence $\beta_N\le b_1r^2$, and by \eqref{nl:P1Q}
\begin{equation}\label{nl:etaN}
\eta_N\le C\mu^{-2}\Bigl(2a_1r\cdot b_1r^2+b_1^2r^4+\sum_{i\ge3}i^28^i(3a_1r)^i\Bigr)\le C_3\mu^{-2}r^3 .
\end{equation}
Since $\mu^{-2}r^2\le c_*^2$, this is at most $a_1r$ if $C_3c_*^2\le a_1$. This proves \eqref{nl:claim}. We let $N\to\infty$ and obtain \eqref{nl:N6b} for $m=1$, together with $\|Z\|_1\le3a_1r\le\frac1{32}$.

\emph{Step 4: $m\ge2$.} We show by induction on $m$ that \eqref{nl:N6b} holds for $0\le r\le c_*\mu$, where $c_*$ does not depend on $m$. Suppose that it holds with $m-1$ in place of $m$. Then $\|Z\|_{m-1}\le C_mr$, because $\mu^{-2}r^3\le r$. We use Lemma \ref{nl:tame}(c) and sum over the orders $i$. For $X=\|Z^{(N-1)}\|_1\le3a_1r\leq\frac1{32}$ and
$Y=\|Z^{(N-1)}\|_{m-1}\le C_mr$ we have $X\le Y$. For $i\ge2$, $0\le s\le\min(m,i)$ we have $Y^sX^{i-s}\le(1+Y)^mY^2X^{(i-2-m)_+}$. Indeed at least two factors may be bounded by $Y$, at most $m$ others by $1+Y$, leaving at least $(i-2-m)_+$ factors $X$. The lower order terms are summable since the number of subsets is at most $C_m i^m$ and $8X\le1/4$. The coefficient of the top derivative is bounded by $C\sum_{i\ge2}i^38^iX^{i-1}\le C'X$ independently of $m$. Hence
\begin{equation}\label{nl:Qm}
\|\mathcal Q(Z^{(N-1)})\|_m\le C\,\|Z^{(N-1)}\|_1\|Z^{(N-1)}\|_m+C_mr^2\le C'r\,\|Z^{(N-1)}\|_m+C_mr^2 ,
\end{equation}
where $C'$ does not depend on $m$. In the same way, from \eqref{nl:P1Q} and Lemma \ref{nl:tame}(a),(c),
\begin{equation}\label{nl:P1Qm}
\|P_1\mathcal Q(Z)\|_{m-1}\le C_m\bigl(\|A\|_{m-1}\|B\|_{m-1}+\|B\|_{m-1}^2+\|Z\|_{m-1}^3\bigr)\le C_mr^3 .
\end{equation}
Let $x_N=\|Z^{(N)}\|_m$, which is finite. By \eqref{nl:reseq}, \eqref{nl:Qm} and \eqref{nl:P1Qm},
\[
\begin{aligned}
x_N&\le r|Z_1|_{(1,m),0}+C\|\mathcal Q(Z^{(N-1)})\|_m+C_m\|\mathcal Q(Z)\|_{m-1}+C_m\mu^{-2}\|P_1\mathcal Q(Z)\|_{m-1}\\
&\le C''r\,x_{N-1}+C_mr ,
\end{aligned}
\]
where $C''$ does not depend on $m$. We take $c_*$ so small that $C''c_*\le\frac12$. Since $x_1\le C_mr$, we get $x_N\le C_mr$ for all $N$, and thus $\|Z\|_m\le C_mr$. Now $\|\mathcal Q(Z)\|_m\le C_mr^2$, and Lemma \ref{nl:res} gives
$\|P_2Z\|_m\le C_mr^2$. With this, \eqref{nl:P1Qm} holds with $m$ in place of $m-1$, and Lemma \ref{nl:res} gives $\|P_1Z-rZ_1\|_m\le C_m\mu^{-2}r^3$. This completes the induction and the proof of \eqref{nl:N6b}.

\emph{Step 5: \eqref{nl:N6c} and (c).} Since $|k|\le n$ for the frequencies of $Z_n$, we have
\[
r^n|Z_n|_{(a,m),\rho}\le(1+\lambda_fn)^ae^{\rho n}r^n|Z_n|_{(0,m),0}\le C_a(2e^\rho r)^n|Z_n|_{(1,m),0},
\]
and \eqref{nl:N6c} follows from \eqref{nl:N6b} with $2e^\rho r$ in place of $r$. For $0\le r\le c_*\mu$ we have $|Z(r)|_{(1,1),0}\le\|Z\|_1\le\frac1{32}$, $Z(r)$ is real, and its frequencies are nonzero integers. So Proposition \ref{nl:N0} applies. The double series $\sum_i\mathcal D_i(Z(r),\dots,Z(r))$ converges absolutely in $|\cdot|_{(1,1),0}$
and may be rearranged according to powers of $r$ by Step 2, which bounds the sum of the norms of all terms after substitution. For $f$ with frequencies $|k|\ge1$ we have $|\lambda_f\partial_x\mathcal D'(0)f|_{(0,1),0}\le C|f|_{(1,1),0}$ by \eqref{nl:symbol} and Lemmas \ref{nl:Gk}, \ref{nl:U}. Thus by \eqref{nl:rec} the series $\sum nh\,r^nZ_n=\sum r^n\lambda_f\partial_x(\mathcal D'(0)Z_n+\mathcal Q(Z)_n)$ converges absolutely in $|\cdot|_{(0,1),0}$ even at $R=c_*\mu>0$. Dividing the majorant there by $hR>0$ shows that the derivative series converges uniformly on $[0,R]$. Its sum is $\partial_rZ$ with one-sided derivatives at the endpoints, proving \eqref{nl:wave}.
\end{proof}

\begin{remark}[On the statement of Proposition \ref{nl:N6}]\label{nl:N6rem}
(i) \emph{The component along the growing eigenvector.} Let $h$ be an isolated simple eigenvalue of $\mathcal L_1$ with spectral projection $P_+$. If we apply $P_+$ to \eqref{nl:rec} with $k=1$, we get
\[
P_+\hat Z_n(1)=\frac{i\lambda_f}{(n-1)h}\,P_+\widehat{\mathcal Q(Z)_n}(1)\qquad(n\ge2).
\]
So this component is determined by the equation, and setting $P_+\hat Z_n(1)=0$ would require the projected source to vanish. This holds automatically at even orders by parity. It is not a free normalization. The prescribed $Z_1$ already determines the formal solution. A change of $Z_1$ into $tZ_1(x+x_0,y)$, $t>0$, replaces $Z(r;x,y)$ by $Z(tr;x+x_0,y)$.
The following numerical observations are exploratory. We have not independently reproduced the calculations. The computations used $c_\alpha=\Gamma(\alpha/2)/(2^{2-\alpha}\pi\,\Gamma(1-\alpha/2))$, the constant for which $G$ is the kernel of $(-\Delta)^{-1+\alpha/2}$ in the plane, $p(y)=C\operatorname{sgn}(y)\exp(-1/(1-(|y|-1)^2/\varepsilon_0^2))$ in the interior of $E$ and zero outside it, $\varepsilon_0=\frac1{10}$, $\alpha\in\{\frac14,\frac12,\frac34\}$ and $\mu$ down to $0.005$. The data suggest that $\mu^2\hat Z_3(1)$ approaches a nonzero limit (it is close to $a_3\hat Z_1(1)$ with $a_3\approx0.035,\,0.024,\,0.016$) and that
$|P_+\hat Z_3(1)|_{C^0}/|\hat Z_3(1)|_{C^0}$ approaches $2$.

(ii) \emph{The size of $r$.} For fixed positive constants and sufficiently small $\mu$, the interval $0\le r\le c_*\mu$ strictly contains $0\le r\le c\mu^{3/2}$. Whether the exponent one is optimal for the PDE remains open here. The computations motivate the following heuristic amplitude equation $a_{ss}=h^2a+8a_3\lambda_f^2a^3$, a scalar model for the threshold regime. We claim neither a reduction of the PDE to this model nor optimality of the radius. One
solution with $a\sim r$ as $r=e^{hs}\to0$ is $r/(1-a_3\mu^{-2}r^2)$, as follows by applying $h r\partial_r$ twice. For $a_3>0$ the pole occurs at $r=\mu/\sqrt{a_3}$. The reported computations of $\mu^4\hat Z_5(1)$ suggest a limit $a_3^2\hat Z_1(1)$. They omitted $\mathcal D_4,\mathcal D_5$. At order five the direct terms involve only $Z_1$ and $Z_2$, uniformly bounded by \eqref{nl:N6b} and the estimate for $Z_1$. Even omitting $\mathcal D_4$ at order four changes $Z_4$ by a bounded amount, since only even nonzero modes enter its resolvent. The resulting change in the quadratic term of order five is again bounded by Lemma \ref{nl:tame}(a). Hence the omission contributes $O(\mu^{-2})$ to $\hat Z_5(1)$ by \eqref{nl:reseq}. Let $b_3$ and $b_5$ be the coefficients of $\hat Z_1(1)$ in the projections of the computed $\mu^2\hat Z_3(1)$ and $\mu^4\hat Z_5(1)$ onto $\hat Z_1(1)$ in $L^2(|p|dy)$.
At $\mu=0.005$ the reported quotients $b_5/b_3^2$ are $0.999805,\,0.999672,\,0.999451$ in the order above. The relative errors
$\|\mu^4\hat Z_5(1)-b_3^2\hat Z_1(1)\|_\infty/b_3^2$ are reported as $6.07,\,7.81,\,10.03$ percent. The rounded figures are $0.9998,\,0.9997,\,0.9995$ and $6,\,8,\,10$ percent, respectively. These roundings are stable within half a unit in the last digit of each reported value. We have no bound on the accuracy of the underlying computations.

These data do not determine a limit. Given any nonnegative values at finitely many positive arguments, interpolate their square roots together with the square root of any prescribed nonnegative value at zero, then square the interpolating polynomial. Nor does a finite prefix of an odd scalar series determine its radius. Appending a tail with terms $(r/R)^{2j+1}$ gives radius $R$, which could be $2c_*\mu$ or $1$ when $2c_*\mu<1$. Both series converge on $[0,c_*\mu]$. These scalar examples impose no wave recurrence.

(iii) For $m\ge1$, $\mu=L^{-40}$ and $0\le r\le2\mu^2L^2$ we have $r\leq 2L^{-38}\mu\le c_*\mu$ for large $L$, and \eqref{nl:N6b} gives
$\sum_{n\ge2}r^n|Z_n|_{(1,m),0}\le C_mr\,(r+\mu^{-2}r^2)\le 6C_mL^4\mu^2\,r$.
\end{remark}

\subsection{Complement: dependence on \texorpdfstring{$\lambda$ and $d$}{lambda and d}}\label{nl:s:lam}
The following lemma measures how well a solution of the problem with $\lambda=\lambda_f$, $d=\infty$ solves the equation with a nearby value of $\lambda$ and with a large $d$. For $\lambda_1,\lambda_2>0$ let
$\mathcal D^{[1]}_n,\mathcal D^{[2]}_n$ and $\mathcal D_d^{[1]}{}'(0),\mathcal D_d^{[2]}{}'(0)$ be the operators belonging to $\lambda_1$ and $\lambda_2$, with the same $d\in[8,\infty]$, and let $\ell_m$ be formed with $\max(\lambda_1,\lambda_2)$.

\begin{lemma}\label{nl:lam}\leavevmode
\begin{itemize}
\item[(a)] For $n\ge2$, $m\ge0$ and $\ell_{m+1}(f_l)\in L^1(\mathfrak m)$ for every $l$, the function $\sigma_m\bigl((\mathcal D_n^{[1]}-\mathcal D_n^{[2]})(f_1,\dots,f_n)\bigr)$ is at most
\[
C_m8^n\,|\lambda_1-\lambda_2|\sum_{l=1}^n\sum_S\sigma_m(\partial_xf_l)\star\prod_{l'\in S}^\star\ell_{m+1}(f_{l'})\star\prod_{l'\notin S\cup\{l\}}^\star\ell_1(f_{l'}),
\]
where $S$ runs over the subsets of $\{1,\dots,n\}\setminus\{l\}$ with at most $m$ elements.
\item[(b)] For $k\ne0$, $\hat f(k)\in C^m(E)$, and $\kappa_*=\min(\lambda_1,\lambda_2)|k|$
\[
\bigl|\bigl((\mathcal D_d^{[1]}{}'(0)-\mathcal D_d^{[2]}{}'(0))f\bigr)^\wedge(k)\bigr|_{C^m}\le C_m|\lambda_1-\lambda_2||k|\,\kappa_*^{-(2-\alpha)}|\hat f(k)|_{C^m}.
\]
\item[(c)] Let $\lambda_f\in[\lambda_*,\lambda^*]$, $|\lambda-\lambda_f|\le\frac12\lambda_f$, $\max(8,4\lambda_*^{-2})\le d\le\infty$, $m\ge1$, $\rho\ge0$ and $\eta=|\lambda-\lambda_f|+d^{-1-\alpha}$, where $d^{-1-\alpha}=0$ if $d=\infty$. Let $f$ be real, $\hat f(k)=0$ for $|k|<1$, and let $|f|_{(1,1),\rho}\le\frac1{64}$, where the norms are
formed with $\lambda_f$. Let $\mathcal A,\mathcal Q$ and $\tilde{\mathcal A},\tilde{\mathcal Q}$ be the operators $\mathcal D_d'(0)$ and $\sum_{n\ge2}\mathcal D_n$ belonging to $(\lambda_f,\infty)$ and to $(\lambda,d)$, respectively. With $F=|f|_{(2,m+1),\rho}<\infty$ and constants which may also depend on $\lambda_*,\lambda^*$
\begin{align*}
|\lambda_f\partial_x\mathcal Af-\lambda\partial_x\tilde{\mathcal A}f|_{(0,m),\rho}&\le C_m\eta\,|f|_{(1,m),\rho},\\
|\lambda_f\partial_x\mathcal Q(f)-\lambda\partial_x\tilde{\mathcal Q}(f)|_{(0,m),\rho}&\le C_m\eta\,F^2(1+F)^m .
\end{align*}
If $f=Z(r)$ is the wave of Proposition \ref{nl:N6} and $2e^\rho r\le c_*\mu$, then the hypothesis on $f$ is satisfied and $F\le C_me^\rho r$. So the two differences are at most $C_m\eta e^\rho r$ and $C_m\eta e^{2\rho}r^2$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) By \eqref{nl:leibf} the derivatives of order at most $m$ lead to terms with $p^{(i)}$ in place of $p$ and with factors $\partial_y^{m_l}f_l$, at most $m$ of which have $m_l\ge1$. So it suffices to show, for $q=p^{(i)}$ and for the functions $M_n^{[1]},M_n^{[2]}$ belonging to $\lambda_1,\lambda_2$,
\[
|(M_n^{[1]}-M_n^{[2]})[q;a_1,\dots,a_n]|_{C^0}\le C_i8^n|\lambda_1-\lambda_2|\sum_l|k_l||a_l|_{C^0}\prod_{l'\ne l}(1+\max(\lambda_1,\lambda_2)|k_{l'}|)|a_{l'}|_{C^1}.
\]
Write the difference of the two products $\prod_l\Delta_l$ as a telescoping sum. In its $l$-th term $\Delta_l$ is replaced by $-(e^{-i\lambda_1k_lr}-e^{-i\lambda_2k_lr})a_l(y')$, which is at most $|\lambda_1-\lambda_2||k_l||r||a_l|_{C^0}$. For $|r|\le4$ we estimate the other factors by the
second inequality in \eqref{nl:Delta}. By Lemma \ref{nl:ker}(a) the kernel together with the factors $|z|^{n-1}|r|$ is at most $C8^n|z|^{-\alpha-n+1}|z|^{n-1}|r|\le C8^n|z|^{-\alpha}$. For $|r|\ge4$ we use the first inequality in \eqref{nl:Delta} and Lemma \ref{nl:ker}(b), and get $C8^n|r|^{-\alpha-2}|r|$. Both functions
are integrable over $|y-y'|\le2.2$ and the respective set of $r$.

(b) By \eqref{nl:symbol} the difference is $\int_E(G_{\lambda_1k,d}-G_{\lambda_2k,d})(y-y')p(y')\hat f(k,y')dy'$, and derivatives in $y$ can be moved to $p\hat f$. So it is enough to show that $|\partial_\kappa G_{\kappa,d}(v)|\le C|\kappa|^{-(2-\alpha)}$ for $\kappa\ne0$, $|v|\le3$. For $d=\infty$ this follows from
\eqref{nl:subord}, since $|\kappa|\int_0^\infty t^{(\alpha-5)/2}e^{-\kappa^2/(4t)}dt=C|\kappa|^{\alpha-2}$. Let $d<\infty$. Then $\partial_\kappa G_{\kappa,d}(v)=-i\int e^{-i\kappa r}\omega(r)\,dr$ with $\omega(r)=r\varrho(r/d)G(r,v)$, and
$|\omega^{(i)}(r)|\le C|r|^{1-\alpha-i}$ for $i\le2$. The part $|r|\le|\kappa|^{-1}$ of the integral is at most $C|\kappa|^{-(2-\alpha)}$. In the part $|r|\ge|\kappa|^{-1}$ integrate by parts twice. The boundary terms and the remaining integral
$\kappa^{-2}\int_{|r|\ge1/|\kappa|}|\omega''|\,dr$ have the same bound.

(c) We pass from $(\lambda_f,\infty)$ to $(\lambda,d)$ in three steps: first the factor $\lambda_f$ in front of $\partial_x$ is replaced by $\lambda$, then $\lambda_f$ by $\lambda$ inside the operator, and then $\infty$ by $d$. For the linear operators the three differences have, at the frequency $k$, $|k|\ge1$, norms in $C^m(E)$ of at most
$C_m|\lambda-\lambda_f||k|$, by the boundedness of \eqref{nl:symbol} for $\lambda_f|k|\ge\lambda_*$, $C_m\lambda|k||\lambda-\lambda_f||k|^{\alpha-1}$, by (b), and $C_m\lambda|k|d^{-1-\alpha}$, by \eqref{nl:N5high} with $C^m$, because $\lambda|k|d\ge\frac12\lambda_*d\ge d^{1/2}$.

For the terms of order $n\ge2$ the first difference is at most $C|\lambda-\lambda_f||\mathcal Q(f)|_{(1,m),\rho}$, and Lemma \ref{nl:tame} applies. The second one is the sum of $n(\mathcal D^{[1]}_n-\mathcal D^{[2]}_n)(\lambda\partial_xf,f,\dots,f)$ with $\lambda_1=\lambda_f$, $\lambda_2=\lambda$, to which we apply (a). Indeed $F$ controls the integrals of $\ell_{m+1}(f)$ and $\ell_{m+1}(\lambda\partial_xf)$ up to a uniform factor, since $\max(\lambda,\lambda_f)\le3\lambda_f/2$. The third one is the sum of the same
expressions with the difference of the kernels $G$ and $G_d$, to which we apply \eqref{nl:leibf} and \eqref{nl:Mdsup}. In each case the term of order $n$ is at most
$C_m\eta\,n^{m+3}8^nF^2(1+F)^mX^{(n-2-m)_+}$, where $X\le\frac3{128}$ is a bound for the norm $|f|_{(1,1),\rho}$ formed with $\max(\lambda,\lambda_f)\le\frac32\lambda_f$. The sum over $n$ converges. The statements on $Z(r)$ follow from \eqref{nl:N6c} and from $|Z(r)|_{(1,1),\rho}\le3a_1e^\rho r\le\frac1{64}$, see Step 3 of the
proof of Proposition \ref{nl:N6}.
\end{proof}

\paragraph{Uniform estimates in time.}
Keep $\lambda_f,d$ fixed and allow $f,Z,\lambda$ and the radius $\rho$ to depend continuously on $s$ as in Remark \ref{nl:param}. Form the norms in Lemma \ref{nl:lam}(c) by integrating the supremum in $s$ of the full weighted integrand, including in the assumption $|f|_{(1,1),\rho}\le1/64$ and in $F<\infty$. The two estimates remain valid with $\eta$ replaced by $\sup_s\eta(s)$. In fact, one may divide each left-hand integrand by $\eta(s)$ before taking the supremum and omit $\eta$ on the right, assigning value zero to the quotient at $\eta(s)=0$. Indeed each term in the proof has an explicit factor $|\lambda-\lambda_f|$ or $d^{-1-\alpha}$. The remaining products are bounded using \eqref{nl:weight} at the same time for all factors, then taking the supremum for each factor inside its frequency integral. In particular $X\le 3/128$ still holds. Exactly the same procedure with $\int\sup_s\ell_1(Z)\,d\mathfrak m\le1/32$ proves the corresponding uniform estimate in Proposition \ref{nl:N5}(d).

For the fixed wave coefficients in Section \ref{st:sec}, let $0<r(s)\le r_0$ and $0\le\rho(s)\le\rho_0$, with $2e^{\rho_0}r_0\le c_*\mu$. In a multilinear term of total degree $j\ge b$ in $r$, division by $r(s)^b$ costs at most $r_0^{j-b}$ in place of $r(s)^j$. Taking absolute values of the coefficients before summing therefore gives an integrable majorant by \eqref{nl:N6c} and the preceding proof, with $r_0,\rho_0$ in place of $r,\rho$ and an overall factor $r_0^{-b}$. This applies with $b=2$ both to the linear comparison on the wave tail $\sum_{j\ge2}r^j Z_j$ and to the nonlinear comparison on the full wave. The former uses $\sum_{j\ge2}r_0^{j-2}|Z_j|_{(2,2),\rho_0}\le C(e^{2\rho_0}+e^{3\rho_0}\mu^{-2}r_0)$ for $m=1$.

\paragraph{Domains in the strip applications.}
The slow solution has integrable $\ell_m$ by the bound following \eqref{st:duh}. For the other graphs, \eqref{st:masses} and \eqref{st:zmass} give the required integrable $\ell_1$ bounds, with the time supremum inside the integral. Thus every factor of the undifferentiated forms in the contraction has integrable $\ell_1$. The mixed first derivatives use at most two differentiated slots, estimated by $\sigma_0$ as in Lemma \ref{nl:tame}(a). In \eqref{st:N2w} the factor estimated in weighted $L^2$ also has integrable $\sigma_0$ before that estimate is made. The stronger norms needed in Lemma \ref{nl:lam}(c) concern only the wave and its tail as above. For the exterior field in the slow equation one expands the vertical derivative, using Lemma \ref{st:ext}(b). For the differences in Lemma \ref{st:src} the composition uses the same $\ell_1$ control of the graphs and the weighted bounds of Lemma \ref{st:ext}. On the first strip these arguments use the counting measure on $N^{-1}\mathbb Z$, the graph bounds in the source estimate of Proposition \ref{st:S1}, and \eqref{st:psiper} for the exterior field, retaining its differentiated input at frequency zero. Lemma \ref{nl:push} there reduces to absolutely convergent sums. The wave itself uses only integer frequencies.

\section{The linear equation with time dependent coefficients}\label{ev:sec}

\subsection{Setting}\label{ev:setting}
We use the operators $D_{\kappa,B},K_{\kappa,B},\mathcal A_{\kappa,B}$ on $\mathsf H=L^2(E_+)\times L^2(E_+)$ of Section \ref{fr:sec}, and
$\phi=\varphi$. Let $\mu=L^{-40}$, let $\lambda_f=\lambda_f(\mu)$ be the frequency of Lemma \ref{fr:lambda}, let $0<c_0\le1$ and
\[
h=\lambda_f\mu,\quad Q=\exp((\log L)^2),\quad S=c_0L/h,\quad s_e=-S,\quad r_0=L^{-78},\quad r(s)=r_0e^{hs},\quad r_e=r(s_e)=r_0e^{-c_0L}.
\]
Let $s_0<-2S$ and let $\lambda,B:[s_0,0]\to(0,\infty)$ be Lipschitz functions with the following properties, where $C_\Lambda\ge3$ is a constant.
\begin{itemize}
\item[($\Lambda$1)] $|s_0|\le Q^2$. Both functions are nonincreasing, $\lambda(0)=\lambda_f$, $\lambda+B+|\lambda_s|+|B_s|\le Q^{C_\Lambda}$, and $-B_s\ge Q^{-3}$ almost everywhere.
\item[($\Lambda$2)] $|\lambda-\lambda_f|+B\le Q^{-1/2}$ on $[-2S,0]$.
\end{itemize}
Put $I=[s_0,s_e]$, $J=[s_e,0]$. For $k>0$ we consider
\begin{equation}\label{ev:eq}
X_s=\mathcal A(s)X+F,\qquad \mathcal A(s)=\mathcal A^{(k)}(s)=\mathcal A_{\lambda(s)k,B(s)},\qquad X=(P,\mathsf Q)\in\mathsf H .
\end{equation}
Let $f$ be a function on $E$ with $\phi f\in L^2(E)$. We write $j\phi f=P+j\mathsf Q$ with even functions $P,\mathsf Q$ and identify $f$ with $X=(P,\mathsf Q)|_{E_+}$. So
\begin{equation}\label{ev:graphf}
f=(jP+\mathsf Q)/\phi,\qquad |\phi f|_{L^2(E)}=\sqrt2\,\|X\| ,
\end{equation}
where the quotient represents an equivalence class in $L^2(E,\phi^2dy)$. We call it the graph function of $X$. We take point values only when a continuous representative has been established, in which case it is unique by positivity of $\phi$ in the interior. In these coordinates $f_s=i\kappa(-U_Bf+G_\kappa*(pf)+N)$, $\kappa=\lambda k$, is equation \eqref{ev:eq} with
\begin{equation}\label{ev:F}
F=i\lambda k\,\iota N,\qquad \iota N=(\phi\,N_{\rm odd},\ \phi N_{\rm even})|_{E_+}.
\end{equation}
For $k<0$ the equation is the complex conjugate of the one for $|k|$, and all definitions are extended by conjugation. We put $k_1=Q^{-C_1}$, where $C_1=C_1(\alpha,C_\Lambda)$ is chosen in the
proof of Proposition \ref{ev:E}. In this section $C$ and $c$ depend only on $\alpha$ and the profile. Constants $C_m$ may also depend on the derivative order $m$. The constants $C',C'',C_2,C_*$ and the exponents $C_m$ in $Q^{C_m}$ may additionally depend on $C_\Lambda,C_1$. We take $L$ sufficiently large in terms of these constants
and of $c_0$. In particular $L^n\le Q^{1/100}$ for every fixed power $n$ which occurs, and $Q^{n}\le e^{c_0L/100}$. The function $\mathcal A(s)$ is Lipschitz continuous with values in the bounded operators (Lemma \ref{fr:kernels}(iv)), so that
\eqref{ev:eq} has exactly one absolutely continuous solution with a given value at one time for every $F\in L^1([s_0,0];\mathsf H)$. We take Bochner integrals of strongly measurable sources, interpret differential equations with such sources almost everywhere and use essential time suprema for their $L^\infty$ bounds. Let $\Phi(s,u)$ be the propagator of the homogeneous equation.

For $X=(P,\mathsf Q)$ let $X^\flat=(\mathsf Q,P)$. We recall $[X,X']=\langle P,\mathsf Q'\rangle+\langle\mathsf Q,P'\rangle$. So $[X,X^\flat]=\|X\|^2$ and $|[X,X']|\le\|X\|\|X'\|$. Let
\[
\mathcal E_s(X)=\langle P,D(s)P\rangle+\langle\mathsf Q,K(s)\mathsf Q\rangle,\qquad D(s)=D_{\lambda(s)k,B(s)},\quad K(s)=K_{\lambda(s)k,B(s)} .
\]

\begin{lemma}\label{ev:mon}
Let $X,X'$ be solutions of \eqref{ev:eq} with $F=0$ on an interval. Then $[X,X']$ is constant, and $\mathcal E_s(X(s))$ is Lipschitz continuous with
$\frac d{ds}\mathcal E_s(X(s))\le-\frac12Q^{-3}\|X(s)\|^2$ almost everywhere.
\end{lemma}
\begin{proof}
With $\kappa=\lambda k$ we have $\langle-i\kappa K\mathsf Q,\mathsf Q'\rangle+\langle P,-i\kappa DP'\rangle+\langle-i\kappa DP,P'\rangle+\langle\mathsf Q,-i\kappa K\mathsf Q'\rangle=0$, because $K,D$ are
self-adjoint and the inner product is antilinear in the first argument. Next, $2\operatorname{Re}\langle P,D(-i\kappa K\mathsf Q)\rangle+2\operatorname{Re}\langle\mathsf Q,K(-i\kappa DP)\rangle=
2\kappa\operatorname{Im}(\langle DP,K\mathsf Q\rangle+\langle K\mathsf Q,DP\rangle)=0$. Thus $\frac d{ds}\mathcal E_s(X)=\langle P,D_sP\rangle+\langle\mathsf Q,K_s\mathsf Q\rangle$, where
$D_s=B_sy+\kappa_s\partial_\kappa D$ and $K_s=B_sy+\kappa_s\partial_\kappa K$. By Lemma \ref{fr:D}(i) $\partial_\kappa D,\partial_\kappa K\ge0$, and $\kappa_s\le0$. Finally $y\ge\frac34$ on $E_+$ and $B_s\le-Q^{-3}$.
\end{proof}

\noindent\emph{Why a monotonicity assumption matters.}
With $\kappa$ constant the energy derivative is $B_s\int_{E_+} y(|P|^2+|\mathsf Q|^2)\,dy$. There is even a parametric resonance example if the hypotheses on the time dependence are dropped. We give the details for sufficiently small $\varepsilon_0$ depending on $\alpha$ only. This example is separate from the selection argument.

Freeze $B=1$ and put
\[
 V=1-G_0(2),\qquad d=V-G_\kappa(0)-G_\kappa(2),\qquad
 b_*=V-G_\kappa(0)+G_\kappa(2).
\]
Choose $\kappa>0$ with $0<d<b_*$ and $db_*=V^2/4$. Indeed $V>0$, $b_*>d$,
and the continuous function $\max(d,0)b_*$ vanishes near zero and tends to $V^2$ at infinity
by \eqref{fr:G}. Keep this $\kappa$ fixed. With $u,\Pi$ as in Section \ref{fr:setting},
we have in operator norm as $\varepsilon_0\to0$
\[
 D=V(I-\Pi)+d\Pi+o(1),\qquad K=V(I-\Pi)+b_*\Pi+o(1),\qquad S=I+o(1),
\]
where $S$ denotes multiplication by the vertical variable on $E_+$. Indeed the arguments of the
kernels in $T_\kappa^\pm$ and $U$ converge uniformly to $0$ or $2$, so continuity and
\eqref{fr:sup} give these estimates uniformly in the profile. The changes in $D,K$ at another
value of $B$ are both $(B-1)S$. Thus for sufficiently thin profiles and $B$ sufficiently close
to $1$, both operators are uniformly positive. Each such frozen flow is bounded by conservation
of its positive definite energy.

We construct a real mode directly. Set $g=V^2-db_*>0$ and
$R=KD-V^2(I-\Pi)-db_*\Pi$, so $\|R\|=o(1)$. On the real unit ball of $u^\perp$ the map
\[
 z\longmapsto g^{-1}\bigl(\langle u,R(u+z)\rangle z-(I-\Pi)R(u+z)\bigr)
\]
has norm and Lipschitz constant at most $4\|R\|/g$. For small $\varepsilon_0$ it has a
fixed point $z=o(1)$. Taking $x=u+z$ gives $KDx=\rho^2x$ with
$\rho^2=db_*+\langle u,Rx\rangle$ and $\rho>0$. Then
\[
 y=Dx/\rho,\qquad Ky=\rho x,\qquad
 \rho=V/2+o(1),\qquad y=\sqrt{d/b_*}\,u+o(1).
\]
In particular $\ell=\langle y,x\rangle>0$ and $\langle x,Sx\rangle>\langle y,Sy\rangle$.

On the invariant real subspace write $(P,\mathsf Q)=(P,-iQ)$ with $P,Q$ real and put
\[
 A=\kappa\begin{pmatrix}0&-K\\D&0\end{pmatrix},\qquad
 L_1=\kappa\begin{pmatrix}0&-S\\S&0\end{pmatrix},\qquad
 \omega=\kappa\rho,\qquad T_p=\pi/\omega .
\]
For $B(t)=1+\delta\cos(2\omega t)$ the generator is $A+\delta\cos(2\omega t)L_1$.
Define $J_0=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ and
\[
 I_* (a,b)=(ax,by),\qquad
 C_*(P,Q)=\ell^{-1}(\langle y,P\rangle,\langle x,Q\rangle),\qquad
 P_*=I_*C_* .
\]
Self-adjointness and the mode equations give $C_*I_*=I$, $AI_*=I_*\omega J_0$ and
$C_*A=\omega J_0 C_*$. Hence $M_0=e^{T_p A}$ satisfies $M_0P_*=P_*M_0=-P_*$.

Moreover $\|(M_0-I)(I-P_*)\|=o(1)$. To see this, $P_*=\operatorname{diag}(\Pi,\Pi)+o(1)$,
and $A$ on the range of $I-\operatorname{diag}(\Pi,\Pi)$ differs by $o(1)$ from
$2\omega J_0$, with $J_0$ acting on pairs of functions. For $h=(I-P_*)f$, both $h$ and $J_0 h$ have $\operatorname{diag}(\Pi,\Pi)$ component of norm $o(1)\|f\|$, since this projection commutes with $J_0$. The comparison
curve $\cos(2\omega t)h+\sin(2\omega t)J_0 h$ therefore solves the unperturbed equation
up to a forcing of norm $o(1)\|f\|$, uniformly on $[0,T_p]$. Gronwall's inequality
gives the claim since $T_p$ and $\|A\|$ are bounded and the curve returns to $h$.
Consequently $Z_{\rm b}=M_0+I+2P_*=2I+(M_0-I)(I-P_*)$ is invertible.

Let $F_\delta(t)$ be the fundamental solution with $F_\delta(0)=I$ and put
$M_\delta=F_\delta(T_p)$. Differentiating $e^{(t-s)A}F_\delta(s)$ in $s$ gives
\[
 F_\delta(t)-e^{tA}
   =\delta\int_0^t\cos(2\omega s)e^{(t-s)A}L_1F_\delta(s)\,ds .
\]
For $|\delta|\le1$, Gronwall's inequality bounds $F_\delta$ uniformly on $[0,T_p]$.
Thus the left side is $O(|\delta|)$ in operator norm, and substituting this estimate
back into the integral gives
\[
 M_\delta=M_0+\delta M'_0+O(\delta^2),\qquad
 M'_0=\int_0^{T_p}\cos(2\omega s)e^{(T_p-s)A}L_1e^{sA}\,ds.
\]
The compression $C_*L_1I_*$ has off-diagonal entries $-\beta,\gamma$ and zero diagonal,
where $\beta=\kappa\langle y,Sy\rangle/\ell$ and $\gamma=\kappa\langle x,Sx\rangle/\ell$.
Writing $H=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$, this matrix is
$(\gamma+\beta)J_0/2+(\gamma-\beta)H/2$. Since
$e^{-\theta J_0}He^{\theta J_0}=\cos(2\theta)H+\sin(2\theta)\operatorname{diag}(1,-1)$
and $e^{\pi J_0}=-I$, integration gives $C_*M'_0I_*=-cH$, where
$c=(\gamma-\beta)T_p/4>0$.

For $\delta>0$ and $0\le r\le2c$ put
\[
 X_r=(M_\delta-M_0)/\delta+rI,\qquad Z_r=Z_{\rm b}+\delta X_r .
\]
For sufficiently small $\delta$, all these $Z_r$ are invertible by the uniform
bound on $X_r$. Since $Z_{\rm b}^{-1}I_*=I_*/2$, at each fixed $r$
\[
 \det(C_*X_r Z_r^{-1} I_*)\longrightarrow (r^2-c^2)/4 .
\]
The determinant is continuous in $r$ and has opposite signs at $0$ and $2c$.
At a zero $r\in(0,2c)$ choose $0\ne w\in\operatorname{ran}P_*$ with
$P_*X_r Z_r^{-1}w=0$. Setting $v=Z_r^{-1}w$ gives $w=P_* Z_r v=2P_*v$,
whence $M_\delta v=-(1+\delta r)v$. Finally periodicity and uniqueness yield
$F_\delta(t+nT_p)v=(-1-\delta r)^n F_\delta(t)v$. The orbit never vanishes,
so its norm is bounded above and below by positive multiples of
$\exp(t\log(1+\delta r)/T_p)$ for $t\ge0$, by compactness of one period.

\subsection{Hyperplanes on which the energy is nonnegative}
\begin{lemma}\label{ev:hyp}
There is $C'$ such that the following holds. Let $k_1\le k\le\frac72$, $s'\in[s_0,0]$, and let $0\ne Y'\in\mathsf H$ with $[Y',Y']=0$ be such that $\mathcal E_{s'}(X)\ge0$ for all $X\in\mathsf H$ with $[Y',X]=0$. Let $Y$ be the solution
of \eqref{ev:eq} with $F=0$ and $Y(s')=Y'$.
\begin{itemize}
\item[(a)] If $X$ solves \eqref{ev:eq} with $F=0$ on $[s_1,s']$ and $[Y,X]=0$, then $\mathcal E_s(X(s))\ge0$ for $s_1\le s\le s'$, and $\|X(s_2)\|\le Q^{C'}\|X(s_1)\|$ for $s_1\le s_2\le s'$. This applies to $X=Y$. The hypotheses of the lemma are also
satisfied by every $s''\in[s_0,s']$ and $Y''=Y(s'')$ in place of $s'$ and $Y'$, with the same function $Y$.
\item[(b)] Let $F\in L^1([s_0,s'];\mathsf H)$ and $y'\in\mathbb C$. Put $y(s)=y'-\int_s^{s'}[Y,F]\,du$ and let $X$ be the solution of \eqref{ev:eq} on $[s_0,s']$ with
\begin{equation}\label{ev:rule}
X(s_0)=y(s_0)\,\|Y(s_0)\|^{-2}\,Y(s_0)^\flat .
\end{equation}
Then $[Y,X]=y$ on $[s_0,s']$ and $\|X(s)\|\le Q^{C'}\bigl(\int_{s_0}^{s'}\|F\|\,du+\|Y(s')\|^{-1}|y'|\bigr)$ for $s_0\le s\le s'$.
\end{itemize}
If $\mathcal E_{s'}\ge0$ on $\mathsf H$, then the estimate in (a) holds for all solutions with $F=0$, and the solution with $X(s_0)=0$ satisfies the estimate in (b) with $y'=0$.
\end{lemma}
\begin{proof}
For these $k$ we have $cQ^{-C_1}\le\kappa\le CQ^{C_\Lambda}$. By Lemma \ref{fr:K}(ii) and Lemma \ref{fr:D}(i) there is $N=Q^{C''}\ge1$ with $\|\mathcal A(s)\|\le N$ and $|\mathcal E_s(X)|\le N\|X\|^2$.

(a) By Lemma \ref{ev:mon} $[Y',X(s')]=0$, so $\mathcal E_{s'}(X(s'))\ge0$, and $\mathcal E_s(X(s))$ is nonincreasing. Hence it is nonnegative. Put $c_{\rm d}=\frac12 Q^{-3}$. Since $(\|X\|^2)'\le 2N\|X\|^2$ and $\mathcal E_s(X(s))'\le-c_{\rm d}\|X\|^2$ almost everywhere, the absolutely continuous function
$c_{\rm d}\|X(s)\|^2+2N\mathcal E_s(X(s))$ is nonincreasing. Thus
\[
c_{\rm d}\|X(s_2)\|^2\le (c_{\rm d}+2N^2)\|X(s_1)\|^2.
\]
As $[Y,Y]$ is constant and vanishes at $s'$, this applies to $Y$. Every $X''$ with $[Y(s''),X'']=0$ is the value at $s''$ of a solution
on $[s'',s']$ with $[Y,X]=0$, and so $\mathcal E_{s''}(X'')\ge0$.

(b) $\frac d{ds}[Y,X]=[Y,F]$ and $[Y,X](s_0)=y(s_0)$, so $[Y,X]=y$. Let $e=\|Y\|^{-2}Y^\flat$ and $w=X-ye$. Then $[Y,w]=0$ and $w(s_0)=0$. We have $w_s=\mathcal Aw+g$ with $g=F-[Y,F]e+y(\mathcal Ae-e_s)$, and
$0=\frac d{ds}[Y,w]=[Y,g]$. Since $\|Y_s\|\le N\|Y\|$, we have $\|e\|=\|Y\|^{-1}$ and $\|\mathcal Ae-e_s\|\le CN\|Y\|^{-1}$. By (a) $\|Y(u)\|\le Q^{C'}\|Y(s)\|$ for $s\le u\le s'$, therefore
\[
\|Y(s)\|^{-1}|y(s)|\le Q^{C'}\Bigl(\|Y(s')\|^{-1}|y'|+\int_s^{s'}\|F\|\,du\Bigr),\qquad\|g\|\le2\|F\|+CN\|Y\|^{-1}|y| .
\]
We have $w(s)=\int_{s_0}^s\Phi(s,u)g(u)\,du$. For fixed $u$ the function $\Phi(\cdot,u)g(u)$ is a solution with $F=0$ on $[u,s']$ to which (a) applies. So $\|w(s)\|\le Q^{C'}\int_{s_0}^s\|g\|\,du$. As $|s_0|\le Q^2$, this proves the claim after an increase of $C'$.

If $\mathcal E_{s'}\ge0$ on $\mathsf H$, then the proof of (a) works for all solutions, and $X(s)=\int_{s_0}^s\Phi(s,u)F(u)\,du$.
\end{proof}

\subsection{Selection of the solution}\label{ev:select}
Let $\kappa_f=\lambda_fk$, $B_0=B(0)$ and $\sigma_f(k)=\sigma(\kappa_f,B_0)$, which is zero if $\kappa_f\ge\kappa_c(B_0)$. We put
\begin{equation}\label{ev:U}
\mathfrak U=\{k>0:\ \sigma_f(k)>h\},\qquad\mathfrak P=\{k>0:\ \lambda(s_e)k\ge\kappa_c(B(s_e))\} .
\end{equation}
By Lemma \ref{fr:rate}(i) $\sigma_f(k)^2\le C(\kappa_f^{2+2\alpha}+B_0\kappa_f^{1+\alpha})$, so that $\mathfrak U\subset(k_1,\frac72)$, and $\mathfrak U\cap\mathfrak P=\emptyset$, because
$\sigma_f(k)>h$ implies $\kappa_c(B_0)-\kappa_f\ge c\mu^2$, while $|\lambda(s_e)-\lambda_f|+|\kappa_c(B(s_e))-\kappa_c(B_0)|\le CQ^{-1/2}$ by Lemma \ref{fr:D}(iv). For $k\in[k_1,\frac72]\setminus\mathfrak P$ we define
\[
\begin{aligned}
&s'(k)=0,&&Y'=n_-(\kappa_f,B_0)&&\text{if }k\in\mathfrak U,\text{ see \eqref{fr:npm}},\\
&s'(k)=s_e,&&Y'=(0,\,i\,v_{\lambda(s_e)k,B(s_e)})&&\text{if }k\notin\mathfrak U,\text{ see Lemma \ref{fr:D}(iii)}.
\end{aligned}
\]
In both cases $Y'$ satisfies the hypotheses of Lemma \ref{ev:hyp}. Indeed $[n_-,n_-]=\langle\xi,-i\tau\eta\rangle+\langle-i\tau\eta,\xi\rangle=0$, and $\mathcal E_0\ge0$ on $\{[n_-,X]=0\}$ by Lemma \ref{fr:group}(ii). For $Y'=(0,iv)$ the
condition $[Y',X]=0$ means that $\langle v,P\rangle=0$, and then $\langle P,D(s_e)P\rangle\ge0$ by Lemma \ref{fr:D}(iii), while $K>0$ always. If $k\in\mathfrak P$, then $D(s_e)\ge0$ and $\mathcal E_{s_e}\ge0$ on $\mathsf H$. Let $Y=Y_k$ be the solution of \eqref{ev:eq}
on $[s_0,s'(k)]$ with $F=0$ and $Y(s')=Y'$.

\begin{definition}\label{ev:sel}
Let $k>0$ and $F\in L^1([s_0,0];\mathsf H)$. The \emph{selected solution} $X=\mathcal V_kF$ is the solution of \eqref{ev:eq} on $[s_0,0]$ with $X(s_0)=0$ if $k<k_1$, $k>\frac72$ or $k\in\mathfrak P$, and with
\[
X(s_0)=y(s_0)\|Y(s_0)\|^{-2}Y(s_0)^\flat,\qquad y(s)=-\int_s^{s'(k)}[Y,F]\,du
\]
in the other cases. So $[Y,X](s')=0$ in these cases.
\end{definition}

\noindent\emph{Symmetry.} Let $\mathsf H_{\rm r}$ be the real space of all $(P,\mathsf Q)$ with $P$ and $i\mathsf Q$ real. It is invariant under $\mathcal A(s)$, and it contains the vectors $Y'$. If $X,X'\in\mathsf H_{\rm r}$, then $[X,X']\in i\mathbb R$ and $iX^\flat\in\mathsf H_{\rm r}$. Hence
$\mathcal V_kF$ has values in $\mathsf H_{\rm r}$ if $F$ has. In terms of graph functions, $X\in\mathsf H_{\rm r}$ means $f(-y)=-\overline{f(y)}$.

\subsection{The frozen problem on \texorpdfstring{$J$}{J}}
For $k\in(0,\frac72]$ and $G=(G^1,G^2)\in\mathsf H$ let
\begin{equation}\label{ev:star}
\|G\|_*=(1+\kappa_f^{-1})\|G^1\|+\|G^2\|,\qquad\text{so that}\quad\|G\|\le\|G\|_*.
\end{equation}
If $s\in J$ and $F=i\lambda k\,\iota N$, then $\|F\|_*\le C\bigl(|\phi N_{\rm odd}|_{L^2(E)}+\min(1,k)|\phi N_{\rm even}|_{L^2(E)}\bigr)$. With $C_\flat=C_\flat(\alpha)$ we put
\begin{equation}\label{ev:ck}
\mathfrak c(k)=C_\flat L^2\mu^{-2}\ \text{ if }\bigl||k|-1\bigr|\le\mu,\qquad\mathfrak c(k)=C_\flat L\mu^{-3/2}\ \text{ for the other $k$ with $|k|\le\frac72$}.
\end{equation}
Let $\mathcal A_0=\mathcal A_{\kappa_f,B_0}$, $S_0(t)=e^{t\mathcal A_0}$ and, if $k\in\mathfrak U$, $P_+=P_+(\kappa_f,B_0)$. For $G\in L^\infty(J;\mathsf H)$ let
\begin{align*}
\mathcal SG(s)&=\int_{s_e}^sS_0(s-u)(1-P_+)G(u)\,du-\int_s^0S_0(s-u)P_+G(u)\,du&&(k\in\mathfrak U),\\
\mathcal SG(s)&=\int_{s_e}^sS_0(s-u)G(u)\,du&&(k\notin\mathfrak U).
\end{align*}
Then $(\mathcal SG)_s=\mathcal A_0\mathcal SG+G$ almost everywhere. We write $\|G\|_r=\sup_Jr^{-1}\|G\|$ and $\|G\|_{*,r}=\sup_Jr^{-1}\|G\|_*$. In the frozen estimate below we allow $B_0$ to be any number in $[0,Q^{-1/2}]$ in part (i), using $\sigma(\kappa_f,B_0)>h$ for the backward projection and the forward formula at equality. This includes the constant problem for the first strip.

\begin{lemma}\label{ev:frozen}
Let $0<k\le\frac72$.
\begin{itemize}
\item[(i)] $\|\mathcal SG\|_r\le\frac14\mathfrak c(k)\|G\|_{*,r}$.
\item[(ii)] $\|(\mathcal A(s)-\mathcal A_{\kappa_f,B'})X\|_*\le CQ^{-1/2}\|X\|$ for $-2S\le s\le0$ and $0\le B'\le B_0$.
\item[(iii)] If $k\in[k_1,\frac72]\setminus\mathfrak U$, then $\|S_0(t)\|\le Q^{C'}e^{ht}$ for $0\le t\le S$.
\end{itemize}
\end{lemma}
\begin{proof}
We use Lemma \ref{fr:small} with $B=B_0\le Q^{-1/2}$ and $\kappa_0-\kappa_c(B_0)\le CQ^{-1/2}$, $c\mu^2\le\kappa_0-\lambda_f\le C\mu^2$. We have $1\le hS=c_0L$, $\int_{s_e}^se^{-a(s-u)}r(u)du\le(h+a)^{-1}r(s)$ for $a\ge0$, and
$\int_{s_e}^se^{h(s-u)}r(u)du\le Sr(s)$. Let $\|G\|_{*,r}\leq1$.

(i) \emph{Case $\kappa_f\le\frac12\kappa_0$.} With $G=(\kappa_fF_1,\kappa_fF_2)$ we have $\|F_1\|+\kappa_f\|F_2\|\le\|G\|_*$, so by Lemma \ref{fr:small}(I) $\|S_0(t)P_\pm G\|\le Ce^{\pm\sigma_ft}\|G\|_*$ for all $t\in\mathbb R$ and $\|S_0(t)P_0G\|\le C\|G\|_*$. If $k\in\mathfrak U$, the parts
with $P_0,P_-$ contribute at most $Ch^{-1}r(s)$, and the part with $P_+$ at most $C\int_s^0e^{-\sigma_f(u-s)}r(u)du\le C\int_s^0r(s)du\le CSr(s)$, because $\sigma_f>h$. If $k\notin\mathfrak U$, then $\sigma_f\le h$ and $\|S_0(t)G\|\le Ce^{ht}\|G\|_*$, which gives $CSr(s)$ again. Now
$S\le CL\mu^{-1}$.

\emph{Case $\frac12\kappa_0<\kappa_f<\kappa_c(B_0)$.} Let $\delta=\kappa_c(B_0)-\kappa_f$, so that $\sigma_f^2\asymp\delta$. If $k\in\mathfrak U$, then $\delta\ge c\mu^2$, and by Lemma \ref{fr:small}(II) we get as before the bound $C\delta^{-1/2}Sr(s)\le CL\mu^{-2}r(s)$. If moreover $|k-1|>\mu$, then
$k<1-\mu$, because otherwise $\kappa_f\ge\lambda_f+\lambda_f\mu>\kappa_0$. Then $\delta\ge\lambda_f\mu-CQ^{-1/2}\ge c\mu$, and the bound is $CL\mu^{-3/2}r(s)$. If $k\notin\mathfrak U$, then $\sigma_f\le h$, $\delta\le C\mu^2$ and therefore $|k-1|\le C\mu^2\le\mu$. By Lemma \ref{fr:small}(II)
$\|S_0(t)\|\le C(1+t)e^{ht}$, and the bound is $CS^2r(s)\le CL^2\mu^{-2}r(s)$.

\emph{Case $\kappa_c(B_0)\le\kappa_f\le\kappa_0+1$.} Here $k\notin\mathfrak U$. At $\kappa_f=\kappa_c(B_0)$ the minimum below is $t$, as in Lemma \ref{fr:stable}. By Lemma \ref{fr:small}(III) the bound is
$C\int_0^\infty\bigl(1+\min\{t,(\kappa_f-\kappa_c(B_0))^{-1/2}\}\bigr)e^{-ht}dt\;r(s)$, which is at most $Ch^{-2}r(s)\le C\mu^{-2}r(s)$. If $|k-1|>\mu$, then $k>1+\mu$, because $\kappa_f\ge\kappa_c(B_0)>\lambda_f(1-\mu)$. So $\kappa_f-\kappa_c(B_0)\ge\lambda_f+\lambda_f\mu-\kappa_0\ge c\mu$, and the bound is
$C\mu^{-1/2}h^{-1}r(s)\leq C\mu^{-3/2}r(s)$.

\emph{Case $\kappa_f>\kappa_0+1$.} By Lemma \ref{fr:small}(IV) the bound is $Ch^{-1}r(s)$. We choose $C_\flat$ accordingly.

(ii) Let $\kappa=\lambda(s)k$, $B=B(s)$. The components of $(\mathcal A(s)-\mathcal A_{\kappa_f,B'})X$ are $-i(\kappa K_{\kappa,B}-\kappa_fK_{\kappa_f,B'})\mathsf Q$ and $-i(\kappa D_{\kappa,B}-\kappa_fD_{\kappa_f,B'})P$. From \eqref{fr:G} we get
$\partial_\kappa G_\kappa'(v)=v\kappa G_\kappa(v)$ for $v>0$, so that $|\partial_\kappa G^-_\kappa(y,y')|=\int_{|y-y'|}^{y+y'}v\kappa G_\kappa(v)dv\le C\kappa^\alpha$, including the diagonal by continuity of $\partial_\kappa G_\kappa$. Also $|\partial_\kappa(\kappa G_\kappa^+)|\le C\kappa^{-(1-\alpha)}$. Since $\kappa_f\le\kappa\le2\kappa_f$, it follows that
\[
\|\kappa K_{\kappa,B}-\kappa_fK_{\kappa_f,B'}\|\le C|\kappa-\kappa_f|+\kappa_f\bigl(C|B-B'|+C|\kappa-\kappa_f|\kappa_f^\alpha\bigr)\le C\kappa_f\bigl(|\lambda-\lambda_f|+|B-B'|\bigr)
\]
and $\|\kappa D_{\kappa,B}-\kappa_fD_{\kappa_f,B'}\|\le C|\kappa-\kappa_f|(1+\kappa_f^{-(1-\alpha)})+C\kappa_f|B-B'|\le C(|\lambda-\lambda_f|+|B-B'|)$. By ($\Lambda$2) this proves (ii).

(iii) Since $\sigma_f\le h$, this follows from Lemma \ref{fr:small}, where $\kappa_f^{-1}\le Q^{C'}$.
\end{proof}

\subsection{The main estimate}
\begin{proposition}\label{ev:E}
There is $C_*$ such that the following holds. Let $0<k\le\frac72$, $F\in L^\infty([s_0,0];\mathsf H)$, $n_I=\sup_I\|F\|$, $n_J=\sup_Jr^{-1}\|F\|_*$. Then $X=\mathcal V_kF$ satisfies
\begin{align}
\|X(s)\|&\le Q^{C_*}(n_I+n_Jr_e)&&(s\in I),\label{ev:EI}\\
\|X(s)\|&\le\mathfrak c(k)\,n_J\,r(s)+Q^{C_*}\bigl(n_Jr_e+n_Ir(s)/r_e\bigr)&&(s\in J).\label{ev:EJ}
\end{align}
If $k\ge\frac72$, then $\|\Phi(s,u)\|\le C$ for $s_e\le u\le s\le0$ and $\|\Phi(s,u)\|\le Q^{C_\Lambda}$ for $s_0\le u\le s\le0$.
\end{proposition}
\begin{proof}
\emph{Case $k<k_1$.} By Lemmas \ref{fr:K}(ii) and \ref{fr:D}(i) $\|\mathcal A(s)\|\le C(\kappa(1+B)+\kappa^\alpha)$ with $\kappa\le Q^{C_\Lambda-C_1}$. Fix $C_1> \max\{2C_\Lambda+3,C_\Lambda+3/\alpha\}$. Since $|s_0|\le Q^2$, we have $\int_{s_0}^0\|\mathcal A\|ds\le1$ for large $L$ and $\|\Phi\|\le3$. Hence $\|X(s)\|\le3\int_{s_0}^s\|F\|du$, which is at most
$3Q^2n_I$ on $I$ and at most $3Q^2n_I+3h^{-1}n_Jr(s)$ on $J$.

\emph{Case $k\in[k_1,\frac72]$: the frozen part.} By Lemma \ref{ev:frozen} the map $X\mapsto\mathcal S(F+(\mathcal A-\mathcal A_0)X)$ is a contraction with constant $\mathfrak c(k)CQ^{-1/2}\le\frac14$ for the norm $\|\cdot\|_r$. Its fixed point $X_J$ solves \eqref{ev:eq} on $J$ and
\begin{equation}\label{ev:XJ}
\|X_J(s)\|\le\tfrac12\mathfrak c(k)n_Jr(s)\quad(s\in J).
\end{equation}

\emph{Case $k\in[k_1,\frac72]\setminus\mathfrak U$.} By Lemma \ref{ev:hyp}, applied with $s'=s_e$ and $y'=0$ if $k\notin\mathfrak P$, and by its last statement if $k\in\mathfrak P$, we have $\|X\|\le Q^{C'+2}n_I$ on $I$. Now $X_J(s_e)=0$. So $X_h=X-X_J$ is a solution on $J$ with $F=0$ and $X_h(s_e)=X(s_e)$, and
$X_h=S_0(\cdot-s_e)X(s_e)+\mathcal S((\mathcal A-\mathcal A_0)X_h)$. By Lemma \ref{ev:frozen}, $\|X_h\|_r\le2\sup_Jr(s)^{-1}\|S_0(s-s_e)X(s_e)\|\le2Q^{C'}r_e^{-1}\|X(s_e)\|$. This proves \eqref{ev:EI} and \eqref{ev:EJ}.

\emph{Case $k\in\mathfrak U$.} Now $P_+X_J(0)=0$, that is, $[n_-,X_J(0)]=0$ by Lemma \ref{fr:group}(i). Since $y(0)=0$ and $[Y,X]=y$, the solution $X_h=X-X_J$ with $F=0$ on $J$ satisfies $[Y,X_h]=0$. In particular $|y(s_e)|=|[Y(s_e),X_J(s_e)]|\le\|Y(s_e)\|\cdot\frac12\mathfrak c(k)n_Jr_e$. By
Lemma \ref{ev:hyp}(a) we may apply Lemma \ref{ev:hyp}(b) on $[s_0,s_e]$ with $Y''=Y(s_e)$ and $y'=y(s_e)$. We get $\|X(s)\|\le Q^{C'}(Q^2n_I+\mathfrak c(k)n_Jr_e)$ on $I$, which is \eqref{ev:EI}. Finally Lemma \ref{ev:hyp}(a) on $J$ yields
$\|X_h(s)\|\le Q^{C'}\|X_h(s_e)\|\le Q^{C'}(\|X(s_e)\|+\|X_J(s_e)\|)$. Together with \eqref{ev:XJ} this proves \eqref{ev:EJ}.

\emph{Case $k\ge\frac72$.} Since $\lambda_f\ge\frac34\kappa_0$ we have $\kappa\ge2\kappa_0$, and Lemma \ref{fr:D}(v) with $\delta=\min(1,\kappa_0)$ and Lemma \ref{fr:K}(ii) give $c(1+B(s))\|X\|^2\le\mathcal E_s(X)\le C(1+B(s))\|X\|^2$. By Lemma \ref{ev:mon} $\|\Phi(s,u)\|^2\le C(1+B(u))/(1+B(s))$.
\end{proof}

\subsection{The growing wave}
Let $n_\pm=n_\pm(\lambda_f,0)=(\xi,\pm i\mu\eta)$, let $f_+=(j\xi+i\mu\eta)/\phi$ be the graph function of $n_+$, see Lemma \ref{fr:smooth}(iii), and $e_+=f_+/|f_+|_{C^0(E)}$. Then $|e_+|_{C^0}=1$, $-\overline{e_+(-y)}=e_+(y)$, and $e_+$ is an eigenfunction for the
eigenvalue $h$ of the operator $f\mapsto i\lambda_f(-Uf+G_{\lambda_f}*(pf))$. Let $X_1=-n_+/|f_+|_{C^0}$ be the element of $\mathsf H$ with the graph function $-e_+$. Since $\|\xi\|\asymp1$, Lemma \ref{fr:smooth}(i),(iii) shows $\|X_1\|\asymp1$.

\begin{proposition}\label{ev:wave}
Let $k=1$. Then $1\notin\overline{\mathfrak U}\cup\overline{\mathfrak P}$, and there is a unique solution $\ell:[s_0,0]\to\mathsf H_{\rm r}$ of \eqref{ev:eq} with $F=0$ which is a real multiple of $iY(s_0)^\flat$ at $s=s_0$ and has $c_+(\ell(0))=-r_0/|f_+|_{C^0}$, where $c_+$ is taken at $(\lambda_f,0)$. It satisfies
\begin{equation}\label{ev:ell}
\|\ell(s)\|\le Q^{C_*}r_e\quad(s\in I),\qquad\|\ell(s)-r(s)X_1\|\le Q^{-1/4}r(s)\quad(s\in J).
\end{equation}
\end{proposition}
\begin{proof}
\emph{Step 1: the type of $k=1$.} We have $0<B_0\le B(s_e)\le Q^{-1/2}\le B_1$ and $\kappa_c(B(s_e))-\lambda(s_e)\ge\kappa_0-\lambda_f-CQ^{-1/2}\ge c\mu^2$. Thus $\kappa_2\le\lambda_f<\kappa_c(B)$ for $0\le B\le B_0$. By Lemma \ref{fr:rate}(iii) $\sigma(\lambda_f,B)$ is strictly decreasing on this interval. So $\sigma_f(1)<\sigma(\lambda_f,0)=h$. Both $\sigma_f(1)<h$ and $\lambda(s_e)<\kappa_c(B(s_e))$ are strict and
remain true for $k$ near $1$. Hence $s'(1)=s_e$ and $Y(s_e)=(0,iv)$ with $v=v_{\lambda(s_e),B(s_e)}$.

\emph{Step 2: the size of $Y$.} Let $\mathcal A_{00}=\mathcal A_{\lambda_f,0}$ for $k=1$, with the group $S_{00}$ and the projections $P_\pm,P_0$ of Lemma \ref{fr:group}, where $\tau=\mu$. By Lemma \ref{fr:small}(II), $\|P_\pm\|\le C\mu^{-1}$, $\|S_{00}(t)P_0\|\le C$ and
$\|S_{00}(-t)\|\le C\mu^{-1}e^{ht}$ for $t\ge0$. Let $0\le t\le S$. By Lemma \ref{ev:frozen}(ii) with $B'=0$ and Duhamel's formula, Gronwall's lemma for $e^{-ht}\|Y(s_e-t)\|$ gives $\|Y(s_e-t)\|\le2C\mu^{-1}e^{ht}$, and then
$\|Y(s_e-t)-S_{00}(-t)Y(s_e)\|\le CS\mu^{-2}Q^{-1/2}e^{ht}\le Q^{-1/3}e^{ht}$. By \eqref{fr:proj} $P_-Y(s_e)=-(2\mu)^{-1}\langle\xi,v\rangle n_-$, where $\langle\xi,v\rangle\ge c$ because $\xi\ge c\,\phi$ and $v\ge\frac12\phi$ by Lemmas \ref{fr:smooth}(i) and \ref{fr:D}(iii). Therefore
\[
\|Y(s_e-t)\|\ge(c\mu^{-1}-Q^{-1/3})e^{ht}-C\mu^{-1}e^{-ht}-C\ge e^{ht}\qquad\text{if }C\le ht\le hS .
\]
For $ht\le C$ we use $\|Y(s_e-t)\|\ge Q^{-C'}\|Y(s_e)\|=Q^{-C'}$, which is Lemma \ref{ev:hyp}(a). So $Q^{-C''}e^{ht}\le\|Y(s_e-t)\|\le Q^{C''}e^{ht}$ for $0\le t\le S$.

\emph{Step 3: the size of the solution $\ell_0$ with $F=0$ and $\ell_0(s_0)=iY(s_0)^\flat$.} Let $y_0=[Y,\ell_0]=i\|Y(s_0)\|^2$. For $s\in I$ we have $|y_0|\le\|Y(s)\|\|\ell_0(s)\|$. On the other hand Lemma \ref{ev:hyp}(b) on $[s_0,s]$ with $F=0$ and $y'=y_0$ gives $\|\ell_0(s)\|\le Q^{C'}|y_0|\|Y(s)\|^{-1}$.
So $\|\ell_0(s)\|$ is comparable to $|y_0|\|Y(s)\|^{-1}$ up to factors $Q^{\pm C'}$. By Step 2
\begin{equation}\label{ev:ellsize}
Q^{-C''}|y_0|e^{-ht}\le\|\ell_0(s_e-t)\|\le Q^{C''}|y_0|e^{-ht}\qquad(0\le t\le S),
\end{equation}
and $\|\ell_0(s)\|\le Q^{C''}\|\ell_0(s_e)\|$ for all $s\in I$, by Lemma \ref{ev:hyp}(a) for $Y$.

\emph{Step 4: domination of the growing part.} On $[-2S,0]$ write $\ell_0=a\,n_++b$ with $a=c_+(\ell_0)$ and $b=(1-P_+)\ell_0$. By Lemma \ref{fr:group}, $|c_+(X)|\le C\mu^{-1}\|X\|$, and by Lemma \ref{fr:small}(II) $\|S_{00}(t)(1-P_+)\|\le C\mu^{-1}$ for $t\ge0$. With Lemma \ref{ev:frozen}(ii) it follows that for
$-2S\le s_1\le s\le0$
\begin{equation}\label{ev:cone}
|a'-ha|\le C\mu^{-1}Q^{-1/2}\|\ell_0\|,\qquad\|b(s)\|\le C\mu^{-1}\|b(s_1)\|+C\mu^{-1}Q^{-1/2}\int_{s_1}^s\|\ell_0\|\,du .
\end{equation}
Let $t_1=C_2h^{-1}\log Q\le\frac12S$. There is $s_1\in[-2S,-2S+t_1]$ with $\|b(s_1)\|\le|a(s_1)|$. Otherwise we would have $\|\ell_0\|\le C\|b\|$ on this interval, and \eqref{ev:cone} and Gronwall's lemma would give $\|\ell_0(-2S+t_1)\|\le C\mu^{-2}\|\ell_0(-2S)\|$. But by \eqref{ev:ellsize} the quotient of these two numbers is at least
$Q^{-2C''}e^{ht_1}=Q^{C_2-2C''}$, a contradiction if $C_2=2C''+1$. Since $\ell_0\ne0$, we have $a(s_1)\ne0$.

Let $K_1=2C\mu^{-1}+1$ with the constant $C$ of \eqref{ev:cone}, and let $[s_1,s_2]\subset[s_1,0]$ be the largest interval on which $\|b\|\le K_1|a|$. There $\|\ell_0\|\le C\mu^{-1}|a|$ and $|a'-ha|\le Q^{-2/5}|a|$, so that $a\ne0$, $|a(u)|\le|a(s)|e^{-\frac12h(s-u)}$ for $u\le s$, and by \eqref{ev:cone}
\[
\|b(s)\|\le C\mu^{-1}|a(s_1)|+Q^{-2/5}\int_{s_1}^s|a(u)|\,du\le\bigl(C\mu^{-1}e^{-\frac12h(s-s_1)}+Q^{-1/3}\bigr)|a(s)|<K_1|a(s)| .
\]
By continuity $s_2=0$. If $s\in J$, then $h(s-s_1)\ge h(S-t_1)\ge\frac12c_0L$ and hence $\|b(s)\|\le2Q^{-1/3}|a(s)|$. Moreover $a(s)=a(0)e^{hs}(1+O(Q^{-1/3}))$ on $J$. Let $\ell=\vartheta\ell_0$ with $\vartheta a(0)=-r_0/|f_+|_{C^0}$. This proves the second inequality in \eqref{ev:ell}, and the first one follows from
$\|\ell(s)\|\le Q^{C''}\|\ell(s_e)\|$, $s\in I$. Finally $\ell_0$ has values in $\mathsf H_{\rm r}$, and on $\mathsf H_{\rm r}$ the functional $c_+(P,\mathsf Q)=\frac12(\langle\eta,P\rangle-\frac i\mu\langle\xi,\mathsf Q\rangle)$ is real. Hence $\vartheta$ is real. Every solution with the prescribed initial direction is a scalar multiple of $\ell_0$, and $a(0)\ne0$ fixes that scalar uniquely by the normalization.
\end{proof}

\subsection{Graph functions}
\begin{lemma}\label{ev:graph}
Let $k>0$, $\kappa=\lambda k$ and $m\ge0$ be the integer order of differentiability. In (i) we may take any compact time interval, with continuous $\lambda>0$ and $B\ge0$, including constant coefficients.
\begin{itemize}
\item[(i)] Let $s_1\in[s_0,0]$, $f(s_1)\in C^m(E)$, $N\in L^1([s_0,0];C^m(E))$ and let $f$ solve $f_s=i\kappa(-U_Bf+G_\kappa*(pf)+N)$. Then $f\in C([s_0,0];C^m(E))$, and for $s\ge s_1$
\begin{align}
|f(s)|_{C^0}&\le|f(s_1)|_{C^0}+\int_{s_1}^s\bigl(C\kappa^\alpha|\phi f|_{L^2(E)}+\kappa|N|_{C^0}\bigr)du,\label{ev:g0}\\
|\partial_yf(s)|_{C^0}&\le|\partial_yf(s_1)|_{C^0}+\int_{s_1}^s\kappa\bigl(C(1+B)|f|_{C^0}+|\partial_yN|_{C^0}\bigr)du\qquad(m\ge1),\label{ev:g1}\\
|f(s)|_{C^m}&\le|f(s_1)|_{C^m}+\int_{s_1}^s\bigl(C\kappa^\alpha|\phi f|_{L^2(E)}+C_m\kappa(1+B)|f|_{C^{m-1}}+\kappa|N|_{C^m}\bigr)du\qquad(m\ge1).\label{ev:gm}
\end{align}
For $s\le s_1$ the same is true with $\int_s^{s_1}$.
\item[(ii)] Let $k\le\frac72$ and $X=\mathcal V_kF$. The graph function $f$ of $X$ satisfies $|f(s_0)|_{C^m}\le Q^{C_m}\|X(s_0)\|$. The same holds for the graph function of $\ell(s_0)$ in Proposition \ref{ev:wave}.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Multiplication by $p$ followed by extension by zero maps $C^m(E)$ boundedly into $C^m(\mathbb R)$, since all derivatives of $p$ vanish at the endpoints. Passing derivatives to $pf$ shows that $f\mapsto i\kappa(-U_Bf+G_\kappa*(pf))$ is bounded on $C^m(E)$ and continuous in $(\kappa,B)$ in operator norm for $\kappa>0$, by Lemma \ref{fr:kernels}(iv). Solve the integral equation in this Banach space. Its absolutely continuous solution maps under \eqref{ev:graphf} to the prescribed energy solution by uniqueness. The derivative $\partial_y^mf$ satisfies
\[
(\partial_y^mf)_s=-i\kappa U_B\,\partial_y^mf-i\kappa\sum_{i<m}\tbinom mi\,\partial_y^{m-i}U_B\,\partial_y^if+i\kappa\,\partial_y^m\bigl(G_\kappa*(pf)\bigr)+i\kappa\,\partial_y^mN ,
\]
and the first term on the right does not change $|\partial_y^mf|$. For $m=0$ use $|G_\kappa*(pf)|\le G_\kappa(0)\int\phi|\phi f|\le C\kappa^{-(1-\alpha)}|\phi f|_{L^2(E)}$. This is \eqref{ev:g0}. For $m\ge1$ use
$\partial_y^m(G_\kappa*(pf))=G_\kappa'*\partial_y^{m-1}(pf)$ and $|G_\kappa'(v)|\le C|v|^{-\alpha}$, see Lemma \ref{fr:kernels}. The singularity is integrable and integration by parts gives no jump at $v=0$ by continuity. Removing the real phase generated by $-\kappa U_B$ with an integrating factor of modulus one gives, for $1\le i\le m$,
\[
|\partial_y^if(s)|_{C^0}\le|\partial_y^if(s_1)|_{C^0}+\int_{s_1}^s\kappa\bigl(C_i(1+B)|f|_{C^{i-1}}+|\partial_y^iN|_{C^0}\bigr)du ,
\]
which is \eqref{ev:g1} for $i=1$. The sum over $1\le i\le m$ and \eqref{ev:g0} give \eqref{ev:gm}. No differentiability can be inferred from continuity alone at $s=s_1$, as the datum $f(s_1,y)=|y-1|$ shows.

The first term in the integrand of \eqref{ev:gm} is needed even for $m=1$. Take $N=0$, $s_1$ in the interior of $J$ and $f(s_1)=(j+i)/\sqrt2$. Write $\kappa=\lambda(s_1)k$. Then $\int_E pf(s_1)=\sqrt2$ and $G_\kappa(v)=g_\alpha\kappa^{\alpha-1}+O(1)$ for $|v|\le3$. Thus uniformly on $E$,
\[
\left.\frac{d}{ds}|f(s,y)|\right|_{s=s_1}
=\operatorname{Re}\bigl(\overline{f(s_1,y)}\,i\sqrt2 g_\alpha\kappa^\alpha\bigr)+O(\kappa)
=g_\alpha\kappa^\alpha+O(\kappa).
\]
At $s_1$ the full $C^1$ norm is $1=|f(s_1,y)|$, so the lower right derivative of that norm is at least this large. The drift contributes zero to the derivative of the modulus, and $B(s_1)\le1$. A bound by $C\kappa$ would fail as $\kappa\downarrow0$.

(ii) If $X(s_0)\neq 0$, then $X(s_0)=y(s_0)\|Y(s_0)\|^{-2}Y(s_0)^\flat$. If $\varpi$ is the graph function of $Y$, then that of $Y^\flat$ is $j\varpi$. So it suffices to show $|\varpi(s_0)|_{C^m}\le Q^{C_m}\|Y(s_0)\|$. By Lemma \ref{fr:smooth}(ii),(iii) $|\varpi(s')|_{C^m}\le C_m\|Y'\|$. By
Lemma \ref{ev:hyp}(a) $\|Y(u)\|\le Q^{C'}\|Y(s)\|$ for $s\le u\le s'$. We have $\kappa\le Q^{C'}$ and $|s_0|\le Q^2$. So \eqref{ev:g0} and \eqref{ev:gm}, integrated backwards from $s'$, give
$|\varpi(s)|_{C^m}\le Q^{C_m}\|Y(s)\|$ for all $s\in[s_0,s']$ by induction on $m$. The function $\ell(s_0)$ is a multiple of $Y(s_0)^\flat$ as well.
\end{proof}

\subsection{Continuous dependence}\label{ev:contsec}
We call $k>0$ exceptional if $k\in\{k_1,\frac72\}$, $\sigma_f(k)=h$, or $\lambda(s_e)k=\kappa_c(B(s_e))$.

\begin{lemma}\label{ev:cont}\leavevmode
\begin{itemize}
\item[(i)] There are only finitely many exceptional $k$, and none of them is an integer.
\item[(ii)] Fix an integer $m\ge0$. Let $(s_0^n,\lambda^n,B^n)$, $n\in\mathbb N$, and $(s_0,\lambda,B)$ satisfy the hypotheses of Section \ref{ev:setting} with the same constants and scales. Suppose $s_0^n\to s_0$ and $\lambda^n\to\lambda$, $B^n\to B$ uniformly on $[-Q^2,0]$ after constant extension to the left. Let $k>0$ be nonexceptional for the limit. Assume $N^n,N$ are strongly measurable with values in $C^m(E)$ on their respective intervals, uniformly bounded there in $L^\infty$, and $N^n(s)\to N(s)$ in $C^m(E)$ for almost every $s\in(s_0,0)$. Then the graph functions of $\mathcal V^n_k(i\lambda^nk\,\iota N^n)$ converge to that of $\mathcal V_k(i\lambda k\,\iota N)$ uniformly in $C^m(E)$ on $[-Q^2,0]$ after constant extension to the left. They are Lipschitz in time with constant $C_k$ independent of $n$ at this fixed frequency, order and scale, for the given uniform source bound. Both conclusions hold also for the graph functions of $\ell^n$ and $\ell$ at $k=1$.
\item[(iii)] For fixed data and integer $m\ge0$, if $k\mapsto N(\cdot,k)$ is strongly measurable with values in $L^1([s_0,0];C^m(E))$, in particular if it is strongly measurable with values in $L^\infty([s_0,0];C^m(E))$, then the graph function of $\mathcal V_k(i\lambda k\,\iota N(\cdot,k))$ is strongly measurable in $k>0$ with values in $C([s_0,0];C^m(E))$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) By \eqref{fr:G} $G_\kappa(v)$ is real analytic in $\kappa>0$, uniformly in $v$. Indeed on a sufficiently small complex disk about each positive $\kappa$ one has $\operatorname{Re}(z^2)\ge\kappa^2/2$, so the defining integral converges there with a common integrable majorant. Thus $K_{\kappa,B_0}D_{\kappa,B_0}$ is real analytic in operator norm. This operator is similar to $H_{\kappa,B_0}$, and hence its simple isolated eigenvalue $-\tau^2$ is real analytic for $0<\kappa<\kappa_c(B_0)$, by the local contour formula for its rank-one spectral projection. The
function $\sigma^2=\kappa^2\tau^2$ is positive on this interval and tends to zero at both ends. So it takes the value $h^2$ only finitely often. The equation $\lambda(s_e)k=\kappa_c(B(s_e))$ has one solution. The integer $k=1$ is not exceptional by Proposition \ref{ev:wave}. If $k\ge2$ is an integer,
then $\lambda(s_e)k\ge\lambda_fk\ge\frac32\kappa_0$, so that $\sigma_f(k)=0$ and $k\in\mathfrak P$ is not on the boundary.

(ii) Fix $k$. By continuity of $\sigma$ and $\kappa_c$ and nonexceptionality, the branch of Definition \ref{ev:sel} is eventually constant, including the choice of $s'$ whenever $Y$ is used. In that case the terminal vectors $(Y')^n$ converge to $Y'$ in $\mathsf H$ by Lemma \ref{fr:rate}(ii) or by continuity of the simple spectral projection in Lemma \ref{fr:D}(iii), with sign fixed by positivity. Their graph functions are bounded in $C^{m+1}(E)$ by Lemma \ref{fr:smooth}(ii),(iii). Compactness in $C^m(E)$ and uniqueness of the continuous representative in \eqref{ev:graphf} therefore give convergence in $C^m(E)$.

Write $A_n(s)$ for the homogeneous graph operator of Lemma \ref{ev:graph}(i) at $(\lambda^n(s)k,B^n(s))$, and $A$ for the limit. The parameters stay in a compact subset of $\{\kappa>0,\ B\ge0\}$. Thus $A_n\to A$ uniformly in operator norm after constant extension. Put $\chi_n(s)=1_{[s_0^n,0]}(s)$ and $\chi(s)=1_{[s_0,0]}(s)$. Then $\chi_nA_n\to \chi A$ in time $L^1$, and with $b_n=i\lambda^n k N^n$, $b=i\lambda k N$, we have $\chi_nb_n\to \chi b$ in $L^1([-Q^2,0];C^m(E))$ by dominated convergence. Here and below multiplying by the indicator means extending the product by zero, regardless of any chosen extension of a source.

For the backward homogeneous problem for the graph $\varpi^n$ of $Y^n$ on $[-Q^2,s']$, use the coefficient $\chi_nA_n$. This gives exactly the constant extension of the solution. Gronwall's inequality and terminal convergence give uniform convergence in $C^m(E)$, since the integral of the operator difference times the bounded limit solution tends to zero. In particular $Y^n(s_0^n)\to Y(s_0)\ne0$, by evaluation of the extensions at $-Q^2$ and uniqueness of homogeneous solutions. Moreover
\[
y^n(s_0^n)=-\int_{-Q^2}^{s'} [Y^n,\chi_n\iota b_n]\,ds\longrightarrow y(s_0)
\]
by the same uniform convergence in $\mathsf H$ and $L^1$ convergence of the sources. The graph of $(Y^n)^\flat$ is $j\varpi^n$, so \eqref{ev:rule} gives convergence of the initial graphs in $C^m(E)$. In the zero initial branch this is immediate.

Now let $f_n$ denote the extended selected graph. It satisfies $f_n'=\chi_n(A_nf_n+b_n)$ almost everywhere, with the initial graph just obtained at $-Q^2$. The same integral comparison gives uniform convergence on the full interval and in particular a common bound on $|f_n|_{C^m}$. Consequently
\[
|f_n(t)-f_n(s)|_{C^m}
\le |t-s|\bigl(\sup_u\|A_n(u)\|\sup_u|f_n(u)|_{C^m}
               +\|\chi_nb_n\|_{L^\infty(C^m)}\bigr)\le C_k|t-s|.
\]
This controls the interval between $s_0^n$ and $s_0$ in either order. For $\ell_0$ of Proposition \ref{ev:wave} apply the same argument at $k=1$ with initial graph $ij\varpi^n(s_0^n)$ and zero source. The terminal coefficients $a^n(0)$ then converge to $a(0)\ne0$, so the normalizing factors converge as well.

(iii) On each open interval between exceptional values the same integral comparison proves joint continuity in $k$ and $N$ with the $L^1$ time norm. The argument uses only $L^1$ convergence of the sources until the Lipschitz estimate. Approximate $N(\cdot,k)$ by simple functions of $k$ in this space. The corresponding graphs are measurable by piecewise continuity for each fixed source, and their limit is strongly measurable since the target space is separable. The finitely many exceptional frequencies are treated individually. For a jointly strongly measurable source whose time slices at almost every $k$ are integrable, the map into time $L^1$ is strongly measurable as well, by Fubini applied to the distances to a countable dense subset.
\end{proof}

\section{One strip in the field of the others}\label{st:sec}

\subsection{Data and statement}\label{st:data}
\emph{Scales.} Let $l$ be large, $L=l^{5/4}$, $Q=\exp((\log L)^2)$, $H=QH_p$ with $1\le H_p\le H\le Q^3$, and $0<T\le L^{40}$. As in Section \ref{ev:setting} let $\mu=L^{-40}$, $\lambda_f=\lambda_f(\mu)$, $h=\lambda_f\mu$, $r_0=L^{-78}$, $r(s)=r_0e^{hs}$,
$S=c_0L/h$, $s_e=-S$, $r_e=r(s_e)$. Let
\[
D=\exp\bigl(\tfrac{\alpha}{100}\sqrt l\bigr),\qquad M_a=Q^{C_M},\qquad d=\frac D{100M_a},\qquad R_b=DQ^{1000},\qquad\varepsilon_*=\exp(-L^{1/15}) .
\]
The profile $\phi,p,b$ is that of Section \ref{fr:sec} with $\varepsilon_0\le\frac1{10}$ small enough for the conclusions there. In particular $\kappa_2\le\lambda_f<\kappa_0$ by Lemma \ref{fr:lambda}, so $0<c\le\lambda_f\le C$ and $\lambda_f\ge\frac34\kappa_0$ for large $L$. $G_d$ and $K_dW=J\nabla(G_d*W)$ are the kernel of Section \ref{nl:s:not} and the corresponding velocity operator, $J\nabla\Psi=(-\partial_Y\Psi,\partial_X\Psi)$. The cut-off function $\varrho$ in the
definition of $G_d$ is fixed once and for all. Constants may depend on it, and this will not be mentioned.

\emph{Exterior flow.} Let $M:[0,T]\to\mathbb R^{2\times2}$ be continuous and trace free, $F'=MF$, $F(0)=\mathrm{Id}$, $g=|Fe_1|$, $R=g(T)$, $e=Fe_1/g$, $e^\perp=Je$, $\chi=e\cdot Me$, $b_*=e\cdot Me^\perp+e^\perp\cdot Me$ and
\[
\mathcal A=\partial_t+(2\chi X+b_*Y)\,\partial_X .
\]
Here and in the ordinary strip assumptions of Section \ref{ou:sec},
$|M|$ is the largest absolute matrix entry. In (H3) use Euclidean lengths
for vector derivatives and take derivatives at faces and corners within
the closed square.
We assume, with constants $0<c_H\le1\le C_H$, $\tau\in(0,1]$, $C_V\ge1$, $c_1\in(0,1]$, $\gamma\in(0,\frac1{16}]$, and with $\tau l^{40}/H_p\le T$:
\begin{itemize}
\item[(H1)] $|M|\le C_HH_p$, $e^{c_Hl}\le R\le e^{C_Hl}$, and $g(u)\le l\,g(t)$ for $0\le u\le t\le T$.
\item[(H2)] For $T-\tau l^{40}/H_p\le t\le T$ we have $c_HH_pl^{-39}\le\chi\le C_HH_pl^{-39}$ and $c_HH_p\le b_*\le C_HH_p$, and $b_0$ is a Lipschitz function on this last interval with $|b_*-b_0|\le2\exp(-l^{1/10})$ everywhere and $|b_0'|\le C_HH_p^2l^{-78}$ almost everywhere.
\item[(H3)] $V_0(t,X,Y)$ is odd in $(X,Y)$, divergence free, continuous in $t$ with values in $C^\infty(\{|X|,|Y|\le2R_b\})$, and $|\partial^\beta V_0|\le D^{-\alpha/2}C_V^{n+1}(n!)^2d^{-n}$, $n=|\beta|$.
\item[(H4)] $\vartheta(t,X,Y)$ is even in $(X,Y)$, supported in $|X|\le2R_b$, $|Y|\le2\gamma$, $|\vartheta|\le e^{-c_1L}$, and $t\mapsto\vartheta(t)$ is continuous with values in $L^1(\mathbb R^2)$. We use $V_1=J\nabla(G*\vartheta)$ for $|Y|>2\gamma$. The support, size and parity conditions on $\vartheta(t)$ hold almost everywhere.
\end{itemize}

\emph{Domains of the fields.} In the residual below, for $|X|\le R_b/2$, evaluate $V_i\cdot\nabla W$ for $3/4\le |Y|\le5/4$ and extend the product by zero elsewhere. Indeed $5/4<2R_b$ and $2\gamma\le1/8$, so both fields are defined in a neighbourhood of this part of the support of $\nabla W$. This gives the same product for any pointwise extension of the fields. In particular it agrees with using the global convolution $(J\nabla G)*\vartheta$ for $V_1$, which exists since $\nabla G$ is locally integrable and $\vartheta$ is bounded with compact support. No derivatives of this field near the support of $\vartheta$ are required.

\emph{Horizontal frequencies.} The frequency measure for $x$ is $\mathfrak m=dk+\sum_{n\in\mathbb Z}\delta_n$ as in Section \ref{nl:s:not}. A Lebesgue density $a(t,k)$ represents the $\mathfrak m$-density $1_{\mathbb R\setminus\mathbb Z}(k)a(t,k)$, defined to be zero at \emph{every} integer. This convention applies after changes of frequency as in \eqref{st:resc}. At the integers the coefficients are exclusively those of the discrete waves and any other atomic terms. For products this follows from \eqref{nl:star}, since every convolution with an absolutely continuous factor is absolutely continuous. The output of a horizontal derivative has zero coefficient at the atom $k=0$. This rule is applied after products and compositions have been formed. It imposes no zero-mode restriction on the fields being composed.

\begin{proposition}\label{st:S}
Let $c_H,C_H,\tau,C_V,c_1,\gamma$ be as above, and let $C_M\ge1$ and $c_0\in(0,\frac1{16}c_1]$ be given. If $l$ is large enough, depending only on $\alpha$, $\phi$ and these constants, then there is a map assigning to each datum as above functions $W:[0,T]\times\mathbb R^2\to[0,1]$, $q^0\in C_c^\infty(\mathbb R^2)$ and $A:[0,T]\to\mathbb R^{2\times2}$ with the following properties. Here $s(t)=-\int_t^T\nu$, $\nu=H(g/R)^\alpha$, and $w>0$ is a given
number. The scales, including $w$, are held fixed when asserting continuity of the map.
\begin{itemize}
\item[(S1)] $W$ is of class $C^1$, even in $(X,Y)$, $W=1$ for $|Y|\le\frac34$, $W=0$ for $|Y|\ge\frac54$, $|\nabla_{X,Y}W|\le Q$, and
\[
\bigl|\mathcal AW+(\nu K_dW+V_0+V_1)\cdot\nabla W\bigr|\le e^{-2M_a}\qquad\text{for }|X|\le\tfrac12R_b .
\]
\item[(S2)] $\int_0^T\sup_{|X|\le\frac12R_b,\,|Y|\le\frac12}|(\nu K_dW)_2|\,dt\le\gamma/8$.
\item[(S3)] $q^0$ is even, $0\le q^0\le1$, $q^0(z)=0$ if $|z_1|\ge R_bw$ or $|z_2|\ge\frac54w$, $q^0=1$ if $|z_1|\le\frac12R_bw$ and $|z_2|\le\frac34w$, and $|q^0(z)-W(0,z/w)|\le e^{-2M_a}$ for $|z_1|\le\frac12R_bw$. For every $m$ there are $C_m$, depending on $\alpha$, $\phi$, $m$ only, and
$l(m)$ such that $w^i|D^iq^0|\le C_i$ for $i\le m$ if $l\ge l(m)$. Moreover $w^i|D^iq^0|\le C_{i,L}$ for all $i$, where $C_{i,L}$ does not depend on the data.
\item[(S4)] $A\in C([0,T];\mathbb R^{2\times2})$ and $A(t)=D_{X,Y}(K_dW)(t,0)$ is trace free. If $s(t)\le s_e$, then $|A-\bigl(\begin{smallmatrix}0&\beta_0\\0&0\end{smallmatrix}\bigr)|\le C_nQ^{-n}$ for every $n$, where $\beta_0=U'(0)>0$. If $s_e\le s(t)\le0$, then
\[
c\le A_{12}\le C,\quad|A_{11}|\le Cr(s)+L^{-400},\quad cr(s)-L^{-400}\le A_{21}\le Cr(s)+L^{-400},\quad|\partial_sA|\le CL^{-78},
\]
where $c,C>0$ depend on $\alpha$ and $\phi$ only.
\item[(S5)] The map $(M,b_0,V_0,\vartheta)\mapsto(q^0,A)\in C_c^\infty(\mathbb R^2)\times C([0,T];\mathbb R^{2\times2})$ is continuous, for the uniform convergence of $M$ and $b_0$, of $V_0$ with all its derivatives, and the convergence of $\vartheta$ in $C([0,T];L^1)$.
\end{itemize}
The numbers $l(m)$ and $C_n$ depend only on $m$, respectively $n$, and on $\alpha,\phi,c_H,C_H,\tau,C_V,c_1,\gamma,C_M,c_0$. They do not depend on the data, nor on $l,H,H_p,T,w$. The numbers $C_{i,L}$ depend only on $i,L,C_M,\alpha,\phi$.
\end{proposition}

\emph{Constants.} In this section $C,c>0$ depend on $\alpha$ and $\phi$ only, except in expressions of the form $Q^C$ and $e^{Cl}$, where $C$ may depend on all the constants in the proposition; the same holds for $C'$. The number $l$ is large in terms of all constants, and in terms of $m$ if an integer $m$ occurs. In particular, for every fixed $C$
\begin{equation}\label{st:eps}
L^C\le Q^{1/100},\qquad Q^C\bigl(D^{-\alpha/4}+d^{-\alpha}+\exp(-l^{1/10})\bigr)\le\varepsilon_*^2,\qquad\varepsilon_*\le Q^{-C},\qquad Q^Ce^{Cl}\le e^{c_0L/100},
\end{equation}
because $\sqrt l=L^{2/5}$, $l^{1/10}=L^{2/25}$ and $l=L^{4/5}$. We put $A_1=2010/\alpha$ and $\rho_0=\frac1{16}\lambda_f$.

\subsection{The time variable, and the level set equation}\label{st:time}
Let
\begin{equation}\label{st:lam}
\lambda(t)=\lambda_fR^2g(t)^{-2},\qquad\nu(t)=H\,(g(t)/R)^\alpha=H(\lambda_f/\lambda)^{\alpha/2},\qquad x=\lambda(t)X .
\end{equation}

\begin{lemma}\label{st:t}\leavevmode
\begin{itemize}
\item[(i)] $\lambda'=-2\chi\lambda$, $\lambda(T)=\lambda_f$, $\lambda(t)\le l^2\lambda(u)$ for $0\le u\le t\le T$, and $e^{-Cl}\le\lambda\le e^{Cl}$.
\item[(ii)] There is exactly one $t_0\in[T-\tau l^{40}/H_p,T]$ with $\lambda(t_0)=Q^{A_1}$. We have $\int_0^{t_0}\nu\,dt\le Q^{-1000}$.
\item[(iii)] $s=-\int_t^T\nu\,dt$ maps $[t_0,T]$ onto an interval $[s_0,0]$, and as functions of $s\in[s_0,0]$ the functions $\lambda$ and $B=b_0/\nu$ satisfy the hypotheses of Section \ref{ev:setting} with $C_\Lambda=2A_1+3$. With $\hat B=b_*/\nu$ we have $|\hat B-B|\le\varepsilon_*^2$ and $\nu^{-1}\le Q^{A_1}$ on $[s_0,0]$, and
$\hat B\le CC_HQ^{-1}$ on $[-2S,0]$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) $g'=\chi g$, and (H1) gives $g(u)\le lg(t)$, in particular $l^{-1}\le g\le lR$. (ii) On the last interval $\chi\ge c_HH_pl^{-39}$. At its left end $\lambda\ge\lambda_f\exp(2c_H\tau l)>Q^{A_1}$, and $\lambda$ is strictly decreasing there. So $t_0$ exists, and
\begin{equation}\label{st:t0}
T-t_0\le(2c_HH_p)^{-1}l^{39}\log(Q^{A_1}/\lambda_f)\le Q^{1/2}/H_p .
\end{equation}
For $t\le t_0$ we have $\lambda(t)\ge l^{-2}Q^{A_1}$, hence $\nu\le C Hl^\alpha Q^{-\alpha A_1/2}\le Q^{-1001}$ since $\alpha A_1/2=1005$ and $H\le Q^3$. This gives (ii) upon integration, as $T\le L^{40}\le Q$. (iii) First $|s_0|\le H(T-t_0)\le Q^2$. As $s_t=\nu>0$, the change of variables is invertible and has a Lipschitz inverse on this compact interval. By (H2), $b_0\ge c_H H_p/2$. We have $\eta:=-\lambda_s/\lambda=2\chi/\nu$ and almost everywhere
\[
B_s=B\Bigl(\frac{b_0'}{b_0\nu}-\frac\alpha2\eta\Bigr),\qquad\Bigl|\frac{b_0'}{b_0\nu}\Bigr|\le\frac{2C_HH_pl^{-78}}{c_H\nu}\le\frac{C_H}{c_H^2}l^{-39}\eta .
\]
So $B_s\le-\frac\alpha4\eta B<0$ for large $l$. Since $\nu\le H$ we have $\eta\ge2c_HQ^{-1}l^{-39}$ and $B\ge\frac12c_HQ^{-1}$, and therefore $-B_s\ge Q^{-3}$. From $\lambda\le Q^{A_1}$ and $\nu^{-1}=H^{-1}(\lambda/\lambda_f)^{\alpha/2}$ we get $\nu^{-1}\le Q^{A_1}$ and $B+\eta\le C' Q^{-1+\alpha A_1/2}\le Q^{A_1}$. Thus $\lambda+B+|\lambda_s|+|B_s|\le Q^{2A_1+3}$. As long as $\lambda\le2\lambda_f$ we have $\eta\le CC_HQ^{-1}$ and
$\hat B,B\le CC_HQ^{-1}$. Integrating $\eta$ backwards from $0$ up to the first doubling of $\lambda$ shows that the doubling takes more than $2S$ units of $s$-time, since $CC_HSQ^{-1}=o(1)$. It must occur before reaching $s_0$, where $\lambda=Q^{A_1}$. Hence $s_0<-2S$ and $|\lambda-\lambda_f|\le CC_HSQ^{-1}$ on $[-2S,0]$, proving ($\Lambda$2). The bound for $\hat B-B$ is \eqref{st:eps}.
\end{proof}

We say that a real function $Z(x,y)$, $x\in\mathbb R$, $y\in E$, is \emph{admissible} if $Z(-x,-y)=-Z(x,y)$ and $|Z|_{(1,1),0}\le\frac1{32}$, for the norms of Section \ref{nl:s:not} with the parameter $\lambda=\lambda(t)$. Then $y\mapsto y+Z(x,y)$ is strictly increasing on $E$ and $|Z|\le\frac1{32}$. The \emph{function with the level sets} $y+Z$ is
\begin{equation}\label{st:W}
W(X,Y)=\int_Ep(y')\,1_{\{Y<y'+Z(\lambda X,y')\}}\,dy',\qquad\text{so that}\quad W(X,y+Z(\lambda X,y))=b(y)\quad(y\in E).
\end{equation}
It is even, $0\le W\le1$, $W=1$ for $|Y|\le.86$ and $W=0$ for $|Y|\ge1.14$. If $Z$ is of class $C^m$, then so is $W$, because all derivatives of $b$ vanish on $\partial E$.

For a locally $C^1$ profile $W$ and finite $d$ we have $J\nabla(G_d*W)=(J\nabla G_d)*W$. Fix $z$ and put $F(q)=G_d(q)W(z-q)$. Both $F$ and its first derivatives off the origin are integrable by compact support of $G_d$ and $|\nabla G_d(q)|\le C|q|^{-1-\alpha}$. Almost every line parallel to either axis misses the origin. On each such line the integral of the corresponding derivative is zero, hence so is the plane integral by Fubini. This transfers the derivative from $W$ to $G_d$. Differentiation on $W$ under the integral uses only a compact neighborhood of $z-\operatorname{supp}G_d$.

\begin{lemma}\label{st:level}
Let $Z(t,x,y)$ be of class $C^1$ and admissible for each $t$, let $\Psi(t,X,Y)$ be continuous with continuous second derivatives in $(X,Y)$ for $\frac34\le|Y|\le\frac54$, and suppose that
\begin{equation}\label{st:lev}
\partial_tZ=\lambda\partial_x\Bigl\{\nu\mathcal D_d(Z)-\tfrac12b_*(y+Z)^2+\Psi\bigl(t,\tfrac x\lambda,y+Z\bigr)\Bigr\}.
\end{equation}
Then $W$ is of class $C^1$ and $\mathcal AW+(\nu K_dW+J\nabla\Psi)\cdot\nabla W=0$, extending $J\nabla\Psi\cdot\nabla W$ by zero off the indicated bands.
\end{lemma}
\begin{proof}
The image of each component of $E$ under $y\mapsto y+Z$ lies strictly inside the corresponding band. Its inverse is $C^1$ up to the endpoints since $1+\partial_y Z\ge31/32$. On these images $W$ equals $b$ composed with the inverse, and in the gaps it is constant. The first derivatives match across the endpoints since $b'=0$ there. Let $x=\lambda X$ and $Y=y+Z(t,x,y)$. By \eqref{st:W} and $\int_Ep=0$, using $G_d\in L^1$ to interchange the integrals, we have
\[
(G_d*W)(X,Y)=\int_{\mathbb R}dr\int_Ep(y')\int_{Y-y'-Z(t,x-\lambda r,y')}^\infty G_d(r,v)\,dv\,dy'=\mathcal D_d(Z)(x,y).
\]
Put $\Psi_*=\nu\,G_d*W+\Psi$. The bracket in \eqref{st:lev} is $-\frac12b_*Y^2+\Psi_*(t,X,Y)$ at $Y=y+Z$, so that \eqref{st:lev} says
$\partial_tZ=-b_*Y\lambda\partial_xZ+\partial_X\Psi_*+\lambda\partial_xZ\,\partial_Y\Psi_*$. Differentiating $W(t,X,y+Z(t,\lambda X,y))=b(y)$ we find $\partial_XW=-\lambda\partial_xZ\,\partial_YW$ and, since $\lambda'X=-2\chi x$, $\partial_tW=-(\partial_tZ-2\chi x\partial_xZ)\partial_YW$. Hence
\[
\mathcal AW+J\nabla\Psi_*\cdot\nabla W=-\partial_YW\bigl(\partial_tZ+b_*Y\lambda\partial_xZ-\lambda\partial_xZ\,\partial_Y\Psi_*-\partial_X\Psi_*\bigr)=0 .\qedhere
\]
\end{proof}

\subsection{The exterior stream functions}\label{st:s:ext}
For $|X|,|Y|\le2R_b$ let
\[
\Psi_0(t,X,Y)=\int_0^1\bigl[X\,V_{0,2}(t,\theta X,\theta Y)-Y\,V_{0,1}(t,\theta X,\theta Y)\bigr]\,d\theta .
\]
This integrates the closed form $V_{0,2}\,dX-V_{0,1}\,dY$ along the straight segment from the origin. Indeed its exterior derivative is $-\operatorname{div}V_0\,dX\wedge dY=0$. Thus $J\nabla\Psi_0=V_0$ and oddness of $V_0$ gives evenness of $\Psi_0$. Let $\varrho_b(X)$ be an
even function with values in $[0,1]$, $\varrho_b=1$ for $|X|\le\frac54R_b$, $\varrho_b=0$ for $|X|\ge\frac74R_b$ and $|\varrho_b^{(n)}|\le C^{n+1}(n!)^2R_b^{-n}$. For $|Y|\le2$ we put $\tilde\Psi=\varrho_b\Psi_0$, extending by zero beyond $|X|=2R_b$. This extension is smooth since $\varrho_b$ already vanishes on a collar of the vertical edges. By (H3) and Leibniz' formula, with $C'\geq1$ depending on $C_V$,
\begin{equation}\label{st:gev}
|\partial^\beta\tilde\Psi|\le C'^{\,n+1}(n!)^2d^{-n}R_bD^{-\alpha/2}\qquad(X\in\mathbb R,\ |Y|\le2,\ n=|\beta|).
\end{equation}
Let $q_*$ be the integer part of $10M_a$, $\Xi=C_\Xi M_a^3/D$ with a constant $C_\Xi$ to be chosen, let $\eta\in C_c^\infty(\mathbb R)$ be even with $0\le\eta\le1$, $\eta=1$ on $[-1,1]$ and $\eta=0$ outside $[-2,2]$, and let $P_\Xi$ be the Fourier multiplier in $X$ with the symbol
$\eta(\xi/\Xi)$. We define
\begin{equation}\label{st:Psisharp}
\Psi_0^\sharp(t,X,Y)=\sum_{q=0}^{q_*}\frac{Y^q}{q!}\,P_\Xi\bigl[\partial_Y^q\tilde\Psi(t,\cdot,0)\bigr](X),\qquad V_0^\sharp=J\nabla\Psi_0^\sharp,\qquad\Psi_1=G*\vartheta .
\end{equation}
For a function $\Psi(t,X,Y)$ we write $\Psi=\int e^{i\xi X}\hat\Psi(t,\xi,Y)\,d\xi$. In the variable $x=\lambda X$ this means
\begin{equation}\label{st:resc}
\Psi(t,x/\lambda,Y)=\int e^{ikx}\,\lambda\hat\Psi(t,\lambda k,Y)\,dk .
\end{equation}
Let $D_\pm$ be the discs of Section \ref{nl:s:N4}.

\begin{lemma}\label{st:ext}\leavevmode
\begin{itemize}
\item[(a)] $\Psi_0^\sharp$ is real and even, and $|V_0-V_0^\sharp|\le e^{-3M_a}$ for $|X|\le R_b$, $|Y|\le\frac32$.
\item[(b)] $\hat\Psi_0^\sharp$ is a polynomial in $Y$ and vanishes for $|\xi|\ge2\Xi$. For complex $Y$ with $|Y|\le2$ we have $|\xi\hat\Psi_0^\sharp|+|\partial_Y\hat\Psi_0^\sharp|\le Q^CR_bD^{-\alpha/2}$. Hence $|\partial^\beta V_0^\sharp|\le C_\beta Q^CD^{-\alpha/2}$ for $X\in\mathbb R$, $|Y|\le\frac32$, and
the function $\psi_0(k)=\sup_{0\le t\le T}\sup_{|Y|\le2}\lambda\,\bigl(|\xi\hat\Psi_0^\sharp|+|\partial_Y\hat\Psi_0^\sharp|\bigr)(t,\lambda k,Y)$ satisfies $\int\psi_0\,dk\le Q^CD^{-\alpha/2}$.
\item[(c)] $\Psi_1$ is real and even. The function $\hat\Psi_1(t,\xi,\cdot)$, $\xi\ne0$, is holomorphic in a neighbourhood of $D_+\cup D_-\cup\{Y\in\mathbb R:\frac12\le|Y|\le\frac32\}$, and on this set
$|\partial_Y^i\hat\Psi_1|\le C_i|\xi|^{-(1-\alpha)}e^{-|\xi|/8}R_be^{-c_1L}$. Hence $|\partial^\beta\Psi_1|\le C_\beta R_be^{-c_1L}$ for $X\in\mathbb R$, $\frac12\le|Y|\le\frac32$, and the function
\[
\psi_1(k)=\sup_{t_0\le t\le T}\ \sup_{Y\in D_+\cup D_-}\nu^{-1}\lambda\,(1+\lambda|k|)^2e^{\rho_0|k|}\bigl(|\hat\Psi_1|+|\partial_Y\hat\Psi_1|\bigr)(t,\lambda k,Y)\quad\text{satisfies}\quad\int\psi_1\,dk\le e^{-c_1L/2}.
\]
\end{itemize}
\end{lemma}
\begin{proof}
(a) The first statement is clear, because $\partial_Y^q\tilde\Psi(t,\cdot,0)$ has the parity of $q$. Since $J\nabla\tilde\Psi=V_0$ for $|X|\le R_b$, it is enough to show $|\nabla(\tilde\Psi-\Psi_0^\sharp)|\le e^{-3M_a}$ for $|Y|\le\frac32$. Let first $\Psi_0^\sharp$ be replaced by the
Taylor polynomial $\sum_{q\le q_*}\partial_Y^q\tilde\Psi(t,X,0)Y^q/q!$. Write $N=q_*$. Horizontal differentiation gives the Taylor polynomial of degree $N$ of $\partial_X\tilde\Psi$, whereas vertical differentiation gives that of degree $N-1$ of $\partial_Y\tilde\Psi$. Thus the respective remainder orders are $n=N+1$ and $n=N$. Set $C_\Xi=e^2\,4\cdot10^4 C'$. For large $l$,
\[
 4C'N^2/d\le e^{-2}\Xi\le e^{-2},\qquad N\ge 9(M_a+1).
\]
In both cases $n+1\le2N$. By \eqref{st:gev}, $((n+1)!)^2\le(2N)^{2(n+1)}$ and $|Y|^n/n!\le e^2$, each component error is bounded by
\[
 e^2 C' R_bD^{-\alpha/2}(4C'N^2/d)^{n+1}
 \le e^2 C' R_bD^{-\alpha/2}e^{-2N}\le e^{-4M_a},
\]
where $R_b\le e^{M_a/2}$. Next let $g_q=\partial_Y^q\tilde\Psi(t,\cdot,0)$, $q\le q_*$. This function vanishes for $|X|\ge2R_b$. We integrate by parts $q_*$ times and get from \eqref{st:gev} and $(q+q_*)!\le(2q_*)^{q+q_*}$
\[
|\hat g_q(\xi)|\le 2R_b|\xi|^{-q_*}\sup|\partial_X^{q_*}g_q|\le 2C'R_b^2\Bigl(\frac{4C'q_*^2}d\Bigr)^q\Bigl(\frac{4C'q_*^2}{d\,|\xi|}\Bigr)^{q_*} .
\]
Here $4C'q_*^2\le d$, and $4C'q_*^2/(d\Xi)\le4\cdot10^4C'/C_\Xi\le e^{-2}$ by our choice of $C_\Xi$. Therefore $\int_{|\xi|\ge\Xi}(1+|\xi|)|\hat g_q|\,d\xi\le CC'R_b^2e^{-2q_*}\le e^{-5M_a}$, and the gradient of $\sum_{q\le q_*}\frac{Y^q}{q!}(1-P_\Xi)g_q$ is at most $Ce^{-5M_a}$ for $|Y|\le\frac32$.

(b) By \eqref{st:gev} we have
\[
|\xi\hat g_q(\xi)|\le2R_b\sup|g_q'|\le2R_b^2D^{-\alpha/2}C'^{\,q+2}((q+1)!)^2d^{-q-1},\qquad|\hat g_q(\xi)|\le2R_b^2D^{-\alpha/2}C'^{\,q+1}(q!)^2d^{-q}.
\]
Multiply the first bound by $2^q/q!$ and the second one, for $q\ge1$, by $2^{q-1}/(q-1)!$, and sum over $q\le q_*$. Since $q_*/d\le Q^CD^{-1}$, both
sums are at most $C''R_b^2D^{-\alpha/2}d^{-1}$, where $R_b/d=100M_aQ^{1000}$. The bounds for $V_0^\sharp$ follow by integration over $|\xi|\le2\Xi\le1$ and by Cauchy's inequality, because $\Xi R_b=C_\Xi M_a^3Q^{1000}$. By Lemma \ref{st:t}(i)
\[
\psi_0(k)\le Q^CR_bD^{-\alpha/2}\,\min\{e^{Cl},2\Xi/|k|\}\quad\text{for }|k|\le2\Xi e^{Cl},\qquad\psi_0(k)=0\quad\text{for the other }k,
\]
and the integral of the minimum over this interval is at most $C'l\,\Xi$ by splitting at $2\Xi e^{-Cl}$. The factor $R_b\Xi$ is a fixed constant times a power of $Q$.

(c) In the $dk$ estimates the density of the potential at frequency zero may be assigned the value zero. For $1/2\le |Y|\le3/2$ the vertical separation from the support of $\vartheta$ is at least $3/8$. Write $G(z)=c\int_0^\infty\tau^{\alpha/2-1}e^{-\tau|z|^2}d\tau$ and $e^{-\tau X^2}=\int e^{i\xi X}(4\pi\tau)^{-1/2}e^{-\xi^2/(4\tau)}d\xi$. For real $Y$ in these bands, absolute integration in $\xi$ first gives a bound
$C\|\vartheta(t)\|_{L^1}\int_0^\infty\tau^{\alpha/2-1}e^{-\tau(3/8)^2}\,d\tau<\infty$
for the full integral. Thus Fubini gives the density, for $\xi\ne0$,
\[
\hat\Psi_1(t,\xi,Y)=c\int_0^\infty\tau^{\frac{\alpha-3}2}e^{-\frac{\xi^2}{4\tau}}\iint e^{-i\xi X'-\tau(Y-Y')^2}\vartheta(t,X',Y')\,dX'dY'\,d\tau ,
\]
which we continue to complex $Y$ as follows. Let $|Y'|\le2\gamma\le\frac18$. If $|Y\mp1|\le\frac3{10}$, set $a=1\mp Y'\ge7/8$ and $u=\pm\operatorname{Re}Y-1$. Then
$\operatorname{Re}\bigl((Y-Y')^2\bigr)\ge a^2+2au+2u^2-.09\ge(7/8-.3)^2>.33$, since the quadratic is increasing for $u\ge-.3$. If $|Y-Y_0|\le\frac1{20}$ for a real number $Y_0$ with $\frac12\le|Y_0|\le\frac32$, then $\operatorname{Re}\bigl((Y-Y')^2\bigr)\ge(\frac38-\frac1{20})^2-\frac1{400}\ge\frac1{10}$. In both cases
\[
\Bigl|e^{-\frac{\xi^2}{4\tau}-\tau(Y-Y')^2}\Bigr|\le e^{-\frac{\xi^2}{8\tau}}\exp\Bigl(-\tfrac12\Bigl(\frac{\xi^2}{4\tau}+\frac\tau{10}\Bigr)\Bigr)\le e^{-\frac{\xi^2}{8\tau}}e^{-|\xi|/8}.
\]
Since $\iint|\vartheta|\le CR_be^{-c_1L}$ and $\int_0^\infty\tau^{(\alpha-3)/2}e^{-\xi^2/(8\tau)}d\tau=C|\xi|^{-(1-\alpha)}$, this justifies the formula and proves the bound for $i=0$. For $i\ge1$ use Cauchy's inequality on discs of radius $\frac1{20}$. These majorants are integrable in $\xi$ even with any fixed nonnegative power of $|\xi|$. At fixed $\xi\ne0$ the integral depends continuously on $t$ in the supremum norm on these sets by (H4), since the same estimate for a difference holds with $\|\vartheta(t)\|_{L^1}$ replaced by $\|\vartheta(t)-\vartheta(u)\|_{L^1}$. Continuity also holds jointly with $\xi$ away from zero by domination on compact frequency intervals. On $[t_0,T]$ we have $\lambda_f\le\lambda\le Q^{A_1}$, $\nu^{-1}\le Q^{A_1}$ and
$\rho_0|k|\le\frac1{16}\lambda|k|$. Hence $\psi_1(k)\le Q^CR_be^{-c_1L}|k|^{-(1-\alpha)}e^{-\lambda_f|k|/32}$ for $k\ne0$, and the last claim follows from $Q^CR_b\le e^{\sqrt L}$.
\end{proof}

\subsection{The slow part}\label{st:s:slow}
We solve the level set equation with the exterior stream function $\Psi_0^\sharp$ on the whole interval $[0,T]$, starting from the exact shear flow. Let $\bar\lambda(t)=\min_{0\le u\le t}\lambda(u)$. By Lemma \ref{st:t}(i) $\bar\lambda\le\lambda\le l^2\bar\lambda$. Let $C_3=3C_M+1$,
$\rho_b(t)=Q^{-C_3}D\bar\lambda(t)$ and
\[
w_b(t,k)=(1+\bar\lambda(t)|k|)\,\exp\bigl((2-t/T)\rho_b(t)|k|\bigr),\qquad\|f\|_{b,m}=\int_{\mathbb R}\sup_{0\le t\le T}w_b(t,k)\,|\hat f(t,k)|_{C^m(E)}\,dk
\]
for functions $f(t,x,y)=\int e^{ikx}\hat f(t,k,y)dk$. We use the space in which $w_b\hat f\in L^1(dk;C([0,T];C^m(E)))$. It is complete by multiplication by $w_b$ and uniqueness of the Fourier transform of finite measures. In particular $\hat f(\cdot,k)$ is continuous for almost every $k$, and the symmetry and initial conditions below cut out a closed real subspace. The function $w_b$ is submultiplicative in $k$ and nonincreasing in $t$. Since the running minimum of a Lipschitz function is Lipschitz with the same bound, $\rho_b$ is Lipschitz and nonincreasing. Almost everywhere $-\frac d{dt}((2-t/T)\rho_b)\ge\rho_b/T$, and therefore
\begin{equation}\label{st:wb}
w_b(t,k)\le w_b(u,k)\exp\Bigl(-\frac{|k|}T\int_u^t\rho_b\,dt'\Bigr)\qquad(0\le u\le t\le T).
\end{equation}

\begin{lemma}\label{st:slow}
For every $m\ge1$ and $l\ge l(m)$ there is exactly one real function $f_b$ with $\|f_b\|_{b,m}\le\varepsilon_*^3$, $f_b(t,-x,-y)=-f_b(t,x,y)$, $f_b(0,\cdot)=0$ and
\begin{equation}\label{st:slowe}
\partial_tf=\lambda\partial_x\Bigl\{\nu\mathcal D_d(f)-\tfrac12b_*(y+f)^2+\Psi_0^\sharp\bigl(t,\tfrac x\lambda,y+f\bigr)\Bigr\}\qquad(0\le t\le T).
\end{equation}
It does not depend on $m$. Moreover:
\begin{itemize}
\item[(i)] $\displaystyle\int\sup_{t_0\le t\le T}(1+\lambda|k|)^2e^{\rho_0|k|}|\hat f_b(t,k)|_{C^m(E)}\,dk\le\varepsilon_*^3$.
\item[(ii)] $f_b(t)$ is admissible. The function $W_b$ with the level sets $y+f_b$ is of class $C^1$, it satisfies $W_b(0,X,Y)=b(Y)$,
$\mathcal AW_b+(\nu K_dW_b+V_0^\sharp)\cdot\nabla W_b=0$ on $[0,T]\times\mathbb R^2$, and $|\partial_X^i\partial_Y^j(W_b-b)|\le\varepsilon_*^2$ for $i+j\le m$.
\end{itemize}
\end{lemma}
\begin{proof}
In this proof $C$ may depend on all the constants of Proposition \ref{st:S}, and $l$ is large depending on $m$. For a function $g(t,x,y)$ let $Ig(t)=\int_0^t\lambda\partial_xg\,du$. We have
\[
\lambda|k|\le l^2\bar\lambda|k|=l^2Q^{C_3}D^{-1}\rho_b|k|,\qquad\int_0^t\rho_b(u)|k|\exp\Bigl(-\frac{|k|}T\int_u^t\rho_b\,dt'\Bigr)du\le T .
\]
So \eqref{st:wb} gives
\begin{equation}\label{st:duh}
\|Ig\|_{b,m}\le Q^CD^{-1}\|g\|_{b,m},\qquad\Bigl\|\int_0^tg\,du\Bigr\|_{b,m}\le T\|g\|_{b,m}.
\end{equation}
We write \eqref{st:slowe} as $f=\mathcal K_bf$, where with $\mathcal Q_d(f)=\sum_{n\ge2}\mathcal D_n(f,\dots,f)$, see Proposition \ref{nl:N0},
\begin{align*}
\mathcal K_bf={}&I\bigl(\nu\mathcal D_d'(0)f-b_*yf\bigr)+I\Bigl(\nu\mathcal Q_d(f)-\tfrac12b_*f^2+f\int_0^1(\partial_Y\Psi_0^\sharp)\bigl(t,\tfrac x\lambda,y+\theta f\bigr)d\theta\Bigr)+\int_0^t(\partial_X\Psi_0^\sharp)\bigl(u,\tfrac x{\lambda(u)},y\bigr)du .
\end{align*}
Here $\nu\le l^\alpha H\le Q^4$ and $|b_*|\le Q^4$. The terms omitted inside $I$ are independent of $x$. Every remaining term has a Lebesgue density. Indeed the products and the multilinear terms are convolutions or integrals over sums of frequencies with at least one Lebesgue variable, as in Lemma \ref{nl:push}. The single-frequency multipliers preserve this property. The densities in the right-hand side before integration are continuous in time for almost every frequency by Remark \ref{nl:param} and the continuity of the data in (H1)--(H3). The estimates below give summable time-uniform majorants also for the series, so the map acts in the specified space.

\emph{Linear terms.} By \eqref{nl:symbol} and Lemma \ref{nl:Gk} we have $|(\mathcal D_d'(0)f)^\wedge(k)|_{C^m}\le C_m(1+|\kappa|^{-(1-\alpha)})|\hat f(k)|_{C^m}$ with $\kappa=\lambda k\ne0$. To bound derivatives of the convolution one transfers them to $p\hat f$ extended by zero, using flatness of $p$ at $\partial E$. We apply the estimate only after multiplication by $\kappa$. Indeed $|\kappa|^\alpha\le D^{-\alpha/2}+D^{(1-\alpha)/2}|\kappa|$. With \eqref{st:duh} the first term of $\mathcal K_bf$ is at most
$C_mQ^C\bigl(TD^{-\alpha/2}+D^{-1}D^{(1-\alpha)/2}\bigr)\|f\|_{b,m}\le C_mQ^CD^{-\alpha/2}\|f\|_{b,m}$.

For a continuous splitting denote the symbol of $\nu\mathcal D_d'(0)-b_*y$ by $M(\kappa)$, suppressing time, and let $r=D^{-1/2}$. Write
\[
 i\kappa M(\kappa)=\frac{i\kappa r}{r+|\kappa|}M(\kappa)
     + i\kappa\left[\frac{|\kappa|}{r+|\kappa|}M(\kappa)\right].
\]
For $|\kappa|\le r$ the first term is bounded by $C_mQ^C r^\alpha$ and the bracket by $C_mQ^C r^{\alpha-1}$. For $|\kappa|>r$ use $1+|\kappa|^{\alpha-1}\le 2r^{\alpha-1}$ for the same bounds. At fixed finite $d$ the symbol is continuous through zero by dominated convergence. Apply the ordinary integral and $I$ in \eqref{st:duh}, respectively.

\emph{Quadratic terms.} Let $\|f\|_{b,m}\le\varepsilon_*^3$. Since $1+\lambda|k|\le l^2(1+\bar\lambda|k|)$, the function $\ell_m(f)$ of Section \ref{nl:s:not} satisfies $\int\sup_te^{(2-t/T)\rho_b|k|}\ell_m(f)\,dk\le l^2\|f\|_{b,m}\le\frac1{64}$. By Lemma \ref{nl:tame}, \eqref{nl:weight} and Remark
\ref{nl:param} we obtain, writing the difference as a telescoping sum,
\[
\|\mathcal Q_d(f_1)-\mathcal Q_d(f_2)\|_{b,m}\le C_ml^4\bigl(\|f_1\|_{b,m}+\|f_2\|_{b,m}\bigr)\|f_1-f_2\|_{b,m}.
\]
Here one puts the weight on the input frequencies at the same time before taking each supremum. For each term of degree $n$ use $\ell_m$ for both the difference and one other input and bound the other $n-2$ factors, including the exponential weights, by $l^2\varepsilon_*^3\le 1/64$ in the integrated supremum norm. The number of choices in Lemma \ref{nl:tame} and in telescoping is polynomial in $n$ for fixed $m$. This gives a convergent sum with the factor $l^4$ from the two retained inputs. The same estimate is true for $f^2$, by the product rule in $C^m(E)$ and submultiplicativity of $w_b$. The function $P_q(t,x,y)=(\partial_Y^{q+1}\Psi_0^\sharp)(t,x/\lambda,y)$ has by \eqref{st:resc} the transform $\lambda\,\partial_Y^{q+1}\hat\Psi_0^\sharp(t,\lambda k,y)$, which vanishes for $\lambda|k|\ge2\Xi$. For $\lambda|k|\le2\Xi$ we have
$w_b\le2\exp(4Q^{-C_3}D\Xi)\le C$, since $D\Xi=C_\Xi Q^{3C_M}$. By Lemma \ref{st:ext}(b) and Cauchy's inequality on discs of radius $\frac34$ we get $\|P_q\|_{b,m}\le C_m(q+m)!\,(\frac43)^qQ^CD^{-\alpha/2}$. Hence the function
$f\int_0^1\sum_q\frac{\theta^q}{q!}f^qP_q\,d\theta$ is Lipschitz continuous on the ball with the constant $C_mQ^CD^{-\alpha/2}$, and the last term of $\mathcal K_bf$ is at most $C_mQ^CD^{-\alpha/2}$, again by Lemma \ref{st:ext}(b) and \eqref{st:duh}.

Altogether $\mathcal K_b$ is a contraction of the ball $\|f\|_{b,m}\le\varepsilon_*^3$ with the constant $\frac12$, because $C_mQ^CD^{-\alpha/2}\le\frac14\varepsilon_*^3$ by squaring the $D^{-\alpha/4}$ bound in \eqref{st:eps}. It preserves the real functions with $f(-x,-y)=-f(x,y)$, since for these all the functions in the brackets $I(\cdot)$ are even up to functions of $y$ and
$t$; for $\mathcal D_d$ see Step 1 of the proof of Proposition \ref{nl:N6}. The ball for $m$ is contained in the ball for $m=1$, so the fixed point is independent of $m$ whenever both bounds apply.

(i) For $t\ge t_0$ we have $\rho_b\ge Q^{-C_3}l^{-2}D\lambda\ge2\lambda+\rho_0$ and $(1+\lambda|k|)^2e^{\rho_0|k|}\le e^{(2\lambda+\rho_0)|k|}\le w_b$.

(ii) Since $\lambda/\rho_b\le l^2Q^{C_3}/D\le1$ throughout $[0,T]$, we have $\lambda|k|\le\rho_b|k|\le e^{\rho_b|k|}$. Thus the transform of the right-hand side of \eqref{st:slowe} is dominated by an integrable function of $k$, so $f_b$ is of class $C^1$ and \eqref{st:slowe} holds pointwise by dominated convergence in the inverse transform. Conversely a pointwise solution in this ball satisfies the fixed point equation by integration in time using the same majorants, giving the asserted uniqueness. The norm $|f_b(t)|_{(1,1),0}$ is at most $l^2\varepsilon_*^3$.
Lemma \ref{st:level}, with $\Psi=\Psi_0^\sharp$, yields the equation for $W_b$. For $i+j\le m$ we have
$|\partial_X^i\partial_y^j[f_b(t,\lambda X,y)]|\le\int(\lambda|k|)^i|\hat f_b|_{C^m}dk\le m!\,\varepsilon_*^3$, because $(\lambda|k|)^i\le(\rho_b|k|)^i\le i!\,w_b$. We extend $f_b(t,\lambda X,\cdot)$ from $E$ to $\mathbb R$ by a bounded linear extension operator $C^m(E)\to C^m_b(\mathbb R)$. Then
$y\mapsto y+f_b(t,\lambda X,y)$ is a diffeomorphism of $\mathbb R$, and $W_b(t,X,\cdot)=b\circ\eta(X,\cdot)$, where $\eta(X,\cdot)$ is its inverse. The derivatives of order $\le m$ of $\eta(X,Y)-Y$ with respect to $(X,Y)$ are at most $C_m\varepsilon_*^3$, and
$W_b-b=(\eta-Y)\int_0^1b'(Y+\theta(\eta-Y))\,d\theta$.
\end{proof}

\subsection{The wave}\label{st:s:wave}
From now on, until Section \ref{st:s:early}, we consider the time interval $[t_0,T]$ and use the variable $s\in[s_0,0]$. The operators $\mathcal D^f{}'(0)$ and $\mathcal Q^f=\sum_{n\ge2}\mathcal D_n$ are formed with $\lambda=\lambda_f$ and $d=\infty$, and $\mathcal D'(0)$ with $\lambda=\lambda(s)$ and $d=\infty$. In this subsection the wave coefficients are atoms, distinct from the density of $f_b$.
Let $e_+$ be the function of Proposition \ref{ev:wave}. The hypotheses (H1)--(H3) of Section \ref{nl:s:wave} are satisfied: $\mathcal L_k$ corresponds to $\mathcal A_{\lambda_fk,0}$ under \eqref{ev:graphf}, $h$ is a simple eigenvalue of $\mathcal A_{\lambda_f,0}$ by Lemma \ref{fr:spec}(i), and (H2), (H3) are Lemma
\ref{fr:res}(ii),(iii), since $\lambda_fk\ge\frac32\kappa_0$ for $k\ge2$ and negative frequencies follow by conjugation. In (H2) use $\delta=\min(1,\kappa_0/2)$ in Lemma \ref{fr:res}(ii). The identification \eqref{ev:graphf} is between weighted equivalence classes and the energy space, with the same fixed norm factor on both sides of a resolvent estimate. The eigenvector has a smooth representative by Lemma \ref{fr:smooth}. Also $e_+$ satisfies \eqref{nl:Se}. Let $Z_1=-(e_+e^{ix}+\overline{e_+}e^{-ix})$ and $Z_n$, $n\ge2$, be the functions of Proposition \ref{nl:N6}, and let
\[
\ell(s,x,y)=\hat\ell(s,y)e^{ix}+\overline{\hat\ell(s,y)}e^{-ix},\qquad\zeta_2(s,x,y)=\sum_{n\ge2}r(s)^nZ_n(x,y),
\]
where $\hat\ell(s,\cdot)$ is the graph function of the solution $\ell(s)$ of Proposition \ref{ev:wave}, for the functions $\lambda$, $B$ of Lemma \ref{st:t}(iii).

\begin{lemma}\label{st:wave}\leavevmode
\begin{itemize}
\item[(i)] $\partial_s\ell=\lambda\partial_x\{\mathcal D'(0)\ell-By\ell\}$. There is a constant $C_5$ with $|\hat\ell|_{C^1(E)}\le Q^{C_5}r_e$ on $I$ and $|\hat\ell+r\,e_+|_{C^1(E)}\le Q^{-1/5}r+Q^{C_5}r_e$ on $J$.
\item[(ii)] $\partial_s\zeta_2=\lambda_f\partial_x\{\mathcal D^f{}'(0)\zeta_2+\mathcal Q^f(rZ_1+\zeta_2)\}$ and $\displaystyle\int(1+|k|)^2e^{\rho_0|k|}\sup_{s_0\le s\le0}r(s)^{-2}|\hat\zeta_2(s,k)|_{C^2(E)}\,d\mathfrak m(k)\le CL^2$.
\item[(iii)] $\ell$ and $\zeta_2$ are real and change their sign under $(x,y)\mapsto(-x,-y)$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) The equation is \eqref{ev:eq} with $F=0$, compare \eqref{nl:symbol}. On $I$ we use Lemma \ref{ev:graph}(ii) for $|\hat\ell(s_0)|_{C^1}\le Q^C\|\ell(s_0)\|$, and then \eqref{ev:g0}, \eqref{ev:g1} and \eqref{ev:ell}, where $|s_0|\le Q^2$ and $\lambda+B\le Q^{C_\Lambda}$. On $J$ let
$g=\hat\ell+r\,e_+$. This is the graph function of $\ell(s)-rX_1$, so $|\phi g|_{L^2}\le2Q^{-1/4}r$ by \eqref{ev:ell}. As $he_+=i\lambda_f(-Ue_++G_{\lambda_f}*(pe_+))$, we have $g_s=i\lambda(-U_Bg+G_\lambda*(pg)+N)$ with
\[
\lambda N=r\,\lambda_f\bigl(-Ue_++G_{\lambda_f}*(pe_+)\bigr)-r\,\lambda\bigl(-U_Be_++G_\lambda*(pe_+)\bigr),\qquad|N|_{C^1}\le CQ^{-1/2}r ,
\]
by ($\Lambda$2), Lemma \ref{fr:kernels}(iv) and the smoothness of $e_+$. Now \eqref{ev:g0} and \eqref{ev:g1}, applied on $[s_e,s]$ one after the other, and $\int_{s_e}^sr\,du\le h^{-1}r(s)$ give the claim. More explicitly the two integrations cost at most $C(1+S)^2$ multiplying $Q^{-1/4}r(s)$ and the initial error at $s_e$. Since $(1+S)^2=o(Q^{1/20})$, the first term fits into $Q^{-1/5}r(s)$ and a fixed increase in $C_5$ covers the second.

(ii) $Z=rZ_1+\zeta_2$ solves $Z_s=\lambda_f\partial_x\mathcal D(Z)$ by Proposition \ref{nl:N6}(c), and $rZ_1$ solves the linear equation. Since $r(s)\le r_0$ we have $r(s)^{-2}|\hat\zeta_2(s,k)|_{C^2}\le\sum_{n\ge2}r_0^{n-2}|\hat Z_n(k)|_{C^2}$ for all $s$, so the supremum in $s$ is controlled before summing the frequencies. The right-hand side vanishes at $k=0$ by Proposition \ref{nl:N6}(a). Since $2e^{\rho_0}r_0/\mu=O(L^{-38})$, estimate \eqref{nl:N6c} applies with $r=r_0$, $a=m=2$. By $(1+|k|)^2\le C(1+\lambda_f|k|)^2$ and Tonelli's theorem the desired integral is at most $C(1+\mu^{-2}r_0)\le CL^2$. (iii) follows from $\ell(s)\in\mathsf H_{\rm r}$, see Section \ref{ev:select}, and from Proposition
\ref{nl:N6}(a).
\end{proof}

\subsection{The equation for the remainder}\label{st:s:rem}
We look for a solution $Z=Z_0+z$, $Z_0=f_b+\ell+\zeta_2$, of \eqref{st:lev} on $[t_0,T]$ with $\Psi=\Psi^\sharp:=\Psi_0^\sharp+\Psi_1$. As $\partial_t=\nu\partial_s$, equation \eqref{st:lev} is
$\partial_sZ=\lambda\partial_x\{\mathcal D_d(Z)-\frac12\hat B(y+Z)^2+\nu^{-1}\Psi^\sharp(t,x/\lambda,y+Z)\}$. We work in the small ball specified below and impose $\hat z(s,0)=0$ at the atom of $\mathfrak m$. By \eqref{st:slowe} and Lemma \ref{st:wave} we obtain
\begin{equation}\label{st:zeq}
\partial_sz=\lambda\partial_x\bigl\{\mathcal D'(0)z-Byz+N(z)\bigr\},
\end{equation}
\begin{align}
N(z)={}&\mathcal D_d(Z_0+z)-\mathcal D_d(f_b)-\mathcal D'(0)(\ell+z)+By(\ell+z)-\tfrac12\hat B\bigl[(y+Z_0+z)^2-(y+f_b)^2\bigr]\notag\\
&+\nu^{-1}\bigl[\Psi^\sharp(t,\tfrac x\lambda,y+Z_0+z)-\Psi_0^\sharp(t,\tfrac x\lambda,y+f_b)\bigr]-\frac{\lambda_f}\lambda\bigl[\mathcal D^f{}'(0)\zeta_2+\mathcal Q^f(rZ_1+\zeta_2)\bigr].\label{st:N}
\end{align}
We take the nonzero output coefficients in \eqref{st:N} after forming all products and compositions. A density against $dk$ is represented against $\mathfrak m$ by setting its values at all integers to zero. The integer wave coefficients are added separately. The condition at the atom imposes no decay as $k\to0$ through nonintegers, so we read the formulas at each nonzero frequency separately. That is, $\mathcal D'(0)z$ is the family of the functions \eqref{nl:symbol}, and $N(z)$ is given by its transform $\hat N(z)(s,k,\cdot)$, $k\ne0$. By Proposition
\ref{nl:N5}(b) the only part of $\hat N(z)$ which is possibly not integrable near $k=0$ is the scalar $(\gamma_d(\kappa)-\gamma(\kappa))\langle p,\hat z(k)\rangle$, $\kappa=\lambda k$. After multiplication by $\kappa$ it is integrable, since $|\kappa||\gamma_d(\kappa)-\gamma(\kappa)|\le Cd^{-\alpha}$ by
\eqref{nl:gdiff}. So $\lambda\partial_x\mathcal D'(0)z$ and $\lambda\partial_xN(z)$ are the functions with the transforms $i\lambda k(\mathcal D'(0)z)^\wedge(k)$ and $i\lambda k\hat N(z)(k)$ for $k\neq0$, and $0$ for $k=0$. In \eqref{st:zeq} the two terms with $\mathcal D'(0)z$ cancel for every $k\ne0$. After
that $z$ occurs only in $\mathcal D_d(Z_0+z)$, where $d<\infty$, in products and in compositions with $\Psi^\sharp$, and all these are functions of $x$. At the zero atom $\partial_s\hat z=0$ and the derivative on the right is zero. The background $f_b$ has an absolutely continuous spectral measure, and $\ell,\zeta_2$ have zero constant coefficient by construction. Thus \eqref{st:zeq} recovers \eqref{st:lev} in the chosen zero-mode class. We never evaluate $\gamma(0)$.

By \eqref{ev:F} the function $\hat z(\cdot,k)$ has to be, for $\mathfrak m$-almost every $k\ne0$, the graph function of a solution of \eqref{ev:eq} with $F=i\lambda k\,\iota\hat N(z)(k)$. We select the solution $\mathcal V_kF$ of Definition \ref{ev:sel}, so that we have to solve the fixed point equation
\begin{equation}\label{st:fix}
z=\mathcal K(z),\qquad\mathcal K(z)^\wedge(\cdot,k)=\text{graph function of }\mathcal V_k\bigl(i\lambda k\,\iota\hat N(z)(k)\bigr)\quad(k\ne0),\qquad\mathcal K(z)^\wedge(\cdot,0)=0 .
\end{equation}

\emph{Weights.} Let $\omega_e=Q^{C_6}r_e$ and let $\rho:[-Q^2,0]\to[\frac12\rho_0,\rho_0]$ be the decreasing function which is affine on $[-Q^2,s_e]$ and on $J$, with $\rho(-Q^2)=\rho_0$ and with the slope $-\rho_0/(4Q^2)$ on the first interval and $-\rho_0/(4S)$ on $J$. For $i=0,1$ let
\[
\begin{aligned}
&\mathsf w(s)=\omega_e,&&\Lambda_i(s)=Q^{(1+i)C_7}&&\text{for }s<s_e,\\
&\mathsf w(s)=r(s)+\omega_e,&&\Lambda_i(s)=\mu^{-3-2i}+Q^{(1+i)C_7}r_e/r(s)&&\text{for }s\in J,
\end{aligned}
\qquad\qquad\mathsf w_2=\mathsf w^2+\varepsilon_*^{1/2}\mathsf w .
\]
At the common endpoint $s_e$ we use the $J$ values. They are between the left limits and twice the left limits, so the estimates on $I$ include this endpoint up to an absolute factor. We choose first $C_6\ge\max\{C_*+1,\,C_5+C_\Lambda+2\}$ and then $C_7\ge\max\{C_{10}+C_6+1,\,\frac12(C_{11}+C_6+1)\}$, where $C_*$ and $C_5$ are the constants of Proposition \ref{ev:E} and Lemma \ref{st:wave}, and $C_{10},C_{11}\ge0$ are constants which occur in the
proof of Lemma \ref{st:lin} below and which depend neither on $C_6$ nor on $C_7$. Since $Q^Cr_e\le e^{-c_0L/2}\le\varepsilon_*^2$, we have on $J$
\begin{gather}
r^{-1}\mathsf w_2\le4r_0,\qquad\mathsf w\cdot\mathsf w\Lambda_i\le\mu^{-3-2i}\mathsf w_2,\qquad(\mathsf w\Lambda_1)^2\le2\mu^{-10}\mathsf w_2,\qquad\mathsf w\Lambda_1\le L^{130},\label{st:w1}\\
\mathsf w_2(u)\Lambda_i(u)\le4r_0\,\mathsf w(s)\Lambda_i(s),\qquad\mathsf w(u)\Lambda_0(u)\le4\mu^2\,\mathsf w(s)\Lambda_1(s)\qquad(s_e\le u\le s\le0).\label{st:w2}
\end{gather}
Indeed $\mathsf w^2/r\le2r+2\omega_e^2/r_e\le3r_0$ and $\mathsf w/r\le1+Q^{C_6}$. This gives the first three inequalities, because $\mathsf w^2Q^{(1+i)C_7}r_e/r\le Q^Cr_e\mathsf w\le\varepsilon_*\mathsf w$ and $(\mathsf wQ^{2C_7}r_e/r)^2\le Q^Cr_e^2\le\varepsilon_*\mathsf w$. Next,
$\mathsf w_2(u)\Lambda_i(u)\le4r_0(r(u)\mu^{-3-2i}+Q^{(1+i)C_7}r_e)\le4r_0r(s)\Lambda_i(s)$. The four terms of
$\mathsf w\Lambda_0(u)=(r+\omega_e)\mu^{-3}+Q^{C_7}r_e+\omega_eQ^{C_7}r_e/r$ are compared with $\mathsf w(s)\Lambda_1(s)\ge(r(s)+\omega_e)\mu^{-5}$ and $\mathsf w(s)\Lambda_1(s)\ge Q^{2C_7}r_e$.

\emph{The space.} Let $\mathfrak T=\{k:||k|-1|\le\mu\}$, $\varpi=L^{-5}$ on $\mathfrak T$ and $\varpi=1$ on $\mathbb R\setminus\mathfrak T$. For $z(s,x,y)=\int e^{ikx}\hat z(s,k,y)\,d\mathfrak m(k)$, $s\in[-Q^2,0]$, let
\begin{gather*}
z^v(k)=\sup_s\frac{e^{\rho|k|}}{\mathsf w}|\phi\hat z(s,k)|_{L^2(E)},\qquad z^i(k)=\sup_s\frac{e^{\rho|k|}}{\mathsf w\Lambda_i}|\partial_y^i\hat z(s,k)|_{C^0(E)}\quad(i=0,1),\\
\|z\|=\int(1+|k|)\bigl(\varpi z^v+z^0+z^1\bigr)d\mathfrak m .
\end{gather*}
Let $\mathcal Z$ be the Banach space of all real $z$ with $\hat z\in L^1(\mathfrak m;C([-Q^2,0];C^1(E)))$, $\|z\|<\infty$, $z(s,-x,-y)=-z(s,x,y)$, $\hat z(\cdot,0)=0$ and $z(s)=z(s_0)$ for $s\le s_0$. The norm does not depend on the data. Functions on $[s_0,0]$ are extended to $[-Q^2,0]$ in this way.
For fixed scales, $\mathsf w,\Lambda_i$ and their reciprocals are bounded. Hence this norm is equivalent to the integral of $(1+|k|)\sup_s e^{\rho(s)|k|}|\hat z(s,k)|_{C^1}$. Multiplying the coefficients by $(1+|k|)e^{\rho(s)|k|}$ identifies the ambient space with a Bochner $L^1$ space. The stated conditions define a closed real subspace.

\begin{lemma}[Linear step]\label{st:lin}
There is a constant $C_8$, which depends on $C_6$ and $C_7$, such that the following holds. Let $k\neq0$, let $N=N'+N^0$ with $N'(s)\in C^1(E)$ and $N^0(s)\in\mathbb C$ for $s\in[s_0,0]$. Assume that $N'$ and $N^0$ are strongly measurable in time and that the four bounds below are finite. Let $a,a^0,a^1$ be nonnegative numbers such that for all $s\in J$
\begin{gather*}
e^{\rho|k|}\bigl(|\phi N'|_{L^2(E)}+\min(1,|k|)|N^0|\bigr)\le\mathsf w_2\,a,\\
e^{\rho|k|}\bigl(|N'|_{C^0}+\min(1,|k|)|N^0|\bigr)\le\mathsf w_2\Lambda_0\,a^0,\qquad
e^{\rho|k|}|\partial_yN'|_{C^0}\le\mathsf w_2\Lambda_1\,a^1,
\end{gather*}
and let $a_I$ be a nonnegative number such that $e^{\rho|k|}\bigl(|N'|_{C^1}+\lambda|k||N^0|\bigr)\le\omega_e\,a_I$ for all $s\in I$.
Let $f$ be the graph function of $\mathcal V_k(i\lambda k\,\iota N)$. Extend $f$ constantly to the left of $s_0$. With $\mathfrak c(k)$ from \eqref{ev:ck} for $|k|\le\frac72$ and $\mathfrak c(k)=S$ for $|k|>\frac72$ we have
\[
f^v\le C\mathfrak c(k)r_0\,a+Q^{C_8}a_I,\qquad f^0\le\mu f^v+CSr_0\,a^0+Q^{C_8}a_I,\qquad f^1\le L^2\mu\,(f^v+f^0)+CSr_0\,a^1+Q^{C_8}a_I .
\]
\end{lemma}
\begin{proof}
It suffices to consider $k>0$. Since $\rho$ is decreasing with the slopes given above, $\lambda\le Q^{C_\Lambda}$, and $\lambda\le2\lambda_f=32\rho_0$ on $J$,
\begin{equation}\label{st:abs}
\begin{aligned}
\int_{s_0}^{\min(s,s_e)}\lambda(u)|k|e^{-(\rho(u)-\rho(s))|k|}du&\le Q^{C} &&(s_0\le s\le0),\\
\int_{s_e}^s\lambda(u)|k|e^{-(\rho(u)-\rho(s))|k|}du&\le CS &&(s\in J).
\end{aligned}
\end{equation}
Indeed, for $k\ne0$ integrating $|k|e^{-b(s-u)|k|}$ on $u\le s$ gives $1/b$, and the two values of $b$ are the absolute slopes on the respective intervals. For the first integral with $s\in J$ we can replace $\rho(s)$ by $\rho(s_e)$ in the upper bound.

\emph{The norm $f^v$, $k\le\frac72$.} Here $e^{\rho|k|}\le C$. In Proposition \ref{ev:E} we have $n_I\le Q^C\omega_ea_I$, and, by \eqref{ev:star} and \eqref{st:w1}, $n_J\le C\sup_Jr^{-1}\mathsf w_2\,a\le Cr_0a$. As $C_6\ge C_*+1$, \eqref{ev:EI} and \eqref{ev:EJ} give
\begin{align*}
\|X(s)\|&\le Q^{C}\omega_ea_I+Q^{C_*}Cr_0a\,r_e\le(Q^Ca_I+r_0a)\,\omega_e&&(s\in I),\\
\|X(s)\|&\le C\mathfrak c(k)r_0a\,r(s)+r_0a\,\omega_e+Q^{C+C_6}a_I\,r(s)&&(s\in J).
\end{align*}
\emph{The norm $f^v$, $k>\frac72$.} Now $X(s)=\int_{s_0}^s\Phi(s,u)F(u)\,du$ and $\|F\|\le C\lambda k(|\phi N'|_{L^2}+|N^0|)$. By the last statement of Proposition \ref{ev:E}, by \eqref{st:abs} and because $\mathsf w_2$ is nondecreasing on $J$ and $\mathsf w_2\le4r_0\mathsf w$, we get
$e^{\rho(s)k}\|X(s)\|\le Q^C\omega_ea_I$ on $I$ and $\le Q^C\omega_ea_I+CS\,4r_0\mathsf w(s)a$ on $J$.

\emph{The norm $f^0$.} We have $f(s_0)=0$ if $k>\frac72$, and $|f(s_0)|_{C^1}\le Q^C\|X(s_0)\|$ if $k\le\frac72$, by Lemma \ref{ev:graph}(ii). So \eqref{ev:g0}, \eqref{st:abs} and $\kappa^\alpha\le1+\kappa$ yield
\begin{equation}\label{st:f0I}
e^{\rho(s)k}|f(s)|_{C^0}\le Q^{C_{10}}\omega_e(f^v+a_I)\qquad(s\in I),
\end{equation}
where $C_{10}$ does not depend on $C_6$, $C_7$. On $J$ we apply \eqref{ev:g0} with $s_1=s_e$. By \eqref{st:abs}, \eqref{st:w2} and $\kappa^\alpha\le C+\kappa$, $\kappa|N^0|\le C(1+\kappa)\min(1,|k|)|N^0|$,
\[
e^{\rho(s)k}|f(s)|_{C^0}\le Q^{C_{10}}\omega_e(f^v+a_I)+CS\,\mathsf w(s)f^v+CS\,4r_0\,\mathsf w(s)\Lambda_0(s)a^0 .
\]
We divide by $\mathsf w\Lambda_0$. On $J$ we have $\mathsf w\Lambda_0\ge Q^{C_7}r_e$ and $\Lambda_0\ge\mu^{-3}$, while $CS\le\frac12\mu^{-2}$. This proves the estimate of $f^0$, because $C_7\ge C_{10}+C_6+1$.

\emph{The norm $f^1$.} On $I$ we get from \eqref{ev:g1}, \eqref{st:f0I} and \eqref{st:abs} that $e^{\rho(s)k}|\partial_yf(s)|_{C^0}\le Q^{C_{11}}\omega_e(f^v+a_I)$, where $C_{11}$ depends on $C_{10}$ only. On $J$ \eqref{ev:g1}, \eqref{st:abs} and \eqref{st:w2} give
\[
e^{\rho(s)k}|\partial_yf(s)|_{C^0}\le Q^{C_{11}}\omega_e(f^v+a_I)+CS\,4\mu^2\,\mathsf w(s)\Lambda_1(s)f^0+CS\,4r_0\,\mathsf w(s)\Lambda_1(s)a^1 .
\]
Since $\mathsf w\Lambda_1\ge Q^{2C_7}r_e$ and $2C_7\ge C_{11}+C_6+1$, we obtain the claim. For $s<s_0$ the function is constant. It vanishes there if $k>\frac72$, and otherwise $e^{\rho(s)k}\le Ce^{\rho(s_0)k}$.
\end{proof}

By $S\le CL\mu^{-1}$, $r_0=L^{-78}$ and \eqref{ev:ck} we have $\varpi\mathfrak cr_0\le CL^{-1}$ on $\mathfrak T$ and $\mathfrak cr_0\le CL^{-17}$ outside $\mathfrak T$, $Sr_0\le CL^{-37}$, and $\mu\le L^{-5}\varpi$. Let the strongly measurable coefficient families $N(s,k)$ and $\hat f(s,k)$ be related as in Lemma \ref{st:lin} for $\mathfrak m$-almost every $k\ne0$, with measurable controls and with $\hat f(\cdot,0)=0$. Set $a,a^0,a^1,a_I$ equal to zero at $k=0$. Integrating the lemma with these conventions gives
\begin{equation}\label{st:linn}
\|f\|\le C\int(1+|k|)\Bigl[\bigl(L^{-1}1_{\mathfrak T}+L^{-17}1_{\mathbb R\setminus\mathfrak T}\bigr)a+L^{-37}(a^0+a^1)+Q^{C_8}a_I\Bigr]d\mathfrak m(k).
\end{equation}
Indeed the terms involving $\mu f^v$ and $L^2\mu f^v$ are bounded by $C\varpi f^v$, and $L^2\mu f^0\le f^0$. The zero-mode condition is necessary. With $N=0$ and $f(s,x,y)=y$ all the nonzero-frequency relations hold with zero controls, yet $\|f\|>0$.

\subsection{Estimates of the source}\label{st:s:src}
We need the following complement to Proposition \ref{nl:N2}. In its notation
\begin{equation}\label{st:N2w}
(1+\lambda|k|)\,\tau(\mathcal R)\le C\bigl(\ell_1(z_1)+\ell_1(z_2)\bigr)\star\mathfrak E(\mathfrak g)\star\bigl((1+\lambda|\cdot|)\tau(\zeta)\bigr).
\end{equation}
Indeed $\mathcal R$ is the sum over $n\ge2$ of $n(n-1)$ terms $\mathcal D_n(w_1,\dots,w_{n-2},z_\nu,\zeta)$ with $\ell_1(w_i)\le\mathfrak g$, see \eqref{nl:teles}. By \eqref{nl:leibf} $\lambda\partial_x$ of such a term is a sum of $n$ terms in which one factor is differentiated. If this factor is $\zeta$ or $z_\nu$, then we apply \eqref{nl:L2} with
$\zeta$ and $z_\nu$ as the free factors. If it is $w_i$, then the free factors are $\zeta$ and $\lambda\partial_xw_i$, and $z_\nu$ is estimated by $\ell_1(z_\nu)$. In all cases we get at most $C8^n\ell_1(z_\nu)\star\mathfrak g^{\star(n-2)}\star((1+\lambda|\cdot|)\tau(\zeta))$, and \eqref{nl:sum} yields \eqref{st:N2w}.
In particular the differentiated input is always one of the two free factors, and its $\sigma_0$ is bounded by the original $\ell_1$. The same product majorants therefore justify the termwise integrals in \eqref{nl:leibf}.

For a function $f(s,x,y)$, a set $\mathcal J\subset[s_0,0]$ and a function $\omega>0$ on $\mathcal J$ let
\[
\mathcal M_{\mathcal J}(f;\omega)=\int(1+|k|)\,\sup_{s\in\mathcal J}\frac{(1+\lambda|k|)e^{\rho|k|}}{\omega(s)}|\hat f(s,k)|_{C^1(E)}\,d\mathfrak m(k) .
\]
We have $\lambda\ge\lambda_f$ on $[s_0,0]$, hence $1+|k|\le C(1+\lambda|k|)$, and $\lambda\le2\lambda_f$ on $J$, $\lambda\le Q^{C_\Lambda}$ on $I$. By Lemmas \ref{st:slow}(i) and \ref{st:wave}, where the supremum over $s$ is inside of the integrals, by $r\le r_e$ on $I$ and because $C_6\ge C_5+C_\Lambda+2$,
\begin{equation}\label{st:masses}
\begin{gathered}
\mathcal M_{[s_0,0]}(f_b;1)\le C\varepsilon_*^3,\qquad\mathcal M_J(\ell;\mathsf w)\le C,\qquad\mathcal M_I(\ell;\omega_e)\le1,\\
\mathcal M_J(\zeta_2;\mathsf w^2)\le CL^2,\qquad\mathcal M_I(\zeta_2;\omega_e)\le\varepsilon_* .
\end{gathered}
\end{equation}
For $z\in\mathcal Z$ we only have one factor $1+|k|$, and
\begin{equation}\label{st:zmass}
\int\sup_{J}\frac{(1+\lambda|k|)e^{\rho|k|}}{\mathsf w\Lambda_1}|\hat z|_{C^1(E)}\,d\mathfrak m\le C\|z\|,\qquad
\int\sup_{I}\frac{(1+\lambda|k|)e^{\rho|k|}}{\omega_e}|\hat z|_{C^1(E)}\,d\mathfrak m\le Q^C\|z\| .
\end{equation}
Let $\mathfrak B=\{z\in\mathcal Z:\|z\|\le Q^{-1/7}\}$. By \eqref{st:w1}, \eqref{st:masses} and \eqref{st:zmass}, for $z\in\mathfrak B$ the norms $|\cdot|_{(1,1),\rho}$ of $f_b$, $\ell$, $\zeta_2$, $z$, with the supremum over $s$ inside of the integral, are as small as we please. So the hypotheses of the
propositions of Section \ref{sec:nl} are satisfied. Because of Remark \ref{nl:param} and \eqref{nl:weight} we can multiply their estimates by $e^{\rho|k|}$, by $1+|k|$ and by functions of $s$.
More explicitly, for $z\in\mathfrak B$ the integral of $\sup_s e^{\rho(s)|k|}\ell_1(z)$ is bounded by $C(L^{130}+Q^C\omega_e)Q^{-1/7}=o(1)$. For $Z_0$ the corresponding integral is $O(\varepsilon_*^3+r_0+L^2r_0^2+\omega_e)$. Thus even the sum of the three majorants for $Z_0,z_1,z_2$ has mass below $1/32$. In particular \eqref{nl:sup} applies term by term, including the free factors used for vertical derivatives in Lemma \ref{nl:tame}. In convolutions we distribute the exponential at the same $s$, then take the supremum over $s$ on each factor before integrating in $k$.

\begin{lemma}\label{st:src}\leavevmode
\begin{itemize}
\item[(i)] For $N=N(0)$ there is a decomposition as in Lemma \ref{st:lin} with $\int(1+|k|)(a+a^0+a^1)\,d\mathfrak m\le Q^{-1/6}$ and $\int(1+|k|)a_I\,d\mathfrak m\le\varepsilon_*^{2/3}$.
\item[(ii)] Let $z_1,z_2\in\mathfrak B$ and $\zeta=z_1-z_2$. For $N=N(z_1)-N(z_2)$ there is a decomposition as in Lemma \ref{st:lin} with
\[
a(k)\le C\bigl(\zeta^v(k-1)+\zeta^v(k+1)\bigr)+a'(k),\qquad\int(1+|k|)a'\,d\mathfrak m\le L^{-70}\|\zeta\| ,
\]
$\int(1+|k|)(a^0+a^1)\,d\mathfrak m\le C\|\zeta\|$ and $\int(1+|k|)a_I\,d\mathfrak m\le\varepsilon_*^{1/2}\|\zeta\|$.
\end{itemize}
\end{lemma}
\begin{proof}
All decompositions in this proof are at nonzero output frequencies. We use the zero extensions of the controls in \eqref{st:linn}. When a term $R$ is said to have size $b(s)$ on a time interval $\mathcal J$ in $C^1(E)$, the convention is
\[
  \int(1+|k|)\sup_{s\in\mathcal J}
  \frac{e^{\rho(s)|k|}\sigma_1(R)(s,k)}{b(s)}\,d\mathfrak m(k)\le C
\]
unless a different norm is specified. Here and below constant multiples can be absorbed into the bound. The letter $g$ in the estimates denotes a nonnegative majorant independent of $s$ with $\int(1+|k|)g\,d\mathfrak m\le C$ and may change at each occurrence.

We specify how the decompositions are represented. Separate
$(\mathcal D_d'(0)-\mathcal D'(0))z$ in \eqref{st:N} and keep its scalar part as $N^0$.
The remaining physical potential, with this entire linear discrepancy removed, has integrable $C^1(E)$ coefficients at each time by the estimates below. We identify it up to a function independent of $x$ by subtracting its value at $x=0$. Thus the terms constructed below represent this potential at every time, since the physical identities hold up to horizontal constants. Uniqueness of Fourier transforms of finite measures gives equality of the coefficients for $\mathfrak m$-almost every $k\ne0$ at each fixed time. For the $C^1(E)$-valued coefficients it suffices to test values on a countable dense subset of $E$.

The product integrals and series give jointly measurable representatives by Remark \ref{nl:param} and the summable bounds below. Fubini therefore gives equality almost everywhere in time for almost every nonzero frequency, which suffices for the integrals in the selected solution. The four bounds themselves hold at all times in the respective closed intervals for the constructed representatives, outside a single frequency null set. To transfer them to the continuous coefficient paths used in Proposition \ref{st:z}, first compare at a countable dense set of times in each interval including its endpoints. Restore the same linear discrepancy on both sides. The scalar coefficient is continuous at each fixed nonzero frequency under consideration. The bounds then extend by continuity on each interval separately, since the early bounds use $\omega_e$ even at $s_e$. Measurable upper bounds for the four controls suffice by monotonicity in Lemma \ref{st:lin}.

We use the operators $\mathcal T$ and $\mathcal N$ of Propositions \ref{nl:N1}, \ref{nl:N2} for the kernel $G_d$, and $\mathcal Q_d=\sum_{n\ge2}\mathcal D_n$ for $G_d$ and $\lambda=\lambda(s)$. On $J$ we have $\lambda_f\le\lambda\le2\lambda_f$, $\nu^{-1}\le2$, $\hat B\le Q^{-1/2}$, $|\lambda-\lambda_f|\le Q^{-1/2}$, and on $I$ the numbers $\lambda$,
$\nu^{-1}$, $B$, $\hat B$ are at most $Q^C$. As $\Lambda_i\ge1$, a bound for $e^{\rho|k|}|N'|_{C^1}/\mathsf w_2$ is a bound for $a$, $a^0$ and $a^1$, up to a factor $C$. We recall $\varepsilon_*^{1/2}\mathsf w\le\mathsf w_2$, $\mathsf w^2\le\mathsf w_2$, and that $Q^C$ and $L^C$ are smaller than any negative power of $\varepsilon_*$.

(ii) From \eqref{st:N}, \eqref{nl:T} and \eqref{nl:NN}, $N(z_1)-N(z_2)=\sum_{i=1}^6T_i$ with
\begin{align*}
T_1&=\mathcal T\zeta\;(\text{background }Z_0),&T_2&=\bigl(\mathcal D_d'(0)-\mathcal D'(0)\bigr)\zeta,&T_3&=\mathcal N(Z_0,z_1)-\mathcal N(Z_0,z_2),\\
T_4&=(B-\hat B)\,y\,\zeta,&T_5&=-\hat B\bigl(Z_0+\tfrac12(z_1+z_2)\bigr)\zeta,&T_6&=\zeta\int_0^1\nu^{-1}(\partial_Y\Psi^\sharp)\bigl(t,\tfrac x\lambda,y+Z_0+z_2+\theta\zeta\bigr)d\theta .
\end{align*}
\emph{$T_1$ on $J$.} By Proposition \ref{nl:N1}(a), $\tau(\mathcal T\zeta)\le C\bigl(\sigma_0(Z_0)+\sigma_0(Z_0)\star\ell_1(Z_0)\star\mathfrak E(\ell_1(Z_0))\bigr)\star\tau(\zeta)$, and $\sigma_0(Z_0)\le\sigma_0(\ell)+\sigma_0(\zeta_2)+\sigma_0(f_b)$, where $\sigma_0(\ell)$ is carried by $k=\pm1$ and is at most
$C\mathsf w$. With \eqref{st:masses} this gives
\[
e^{\rho|k|}\tau(\mathcal T\zeta)(s,k)\le C\mathsf w^2\bigl(\zeta^v(k-1)+\zeta^v(k+1)\bigr)+\mathsf w\,(L^2\mathsf w^2+\varepsilon_*)\,(g\star\zeta^v)(k),\qquad\int(1+|k|)g\,d\mathfrak m\le C .
\]
So $a\le C(\zeta^v(k-1)+\zeta^v(k+1))+a'$ with $a'=\sup_J\mathsf w(L^2\mathsf w^2+\varepsilon_*)\mathsf w_2^{-1}\,g\star\zeta^v$, where the supremum is at most $2L^2r_0+\varepsilon_*^{1/2}\leq 3L^{-76}$. Since $\int(1+|k|)\zeta^v\le L^5\|\zeta\|$, the integrated error here is at most $CL^{-71}\|\zeta\|$. To see that $g$ can be chosen independent of $s$, normalize $f_b,\ell,\zeta_2$ by the respective bounds in \eqref{st:masses} and take their weighted coefficient suprema. Their $(1+|k|)$ moments are bounded. In the series $\mathfrak E(\ell_1(Z_0))$ the unnormalized weighted moment of the argument is $o(1)$ by \eqref{st:masses}, so the geometric series also has bounded moment. In the same way Proposition \ref{nl:N1}(a),(b) for the norms
in $C^0$ gives
\[
e^{\rho|k|}|(\mathcal T\zeta)^\wedge|_{C^0}\le C(\mathsf w+\varepsilon_*)\,\mathsf w\Lambda_0\,g\star\zeta^0,\qquad
e^{\rho|k|}|\partial_y(\mathcal T\zeta)^\wedge|_{C^0}\le C(\mathsf w+\varepsilon_*)\,\mathsf w\Lambda_1\,g\star(\zeta^1+\zeta^0),
\]
so that $a^0\le Cg\star\zeta^0$ and $a^1\le Cg\star(\zeta^0+\zeta^1)$. On $I$ the integral of $(1+|k|)\sup_Ie^{\rho|k|}\ell_1(Z_0)$ is at most $\varepsilon_*^2$, and Proposition \ref{nl:N1}(a),(b) gives $a_I\le Q^C\varepsilon_*^2\,g\star(\zeta^0+\zeta^1)$.

\emph{$T_2$.} We apply Proposition \ref{nl:N5}(b) with $N^0=(\gamma_d(\kappa)-\gamma(\kappa))\langle p,\hat\zeta(k)\rangle$ and $N'=R_d(k)\hat\zeta(k)$. On $J$ \eqref{nl:gdiff} with exponent $1$ gives $\min(1,|k|)|\gamma_d-\gamma|\le Cd^{-\alpha}$, and on $I$ $\lambda|k||\gamma_d-\gamma|\le Cd^{-\alpha}$. Moreover
$|\langle p,\hat\zeta\rangle|\le C|\phi\hat\zeta|_{L^2}$, $|R_d\hat\zeta|_{L^2(\phi^2dy)}\le Cd^{-1-\alpha}|\phi\hat\zeta|_{L^2}$ and $|R_d\hat\zeta|_{C^i}\le Cd^{-1-\alpha}|\hat\zeta|_{C^i}$. As $Q^Cd^{-\alpha}\le\varepsilon_*^2$, all contributions are at most $\varepsilon_*\,(\zeta^v+\zeta^0+\zeta^1)$.

\emph{$T_3$.} Proposition \ref{nl:N2}(c) controls all four quantities directly. Put
$b_3(s)=(1+\lambda(s))\mathsf w(s)\Lambda_1(s)$.
For $u=z_1,z_2,\zeta$ the definition of the norm gives
\[
 e^{\rho|k|}\ell_1(u)(s,k)\le b_3(s)(1+|k|)(u^0(k)+u^1(k)).
\]
Use this estimate on the two distinguished factors in Proposition \ref{nl:N2}(c), and the common small majorant following \eqref{st:zmass} on the remaining series. Since $1+|k|\le C(1+\lambda|k|)$, we get
\[
 \int (1+|k|)\sup_{s_0\le s\le0}
 \frac{e^{\rho|k|}\sigma_1(T_3)}{b_3(s)^2}\,d\mathfrak m
 \le C(\|z_1\|+\|z_2\|)\|\zeta\|.
\]
By \eqref{st:w1}, $b_3^2\le CL^{400}\mathsf w_2$ on $J$. On $I$, including $s_e$, $b_3^2\le Q^C\omega_e^2\le\varepsilon_*^{1/2}\omega_e$. Take $N^0=0$ for this term. As $|\phi f|_{L^2}\le\sqrt2|f|_{C^0}$ and $\Lambda_i\ge1$, each of the three late moments costs at most $CL^{400}Q^{-1/7}\|\zeta\|\le L^{-70}\|\zeta\|/16$. The early moment costs at most $CQ^{-1/7}\varepsilon_*^{1/2}\|\zeta\|\le\varepsilon_*^{1/2}\|\zeta\|/16$.

\emph{$T_4$, $T_5$.} We estimate both terms in the full $C^1(E)$ norm. Write $\epsilon=\varepsilon_*$ for this calculation. Take $C_6,C_7$ to be integers satisfying the preceding lower bounds. Fix an integer $m\ge\max(2,2C_7+1,A_1+3)$ and put $K=Q^m$. By \eqref{st:eps} and $r_e=r_0e^{-c_0L}$, for all sufficiently large $l$ we have
\[
 L^{200}+Q^{2C_7}\le K,\qquad K\sqrt\epsilon\le1,\qquad
 2K^3\epsilon\le1,\qquad \omega_e\le\epsilon^3 .
\]
In particular $|\hat B|\le K$ on $I$ by (H2), $H_p\le Q^2$ and $\nu^{-1}\le Q^{A_1}$. On $J$ we use $|\hat B|\le Q^{-1/2}$. The input and output weights $p_*,u_*$ for these estimates are
\[
 (p_*,u_*)=(K\omega_e,\omega_e)\quad\text{on }I,\qquad
 (p_*,u_*)=(\mathsf w\Lambda_1,\mathsf w_2)\quad\text{on }J .
\]
Each pair is used on its own closed interval. Since $\Lambda_0\le\Lambda_1$, for $f=z_1,z_2,\zeta$ and $\mathcal J=I,J$ we have
\[
 \int(1+|k|)\sup_{s\in\mathcal J}
 \frac{e^{\rho(s)|k|}\sigma_1(f)(s,k)}{p_*(s)}\,d\mathfrak m(k)
 \le \int (1+|k|)(f^0+f^1)\,d\mathfrak m\le\|f\| .
\]
At $s_e$ the bound from $I$ follows by continuity from the left, so no jump factor is needed. For both terms take $N^0=0$. A bound with weight $u_*$ in the same integral controls the weighted integral of $a_I$ on $I$, and those of $a,a^0,a^1$ on $J$ up to an absolute factor, since $|\phi g|_{L^2}\le\sqrt2|g|_{C^0}$ and $\Lambda_i\ge1$. Projection away from the output atom can only reduce the bound.

For $T_4$ use $|y\hat\zeta|_{C^1}\le3|\hat\zeta|_{C^1}$ and $|B-\hat B|\le\epsilon^2$. On $I$ the ratio $|B-\hat B|p_*/u_*$ is at most $K\epsilon^2$. On $J$ we have
\[
 \epsilon p_*\le \epsilon K\mathsf w\le\sqrt\epsilon\,\mathsf w\le u_*,
 \qquad |B-\hat B|p_*\le\epsilon u_* .
\]
The two contributions after integration are therefore bounded by $CK\epsilon^2\|\zeta\|$ on $I$ and $C\epsilon\|\zeta\|$ on $J$.

For $T_5$ the $C^1$ product inequality and \eqref{nl:weight} allow multiplication of the two time weights before taking suprema. By \eqref{st:masses}, $f_b$ has size $\epsilon^3$ and $\ell+\zeta_2$ has size at most $Cp_*$ on each interval. It thus suffices to bound $|\hat B|(\epsilon^3+p_*)p_*/u_*$. On $I$ this is at most $2K^3\epsilon^3\le\epsilon^2$. On $J$, \eqref{st:w1} gives $p_*^2\le2L^{400}u_*$, while $\epsilon^3p_*\le u_*$. Hence the ratio is at most $3L^{400}Q^{-1/2}$.
After integration the bounds are $C\epsilon^2\|\zeta\|$ on $I$ and $CL^{400}Q^{-1/2}\|\zeta\|\le Q^{-1/3}\|\zeta\|$ on $J$. Together $T_4,T_5$ cost $o(\epsilon^{1/2})\|\zeta\|$ on $I$ and $o(L^{-70})\|\zeta\|$ on $J$. The former remains negligible after multiplication by $Q^{C_8}$ in \eqref{st:linn}, by \eqref{st:eps}.

\emph{$T_6$.} Put $\Psi_Y(t,x,Y)=\nu(t)^{-1}(\partial_Y\Psi^\sharp)(t,x/\lambda(t),Y)$ and write $\widehat{\Psi_Y}$ for its density against $dk$. At each fixed $t\in[t_0,T]$ define
\[
 P(t,k)=(1+\lambda(t)|k|)^2 e^{\rho_0|k|}
       \sup_{Y\in D_+\cup D_-}|\widehat{\Psi_Y}(t,k,Y)|.
\]
For fixed $t,Y$ the rescaled coefficients are continuous in $k$ away from zero by the compactly supported transform and the dominated integral in Lemma \ref{st:ext}(c).
Hence the supremum over $t,Y$ of their weighted moduli is lower semicontinuous there and measurable. The value at zero is immaterial for $dk$.
For the part from $\Psi_0^\sharp$, \eqref{st:resc} gives the coefficient
$\nu(t)^{-1}\lambda(t)\partial_Y\hat\Psi_0^\sharp(t,\lambda(t)k,Y)$. On its support $\lambda(t)|k|\le2\Xi\le1$, so both the polynomial and the exponential weights are bounded, since $\lambda(t)\ge\lambda_f=16\rho_0$. Also $\nu(t)\ge\nu(t_0)$ by (H2). This part of $P(t,k)$ is therefore bounded by $C\nu(t_0)^{-1}\psi_0(k)$. For the part from $\Psi_1$, the bound is $\psi_1(k)$ by Lemma \ref{st:ext}(c). Thus
\[
 \int_{\mathbb R}\sup_{t_0\le t\le T}P(t,k)\,dk
 \le C\nu(t_0)^{-1}\int_{\mathbb R}\psi_0\,dk+\int_{\mathbb R}\psi_1\,dk
 \le \varepsilon_*^2
\]
by Lemmas \ref{st:ext}, \ref{st:t} and \eqref{st:eps}. In this argument the weight is evaluated at the time of the coefficient, before taking the supremum. Since $\lambda_f\ge c_\lambda>0$, the same majorants up to constants control the weaker weight $1+|k|$. We represent these majorants by densities vanishing at the integers when passing to $\mathfrak m$.

Write $Z=Z_0+(1-\theta)z_2+\theta z_1$ and $A_*=\int_0^1\Psi_Y(t,x,y+Z)\,d\theta$. Expand in $Z$ as in Proposition \ref{nl:N4}. By \eqref{nl:cau} the $C^1(E)$ norm of $\partial_Y^q\widehat{\Psi_Y}(t,k,\cdot)/q!$ is at most $C(q+1)(20/3)^q\sup_{D_+\cup D_-}|\widehat{\Psi_Y}|$. The integral of $(1+|k|)\sup_s e^{\rho(s)|k|}\sigma_1(Z)$ is $o(1)$ uniformly in $\theta$ by \eqref{st:masses}, \eqref{st:zmass} and \eqref{st:w1}. Submultiplicativity and summation of the resulting geometric series with a linear factor give
\[
 \int(1+|k|)\sup_s e^{\rho(s)|k|}\sigma_1(A_*)\,d\mathfrak m\le C\varepsilon_*^2 .
\]
For $T_6=\zeta A_*$, use $\tau(\zeta A_*)\le\tau(\zeta)\star\sigma_0(A_*)$ and the ordinary product estimates for zero and one vertical derivative. On $J$ we use $\Lambda_0\le\Lambda_1$ and $\mathsf w/\mathsf w_2\le\varepsilon_*^{-1/2}$, giving a total contribution at most $C L^5\varepsilon_*^{3/2}\|\zeta\|$. On $I$ the bound is $Q^C\varepsilon_*^2\|\zeta\|$. Both are at most $\varepsilon_*\|\zeta\|$.

We now add the bounds for $T_1,T_2,T_3,T_4+T_5,T_6$. Keep the two translates in $T_1$ separate. For large $l$ each of these five contributions to the remaining energy moment costs at most $L^{-70}\|\zeta\|/8$, and each early moment costs at most $\varepsilon_*^{1/2}\|\zeta\|/8$. The two late jet moments for $T_1$ sum to at most $C\|\zeta\|$. Each other late jet moment is at most $L^{-70}\|\zeta\|/8$. Adding the regular and scalar parts separately and using the triangle inequality proves (ii).

(i) We write
\begin{align*}
N(0)={}&\underbrace{(\mathcal D_d'(0)-\mathcal D'(0))\ell+(B-\hat B)y\ell}_{r_1}\;\underbrace{-\hat By\zeta_2-\tfrac12\hat B\bigl[(f_b+\ell+\zeta_2)^2-f_b^2\bigr]}_{r_2}\;+\;\underbrace{\mathcal D_d'(0)\zeta_2-\tfrac{\lambda_f}\lambda\mathcal D^f{}'(0)\zeta_2}_{r_3}\\
&+\underbrace{\mathcal Q_d(f_b+\ell+\zeta_2)-\mathcal Q_d(f_b)-\mathcal Q_d(\ell+\zeta_2)}_{r_4}+\underbrace{\mathcal Q_d(\ell+\zeta_2)-\tfrac{\lambda_f}\lambda\mathcal Q^f(rZ_1+\zeta_2)}_{r_5}\\
&+\underbrace{(\ell+\zeta_2)\int_0^1\nu^{-1}(\partial_Y\Psi_0^\sharp)\bigl(t,\tfrac x\lambda,y+f_b+\theta(\ell+\zeta_2)\bigr)d\theta}_{r_6}+\underbrace{\nu^{-1}\Psi_1\bigl(t,\tfrac x\lambda,y+Z_0\bigr)}_{r_7}.
\end{align*}
\emph{$r_1$:} the frequencies are $\pm1$, so that \eqref{nl:N5high} applies with $C^1$, and $r_1$ is at most $C(Q^Cd^{-1-\alpha}+\varepsilon_*^2)|\hat\ell|_{C^1}$. By \eqref{st:masses} this contributes at most $\varepsilon_*$ to all integrals.
\emph{$r_2$.} With $F=\ell+\zeta_2$ we have $r_2=-\hat B\{y\zeta_2+(f_b+\tfrac12 F)F\}$. Use the two output weights above and again write $\epsilon=\varepsilon_*$. On $I$, \eqref{st:masses} gives sizes $C\epsilon\omega_e$ for $\zeta_2$ and $C\omega_e$ for $F$. The ratio to $\omega_e$ therefore costs at most $CK(\epsilon+\epsilon^3+\omega_e)\le3CK\epsilon$ after integration. On $J$ the corresponding sizes are $CL^2\mathsf w^2$ and $C\mathsf w$, since $L^2\mathsf w\le1$. Both $L^2\mathsf w^2$ and $(\epsilon^3+\mathsf w)\mathsf w$ are bounded by $2L^2\mathsf w_2$. The integrated cost with weight $\mathsf w_2$ is at most $CL^2Q^{-1/2}$. These bounds are $o(\epsilon^{2/3})$ on $I$ and $o(Q^{-1/5})$ on $J$.
\emph{$r_3$:} $\zeta_2$ has only frequencies $|k|\ge1$. On $J$ we apply Lemma \ref{nl:lam}(c) with $f=\zeta_2$, $m=1$ and divide $\lambda\partial_xr_3$ by $\lambda|k|\ge\lambda_f|k|$. The factor $(1+|k|)/(\lambda|k|)$ is bounded on these frequencies. As $|\lambda-\lambda_f|+d^{-1-\alpha}\le2Q^{-1/2}$, we get $C Q^{-1/2}L^2\mathsf w^2$. On $I$ both terms of $r_3$ are at most $C\sigma_1(\zeta_2)$, since
$|G_{\kappa,d}|,|G_\kappa|\le C$ for $|\kappa|\ge\lambda_f$.
\emph{$r_4$:} every term in the expansion contains a factor $f_b$ and a factor $\ell+\zeta_2$. By Lemma \ref{nl:tame}(a) $\ell_1(r_4)\le C\ell_1(f_b)\star\ell_1(\ell+\zeta_2)\star\mathfrak E(\ell_1(f_b)+\ell_1(\ell+\zeta_2))$, which is at most $C\varepsilon_*^3\mathsf w$ on $J$ and
$C\varepsilon_*^3\omega_e$ on $I$.
\emph{$r_5$ on $J$:} by Lemma \ref{nl:tame}(a) $\mathcal Q_d(\ell+\zeta_2)-\mathcal Q_d(rZ_1+\zeta_2)$ is at most $C(Q^{-1/5}r+Q^{C_5}r_e)\,\mathsf w\le CQ^{-1/5}\mathsf w^2$, because the difference of the arguments is $\ell-rZ_1$ and $Q^{C_5}r_e\le Q^{-2}\omega_e$. The remaining difference
$\mathcal Q_d(rZ_1+\zeta_2)-\frac{\lambda_f}\lambda\mathcal Q^f(rZ_1+\zeta_2)$ is treated with the last statement of Lemma \ref{nl:lam}(c), and is at most $CQ^{-1/2}r^2$ for the frequencies $k\ne0$. All nonzero outputs of this wave expression have $|k|\ge1$, so division by $\lambda|k|$ again pays for $1+|k|$. Here and for $r_3$ the supremum over $s$ is inside the integral over $k$. Indeed $2e^{\rho_0}r_0\le c_*\mu$ for large $L$. In the frequency estimates of Lemma \ref{nl:lam}(c) we may replace $\zeta_2/r^2$ by its coefficient majorant from Lemma \ref{st:wave}(ii). For $(rZ_1+\zeta_2)/r$ this gives a bounded $(2,2)$ norm at radius $\rho_0$, since $L^2r_0=o(1)$. Each nonlinear term contains at least two factors of $r$. After division by $r^2$ all remaining powers are bounded by the corresponding powers of $r_0$, and the same summation as in Lemma \ref{nl:lam}(c) applies by Remark \ref{nl:param}.
On $I$ $r_5$ is at most $Q^C\omega_e^2$.
\emph{$r_6$:} as for $T_6$, at most $C\varepsilon_*^2\mathsf w$ on $J$ and $C\varepsilon_*^2\omega_e$ on $I$. \emph{$r_7$:} as for $T_6$, now with $\Psi_1$ itself, at most $Ce^{-c_1L/2}$ after integration. Since $c_0\le\frac1{16}c_1$, this is at most $\varepsilon_*^2\omega_e$.

We sum the seven residuals with the same weights. On $J$, dividing by $\mathsf w_2$ uses
$\mathsf w^2\le\mathsf w_2$ and $\varepsilon_*^2\mathsf w\le\varepsilon_*^{3/2}\mathsf w_2$.
For all sufficiently large $l$, each residual contributes at most $Q^{-1/6}/32$ to each of the three late moments. Indeed the bounds above reduce to $C(Q^{-1/5}+L^2Q^{-1/2}+\varepsilon_*)$, which is $o(Q^{-1/6})$. On $I$ each moment after division by $\omega_e$ is at most $Q^C\varepsilon_*\le\varepsilon_*^{2/3}/8$. Thus all three late moments together cost at most $(21/32)Q^{-1/6}$, and the early moment costs at most $(7/8)\varepsilon_*^{2/3}$. This proves (i).
\end{proof}

\subsection{Solution on \texorpdfstring{$[t_0,T]$}{[t0,T]}}\label{st:s:sol}
\begin{proposition}\label{st:z}
If $l$ is large, then $\mathcal K$ has exactly one fixed point $z$ in $\mathfrak B$. The function $Z=f_b+\ell+\zeta_2+z$ is of class $C^1$ on $[t_0,T]\times\mathbb R\times E$, admissible for every $t$, and solves \eqref{st:lev} with $\Psi=\Psi^\sharp$. Moreover
\begin{align}
&|Z-rZ_1|_{C^0}+|\lambda\partial_x(Z-rZ_1)|_{C^0}\le L^{-75}r+\varepsilon_*^2\quad(s\in J),\qquad|Z|_{C^0}+|\lambda\partial_xZ|_{C^0}\le\varepsilon_*^2\quad(s\in I),\label{st:Zbd}\\
&|\partial_x^i\partial_y^j(Z-f_b)(t_0,\cdot)|\le Q^{C_m}\omega_e\quad\text{for }i+j\le m,\ l\ge l(m).\label{st:Zs0}
\end{align}
\end{proposition}
\begin{proof}
Let $z\in\mathfrak B$. By Lemma \ref{st:src} the functions $a,a^0,a^1,a_I$ belonging to $N(z)$ are finite for almost all $k$. For $\mathfrak m$-almost every $k\ne0$, the source coefficient is continuous in $s$ with values in $C^1(E)$ and is strongly measurable in $k$ with values in $C([s_0,0];C^1(E))$. Indeed the background and $z$ have this property. For the exterior coefficients at fixed $k\ne0$ it follows from \eqref{st:resc}, (H3), (H4) and the dominated kernel integrals in Lemma \ref{st:ext}, since $\lambda(t)|k|$ stays away from zero. For the products, multilinear terms and Taylor series, Remark \ref{nl:param} and the summable time-supremum majorants above give the claim by passage to the limit in the space of continuous functions. The scalar term of $T_2$ has the same property at each such $k$ by continuity of its multiplier off zero. Thus the forcing belongs to $L^1$ in time for each of these frequencies and the selected graph is defined. For $N(z)$ add the measurable controls for $N(0)$ and $N(z)-N(0)$ constructed in Lemma \ref{st:src}. For the difference one may use a common majorant for the two late jet bounds, at the expense of doubling their constant. Since $\mathcal V_{-k}$ is the conjugate of $\mathcal V_k$, the paired coefficients give a real function $\mathcal K(z)$. If $Z$ changes its sign under $(x,y)\mapsto(-x,-y)$, then all terms of
\eqref{st:N} are even up to functions of $y$ and $s$, that is, $i\lambda k\,\iota\hat N(z)(k)\in\mathsf H_{\rm r}$. Hence $\mathcal K(z)$ has the symmetry required in $\mathcal Z$. Lemma \ref{ev:cont}(iii) gives strong measurability of these graphs in $k$. Constant extension to the left preserves this property. The bounds and symmetry place $\mathcal K(z)$ in $\mathcal Z$ by \eqref{st:linn}. By \eqref{st:linn} and Lemma \ref{st:src}(i), $\|\mathcal K(0)\|\le C(Q^{-1/6}+Q^{C_8}\varepsilon_*^{2/3})\le\frac14Q^{-1/7}$. Let
$z_1,z_2\in\mathfrak B$, $\zeta=z_1-z_2$. If $k\in\mathfrak T$, then $k\pm1\notin\mathfrak T$, so that $\varpi(k\pm1)=1$. Moreover integer translations preserve $\mathfrak m$ and $1+|k|\le2(1+|k\pm1|)$. Therefore \eqref{st:linn} and Lemma \ref{st:src}(ii) give
\[
\|\mathcal K(z_1)-\mathcal K(z_2)\|\le CL^{-1}\|\zeta\|+CL^{-17}L^5\|\zeta\|+CL^{-1}L^{-70}\|\zeta\|+CL^{-37}\|\zeta\|+CQ^{C_8}\varepsilon_*^{1/2}\|\zeta\|\le\tfrac14\|\zeta\| .
\]
So $\mathcal K$ maps the closed ball into itself and has exactly one fixed point $z$ there. For almost every $k$ the function $\hat z(\cdot,k)$ is of class $C^1$ on $[s_0,0]$ with values in $C^1(E)$ by the graph equation with continuous source. To pass to the inverse transform, write $C_L$ for a constant at the fixed scales. The linear terms in $\partial_s\hat z$ have $C^0$ norm bounded by $C_L(|k|+|k|^\alpha)|\hat z|_{C^0}$ by Lemma \ref{fr:kernels}. For the source use
\[
 \sup_s\lambda|k|\bigl(|N'|_{C^0}+|N^0|\bigr)
 \le C_L(1+|k|)(a^0+a_I)\qquad(k\ne0).
\]
The factor $|k|$ compensates the possible singularity in $N^0$. These bounds and $(1+|k|)\sup_s|\hat z|_{C^1}$ are integrable against $\mathfrak m$. Differentiating the inverse transform now gives a $C^1$ solution of \eqref{st:zeq}, so $Z$ solves \eqref{st:lev}.

On $J$ we have $|z|_{C^0}+|\lambda\partial_xz|_{C^0}\le C\mathsf w\Lambda_0\|z\|\le Q^{-1/8}r+Q^Cr_e$. The other parts of $Z-rZ_1$ are estimated in Lemmas \ref{st:slow} and \ref{st:wave}, where $L^2r^2\le L^{-76}r$ and $Q^Cr_e\le\varepsilon_*^3$. On $I$ all parts of $Z$ except $f_b$ are at most $Q^C\omega_e$. This proves \eqref{st:Zbd}, and
with similar estimates for $\partial_yZ$ the admissibility. For \eqref{st:Zs0} we use Lemma \ref{ev:graph}(ii): $\hat z(s_0,k)=0$ for $|k|>\frac72$, and for the other $k$
$|\hat z(s_0,k)|_{C^m}\le Q^{C_m}|\phi\hat z(s_0,k)|_{L^2}\le Q^{C_m}\omega_ez^v(k)$. Similarly $|\hat\ell(s_0)|_{C^m}\le Q^{C_m}r_e$, and for $\zeta_2$ we use \eqref{nl:N6c}.
\end{proof}

On $[t_0,T]$ let $W$ be the function with the level sets $y+Z$. By Lemma \ref{st:level}
\begin{equation}\label{st:Wlate}
\mathcal AW+(\nu K_dW+V_0^\sharp+V_1)\cdot\nabla W=0\qquad\text{on }[t_0,T]\times\mathbb R^2 .
\end{equation}
Here and in the sequel $V_1\cdot\nabla W$ is extended by zero across $|Y|\le2\gamma$, since $\nabla W$ vanishes on a larger open strip.

\subsection{The early interval}\label{st:s:early}
Let $\chi_1$ be a fixed smooth even function of $Y$, equal to $1$ for $.7\le|Y|\le1.3$ and supported in $\frac12\le|Y|\le\frac32$. Write $V_{\rm ext}=\chi_1(V_0^\sharp+V_1)$, extended by zero off this band. On $[0,t_0]$ we solve
\begin{equation}\label{st:Wearly}
\mathcal AW+\mathbf V\cdot\nabla W=0,\qquad\mathbf V=\nu K_dW+V_{\rm ext},
\end{equation}
with the given value $W(t_0)$ at the right endpoint.

\begin{lemma}\label{st:early}
There is a unique classical solution with bounded $W$ and bounded spatial gradient. It takes values in $[0,1]$, with $W=1$ for $|Y|\le.85$ and $W=0$ for $|Y|\ge1.15$. If $m\ge2$ and $l$ is large in terms of $m$, its spatial derivatives through order $m$ are bounded and jointly continuous, and $u=W-W_b$ satisfies $|\partial_X^i\partial_Y^ju|\le e^{-c_0L/2}$ on $[0,t_0]\times\mathbb R^2$ for $i+j\le m$.
\end{lemma}
\begin{proof}
Fix $m\ge2$ and take $l$ large enough also for Lemma \ref{st:slow} at order $m+1$. Thus $\nabla W_b$ is bounded in $C_b^m$, where the norm is the sum of the suprema of the spatial derivatives through the indicated order.

\emph{Terminal comparison.}
At $t_0$ put $F_b(X,y)=f_b(t_0,\lambda(t_0)X,y)$ and $F(X,y)=Z(t_0,\lambda(t_0)X,y)$. On each closed band $I$ of $E$, the estimates in the proof of Lemma \ref{st:slow}(ii), \eqref{st:Zs0} and $\lambda(t_0)=Q^{A_1}$ give
\[
 \|F_b\|_{C_b^{m+1}}\le C_m\varepsilon_*^3,\qquad
 \delta_*:=\|F-F_b\|_{C_b^m}\le Q^{C_m}\omega_e .
\]
Here the $X$-derivatives of the difference cost at most $Q^{mA_1}$, absorbed into the exponent. Both vertical perturbations have Lipschitz constant at most $1/2$. Let $\pi_I$ denote projection onto $I$ and solve
\[
 \eta=Y-F(X,\pi_I\eta),\qquad \eta_b=Y-F_b(X,\pi_I\eta_b).
\]
Contraction gives globally Lipschitz functions of $(X,Y)$ and $|\eta-\eta_b|\le 2\delta_*$. In the image of the open band these are the ordinary inverses for the respective graphs.

Write the contribution of $I$ to \eqref{st:W} as $b_I(\eta)$ with $b_I(r)=\int_r^\infty p\,1_I$. In the open image, each positive-order inverse derivative through order $m$ is a polynomial in derivatives of $F$ through that order and $(1+F_y)^{-1}$ at $(X,\eta)$. This follows inductively by moving $F_y D^j\eta$ to the left. Evaluate these polynomials at the clamped labels $\pi_I\eta,\pi_I\eta_b$ for the respective graphs. Their values differ by at most $C_m\delta_*$, since projection is nonexpansive, the denominators are bounded below by $1/2$ and only the background needs one more derivative to change labels.

Each positive-order derivative of $b_I(\eta)$ in the image is a sum of products of these polynomials with a derivative of $p\,1_I$ at the label. At the clamped label these expressions vanish outside the image. They hold at either edge by induction, since every derivative of the weight is flat there and the labels are Lipschitz. Each preceding expression, including the primitive, differs from its edge value by $o(|h|)$ for a displacement $h$ there. The comparison costs $C_m\delta_*$ even if the point lies in only one image. At order zero use the Lipschitz bound of the primitive. Summing the two bands gives $W(t_0)\in C_b^m$ and
\begin{equation}\label{st:ut0}
|\partial_X^i\partial_Y^ju(t_0)|\le Q^{C_m}\omega_e\qquad(i+j\le m,\ l\ge l(m)).
\end{equation}

\emph{Local construction at fixed scales.}
Put $z=P_t(X,Y)=(\lambda(t)X+\beta_\circ(t)Y,Y)$, with $\beta_\circ(t)=\int_t^{t_0}\lambda(r)b_*(r)\,dr$ in physical time. Then $\mathcal A z=0$ by \eqref{st:lam} and Lemma \ref{st:t}(i). Both $P_t$ and $P_t^{-1}$ are uniformly bounded on $[0,t_0]$ at fixed scales by (H1) and that lemma. Changing variables in the convolution and using the chain rule, \eqref{st:Wearly} is equivalent, for $v(t,z)=W(t,P_t^{-1}z)$, to
\[
 \partial_t v+D_zv\,U[v]=0,\qquad U[v]=k^P_t*v+E^P,\qquad
 k^P_t(z)=\frac{\nu(t)}{\det P_t}P_t(J\nabla G_d)(P_t^{-1}z),
\]
where $E^P(t,z)=P_tV_{\rm ext}(t,P_t^{-1}z)$. The equivalence holds also for one-sided time derivatives at the endpoints. At fixed $d$, $\nabla G_d\in L^1(\mathbb R^2)$ by compact support and $\alpha<1$. Approximation by continuous compactly supported functions shows that $t\mapsto k^P_t$ is continuous in $L^1$. The spatial derivatives of $E^P$ of every order are jointly continuous and bounded by (H3), (H4) and Lemma \ref{st:ext}. For $V_1$ the cutoff band stays a positive distance from the support of $\vartheta$, so time continuity in $L^1$ in (H4) suffices.

Consider an interval $[t_*-\Delta,t_*]\subset[0,t_0]$ with terminal value $v_*=W(t_*,P_{t_*}^{-1}\cdot)\in C_b^m$. Let $B_*\ge1$ bound $\|k^P_t\|_1$ and the suprema of the spatial derivatives through order two (including the values) of $v_*$ and $E^P$, using operator norms. Take $K_*=17B_*^2$ and $\Delta K_*\le1/8$. Iterate from $v_*$ constant in time, transporting $v_*$ backwards at each step by the velocity of the preceding iterate. Work with jointly continuous pairs $(w,D_zw)$ with both entries bounded by $16B_*$ and spatially Lipschitz with constant $16B_*$. This is a complete space for the uniform distance of the pairs (maximum norm). Indeed the first-order Taylor remainder is bounded by $16B_*|z-z'|^2$, an inequality preserved in the limit that identifies the derivative.

For a frozen $w$ in this space, $U[w]$ and $D_zU[w]$ have bounds and spatial Lipschitz constants at most $K_*$, by passing the derivative onto $w$. They are jointly continuous by $L^1$ continuity of the kernel and dominated convergence with a fixed kernel. Write $\Phi_{s,t}(z)$ for the characteristic of $U[w]$ starting at $z$ at time $t$ and evaluated at $s\in[t,t_*]$. The integral equation is a contraction on continuous paths on the whole plane. Its spatial derivative $A_{s,t}$ satisfies
\[
 A_{s,t}=I+\int_t^s D_zU[w](r,\Phi_{r,t})A_{r,t}\,dr.
\]
The inverse of the identity minus this linear integral operator has norm at most $2$, since the operator norm is at most $\Delta K_*$. Thus $\|A\|_\infty\le2$, and subtraction at two starting points gives $\operatorname{Lip}_z A\le8\Delta K_*\le1$. These identities follow by difference quotients in the path equation, whose Taylor remainder is quadratic. The path and derivative are jointly continuous, as is seen by rescaling $[t,t_*]$ to $[0,1]$ in the two contraction equations. The update $v_*\circ\Phi_{t_*,t}$ consequently lies in the same space. Its gradient is bounded by $2B_*$ and has spatial Lipschitz constant at most $4B_*+B_*$.

If two frozen velocities and their first derivatives differ by at most $b'$ in supremum norm, subtraction gives path difference at most $2\Delta b'$ and tangent difference at most $4\Delta(b'+2K_*\Delta b')\le5\Delta b'$. By the chain rule the updated pairs differ by at most $9B_*\Delta b'$. Since $b'$ can be taken equal to $B_*$ times the distance of the input pairs, the iteration contracts by a factor at most $1/2$. Its limit $v$ is constant along its own characteristics. Each characteristic extends in both time directions within the interval by the uniform bounds on the velocity and its derivative. Comparing $v(s,z)$ with $v(s,\Phi_{s,t}(z))$ as $s\to t$ along the characteristic through $(t,z)$ gives $\partial_t v=-D_zv\,U[v]$, also at the ends by one-sided limits. Conversely every classical solution has the characteristic representation. For two bounded solutions with bounded gradients and the same terminal data, integrate their difference along the second velocity. Its source is bounded by $\|D_zv\|_\infty\|k^P_t\|_1$ times the spatial supremum of the difference, with $v$ the first solution. Gronwall's inequality gives uniqueness on every common interval ending at $t_*$.

\emph{Higher spatial derivatives.}
We recover the order $m$ on the same interval. Suppose that $v$ has bounded, jointly continuous spatial derivatives through order $n$, $1\le n<m$, and put
\[
 \omega_n(\delta)=\sup_{t,\ |z-z'|\le\delta}|D_z^nv(t,z)-D_z^nv(t,z')| .
\]
For every $\epsilon>0$ the oscillation of $D_z^nU[v]$ at distances at most $2\delta$ is bounded by
\[
 C_\epsilon\delta+\epsilon\omega_n(2\delta).
\]
Indeed $D_z^n$ passes onto $v$. By compactness of the family $k^P_t$ in $L^1$ we can approximate each member to within $\epsilon$ by one of finitely many smooth compactly supported kernels. On the smooth part move one more derivative to the kernel, whose derivative has uniformly bounded $L^1$ norm for this finite family. For the remainder take the difference of the two translates of $D_z^nv$. The exterior field contributes only a Lipschitz term.

This estimate passes to $D_z^nv$ at distances at most $\delta$. To see this, use the flow of $U[v]$ and differentiate its integral equation through order $n$. At each order $j\ge1$ the term containing $D_z^j\Phi$ has the same linear operator as in the equation for $A$. For $j\ge2$ all other terms are products of $D_z^iU[v]$ along the path, $2\le i\le j$, with $i$ positive-order derivatives of $\Phi$ of orders summing to $j$. Successive differentiation is justified by the continuous coefficients and the bounded inverse above, or directly by taking difference quotients at each order. This gives bounded jointly continuous derivatives of $\Phi$ of orders $1$ through $n$. Two paths starting within $\delta$ stay within $2\delta$. Subtract the order-$n$ equations along them. Lower derivatives of the velocity and positive-order derivatives of the paths of order below $n$ have Lipschitz bounds. The difference of $D_z^n\Phi$ on the right is absorbed using the same inverse, and the only remaining term requiring a modulus is the difference of $D_z^nU[v]$ along the paths. For $n=1$ this is the difference of the two coefficients in the equation for $A$. Applying the chain rule to $v=v_*\circ\Phi_{t_*,t}$ uses only bounded derivatives of $v_*$ through order $n+1$. Consequently
\[
 \omega_n(\delta)\le C'_{\epsilon}\delta+C'\epsilon\omega_n(2\delta),
\]
where $C'$ depends on the existing bounds, independently of $\epsilon,\delta$. Choose $C'\epsilon\le1/4$. Iterating $q$ times gives $\omega_n(\delta)\le2C'_\epsilon\delta+2\cdot4^{-q}\|D_z^nv\|_\infty$. Thus $D_z^nv$ is uniformly Lipschitz in space, without any initial assumption of uniform continuity at order $n$.

At each time, $D_z^nv$ now has bounded weak derivatives represented by its almost everywhere derivatives. For each fixed evaluation point, Rademacher's theorem \cite[Ch.~2]{ErnGuermond} and dominated differentiation against $k^P_t$ give a classical derivative of $k^P_t*D_z^nv$ there, bounded by $\|k^P_t\|_1\operatorname{Lip}_z(D_z^nv)$. To see joint continuity near a given time, approximate its kernel in $L^1$ by a single smooth compactly supported kernel. The derivative error is bounded by the $L^1$ error times the same Lipschitz constant, uniformly in space, and remains small for nearby times. With the smooth kernel the derivative falls on the kernel and continuity follows by dominated convergence. Hence $U[v]$ has bounded jointly continuous spatial derivatives through order $n+1$. Applying the flow differentiation argument once more and composing with $v_*$ gives the same conclusion for $v$. This completes the induction. It uses no derivative of the terminal perturbation beyond order $m$. The extra background derivative in the terminal comparison and in the source estimate below comes from Lemma \ref{st:slow} at order $m+1$.

\emph{Restart.}
Returning through $P_t$ preserves these bounds at fixed scales. The step length above can be chosen uniformly at every restart with bounded spatial $C_b^2$ norm, and higher orders already present are propagated over that step. The weighted estimates below apply on every closed interval of existence ending at $t_0$. Once they bound $W$ in $C_b^m$ there uniformly, we can restart within one step of any putative left endpoint and use uniqueness on the overlap. This extends the solution to $0$ without requiring a limit in the global $C_b^m$ norm at the endpoint.

\emph{Vertical displacement.}
Transport preserves $0\le W\le1$. For estimates uniform in $d$, note that
\[
 \sup_Y\int_{|Y'|\le5/4}\int_{\mathbb R}|\nabla G_d(r,Y-Y')|\,dr\,dY'\le C.
\]
Indeed $|\nabla G_d(r,v)|\le C|(r,v)|^{-1-\alpha}$, integrable near zero and integrable in $r$ at infinity on any such band. As long as $W$ vanishes for $|Y|\ge5/4$, the vertical speed is thus at most $C\nu+\varepsilon_*$ by Lemma \ref{st:ext}. By Lemma \ref{st:t}(ii) the total vertical displacement from $t_0$ is at most $CQ^{-1000}+T\varepsilon_*<1/100$. At $t_0$ the plateau extends to $.865$ and the support to at most $1.135$, since $\varepsilon_0\le1/10$ and $|Z|\le1/32$. This gives the claimed stronger margins $.85$ and $1.15$ throughout the interval of existence. Indeed a first exit from $|Y|<5/4$ for the transported support is excluded by these strict margins and the uniform bound on vertical speed at fixed scales.

As $\chi_1=1$ on the support of $\nabla W_b$, Lemma \ref{st:slow}(ii) shows
\begin{equation}\label{st:ueq}
\mathcal Au+\mathbf V\cdot\nabla u=-(\nu K_du+\chi_1V_1)\cdot\nabla W_b .
\end{equation}
For $0\le t\le t_0$ let
\[
p_1(t)=\frac{\lambda(t_0)}{\lambda(t)},\quad\pi(t)=\max_{t\le t'\le t_0}\frac{\lambda(t')}{\lambda(t_0)},\quad\mathsf N=Q^5,\quad[u](t)=\max_{i+j\le m}(\mathsf N\pi)^{-j}p_1^i\,|\partial_X^i\partial_Y^ju(t)|_{C^0}.
\]
Lemma \ref{st:t}(i) gives $p_1\le l^2$ and $\pi\ge1$, $1\le p_1\pi\le l^2$, $\pi\le e^{Cl}$. Since $p_1'=2\chi p_1$, we get from \eqref{st:ueq}, for $\beta=(i,j)$ and $\partial^\beta=\partial_X^i\partial_Y^j$,
\begin{equation}\label{st:comm}
\begin{aligned}
(\mathcal A+\mathbf V\cdot\nabla)(p_1^i\partial^\beta u)=-p_1^i\Bigl\{&j\,b_*\,\partial_X^{i+1}\partial_Y^{j-1}u+\sum_{0\ne\beta'\le\beta}\tbinom\beta{\beta'}\partial^{\beta'}\mathbf V\cdot\nabla\partial^{\beta-\beta'}u\\
&+\partial^\beta\bigl[(\nu K_du+\chi_1V_1)\cdot\nabla W_b\bigr]\Bigr\}.
\end{aligned}
\end{equation}
Here and below the shear term is absent when $j=0$. At $|\beta|=m$, \eqref{st:comm} means the identity integrated along the characteristics. To obtain it, differentiate the identity for $u$ composed with the flow in its starting point through order $m$. The chain rule and the invertibility of the spatial flow derivative give the displayed commutators, without using any derivative of $u$ of order $m+1$.

Let $R_\beta$ be the right-hand side. Since $\pi$ is nonincreasing in $t$, integration backwards gives
\[
 {}[u](t)\le[u](t_0)+\int_t^{t_0}\max_{\beta=(i,j),\ i+j\le m}
 (\mathsf N\pi(t'))^{-j}|R_\beta(t')|_{C^0}\,dt'.
\]
All suprema here are measurable, being suprema over a countable dense set of spatial points. We estimate the weighted terms, writing $\beta'=(i',j')$.

\emph{Shear.} Its contribution is at most $m|b_*|(\mathsf N\pi p_1)^{-1}[u]\le C_mQ^3\mathsf N^{-1}[u]$, since $|b_*|\le2C_HH_p\le Q^3$ for large $l$.

\emph{Commutators.} The terms with the first and with the second component of $\mathbf V$ are at most
\begin{equation}\label{st:cw}
C_m(\mathsf N\pi)^{-j'}p_1^{i'-1}|\partial^{\beta'}\mathbf V_1|\,[u]\qquad\text{and}\qquad C_m(\mathsf N\pi)^{1-j'}p_1^{i'}|\partial^{\beta'}\mathbf V_2|\,[u] .
\end{equation}
Since $i'+j'\ge1$ and $p_1^{-1}\le\pi$, $\pi\le l^2p_1^{-1}$, the weights in \eqref{st:cw} are at most $l^{2m}$ and $\mathsf N l^{2m}$, respectively. We have $\mathbf V=\nu K_db+\nu K_d(W_b-b)+\nu K_du+\chi_1(V_0^\sharp+V_1)$. The spatial derivatives through order $m$ of the first two terms are bounded by $C_m\nu$ by the uniform band integral, and those of the last one are at most $\varepsilon_*$. For the third one
$|\partial^{\beta'}K_du|\le C|\partial^{\beta'}u|_{C^0}\le C(\mathsf N\pi)^{j'}p_1^{-i'}[u]$, and \eqref{st:cw} is at most $C_m\nu\mathsf N\pi[u]^2$.

Here we used the uniform band integral above, with derivatives passed to the scalar. In the first component the remaining factor is $p_1^{-1}\le\pi$, and in the second it is $\mathsf N\pi$.

\emph{Source.} For $0\le\beta'\le\beta$, the term $\nu\partial^{\beta'}K_du\cdot\nabla\partial^{\beta-\beta'}W_b$ contributes at most $C_m\nu l^{2m}[u]$, since the remaining weight $p_1^{i-i'}(\mathsf N\pi)^{j'-j}$ is at most $l^{2m}$. Here we use $m+1$ derivatives of $W_b$. By Lemma \ref{st:ext}(c) the term with $V_1$ contributes at most $C_ml^{2m}R_be^{-c_1L}$.

\emph{Continuation.} We may thus take
\[
 \alpha_1=C_m\bigl(Q^3/\mathsf N+\mathsf N l^{2m}(\nu+\varepsilon_*)\bigr),\qquad
 \alpha_2=C_m\nu\mathsf N\pi .
\]
Using $\int_0^{t_0}\nu\,dt\le Q^{-1000}$, $T\le L^{40}$ and \eqref{st:eps}, we get
\[
 \begin{aligned}
 {}[u](t)&\le B_u(t):=a+\int_t^{t_0}\bigl(\alpha_1+\alpha_2[u]\bigr)[u]\,dt',
 &a&=[u](t_0)+e^{-c_1L/2},\\
 \int_0^{t_0}\alpha_1\,dt'&\le Q^{-1},
 &\int_0^{t_0}\alpha_2\,dt'&\le e^{Cl}.
 \end{aligned}
\]
By \eqref{st:ut0}, $c_0\le c_1/16$ and $\omega_e=Q^{C_6}L^{-78}e^{-c_0L}$ we have $0<a\le Q^{C_m}\omega_e$ and $ae^{Cl}\le1/16$. On each compact interval of existence $B_u$ is continuous by local boundedness and measurability of $[u]$. If $B_u\le2a$ on $[t,t_0]$, then
\[
 B_u(t)\le a+2aQ^{-1}+4a^2e^{Cl}<2a .
\]
Since $B_u(t_0)=a$, this precludes a first contact with $2a$ going backwards. No continuity in time of the highest derivative in the global supremum norm is required. It follows that
\[
 |\partial_X^i\partial_Y^ju|\le(\mathsf N\pi)^jp_1^{-i}[u]\le e^{C_ml}Q^{C_m}\omega_e\le e^{-c_0L/2}
 \qquad(i+j\le m),
\]
because $l=L^{4/5}$. This bounds $W$ in $C_b^m$ and therefore extends the solution to $0$. Take $m=2$ first, and use uniqueness to identify the solutions for the other admissible orders.
\end{proof}

\subsection{Velocity near the centre, and proof of (S1)--(S4)}\label{st:s:vel}
\begin{lemma}\label{st:vel}
Let $W$ be measurable with $0\le W\le1$, $W=1$ for $|Y|\le.85$ and $W=0$ for $|Y|\ge1.15$. In (i) use the uniform bound for $W-b$, also for merely measurable $W$.
\begin{itemize}
\item[(i)] $|K_dW|\le C$ and $|(K_dW)_2|\le C|W-b|_{C^0}$ for $|Y|\le\frac32$. For $|Y|\le\frac12$ and every $\beta$, $|\partial^\beta(K_dW-(U_d,0))|\le C_\beta|W-b|_{C^0}$, where $U_d(Y)=\int dr\int_Ep(y')G_d(r,Y-y')dy'$.
\item[(ii)] If $W$ has the level sets $y+Z$ with an admissible function $Z$, then $|W-b|_{C^0}\le C|Z|_{C^0}$, and
\[
D(K_dW)(0)=\begin{pmatrix}0&U_d'(0)\\0&0\end{pmatrix}+\int_{\mathbb R}dr\int_Ep(y')\,D_{(r,v)}J\nabla G_d(r,-y')\,Z(-\lambda r,y')\,dy'+O(|Z|_{C^0}^2).
\]
The integral defines a bounded linear map on $C_b^0(\mathbb R\times E)$ with the uniform norm. For $Z=\epsilon Z_1$, $\epsilon\in\mathbb R$, its entry in the second row and first column is $\epsilon\,\beta_1(\lambda,d)$ with
\[
\beta_1(\lambda,d)=2\lambda^2\,\frac{2\int_{E_+}G_{\lambda,d}\,\phi\,\xi\,dy}{|f_+|_{C^0(E)}},
\]
where $\xi$ and $f_+$ are as in Proposition \ref{ev:wave}. There are $d_*\ge8$ and $\delta_*>0$, independent of the scales, such that $c\le\beta_1(\lambda,d)\le C$ if $d\ge d_*$ and $|\lambda-\lambda_f|\le\delta_*$. In particular this holds for the present $d$ and $|\lambda-\lambda_f|\le Q^{-1/2}$ for large $l$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Even for bounded measurable $W$, the derivative of $G_d*W$ is $(DG_d)*W$.
Indeed the latter is continuous by continuity of translations in $L^1$.
For fixed $x,h$ the segment $x+th-y$, $0\le t\le1$, misses the singularity
for almost every $y$. Integrate the fundamental theorem of calculus along
these segments. The absolute double integral is at most
$\|W\|_\infty |h|\|DG_d\|_1$, so Fubini gives the increment as
$\int_0^1((DG_d)*W)(x+th)h\,dt$. Continuity proves the derivative formula.

We have $|\partial^\beta G_d(z)|\le C_\beta|z|^{-\alpha-|\beta|}$ and $\int_{|v|\le3}|\nabla G_d|\,dr\,dv\le C$. The first claim follows, and since $K_db$ depends on $Y$ only and has the second component zero, $(K_dW)_2=(K_d(W-b))_2$. For $|Y|\le\frac12$ we have $K_db=(-\partial_Y(G_d*b),0)=(U_d,0)$, because $b'=-p$. The function
$W-b$ vanishes unless $.85\le|Y|\le1.15$. So only points with $|v|\ge.35$ enter in $\partial^\beta K_d(W-b)$, and $\int_{.35\le|v|\le2}|z|^{-1-\alpha-|\beta|}dr\,dv\le C_\beta$.

(ii) For two admissible graphs $Z,\tilde Z$ at a common horizontal argument $x$, write $\delta=\sup_{y\in E}|Z(x,y)-\tilde Z(x,y)|$. The indicators in \eqref{st:W} differ only if $|Y-y'-Z(x,y')|\le\delta$. The derivative of $y'\mapsto y'+Z(x,y')$ is at least $31/32$ on each component of $E$. Thus the set where the indicators differ has length at most $4(32/31)\delta$. Multiplication by $\sup|p|$ gives a bound $C\delta$ for the difference of the two functions, uniform in $Y$ and valid even at the ends of the transition regions. Taking $\tilde Z=0$ gives the first inequality. Also, by \eqref{st:W},
\[
G_d*(W-b)(X,Y)=\int_{\mathbb R}dr\int_Ep(y')\int_0^{Z(\lambda(X-r),y')}G_d(r,Y-y'-v)\,dv\,dy' .
\]
After the substitution $r\to X-r$ the derivatives with respect to $X$ and $Y$ fall on $G_d$. This gives the formula, since $D^2G_d$ and $D^3G_d$ are integrable with respect to $r$, uniformly for $.35\le|v|\le2$. The entry in question is
$\int dr\int p(y')\,\partial_r^2G_d(r,y')\,Z(-\lambda r,y')\,dy'$. For $Z=\epsilon Z_1$ it equals $2\epsilon\lambda^2\operatorname{Re}\int_EpG_{\lambda,d}e_+dy'$. From $-\overline{e_+(-y)}=e_+(y)$ and $\operatorname{Re}e_+=\xi/(\phi|f_+|_{C^0})$ on $E_+$ we get
$\operatorname{Re}\int_EpG_{\lambda,d}e_+=2\int_{E_+}G_{\lambda,d}\phi\xi/|f_+|_{C^0}$. By Lemma \ref{fr:smooth}(i),(iii) we have $\xi\ge\frac12a\phi$ and $\frac12a\le|f_+|_{C^0}\le C\|\xi\|\le C'a$. By Lemma \ref{fr:lambda} the frequencies $\lambda_f$ lie in a compact subinterval of $(0,\infty)$, so $G_{\lambda_f}$ has a uniform positive lower bound on $E_+$. Take $\delta_*$ small enough that $\lambda$ stays in a slightly larger compact subinterval. Lemmas \ref{nl:Gk}(c) and \ref{fr:kernels}(iv) give $|G_{\lambda,d}-G_{\lambda_f}|\le C(d^{-1-\alpha}+|\lambda-\lambda_f|)$ there. Decreasing $\delta_*$ and increasing $d_*$ makes the error less than half the lower bound, proving both estimates since $\int_{E_+}\phi^2=1$.
\end{proof}

\begin{proof}[Proof of (S1)--(S4)]
\emph{(S1).} $W$ is of class $C^1$ on $[0,t_0]\times\mathbb R^2$ and on $[t_0,T]\times\mathbb R^2$. Its spatial gradients agree at $t_0$ because the two traces agree there as functions of $(X,Y)$. On both intervals
\[
\operatorname{supp}\nabla W(t)\subset\{.85\le|Y|\le1.15\}.
\]
On this set $\chi_1=1$, so \eqref{st:Wlate} and \eqref{st:Wearly} give the same time derivative at $t_0$. Off the set both time derivatives vanish. Thus $W$ is $C^1$ across the join. It is even for $t\ge t_0$ by the symmetry of $Z$ and for $t\le t_0$ by uniqueness. By admissibility, Lemma \ref{st:slow}(ii) and Lemma \ref{st:early} we have $|\nabla W|\le C\le Q$. Within $|X|\le R_b$ the indicated support lies in the domain in (H3) and is separated from $|Y|\le 2\gamma$ in (H4). In this region we extend the products with $\nabla W$ by zero wherever the exterior fields are undefined. The residual is then $(V_0-V_0^\sharp)\cdot\nabla W$, bounded by $Ce^{-3M_a}\le e^{-2M_a}$ by Lemma \ref{st:ext}(a).

\emph{(S2).} By Lemma \ref{st:vel}, \eqref{st:Zbd} and $\nu\,dt=ds$,
\[
\begin{aligned}
\int_0^T\sup_{X\in\mathbb R,\,|Y|\le\frac12}|(\nu K_dW)_2|\,dt
&\le C\int_0^{t_0}\nu\,dt+C\int_I\varepsilon_*^2\,ds+C\int_J(r+\varepsilon_*^2)\,ds\\
&\le C\bigl(Q^{-1000}+Q^2\varepsilon_*^2+r_0h^{-1}\bigr)\le L^{-37}\le\frac\gamma8 .
\end{aligned}
\]

\emph{(S3).} Let $\omega\in C_c^\infty(\mathbb R^2)$ be even and nonnegative with $\int\omega=1$ and support in the unit disc, $\omega_\epsilon(z)=\epsilon^{-2}\omega(z/\epsilon)$ with $\epsilon=e^{-4M_a}$, and let $\varrho_1(X)$ be an even smooth function, $\varrho_1=1$ for $|X|\le.6$, $\varrho_1=0$ for
$|X|\ge.9$, $0\le\varrho_1\le1$. We define
\begin{equation}\label{st:q0}
q^0(z)=\bigl(\omega_\epsilon*[\varrho_1(X/R_b)\,W(0,X,Y)]\bigr)(z/w).
\end{equation}
This function is even and takes values in $[0,1]$. For $\epsilon<.1$ and $R_b\ge1$ its support and plateau have the margins in (S3), since $W=1$ for $|Y|\le.85$ and $W=0$ for $|Y|\ge1.15$. For $|z_1|\le R_bw/2$ the cut-off is one throughout the averaging disc, so the error is at most $\epsilon\sup|\nabla W|\le e^{-2M_a}$. For $i\le m$ and $l\ge l(m)$, Lemma \ref{st:early} and $W_b(0)=b$ bound the derivatives of order $i$ of $W(0)$ by $C_i$. Applying the product rule before convolution gives $w^i|D^iq^0|\le C_i$. Here we take $l(m)$ large enough for Lemmas \ref{st:slow} and \ref{st:early}, including the background estimate of order $\max(m,2)+1$. At every fixed scale and for \emph{all} $i$, differentiating the mollifier instead gives
\[
 w^i|D^iq^0|\le\|D^i\omega_\epsilon\|_{L^1}=\|D^i\omega\|_{L^1}e^{4iM_a}.
\]
These bounds have the stated dependencies since $M_a=Q^{C_M}$.

To make a single choice for all orders, take for each $n\ge0$ a threshold $l_n$ sufficient for the construction through order $n+2$, including continuous dependence below. Enlarge these thresholds so that they are nondecreasing and $l_n\ge n+1$. For $l\ge l_0$ take the largest $n$ with $l_n\le l$. This choice precedes $H_p,T,w$ and all four input paths. It tends to infinity with $l$, so the same assignment has the asserted bounds at every fixed order once $l$ is large enough.

\emph{(S4).} Write
\[
 A(t)=D(K_db)(0)+\iint (DJ\nabla G_d)(-X',-Y')\,(W(t,X',Y')-b(Y'))\,dX'\,dY'.
\]
The difference vanishes for $|Y'|<.85$. As in Lemma \ref{st:vel}(i), differentiation of this term at the origin is therefore legitimate. The integrand is bounded by $C|(X',Y')|^{-2-\alpha}1_{\{.85\le|Y'|\le1.15\}}$, which is integrable. The continuity of $W$ and dominated convergence now give $A\in C([0,T];\mathbb R^{2\times2})$ including at $t_0$. The matrix is trace free because $K_dW$ is divergence free.
By Lemma \ref{nl:U}(b), whose proof works for all $|y|\le\frac32$, $|U_d'(0)-U'(0)|\le Cd^{-1-\alpha}$, and \eqref{nl:Uform} gives $\beta_0=U'(0)=2(1-\alpha)g_0\int_{E_+}py^{-\alpha}dy>0$. If $s(t)\le s_e$, then $|W-b|\le C\varepsilon_*^2$ by \eqref{st:Zbd}, respectively by Lemmas \ref{st:slow}(ii)
and \ref{st:early}, and Lemma \ref{st:vel}(i) shows that the difference is at most $C(\varepsilon_*^2+d^{-1-\alpha})$. For every $n$ the numbers $Q^n(\varepsilon_*^2+d^{-1-\alpha})$ are bounded for all $l$, by a constant which depends on $n,\alpha,C_M$ only. This proves the claim. Let $s\in J$. We insert $Z=rZ_1+(Z-rZ_1)$ in Lemma \ref{st:vel}(ii) and use \eqref{st:Zbd}. All entries of $D(K_dW)(0)$ differ from those of $\bigl(\begin{smallmatrix}0&\beta_0\\0&0\end{smallmatrix}\bigr)$ by at most $C(r+\varepsilon_*^2+d^{-1-\alpha})$, and
$|A_{21}-\beta_1(\lambda,d)r|\le C(L^{-75}r+\varepsilon_*^2+r^2)$. Since $r\le L^{-78}$ and $\varepsilon_*^2+d^{-1-\alpha}=o(L^{-400})$, Lemma \ref{st:vel}(ii) and $\beta_0>0$ give the bounds with $c,C$ depending on $\alpha$ and $\phi$ only. Finally, on $J$,
\[
\partial_sA=\iint(DJ\nabla G_d)(-X',-Y')\,\partial_sW(X',Y')\,dX'dY',\qquad|DJ\nabla G_d(z)|\le C|z|^{-2-\alpha},
\]
where by \eqref{st:Wlate} $\partial_sW=-(2\chi\nu^{-1}X+\hat BY)\partial_XW-(K_dW+\nu^{-1}(V_0^\sharp+V_1))\cdot\nabla W$, and $\partial_sW=0$ unless $.85\le|Y|\le1.15$. Here $\chi\nu^{-1}+\hat B\le Q^{-1/2}$, $|\partial_XW|\le C|\lambda\partial_xZ|_{C^0}$, $|(K_dW)_2|\le C|Z|_{C^0}$ and $|V_0^\sharp+V_1|\le\varepsilon_*$ on the support of $\nabla W$. Also $\nu^{-1}\le2$ on $J$ by \eqref{st:lam} and $\lambda\le2\lambda_f$. As
$(1+|X|)|z|^{-2-\alpha}$ is integrable on $.35\le|Y|\le2$ for $\alpha>0$, these bounds justify differentiation under the integral and yield $|\partial_sA|\le C(|Z|_{C^0}+|\lambda\partial_x Z|_{C^0}+\varepsilon_*)\le CL^{-78}$.
\end{proof}

\subsection{Continuous dependence: proof of (S5)}\label{st:s:cont}
We use the following simple fact.
\begin{lemma}\label{st:abstract}
Let $E_{\rm amb}$ be a vector space with a norm $|\cdot|'$, let $E_n\subset E_{\rm amb}$, $n\in\mathbb N\cup\{\infty\}$, be Banach spaces with norms $\|\cdot\|_n$, $|\cdot|'\le K\|\cdot\|_n$, let $\mathfrak B_n=\{\|z\|_n\le\delta_*\}$, and let $\mathcal K_n:\mathfrak B_n\to\mathfrak B_n$ be contractions with the constant $\frac12$ and the fixed
points $z_n$. Suppose that $\zeta_n\in\mathfrak B_n$, $\zeta\in\mathfrak B_\infty$ and $|\zeta_n-\zeta|'\to0$ always imply $|\mathcal K_n(\zeta_n)-\mathcal K_\infty(\zeta)|'\to0$. Then $|z_n-z_\infty|'\to0$.
\end{lemma}
\begin{proof}
By induction on $i$ we have $|\mathcal K_n^i(0)-\mathcal K_\infty^i(0)|'\to0$ for every $i$, and $|z_n-\mathcal K_n^i(0)|'\le K2^{1-i}\delta_*$ for all $n\in\mathbb N\cup\{\infty\}$.
\end{proof}

Let $(M^n,b_0^n,V_0^n,\vartheta^n)$ converge to $(M,b_0,V_0,\vartheta)$ as in (S5). We fix $l,H,H_p,T,w$, all the constants and the auxiliary cut-offs. Bounds in this proof may depend on the fixed scales but are uniform in $n$. The topology of the data is metrizable. We will show $W^n\to W$ locally uniformly on $[0,T]\times\mathbb R^2$. This implies (S5). Indeed, the functions inside the convolution in \eqref{st:q0} have a common compact support and converge uniformly. All derivatives can be placed on the fixed mollifier, and the resulting functions $q^{0,n}$ also have a common compact support. Further,
\[
A^n(t)-A(t)=\iint(DJ\nabla G_d)(-X',-Y')(W^n-W)(t,X',Y')\,dX'dY'
\]
tends to zero uniformly in $t$ by dominated convergence applied to the time supremum of the absolute integrand, with the majorant used for (S4).

\emph{Step 1. The coefficients.} Uniform convergence of $M^n$ gives uniform convergence of the fundamental matrices by Gronwall's inequality. Thus $g^n,\lambda^n,\nu^n,\chi^n,b_*^n$ converge uniformly on $[0,T]$ by (H1). Since $\lambda$ is strictly decreasing near $t_0$ with $\lambda'(t_0)\ne0$, $t_0^n\to t_0$. Also $s^n(t)\to s(t)$ uniformly and $s_0^n\to s_0$. The derivatives $\nu^n$ of $s^n$ have a common positive lower bound at these fixed scales. Hence the inverse times $t^n(s)$ on $[s_0^n,0]$, extended by $t_0^n$ to the left, converge uniformly on $[-Q^2,0]$ to the analogous extension of $t(s)$. This follows by comparing the inverses at $\max(s,s_0^n)$ and $\max(s,s_0)$ and using the lower bound. Thus $\lambda^n,B^n,\hat B^n,\nu^n$ as functions of $s$, extended by constants to the left, converge uniformly. In either time variable $\lambda^n/\lambda\to1$ uniformly.

By \eqref{st:Psisharp} the functions $\xi\hat\Psi_0^{\sharp,n}$ and $\partial_Y\hat\Psi_0^{\sharp,n}$ converge uniformly for $t\in[0,T]$, $\xi\in\mathbb R$, $|Y|\le2$. This follows from uniform convergence of the finitely many Taylor coefficients before truncation on a common compact support. Their transforms after truncation are supported in $|\xi|\le2\Xi$. By the proof of Lemma \ref{st:ext}(c), on the set considered there and for $\xi\ne0$,
\[
 |\hat\Psi_1^n-\hat\Psi_1|\le C|\xi|^{-(1-\alpha)}e^{-|\xi|/8}|\vartheta^n(t)-\vartheta(t)|_{L^1}.
\]
The Gaussian integral in that proof also gives joint continuity of the limiting transform away from $\xi=0$, uniformly on compact subsets. These statements hold for the required vertical derivatives by Cauchy's inequality on smaller discs. Consequently at any fixed $k\ne0$ the rescaled coefficients in \eqref{st:resc} converge uniformly in time, also after composition with the extended inverse times on the late interval. At fixed scales an integrable majorant, uniform in $n$, follows from Lemma \ref{st:ext}. For the first part one can use a constant times the indicator of a fixed bounded frequency interval, and for the second a constant times $|k|^{\alpha-1}e^{-c|k|}$ with $c>0$ on the late interval, allowing a smaller $c$ for polynomial factors. These are majorants for Lebesgue densities, which we set to zero at the integers when using $\mathfrak m$.

\emph{Step 2. The slow part.} We identify the spaces for the different
data by using the weighted Fourier density itself as the coordinate. Set
$R_*=\varepsilon_*^3$ and $\mathcal B=L^1(dk;C([0,T];C^1(E)))$.
Let $U_nf=w_b^n\hat f$ and let $K_n=U_n\mathcal K_b^n U_n^{-1}$.
Omit the subscript for the limiting data. By Lemma \ref{st:slow} and
its proof, $K_n$ and $K$ contract the closed ball of radius $R_*$ in
$\mathcal B$ by a factor at most $1/2$ and send zero into the ball of
radius $R_*/4$. Thus $F_n=U_nf_b^n$ and $F=Uf_b$ have norm at most
$R_*/2$. We claim that for each fixed $G$ in this smaller ball,
\begin{equation}\label{st:gconv}
 \|K_n G-KG\|_{\mathcal B}\longrightarrow0.
\end{equation}

First, $\bar\lambda^n\to\bar\lambda$ uniformly, since taking running minima
does not increase the uniform distance. For each fixed frequency the
weights and their reciprocals converge uniformly in time. In the weighted
coordinates both integration operators in \eqref{st:duh} have the ratio
$w_b^n(t,k)/w_b^n(u,k)$ inside the integral, and the horizontal operator
also has the factor $i\lambda^n(u)k$. At each fixed $k$ these operators
converge on continuous paths. The proof of \eqref{st:duh} bounds their
path norms by $T$ and $Tl^2 Q^{C_3}/D$ uniformly in $k,n$. Hence they
converge strongly on $\mathcal B$ by dominated convergence and may also
be applied to convergent inputs. The two bounded multipliers of the
continuous splitting in Lemma \ref{st:slow} converge strongly by the
same argument. The weighted coefficients of the exterior polynomial and
of the separate $\partial_X\Psi_0^\sharp$ term converge in $\mathcal B$
by Step 1 and their common bounded frequency support.

For each multilinear term of degree $j$ on fixed weighted inputs
$G_1,\ldots,G_j$, the ratio of weights is
$w_b^n(t,\sum k_i)/\prod_i w_b^n(t,k_i)$. For products it is at most one.
For the internal term, retain the polynomial factors of the weights.
The estimate of Lemma \ref{nl:tame}, with
$1+\lambda^n|k|\le l^2(1+\bar\lambda^n|k|)$, then bounds the weighted
integrand in the time supremum norm by
$C_{j,l}\prod_i\sup_t|G_i(t,k_i)|_{C^1(E)}$.
For almost every tuple of frequencies this integrand converges uniformly
in time by Remark \ref{nl:param} and compactness of the ranges of the
continuous input paths. Dominated convergence and Lemma \ref{nl:push}
give convergence in $\mathcal B$. The same product bounds allow
convergent inputs, including the exterior coefficients, by telescoping.

For clarity, let $A_{n,j}$ denote the $j$-linear coefficient of the
nonlinear flux before the horizontal integration, $j\ge2$. The estimates
in the proof of Lemma \ref{st:slow} bound
$\sum_{j\ge2}j\|A_{n,j}\|R_*^{j-1}$ uniformly in $n$ at the fixed scales.
After a fixed scale factor the internal bound is $(8l^2 R_*)^{j-2}$ times a
polynomial in $j$. Here $8l^2R_*\le1/8$ by \eqref{st:eps}, and the exterior expansion is finite. On the smaller
ball each degree therefore contributes at most $C_l R_*2^{-j}$.
This proves \eqref{st:gconv}. In particular
\[
 \|F_n-F\|_{\mathcal B}\le2\|K_nF-KF\|_{\mathcal B}\longrightarrow0 .
\]
Removing the weights gives
$|f_b^n-f_b|'=\int\sup_{0\le t\le T}|\hat f_b^n-\hat f_b|_{C^1(E)}\,dk\to0$,
by the bound $1/w_b^n\le1$ and dominated convergence on the fixed path $F$.

\emph{Step 3. The remainder $z$.} The left end point $s_0^n$ of the interval on which $z^n$ is defined depends on $n$. Let $\theta_n(s)=\max(s,s_0^n)$ and $\theta(s)=\max(s,s_0)$ for $s\in[-Q^2,0]$. To extend a function from $[s_0^n,0]$ to the left as a constant means to compose it with $\theta_n$, and all functions
belonging to the $n$-th data, including the sources of the linear equations, are extended in this way; those belonging to the limit are composed with $\theta$. We have $\theta_n\to\theta$ uniformly. By Step 1 the extended functions $\lambda^n,B^n,\hat B^n,1/\nu^n$, and the times $t^n(\theta_n(s))$ which belong to them,
converge uniformly on $[-Q^2,0]$. For functions of $s\in[-Q^2,0]$ let $|z|'=\int\sup_s|\hat z(s,k)|_{C^1(E)}\,d\mathfrak m$, where the supremum is taken over the whole interval $[-Q^2,0]$. In the definition of $\mathcal Z$ use $s_0^n$ in place of $s_0$ to obtain $\mathcal Z_n$. Only the interval of constancy changes. The embedding constant in Lemma \ref{st:abstract} is uniform since $\mathsf w(\Lambda_0+\Lambda_1)$ is bounded at fixed scales independently of $n$. Let
$z_n\in\mathfrak B_n$, $z\in\mathfrak B$ and $|z_n-z|'\to0$. We show that $|\mathcal K^n(z_n)-\mathcal K(z)|'\to0$. It suffices to find in every subsequence a further subsequence with this property.

\emph{(a) The background.} Let $Z_0^n=f_b^n+\ell^n+\zeta_2$. Then $|Z_0^n-Z_0|'\to0$. For $f_b^n$ this follows from Step 2 and from $\sup_s|\hat f_b(t^n(\theta_n(s)),k)-\hat f_b(t(\theta(s)),k)|_{C^1(E)}\to0$ for almost every $k$, by dominated convergence. Here $\hat f_b(\cdot,k)$ is continuous in $t$. The function
$\hat\ell^n$ at the nonexceptional frequency $1$ converges to $\hat\ell$ uniformly on $[\max(s_0^n,s_0),0]$ by Lemma \ref{ev:cont}(ii), and it is Lipschitz continuous on $[s_0^n,0]$ with values in $C^1(E)$, uniformly in $n$, because it solves a linear equation with bounded coefficients and has the uniform bound in Lemma \ref{st:wave}(i). So the remaining interval, whose length is $|s_0^n-s_0|$, contributes
nothing in the limit. The convergence of $\zeta_2$ composed with $\theta_n$ follows from $r(\theta_n(s))\to r(\theta(s))$ uniformly and the summable majorant in Lemma \ref{st:wave}(ii).

\emph{(b) The sources.} For each \emph{output} $k\ne0$ decompose $\hat N^n(z_n)=N^{\prime,n}+N^{0,n}$ as in Lemma \ref{st:src}, with
\[
 N^{0,n}=(\gamma_d(\kappa)-\gamma(\kappa))\langle p,\hat z_n\rangle,\qquad\kappa=\lambda^nk .
\]
Use $N',N^0$ for the corresponding parts of the limit. Set both pairs of outputs to zero at the atom $k=0$ without evaluating $\gamma(0)$. Products and compositions in \eqref{st:N} are formed with their full inputs before restricting the output. For $k\ne0$ put
\[
 R_n(k)=\sup_{-Q^2\le s\le0}\Bigl(|N^{\prime,n}-N'|_{C^1(E)}+\min(1,|k|)|N^{0,n}-N^0|\Bigr).
\]
Then $R_n(0)=0$ by extension, and we claim that $\int_{|k|\le K}R_n\,d\mathfrak m\to0$ for each $K$.

At time $s$ evaluate every input of the $n$-th source at $\theta_n(s)$,
including the inverse time in the exterior coefficients. First replace
$f_b^n,\ell^n,\zeta_2\circ\theta_n,z_n$ and $(r\circ\theta_n)Z_1$ by their limits.
The errors tend to zero in the primed norm by (a), the assumption on $z_n$
and uniform convergence of the coefficient of the two first modes.

Here is the smallness check for Proposition \ref{nl:N2}(b) with zero background.
For each of the arguments $G=f_b,Z_0+z,(r\circ\theta)Z_1+\zeta_2\circ\theta$,
use the extended paths and put
\[
 H_G(k)=\sup_s(1+\lambda(s)|k|)|\widehat G(s,k)|_{C^1(E)},
\]
using $\lambda_f$ in the frozen term. Define $H^n_{G^n}$ with its own scale.
By \eqref{st:masses}, \eqref{st:zmass} and Lemma \ref{st:wave}, take the
scales large enough that each of these masses in $L^1(\mathfrak m)$ is at most
$1/128$, uniformly in $n$. Constant extension preserves the bounds.
Since $\inf_s\lambda(s)>0$, uniform convergence in Step 1 gives, eventually,
$1+\lambda^n(s)|k|\le2(1+\lambda(s)|k|)$ for every $s,k$.
At the new scale the two inputs therefore have combined mass at most
$3/128<1/32$. Thus the free difference estimate gives a vanishing error for
$\mathcal Q_d$ and $\mathcal Q^f$ in the claimed integral.
After replacement the fixed input has the single integrable majorant $2H_G$,
of mass at most $1/64$. No pointwise domination of all the moving inputs
by this function is needed.

Products are controlled by \eqref{nl:star}, and the compositions by the estimate for $T_6$ in Lemma \ref{st:src} with the exponential and polynomial output weights dropped. For the linear terms, $R_d(k)$ and $\min(1,|k|)|\gamma_d(\kappa)-\gamma(\kappa)|$ are uniformly bounded by Proposition \ref{nl:N5}(b). The remaining linear multipliers act on the frequencies of $\ell$ and $\zeta_2$, all with $|k|\ge1$, where they too are bounded.

With the graphs fixed, the multilinear terms converge by the product argument of Step 2, now using $\mathfrak m$ and the free factors of Proposition \ref{nl:N2}(b). The coefficients of the power series for the compositions converge by Step 1. Cauchy's inequalities and the small graph masses give the summable bounds used for $T_6$. In the frozen wave terms use also the uniform convergence of $r\circ\theta_n$. The linear multipliers are continuous in $|\kappa|>0$ and the scalar difference is controlled with its factor $\min(1,|k|)$. Dominated convergence proves the claim.

\emph{(c) The selected solutions.} By a diagonal extraction on bounded frequency intervals we can arrange $R_n(k)\to0$ for $\mathfrak m$-almost all $k$. For example, require the $j$-th extracted integral on $|k|\le j$ to be less than $2^{-j}$. The selected solutions vanish at $k=0$. For $k\ne0$ exclude the null sets in the source estimates for the countably many data and the exceptional frequencies of the limit, using $|k|$ in Lemma \ref{ev:cont}(i). The latter set is finite and contains no integer. At every remaining $k$ with $R_n(k)\to0$, the extended sources converge uniformly in $s$ in $C^1(E)$ since $\min(1,|k|)>0$. They are strongly measurable and uniformly bounded for this $k$. Indeed, the input paths are continuous, and the product integrals and series converge in the continuous path space for almost every output by Remark \ref{nl:param} and the majorants in (b).

Let $f_n=\mathcal K^n(z_n)^\wedge(\cdot,k)$ and $f=\mathcal K(z)^\wedge(\cdot,k)$. Lemma \ref{ev:cont}(ii) with $m=1$, using conjugation for $k<0$, gives uniform convergence in $C^1(E)$ on $[\max(s_0^n,s_0),0]$ and a time Lipschitz bound $C_k$ on each original interval. On the interval between the two left ends the additional error for the constant extensions is therefore at most $C_k|s_0^n-s_0|$, and to its left both are constant. Thus $\sup_{[-Q^2,0]}|f_n-f|_{C^1(E)}\to0$. On $|k|\le K$ Lemma \ref{st:lin} gives
\[
\sup_s|f_n|_{C^1(E)}\le C(L,K)\sup_s\bigl(|N^{\prime,n}|_{C^1(E)}+\min(1,|k|)|N^{0,n}|\bigr)\le C(L,K)\bigl(\mathsf M(k)+R_n(k)\bigr),
\]
where $\mathsf M=\sup_s(|N'|_{C^1(E)}+\min(1,|k|)|N^0|)$ belongs to $L^1(\{|k|\le K\},\mathfrak m)$ by Lemma \ref{st:src}. The constants here may depend on the fixed scales since the positive time weights are bounded above and away from zero there. For the difference the bound is $C(L,K)(2\mathsf M+R_n)$. Subtract $C(L,K)R_n$ from $\sup_s|f_n-f|_{C^1(E)}$ and take the positive part. Dominated convergence applies to this part and (b) bounds the subtracted integral. Thus
$\int_{|k|\le K}\sup_s|f_n-f|_{C^1(E)}\,d\mathfrak m\to0$. The part $|k|\ge K$ of $|\mathcal K^n(z_n)-\mathcal K(z)|'$ is at most $C(L)e^{-\rho_0K/2}$, because $\mathcal K^n(z_n)\in\mathfrak B_n$, $\mathcal K(z)\in\mathfrak B$ and $\rho\ge\frac12\rho_0$.
This proves $|\mathcal K^n(z_n)-\mathcal K(z)|'\to0$ for the extracted subsequence, hence for the original sequence by the subsequence criterion. Lemma \ref{st:abstract} gives $|z^n-z|'\to0$ for the fixed points.

\emph{Step 4. Late times and the joining values.} The extended graphs converge in the primed norm by Steps 2 and 3. They therefore converge uniformly in $(s,x,y)$, and the limit is uniformly continuous in $s$ with values in the uniform norm in $(x,y)$ by dominated convergence of its Fourier integral. Since $s^n(t)\to s(t)$ uniformly, we obtain uniform convergence of $Z^n(t,x,y)$ to $Z(t,x,y)$ on $\max(t_0^n,t_0)\le t\le T$ for all $x\in\mathbb R$, $y\in E$. Replacing $\lambda^n(t)X$ by $\lambda(t)X$ in the limiting graph costs $o(1)$ for $|X|\le K$ by admissibility and the positive lower bound on $\lambda$. The indicator estimate in Lemma \ref{st:vel}(ii) then gives uniform convergence of $W^n$ to $W$ there for every fixed $K$.

At the respective joining times the extended graph values are exactly their values at $s=-Q^2$. Moreover $\lambda^n(t_0^n)=Q^{A_1}=\lambda(t_0)$, so the horizontal arguments coincide for \emph{every} $X$. The same indicator estimate gives
\[
 d_n:=\|W^n(t_0^n)-W(t_0)\|_{L^\infty(\mathbb R^2)}\longrightarrow0 .
\]
On $[t_0^n,T]$ and $|X|\le K$, \eqref{st:Wlate} gives $|\partial_tW^n|\le C_K$ uniformly in $n$. Indeed, on the support of the gradient the drift is bounded there, the exterior velocities satisfy Lemma \ref{st:ext}, and Lemma \ref{st:vel}(i) bounds $K_dW^n$. Off that support the derivative vanishes. The bound also holds for $W$ on $[t_0,T]$.

\emph{Step 5. Early times and the moving interval.}
Set $\tau_n=\min(t_0,t_0^n)$ and use the maximum norm on the plane and its induced operator norms. Write
\[
 P(z)=1+X^2+Y^2,\qquad
 v(t,z)=(2\chi X+b_*Y,0)+\nu K_d W+V_{\rm ext},\qquad z=(X,Y),
\]
and define $v^n$ analogously. At the fixed scales let $B\ge1$ in this step be a common bound for the values and first spatial derivatives of $W,V_{\rm ext}$ and for $|\nu|,|\chi|,|b_*|$, including the corresponding quantities for every $n$, each on its own early interval. Such a bound follows from (H1), Lemmas \ref{st:t}, \ref{st:ext}, \ref{st:slow} and \ref{st:early}. Put
\[
 m_d=\int_{\mathbb R^2}\|J\nabla G_d(y)\|\,dy,\qquad
 U_*=B^2m_d+4B .
\]
Here $m_d$ is finite by compact support and $\alpha<1$. Both velocities are spatially Lipschitz, by passing the spatial derivative in the convolution onto the scalar, and bounded by $U_*(1+\|z\|)$. Their characteristics thus exist throughout the respective intervals. By \eqref{st:Wearly} and $1+\|z\|\le2P(z)$, the early time derivatives satisfy
\[
 |\partial_tW(t,z)|\le2BU_*P(z),\qquad
 |\partial_tW^n(t,z)|\le2BU_*P(z).
\]
At $\tau_n$ only the solution with the later join has to be compared with its own joining value. Thus Step 4 gives, with $e_n(t)=\sup_z |W(t,z)-W^n(t,z)|/P(z)$ on $[0,\tau_n]$,
\[
 e_n(\tau_n)\le a_n:=d_n+2BU_*|t_0^n-t_0|.
\]

Let $\epsilon_n\ge0$ bound the differences of $\nu,\chi,b_*$ and the quotient $\|V_{\rm ext}^n-V_{\rm ext}\|/P$ uniformly on the common early interval. We can take $\epsilon_n\to0$. Indeed Step 1 gives convergence of the rates. For the exterior fields use \eqref{st:Psisharp} with fixed truncations and convergence of all spatial derivatives in (H3), and the $L^1$ convergence in (H4) with the kernel gradient bounded away from its singularity on the cutoff band. This gives uniform convergence on every fixed spatial ball, while the quotient outside the ball of radius $R$ is at most $2B/(1+R^2)$.

For $\|y\|\le d$ one has $P(z-y)\le(2+4d^2)P(z)$. Since $J\nabla G_d$ vanishes for $\|y\|>d$, this yields
\[
 \frac{\|v-v^n\|(t,z)}{P(z)}
 \le Bm_d(2+4d^2)e_n(t)+\epsilon_n(m_dB+4).
\]
Indeed the convolution of the scalar difference uses the translation bound, the difference of the two factors $\nu$ costs at most $\epsilon_nm_dB$, and the drift and exterior differences cost at most $3\epsilon_n$ and $\epsilon_n$ after division by $P$.

Along any characteristic $z(t)$ of $v^n$ the derivative of $W-W^n$ is $D_zW(v^n-v)$. Moreover $|\frac d{dt}P(z(t))|\le4\|z(t)\|U_*(1+\|z(t)\|)\le8U_*P(z(t))$. Consequently
\[
 \begin{gathered}
 \left|\frac d{dt}\frac{(W-W^n)(t,z(t))}{P(z(t))}\right|
 \le R_*e_n(t)+\epsilon_n F_*,\\
 R_*=B^2m_d(2+4d^2)+8U_*,\qquad F_*=B(m_dB+4).
 \end{gathered}
\]
For the backward Gronwall estimate let $D_n=\sup_{0\le t\le\tau_n}e^{-2R_*(\tau_n-t)}e_n(t)$, finite by boundedness. Insert $e_n(t)\le D_ne^{2R_*(\tau_n-t)}$ on the right and integrate from $t$ to $\tau_n$ along the characteristic through any given point. The first term integrates to $\frac12D_n(e^{2R_*(\tau_n-t)}-1)$. Taking the weighted supremum gives
\[
 D_n\le\tfrac12 D_n+a_n+\tau_n\epsilon_nF_*,
 \qquad \sup_{0\le t\le\tau_n}e_n(t)
 \le 2(a_n+t_0\epsilon_n F_*)e^{2R_*t_0}\longrightarrow0 .
\]
This proves uniform convergence on each fixed spatial ball throughout the common early interval. For $|X|\le K$ we may restrict to $|Y|\le1.15$ since both functions vanish outside this band. The early time derivative bound there is at most $2BU_*(1+K^2+1.15^2)$. Enlarge $C_K$ in Step 4 to include this bound.

Finally for $t$ between $t_0^n$ and $t_0$, in either order, compare each function with its own joining value. The early and late bounds give, for $|X|\le K$,
\[
 |W^n(t,X,Y)-W(t,X,Y)|\le d_n+C_K\bigl(|t-t_0^n|+|t-t_0|\bigr)
 = d_n+C_K|t_0^n-t_0| .
\]
Together with the two common intervals this proves locally uniform convergence on $[0,T]\times\mathbb R^2$ and completes the proof of Proposition \ref{st:S}. \hfill$\square$

\subsection{The first strip}\label{st:s:first}
Now $L=L_1$, $\mu=L^{-40}$, and $\lambda_f,h,r_0$ are as before. Let
\[
T=L^{40}=\mu^{-1},\qquad N=\lceil L^{200/\alpha}\rceil,\qquad\delta_1=\lambda_f/N,\qquad a_1=\delta_1^\alpha,\qquad r(t)=r_0e^{h(t-T)} .
\]
Since $hT=\lambda_f$, we have $cr_0\le r\le r_0$ on $[0,T]$. On $\mathbb T^2=(\mathbb R/2\pi\mathbb Z)^2$ let $\mathcal U=J\nabla(-\Delta)^{-1+\alpha/2}$, where the constant functions are mapped to zero.

\begin{proposition}\label{st:S1}
Let $c_1\in(0,1]$, $\gamma\in(0,\frac1{16}]$, and let $L_1$ be large depending on $c_1,\gamma$. There is a map assigning to each $\vartheta\in C([0,T];L^1(\mathbb T^2))$ which is even in $z$, bounded by $e^{-c_1L_1}$ in absolute value and zero for $2\gamma\delta_1<|z_2|\le\pi$, a function $W_1:[0,T]\times\mathbb T^2\to[0,1]$ with the following properties. The spatial conditions on $\vartheta(t)$ hold almost everywhere for each $t$.
\begin{itemize}
\item[(i)] $W_1$ is of class $C^1$, $W_1(t,\cdot)$ is smooth and even, $W_1=1$ for $|z_2|\le\frac34\delta_1$, $W_1=0$ for $\frac54\delta_1\le|z_2|\le\pi$, and
\begin{equation}\label{st:W1eq}
\partial_tW_1+(a_1\,\mathcal UW_1+\mathcal U\vartheta)\cdot\nabla W_1=0\qquad\text{on }[0,T]\times\mathbb T^2 .
\end{equation}
\item[(ii)] $\int_0^T\sup_{|z_2|\le\delta_1/2}|(a_1\,\mathcal UW_1)_2|\,dt\le\gamma\delta_1/8$.
\item[(iii)] $|D^iW_1(0,\cdot)|\le C_{i,L_1}$ for every $i$, where $C_{i,L_1}$ depends on $i$, $L_1$, $\alpha$ and $\phi$ only.
\item[(iv)] $A(t)=a_1D(\mathcal UW_1)(t,0)$ is trace free, and with $c,C>0$ depending on $\alpha,\phi$ only
\[
c\le A_{12}\le C,\qquad|A_{11}|\le Cr(t),\qquad cr(t)\le A_{21}\le Cr(t),\qquad|\partial_tA|\le CL_1^{-78}\qquad(0\le t\le T).
\]
\item[(v)] The map $\vartheta\mapsto(W_1(0,\cdot),A)\in C^\infty(\mathbb T^2)\times C([0,T])$ is continuous with respect to the convergence of $\vartheta$ in $C([0,T];L^1(\mathbb T^2))$.
\end{itemize}
\end{proposition}
The rest of this section contains the proof. It is a simpler version of the proof of Proposition \ref{st:S}. There is no slow part, no time dependence of $\lambda$ and $B=0$, but we have to take into account the periodicity.

\emph{Step 1: rescaling.} Let $\mathsf L=2\pi/\delta_1$ and $W(t,X,Y)=W_1(t,\delta_1X,\delta_1Y)$. We take the mean-zero Green function
\[
G_{\mathbb T^2}(z)=(2\pi)^{-2}\sum_{0\ne n\in\mathbb Z^2}|n|^{-2+\alpha}e^{in\cdot z}
\]
in the sense of distributions. The heat-kernel argument in the proof of Lemma \ref{ou:ker}(a), subtracting the mean of the potential, shows that $G_{\mathbb T^2}$ is real analytic off $0$ and $G_{\mathbb T^2}-G$ is real analytic near $0$. This argument uses only the kernel, independently of any strip hypothesis. Let
$G^{\rm per}(X,Y)=\delta_1^\alpha G_{\mathbb T^2}(\delta_1X,\delta_1Y)$, a function with the periods $\mathsf L$. Then $\mathcal UW_1(\delta_1\,\cdot)=\delta_1^{1-\alpha}J\nabla(G^{\rm per}*W)$, where the convolution is taken over a period cell. So \eqref{st:W1eq} is equivalent to
\begin{equation}\label{st:Wper}
\begin{gathered}
\partial_tW+(K^{\rm per}W+J\nabla\Psi_1)\cdot\nabla W=0,\\
K^{\rm per}W=J\nabla(G^{\rm per}*W),\qquad\Psi_1=\delta_1^{-\alpha}G^{\rm per}*[\vartheta(t,\delta_1\,\cdot)] .
\end{gathered}
\end{equation}
Let $d=\mathsf L/8$ and $\mathsf E=G^{\rm per}-G_d$, where the function $G_d$, which vanishes for $|r|\ge d$, is restricted to $|r|\le\frac12\mathsf L$ and then extended periodically in $r$. By homogeneity $\mathsf E(r,v)=\mathsf L^{-\alpha}\mathsf E_1(r/\mathsf L,v/\mathsf L)$ with a fixed function $\mathsf E_1$. For the second argument in a fixed complex neighbourhood of zero, the vertical cut-off is identically one on the real slice and is continued as one. Near $(0,0)$ the two singularities cancel. Elsewhere on the horizontal period the kernels are analytic in the second variable, and the horizontal cut-off is smooth. Compactness gives a common complex neighbourhood for these continuations and all fixed horizontal derivatives. Thus $\mathsf E$ is smooth for real $|v|\le4$, $\mathsf L$-periodic in $r$, even in $r$ and in $v$, and Cauchy's estimate gives
\begin{equation}\label{st:Eper}
|\partial_r^i\partial_v^q\mathsf E(r,v)|\le C_iC^q\,q!\,\mathsf L^{-\alpha-i-q},\qquad\mathsf L^{-\alpha}\le CL^{-200},\quad\mathsf L^{-1-\alpha}\le CL^{-400}.
\end{equation}

\emph{Step 2: the level set equation.} Let $x=\lambda_f X$. Since $\lambda_f\mathsf L=2\pi N$, we use the lattice $N^{-1}\mathbb Z$ with counting measure $\mathfrak m_N$ and Fourier coefficients
\[
\hat f(k,y)=\frac1{2\pi N}\int_0^{2\pi N}e^{-ikx}f(x,y)\,dx .
\]
Each frequency, including zero, has mass one. The convolution, multilinear and kernel comparison estimates of Section \ref{sec:nl} used below carry over to this lattice under the same summability assumptions. Indeed Lemma \ref{nl:push} simply groups absolutely summable terms by their sum and \eqref{nl:weight} applies term by term. The constants are independent of the mesh. We use Lemma \ref{nl:res} and Proposition \ref{nl:N6} only on $\mathbb Z$, extending the wave coefficients by zero to the other lattice points. The integer sublattice is closed under addition. The hypotheses on the resolvent there give no estimates at general fractional frequencies.

The restriction is essential. By Lemmas \ref{fr:rate}(iii) and \ref{fr:lambda}, $\sigma(\lambda_f k,0)^2$ equals $h^2$ at $k=1$ and has derivative between $-C$ and $-c$ in a fixed left neighbourhood of $1$ for large $L$. Indeed $\sigma^2=\kappa^2\tau^2$ and $\tau^2$ is small there. Thus there is $k_*<1$ with $1-k_*\asymp\mu^2$ and $\sigma(\lambda_f k_*,0)=2h$. The nearest lattice point $k$ differs from $k_*$ by at most $1/N\ll\mu^2$, giving $|2h-\sigma(\lambda_f k,0)|\le C/(N\mu)$. Applied to the growing graph, the inverse of $2h-\mathcal L_k$ with the same symbol as in Section \ref{nl:s:wave} at that frequency, if it exists, has norm at least $cN\mu\gg\mu^{-2}$. The remainder will instead use a finite-interval evolution at every nonzero lattice frequency.

For admissible $Z$ with period $2\pi N$ in $x$ define $W$ by \eqref{st:W} for $|Y|\le\frac12\mathsf L$ and extend periodically. In the convolution at $Y=y+Z$, integration in the vertical source variable starts at $-\mathsf L/2$ and ends at $y'+Z(x-\lambda_fr,y')$ for the indicator in \eqref{st:W}. The primitive evaluated at the common lower endpoint cancels by $\int_Ep=0$. Thus $(G^{\rm per}*W)(X,y+Z)=\mathcal D_d(Z)+\mathcal E(Z)$, where, with $V=y-y'+Z(x,y)-Z(x-\lambda_fr,y')$,
\[
\mathcal E(Z)(x,y)=-\int_{|r|\le\mathsf L/2}dr\int_Ep(y')\int_0^{V}\mathsf E(r,v)\,dv\,dy',
\]
and $W$ solves \eqref{st:Wper} if
\begin{equation}\label{st:levper}
\partial_tZ=\lambda_f\partial_x\bigl\{\mathcal D_d(Z)+\mathcal E(Z)+\Psi_1(t,x/\lambda_f,y+Z)\bigr\} .
\end{equation}
We expand $\mathsf E$ at $v=0$. As $\mathsf E$ is even in $v$ and $\int_Ep=0$, we have $\mathcal E(Z)=\mathcal E^0Z+\mathcal E^1(Z)$ up to a constant, with
\begin{gather*}
(\mathcal E^0Z)^\wedge(k)=e_\kappa\langle p,\hat Z(k)\rangle,\qquad e_\kappa=\int_{|r|\le\mathsf L/2}\mathsf E(r,0)e^{-i\kappa r}dr,\\
\mathcal E^1(Z)=-\sum_{q\ge1}\int_{|r|\le\mathsf L/2}dr\int_Ep(y')\,\partial_v^{2q}\mathsf E(r,0)\frac{V^{2q+1}}{(2q+1)!}dy'.
\end{gather*}
Here $\kappa=\lambda_fk\in\frac{2\pi}{\mathsf L}\mathbb Z$, so that $e^{-i\kappa r}$ is periodic. We integrate by parts and use \eqref{st:Eper}, and obtain $|\kappa|^i|e_\kappa|\le C_i\mathsf L^{1-\alpha-i}$.

To estimate $\mathcal E^1$ let $Z_1,Z_2$ be admissible, $\zeta=Z_1-Z_2$ and $V_i=y-y'+Z_i(x,y)-Z_i(x-\lambda_fr,y')$. Put
\[
b=3\cdot1_{\{0\}}+2\sigma_1(Z_1)+2\sigma_1(Z_2),\qquad g=b\star b\star\sum_{q\ge0}(C\mathsf L^{-1})^{2q}\,b^{\star2q}.
\]
A translation in $x$ multiplies the transforms by numbers of modulus one. So, for fixed $r,y,y'$, the transforms of $V_1$, $V_2$ and of $\partial_yV_1$, $\partial_yV_2$ are at most $b$, and the transform of $V_1-V_2$ is at most $|\hat\zeta(k,y)|+|\hat\zeta(k,y')|$. We use
$V_1^{2q+1}-V_2^{2q+1}=(V_1-V_2)\sum_{i=0}^{2q}V_1^iV_2^{2q-i}$, the derivative of this identity with respect to $y$, the bound $|\partial_v^{2q}\mathsf E(r,0)|\le C^{2q}(2q)!\,\mathsf L^{-\alpha-2q}$ and $\int_E|p(y')||\hat\zeta(k,y')|dy'\le\sqrt2\,\tau(\zeta)(k)$. The integration over $|r|\le\frac12\mathsf L$ gives
a factor $\mathsf L$. A derivative of the polynomial in $V_1,V_2$ replaces one of its factors by a factor bounded by the same $b$ in Fourier space. The resulting polynomial factors in $q$ are absorbed by increasing $C$ in $g$ and the outer constant. Absolute summability follows since $\int b\,d\mathfrak m_N$ is bounded and $C/\mathsf L$ is small. Since $q\ge1$ in $\mathcal E^1$, we get
\begin{equation}\label{st:E1}
\begin{aligned}
\tau\bigl(\mathcal E^1(Z_1)-\mathcal E^1(Z_2)\bigr)&\le C\mathsf L^{-1-\alpha}g\star\tau(\zeta),\\
\sigma_i\bigl(\mathcal E^1(Z_1)-\mathcal E^1(Z_2)\bigr)&\le C\mathsf L^{-1-\alpha}g\star\sigma_i(\zeta)\quad(i=0,1).
\end{aligned}
\end{equation}
Let now $Z_1,Z_2$ depend on a time $s$, and let $\rho(s)\ge0$. As $e^{\rho(s)|\cdot|}$ is submultiplicative for each $s$, the function $\sup_se^{\rho(s)|k|}g(s,k)$ is bounded by the expression for $g$ with $\sup_se^{\rho(s)|\cdot|}b(s,\cdot)$ in place of $b$. Under the hypothesis below the weighted $\ell^1$ norm of this majorant for $b$ with weight $1+|k|$ is at most $5$, so the geometric sum converges. Therefore
\begin{equation}\label{st:E1g}
\begin{gathered}
\int(1+|k|)\sup_se^{\rho(s)|k|}g\,d\mathfrak m_N\le C\\
\text{if}\qquad \int(1+|k|)\sup_se^{\rho(s)|k|}\bigl(\sigma_1(Z_1)+\sigma_1(Z_2)\bigr)d\mathfrak m_N\le1 .
\end{gathered}
\end{equation}
Only the radius which $Z_1$ and $Z_2$ have at the time $s$ enters here. This matters, since the radius of the remainder below decreases with time.

\emph{Step 3: the exterior function.} Take $L$ large enough that $\mathsf L\ge16$ and $0<\delta=\delta_1=2\pi/\mathsf L\le1$. We write $\Psi_1=\sum_\kappa e^{i\kappa X}\hat\Psi_1(t,\kappa,Y)$, $\kappa\in\frac{2\pi}{\mathsf L}\mathbb Z$, taking the horizontal average with factor $\mathsf L^{-1}$. Denote the unnormalized horizontal integral of the periodic kernel by $H_\kappa(v)$. For $\kappa\ne0$,
\[
H_\kappa(v)=\int_{|r|\le\mathsf L/2}e^{-i\kappa r}G^{\rm per}(r,v)\,dr
=\frac1{\mathsf L}\sum_{p\in\mathbb Z}
\frac{e^{2\pi ipv/\mathsf L}}{(\kappa^2+(2\pi p/\mathsf L)^2)^{1-\alpha/2}}
=\sum_{n\in\mathbb Z}G_\kappa(v+\mathsf L n).
\]
For real $v$ $H_\kappa(v)$ depends
continuously on $v$ by dominated convergence, with majorant
 $C_{\mathsf L}(1+|r|^{-\alpha})$
almost everywhere on the central horizontal interval. This bound follows from the
local form of the Green function and periodicity, and is integrable
because $\alpha<1$.
For fixed $\kappa\ne0$ the heat integral makes $G_\kappa$ continuous and gives $G_\kappa(v)\le C_{\alpha,\kappa}/(1+v^2)$. Indeed, in the heat representation one uses $v^2e^{-v^2/(4t)}\le4t$ for the tail. Thus the periodization converges locally uniformly on the real axis. Its vertical Fourier coefficients agree with those of the continuous slice $H_\kappa$, so equality holds everywhere. The sum of translates provides its holomorphic continuation away from the singularities on the regions used below.
Let $v=Y-Y'$, where $|Y'|\le2\gamma$ and $Y$ belongs to the set considered in Lemma \ref{st:ext}(c). The term with $n=0$ is estimated as in the proof of this lemma. If $n\ne0$, then $\operatorname{Re}((v+\mathsf L n)^2)\ge(\mathsf Ln/2)^2$, and the corresponding term is at
most $C|\kappa|^{-(1-\alpha)}e^{-|\kappa|\mathsf L|n|/4}$, where $|\kappa|\mathsf L\ge2\pi$.

Taking the vertical Fourier coefficients of $H_0$
therefore identifies it everywhere with the absolutely convergent
series below, using the mean-zero convention on the torus.
\[
\begin{aligned}
H_0(v)
 &=\frac1{\mathsf L}\sum_{p\in\mathbb Z\setminus\{0\}}
        |\delta p|^{-(2-\alpha)}e^{i\delta pv}\\
 &=\frac{\delta}{2\pi\Gamma(2-\alpha)}
    \int_0^\infty u^{1-\alpha}
    \sum_{\pm}\frac{1}{\exp(\delta(u\pm iv))-1}\,du .
\end{aligned}
\]
Indeed, for $u>0$ expand each fraction in powers of
$\exp(-\delta(u\pm iv))$. The sum of the integrals of the absolute
values, before the prefactor, is
$2\Gamma(2-\alpha)\sum_{p\ge1}(\delta p)^{-(2-\alpha)}<\infty$.
Thus termwise integration gives the first line. In particular, only
the joint frequency $(0,0)$ has been removed.

The estimates in the proof of Lemma~\ref{st:ext}(c) give
$\operatorname{Re}(v^2)>1/16$ and $|v|<3$ even on the closed
$1/20$-neighbourhood of the indicated $Y$-sets, for $v=Y-Y'$ and
$|Y'|\le2\gamma$. Take $L$ large enough that $\delta\le1$. For
$w=\delta(u\pm iv)=x+iy$ we have $|y|\le\pi$ and
\[
\frac{|e^w-1|^2}{e^x}=2(\cosh x-\cos y)
  \ge x^2+\frac{y^2}{4}
  \ge \frac{\delta^2}{80}(1+u^2).
\]
The first inequality uses $|\sin(y/2)|\ge |y|/\pi$.
For the last, use $1\le16(\operatorname{Re}v)^2$ and
$u^2\le2(u\mp\operatorname{Im}v)^2+2(\operatorname{Im}v)^2$.
It follows that $\delta/|e^w-1|\le 10e^2e^{-\delta u/2}$,
while the modulus of the $v$-derivative of $\delta/(e^w-1)$ is at
most $80/(1+u^2)$. After multiplication by $u^{1-\alpha}$ both
majorants are integrable for fixed $\delta>0$, since $0<\alpha<1$.
The second is independent of $\delta$. This proves
holomorphy and a uniform bound for $H_0'$.

Let $\mathcal C=[-\mathsf L/2,\mathsf L/2]^2$. The normalization
of the source coefficient is
\[
\hat\Psi_1(t,\kappa,Y)=\frac{\delta^{-\alpha}}{\mathsf L}
 \int_{\mathcal C} e^{-i\kappa X'}H_\kappa(Y-Y')
        \vartheta(t,\delta X',\delta Y')\,dX'\,dY' .
\]
For real $Y$ in the bands this follows by Fubini and translating the
horizontal integral over one period, since the source is separated
from $Y$. The formula then gives the holomorphic extension. For
$\kappa\ne0$ the bounds above hold on the same $1/20$-neighbourhood.
The translates with $n\ne0$ are summable there since
$e^{-|\kappa|\mathsf L|n|/4}\le e^{-|\kappa|/8}e^{-|n|/8}$.
The rescaled source has $L^1(\mathcal C)$ norm at most
$4\gamma\mathsf L e^{-c_1L}$. Applying Cauchy's estimate to
$H_\kappa$ for $\kappa\ne0$ and to $H_0'$ for $\kappa=0$ gives
\[
\begin{aligned}
|\partial_Y^i\hat\Psi_1(t,\kappa,Y)|
 &\le C_i\delta^{-\alpha}|\kappa|^{\alpha-1}e^{-|\kappa|/8}e^{-c_1L}
 &&(\kappa\ne0,\ i\ge0),\\
|\partial_Y^i\hat\Psi_1(t,0,Y)|
 &\le C_i\delta^{-\alpha}e^{-c_1L}&&(i\ge1).
\end{aligned}
\]
For real $1/2\le |Y|\le3/2$ the convolution is continuous in $X$ by separation from the support. For fixed $L$ the bounds above imply absolute uniform convergence of the horizontal series and its spatial derivatives of every fixed order on these bands, with the undifferentiated average included separately. Uniqueness of Fourier coefficients therefore gives the convolution pointwise. Writing $k=m/N$ and $\kappa=\lambda_f k$ gives $e^{i\kappa X}=e^{ikx}$. The two components of $J\nabla\Psi_1$ have horizontal coefficients $-\partial_Y\hat\Psi_1$ and $i\kappa\hat\Psi_1$. Thus the horizontal average of the potential can produce a horizontal velocity. Its contribution to the graph equation is $+\lambda_f Z_x\,\partial_Y\hat\Psi_1(t,0,y+Z)$.

Let $\psi_1(k)$ be the supremum of
$|\partial_Y\hat\Psi_1(t,\lambda_fk,Y)|$ over time and
$Y\in D_+\cup D_-$. For $k\ne0$ add the corresponding supremum
of $|\hat\Psi_1(t,\lambda_fk,Y)|$. Then
\begin{equation}\label{st:psiper}
\int(1+|k|)^2 e^{\rho_0|k|}\psi_1(k)\,d\mathfrak m_N(k)
  \le e^{-c_1L/2}.
\end{equation}
Indeed, choose $0<c\le\min(1,\lambda_f)$ independent of $L$.
For $k=m/N\ne0$ put $a=|\lambda_fk|\ge c|m|/N$. Then
$a^{\alpha-1}\le N/c$, $\rho_0|k|=a/16$, and
\[
 (1+|k|)^2e^{a/16-a/8}
 \le C_c e^{-a/32}\le C_c N^2/m^2 .
\]
Each $m$ has mass one. Summing and adding the derivative term at
$m=0$ therefore costs at most $C_c N^3\delta^{-\alpha}e^{-c_1L}$.
The polynomial growth of $N$ and $\delta^{-1}$ gives
\eqref{st:psiper} for large $L$.

For differences of data the $L^1(\mathcal C)$ norm of the rescaled
difference at time $t$ is exactly
$\delta^{-2}\|\vartheta(t)-\vartheta'(t)\|_{L^1(\mathbb T^2)}$
with area measure. The same estimates thus bound the weighted norm
of the coefficient differences by
$C_L\sup_t\|\vartheta(t)-\vartheta'(t)\|_{L^1(\mathbb T^2)}$.
Applying them at two times gives continuity in time. The
undifferentiated horizontal average is also bounded and continuous
in time at fixed $L$, by the integrable majorant for $H_0$ above.

\emph{Step 4: the remainder.} Let $s=t-T\in[-T,0]$ and $Z^w=\sum_{n\ge1}r^nZ_n=rZ_1+\zeta_2$ with the integer modes of Proposition \ref{nl:N6}. Thus $\partial_sZ^w=\lambda_f\partial_x\mathcal D(Z^w)$ with $\mathcal D=\mathcal D_\infty$. We write $P_{\ne0}$ for deletion of the horizontal output coefficient at zero. Then $Z=Z^w+z$ solves \eqref{st:levper} if
$\partial_sz=\lambda_f\partial_x\{\mathcal D'(0)z+N_1(z)\}$, where
\begin{align*}
N_1(z)=P_{\ne0}\Big[&
\bigl(\mathcal D_d'(0)-\mathcal D'(0)\bigr)(Z^w+z)+\mathcal Q_d(Z^w+z)-\mathcal Q(Z^w)\\
&+\mathcal E^0(Z^w+z)+\mathcal E^1(Z^w+z)-\mathcal E^1(0)
+\Psi_1\bigl(t,\tfrac x{\lambda_f},y+Z^w+z\bigr)\Big].
\end{align*}
All linear symbols involving $\gamma(\lambda_fk)$ are evaluated only at $k\ne0$. In particular no value of $\gamma(0)$ occurs. For the exterior term we first compose using
\[
\Psi_1(t,X,y+Z)=\Psi_1(t,X,y)+Z\int_0^1\partial_Y\Psi_1(t,X,y+\theta Z)\,d\theta .
\]
Only then do we apply $P_{\ne0}$. In the first summand the horizontal zero mode disappears. In the integral the input $\partial_Y\hat\Psi_1(t,0,\cdot)$ can contribute at every output frequency carried by $Z$, even to first order. This accounts for the two different conventions in the definition of $\psi_1$.

For $k>0$ the linear equation is $X_s=\mathcal A_{\lambda_fk,0}X+F$, $F=i\lambda_fk\,\iota\hat N_1$. Let $S_0(t)=e^{t\mathcal A_{\lambda_fk,0}}$. We select the solution
\begin{align*}
X(s)&=\int_{-T}^sS_0(s-u)(1-P_+)F(u)\,du-\int_s^0S_0(s-u)P_+F(u)\,du&&\text{if }\sigma(\lambda_fk,0)>h,\\
X(s)&=\int_{-T}^sS_0(s-u)F(u)\,du&&\text{for the other $k>0$},
\end{align*}
and for $k<0$ the complex conjugate. The split is strict. In particular $k=1$ has $\sigma(\lambda_f,0)=h$ and uses the second rule. At $k=0$ put
\[
F(s,0)=X(s,0)=0,\qquad \hat f(s,0)=\hat z(s,0)=0,\qquad a(0)=a^0(0)=a^1(0)=0 .
\]
Here $\hat f$ is the graph function of $X$ at each frequency. The zero coefficient of $Z^w$ also vanishes. Hence the equation at zero reduces to $0=0$ because its right hand side is a horizontal derivative. We use the space of real $z$ with $z(s,-x,-y)=-z(s,x,y)$, $\hat z(s,0)=0$, continuous coefficients in $C^1(E)$ and finite norm
\[
\begin{gathered}
\|z\|=\int(1+|k|)(\varpi z^v+z^0+z^1)\,d\mathfrak m_N,\\
\mathsf w=r_0,\quad \Lambda_i=\mu^{-3-2i},\quad \mathsf w_2=r_0^2,\quad
\rho(s)=\rho_0\bigl(1-\tfrac{s+T}{2T}\bigr).
\end{gathered}
\]
For each $k$ its weighted coefficient norm is equivalent to the $C([-T,0];C^1(E))$ norm, so their $\ell^1$ sum is complete. The symmetry conditions are closed.

\emph{Linear step.} If the inequalities of Lemma \ref{st:lin} for $a,a^0,a^1$ hold on $[-T,0]$ with these weights, then the resulting function $f$ satisfies
\begin{equation}\label{st:lin1}
f^v\le C\mathfrak c(k)r_0\,a,\qquad f^0\le\mu f^v+CTr_0\,a^0,\qquad f^1\le L^2\mu\,(f^v+f^0)+CTr_0\,a^1 .
\end{equation}
For $0<k\le\frac72$ apply Lemma \ref{ev:frozen}(i) with $c_0=1$, $B_0=0$ and $F$ extended by zero to $[-L/h,-T)$. The frozen estimate uses only $0\le B_0\le Q^{-1/2}$. On $[-T,0]$ we have $r\asymp r_0$ and $\|F\|_*\le Cr_0^2a$ by \eqref{ev:star}. The selection agrees with the restriction of the frozen formula. Equivalently, in this estimate alone one may take the duration factor $c_0=\lambda_f/L$,
so $S=c_0L/h=T$. Indeed restricting a forward integral with zero past
source and a backward integral with unchanged upper endpoint gives exactly
the same formula. The bound on the short interval is thus uniform without
any lower bound on the new factor $c_0$. For $k>\frac72$ the semigroup is bounded by Lemma \ref{fr:small}(IV) with $\delta=\min(1,\kappa_0/2)$, since $\lambda_f\ge\frac34\kappa_0$. The loss of one horizontal derivative is covered by
\[
\int_{-T}^s\lambda_f|k|e^{-(\rho(u)-\rho(s))|k|}\,du\le 2T\lambda_f/\rho_0 .
\]
The value $X(-T)$ vanishes except in the split case, where it belongs to the growing eigenspace. Thus $|\hat f(-T,k)|_{C^m}\le C_m\|X(-T)\|$ by Lemma \ref{fr:smooth}(iii). The proof of Lemma \ref{ev:graph}(i) uses no derivative or strict monotonicity of the coefficients, so its estimates apply on $[-T,0]$ with $\lambda=\lambda_f$, $B=0$. The sources are continuous in $C^1(E)$ for each nonzero mode by the majorants below. Using \eqref{ev:g0} and \eqref{ev:g1} with $m=1$ gives the other two estimates, since $\kappa^\alpha\le 1+\kappa$ for $\kappa>0$, $CT\mu^3\le\frac12\mu$ and $CT\mu^2\le\frac12L^2\mu$ for large $L$. As $T\le S$ with $c_0=1$, \eqref{st:linn} follows with $\mathfrak m_N$ in place of $\mathfrak m$ and without $a_I$.

\emph{Source.} The function $Z^w$ has integer frequencies, and $\int(1+|k|)^2e^{\rho_0|k|}\sup_s|\hat Z^w(s,k)|_{C^2}\,d\mathfrak m_N\le Cr_0$, as in Lemma \ref{st:wave}(ii). If $\|z\|\le L^{-250}$, then $\int(1+|k|)\sup_se^{\rho(s)|k|}\sigma_1(z)\,d\mathfrak m_N\le2r_0\Lambda_1\|z\|\le2L^{-128}$. So the condition in
\eqref{st:E1g} is satisfied for $Z_i=Z^w+z_i$ with $\|z_i\|\le L^{-250}$ and for $Z_i=0$, with the function $\rho(s)$ of the norm. From \eqref{nl:N5high}, Proposition \ref{nl:N5}(c), $|e_\kappa|\le C\mathsf L^{-1-\alpha}$ for $|\kappa|\ge\lambda_f$, \eqref{st:E1}, \eqref{st:E1g} and \eqref{st:psiper} we see that for $N_1(0)$ and $k\ne0$ the
functions $a,a^0,a^1$ have integrals $\int(1+|k|)(\cdot)d\mathfrak m_N$ of at most $C(\mathsf L^{-1-\alpha}r_0+e^{-c_1L/2})r_0^{-2}\le L^{-320}$. Indeed the linear terms here see only $|k|\ge1$, where $|\kappa|d\ge d^{1/2}$ and we use two integrations by parts for $e_\kappa$. In the exterior composition the integral of $\partial_Y\Psi_1$ has weighted $C^1$ mass at most $Ce^{-c_1L/2}$ by \eqref{st:psiper} and the power series argument for $T_6$ in Lemma \ref{st:src}, with the radius $\rho(s)$ at the same time as the factors. The base term $\Psi_1(t,x/\lambda_f,y)$ needs only its nonzero frequencies. By \eqref{st:linn} the image of $0$ has norm at most $L^{-250}/4$.

Let $\|z_1\|,\|z_2\|\le L^{-250}$ and $\zeta=z_1-z_2$. After taking nonzero output frequencies, with $\mathcal T,\mathcal N$ formed with $G_d$ and background $Z^w$,
\begin{align*}
N_1(z_1)-N_1(z_2)={}&\mathcal T\zeta+\mathcal N(Z^w,z_1)-\mathcal N(Z^w,z_2)+\bigl(\mathcal D_d'(0)-\mathcal D'(0)+\mathcal E^0\bigr)\zeta\\
&+\mathcal E^1(Z^w+z_1)-\mathcal E^1(Z^w+z_2)+\zeta\int_0^1(\partial_Y\Psi_1)\bigl(t,\tfrac x{\lambda_f},y+Z^w+z_2+\theta\zeta\bigr)d\theta .
\end{align*}
As for $T_1$ in Lemma \ref{st:src}, the leading part of $a(k)$ is bounded by $C(\zeta^v(k-1)+\zeta^v(k+1))$. Its remainder has integrated $(1+|k|)$-weighted mass at most $CL^2r_0L^5\|\zeta\|\le L^{-70}\|\zeta\|$, using the estimate for $\zeta_2$ in Lemma \ref{st:wave}(ii). The analogous mass for $a^0+a^1$ is at most $C\|\zeta\|$. For the second term, \eqref{st:N2w} and Proposition \ref{nl:N2}(c) give, respectively,
\[
C\Lambda_1L^5 L^{-250}\|\zeta\|=CL^{-45}\|\zeta\|,\qquad
C\Lambda_1^2\Lambda_0^{-1}L^{-250}\|\zeta\|=CL^{30}\|\zeta\|.
\]
For the third term put $N^0=(\gamma_d(\kappa)-\gamma(\kappa)+e_\kappa)\langle p,\hat\zeta(k)\rangle$, with $\gamma(\kappa)=G_\kappa(0)$ as in Section \ref{nl:s:ker}. By \eqref{nl:gdiff} and one integration by parts for $e_\kappa$,
$\min(1,|k|)|\gamma_d(\kappa)-\gamma(\kappa)+e_\kappa|\le C\mathsf L^{-\alpha}$. The remaining operator $R_d$ satisfies Proposition \ref{nl:N5}(b). This term and the last two contribute at most $C(\mathsf L^{-\alpha}+e^{-c_1L/2})r_0^{-1}L^5\|\zeta\|\le L^{-110}\|\zeta\|$ to each mass, by \eqref{st:E1}, \eqref{st:E1g} and the preceding composition bound. Here the $\tau$ estimate uses the weighted $L^2$ norm of $\hat\zeta$ and the $C^i$ estimates use $\Lambda_i$ in the denominator, with $\Lambda_0\le\Lambda_1$. Since $k\in\mathfrak T$ implies $k\pm1\notin\mathfrak T$, the shifts cost the factor $L^5$ only on the complement of $\mathfrak T$. Thus \eqref{st:linn} gives a contraction of the ball
$\|z\|\le L^{-250}$ with the constant
\[
C\bigl(L^{-1}+L^{-12}+L^{-1}(L^{-70}+L^{-45}+L^{-110})+L^{-37}(1+L^{30})\bigr)\le\tfrac14 .
\]
In particular $L^{-37}(1+L^{30})=O(L^{-7})$. The selection preserves reality by conjugation and the required odd symmetry by invariance of $\mathsf H_{\rm r}$ under the semigroup and the real spectral splitting. Indeed the source before horizontal differentiation is even under simultaneous reflection, and $P_+$ preserves this real space by the formula for the spectral projection. Continuity in $s$ holds frequency by frequency by the summable majorants above and Step 3. The uniform lower bound $\rho(s)\ge\rho_0/2$ and the factor $k$ on the scalar source give summable time suprema of the first derivatives as in Proposition \ref{st:z}. Consequently the unique fixed point yields an admissible $C^1$ graph $Z=Z^w+z$ solving \eqref{st:levper}, with
\begin{equation}\label{st:Zbd1}
|Z-rZ_1|_{C^0}+|\lambda_f\partial_x(Z-rZ_1)|_{C^0}\le CL^2r_0^2+C\mu^{-3}r_0L^{-250}\le L^{-75}r_0 .
\end{equation}

\emph{Step 5: conclusion.} Define $W$ by \eqref{st:W} on $|Y|\le\frac12\mathsf L$, extend periodically, and set $W_1(t,\delta_1X,\delta_1Y)=W(t,X,Y)$. The graph is admissible and $W$ vanishes in a neighbourhood of the vertical seam, so the argument of Lemma \ref{st:level} gives \eqref{st:Wper} and \eqref{st:W1eq}. The velocity due to $\vartheta$ is continuous even across its support. Indeed, approximating its integrable periodic kernel in $L^1$ by smooth kernels gives uniform approximation by continuous functions, by the uniform bound on $\vartheta$ and its continuity in $L^1$.

Only the split modes and their conjugates can have $\hat z(-T,k)\ne0$. Each such coefficient is a multiple of the smooth growing graph at $\lambda_f|k|$ or its conjugate, and $|k|\le\frac72$. Thus
$|\hat z(-T,k)|_{C^m}\le C_mr_0z^v(k)$. Summing costs at most $C_mr_0L^5\|z\|$ for the corresponding derivatives of $z$. By \eqref{nl:N6c} the wave has all derivatives bounded at $-T$. Since $1+\partial_yZ\ge31/32$ and $b$ is flat at the endpoints, inversion on the two transition regions gives the required bounds on $W(0,\cdot)$. Returning to the original coordinates costs $\delta_1^{-i}$ for order $i$. This gives the bounds in (iii), with the uniform choice specified below.

It remains to show that $W(t,\cdot)$ is smooth. The exterior velocity $J\nabla\Psi_1$ need not be Lipschitz continuous in the strip $|Y|\le2\gamma$, where $\vartheta$ may be discontinuous; for example, if $\vartheta(t,\delta_1\,\cdot)$ is a nonzero multiple of the characteristic function of $\{|Y|\le b\}$, $0<b<2\gamma$, then $\partial_Y^2\Psi_1$ is of the size $\bigl||Y|-b\bigr|^{-\alpha}$ near
$|Y|=b$. Indeed vertical differentiation of the integral over $[-b,b]$ gives a difference of the horizontally integrated kernels at the two endpoints. The derivative of the latter kernel has a nonzero multiple of $\operatorname{sign}(v)|v|^{-\alpha}$ as its leading term, by \eqref{nl:Uform} applied to the kernel difference before convolution with $p$. The periodic correction is smooth there. Since $\nabla W=0$ near the jump, we can change the velocity. Let $\chi_2$ be a smooth even function of
$Y\in\mathbb R/\mathsf L\mathbb Z$ with $\chi_2=1$ for $.8\le|Y|\le1.2$ and $\chi_2=0$ for $|Y|\le\frac12$ and for $\frac32\le|Y|\le\frac12\mathsf L$, and let
\begin{equation}\label{st:Vper}
\mathbf V=K^{\rm per}W+J\nabla(\chi_2\Psi_1).
\end{equation}
As $Z$ is admissible, the support of $\nabla W$ is contained in $\{.85\le|Y|\le1.15\}$, and there $J\nabla(\chi_2\Psi_1)=J\nabla\Psi_1$. Hence $\partial_tW+\mathbf V\cdot\nabla W=0$ on the whole torus. The function $\Psi_1$ is bounded, and by Step 3 all its derivatives with respect to $(X,Y)$ are bounded for
$\frac12\le|Y|\le\frac32$, uniformly in $t$, and continuous in $t$. Constants in the following smoothness argument may depend on $L$.

\emph{A spatial Lipschitz bound for the gradient.}
We use the terminal-value convention of Lemma \ref{st:early}. Lift $W$ periodically to the plane, write $z=(X,Y)$ and put
\[
 w(t,z)=W(T-t,z),\qquad e(t,z)=-J\nabla(\chi_2\Psi_1)(T-t,z).
\]
Let $k$ equal $-J\nabla G^{\rm per}$ on one period cell and zero elsewhere. Its $L^1(\mathbb R^2)$ norm $M$ is finite since the singularity is of order $1+\alpha<2$. Convolution on the plane with this kernel agrees on periodic inputs with the negative of $K^{\rm per}$. Thus $w_t+D w\,V=0$ with $V=k*w+e$, and $w(T)=W(0)$ is smooth. Here $D$ denotes spatial differentiation. All spatial derivatives of $e$ are bounded and jointly continuous.

Take nonnegative bounds $K$ for $w,Dw$, $A_*$ for $e,De,D^2e$ and $F$ for $w(T),Dw(T),D^2w(T)$, in operator norms where applicable. Passing $D$ onto $w$ in the convolution gives $|V|,|DV|\le B:=MK+A_*$. Define
\[
 E_*=\exp(BT),\qquad R=(B+KM)E_*,\qquad C_*=2E_*(F+TKA_*),\qquad
 \omega(t)=\exp(2R(T-t)).
\]
We claim for all $t,x,y$ and integers $n\ge0$ that
\[
 |Dw(t,x)-Dw(t,y)|\le(C_*|x-y|+d_n)\omega(t),\qquad d_n=2K\,2^{-n}.
\]
The bound for $n=0$ is immediate. For the induction let $P,Q$ be characteristics of $V$ starting at $x,y$ at time $t$, and put $a=|x-y|$. Their separation at $u\in[t,T]$ is at most $E_*a$ by Gronwall's inequality. Along either path, say $P$, we have
\[
 \frac{d}{du}Dw(u,P(u))=-Dw(u,P(u))DV(u,P(u)).
\]
This identity needs only first derivatives. For a constant vector $v$ the time derivative of $w(u,P(u)+\epsilon v)$ equals
$Dw(u,P(u)+\epsilon v)\bigl(V(u,P(u))-V(u,P(u)+\epsilon v)\bigr)$.
Subtract the identity at $\epsilon=0$, integrate in time and divide by $\epsilon\ne0$. As $\epsilon\to0$, the integrand is bounded by $KB|v|$ and tends to $-Dw(u,P(u))DV(u,P(u))v$. Dominated convergence gives the asserted identity, including one-sided derivatives at the endpoints.

By the induction hypothesis the difference of $Dw$ at $P(u)-z,Q(u)-z$ is at most
$H(u)=E_*(C_*a+d_n)\omega(u)$ for every translation $z$. Consequently the difference of $DV$ on the paths is at most $MH(u)+A_*E_*a$. For $p(u)=Dw(u,P(u))-Dw(u,Q(u))$ this gives
\[
 |p'(u)|\le (B+KM)H(u)+KA_*E_*a,\qquad |p(T)|\le FE_*a .
\]
Since $\int_t^T R\omega(u)\,du=(\omega(t)-1)/2$, even when $R=0$, integration gives
\[
 |p(t)|\le \tfrac12 C_*a+\tfrac12(C_*a+d_n)(\omega(t)-1)
 \le (C_*a+d_{n+1})\omega(t).
\]
This proves the induction. Letting $n\to\infty$ gives $\operatorname{Lip}_z Dw(t)\le C_*\omega(0)$ on the full interval.

\emph{Propagation on successive intervals.}
Set $B_*=\max\{1,M,A_*,K,C_*\omega(0)\}$ and $\Delta=(8\cdot17B_*^2)^{-1}$. On any closed subinterval of length at most $\Delta$, the pairs $(w,Dw)$ and $(e,De)$ are bounded and spatially Lipschitz with constant $B_*$. The same holds for the terminal pair at its right endpoint. The Taylor remainder for $w$ at the terminal slice is then bounded by $B_*|x-y|^2$. This gives the first-order control needed in the local argument of Lemma \ref{st:early}. In particular the bounds for $V,DV$ and their spatial Lipschitz constants are at most $MB_*+A_*\le17B_*^2$. We use the existing solution on the subinterval, which is the terminal value composed with the characteristic map. The higher derivative argument there uses the terminal bounds through order $m$ to propagate that order, with no further reduction of $\Delta$. Indeed approximation of $k$ in $L^1$ gives the same oscillation estimate for $D^nV$ at each induction step, and $e$ has the required derivatives of every order.

Starting at $T$ and stepping back by $\Delta$ or the remaining time, whichever is smaller, therefore propagates each fixed order $m\ge2$ to time zero in finitely many steps. The higher bounds may grow from one interval to the next. At each join the spatial functions agree identically, so their derivatives agree and the jointly continuous derivatives glue on the closed intervals. Reversing time proves spatial smoothness of $W$ throughout $[0,T]$ and completes (i).

To check (ii) and (iv), apply Lemma \ref{st:vel} to the single vertical copy of $W$, still periodic horizontally. On the relevant range $|v|\le4$ the additional kernel $J\nabla\mathsf E$ and its first derivatives have size at most $C\mathsf L^{-1-\alpha}$. The period in $r$ has length $\mathsf L$, and the vertical support has bounded length. Hence the correction to the velocity and its first derivatives at the centre is $O(\mathsf L^{-\alpha})=O(L^{-200})$. Since $r\asymp r_0=L^{-78}$, this is $o(L^{-75}r_0)$ throughout the interval. Thus $(a_1\mathcal UW_1)_2=\delta_1(K^{\rm per}W)_2$ is bounded on $|Y|\le\frac12$ by $C\delta_1r_0$, giving (ii) since $Tr_0=L^{-38}$. Moreover $A=D(K^{\rm per}W)(t,0)$ is trace free and
\[
A_{12}=\beta_0+O(\mathsf L^{-\alpha}+r_0),\qquad A_{11}=O(r_0),\qquad
A_{21}=\beta_1(\lambda_f,d)r+O(L^{-75}r_0+r_0^2+\mathsf L^{-\alpha}).
\]
By $r\asymp r_0$ and Lemma \ref{st:vel}(ii) these imply the stated two-sided bounds. On the support of $\nabla W$, \eqref{st:Zbd1} and inversion give $|\partial_X W|\le Cr_0$, while $|\partial_YW|\le C$, $|(K^{\rm per}W)_2|\le Cr_0$ and $|J\nabla\Psi_1|\le Cr_0$ by Step 3. The full $K^{\rm per}W$ is bounded there by Lemma \ref{st:vel}(i) and the correction estimate. Hence $|\partial_t W|\le Cr_0$, with support in $.85\le|Y|\le1.15$ in the central cell. There $DJ\nabla G^{\rm per}$ is integrable with uniformly bounded integral of its absolute value. Differentiation under the integral gives $|\partial_tA|\le Cr_0$ and continuity up to both endpoints. This proves (iv).

(v) Fix the bounds in (iii) as follows. For each large $L$ take the
largest integer $0\le n\le\lfloor L\rfloor$ for which Steps 1--4 and the
initial derivative estimates hold throughout the class with $\gamma=1/16$
and decay rate $c_2=1/(n+1)$. Use its bounds $C_{i,L}$. Each fixed $n$
is eventually eligible, so $c_2\le c_1$ eventually for every $c_1>0$.
Restrict the construction to the requested class. In (ii) impose
$CL^{-38}\le\gamma/8$ with the actual $\gamma$, and in (iv) use Step 3
with the actual $c_1$.

On this entire subset of $C([0,T];L^1(\mathbb T^2))$, Step 3 bounds
the difference of the contraction maps uniformly on the ball by
$C_L\sup_t\|\vartheta(t)-\vartheta'(t)\|_{L^1}$. The fixed points differ
by at most $4/3$ times this bound. Thus the graphs converge uniformly
as the data converge, and so does $W_1$ by uniform invertibility and
constant extension at the transition endpoints. By (iii) and
Arzel\`a--Ascoli the initial profiles are precompact in $C^\infty$.
Uniform convergence identifies every subsequential smooth limit.
In the matrix difference the derivative kernel is integrable off the
common plateau, giving uniform convergence in time. This proves (v).
\hfill$\square$

\section{The outer argument}\label{ou:sec}

\subsection{The result}\label{ou:s:res}
Fix $0<\alpha<1$. Let $\mathbb T^2=(\mathbb R/2\pi\mathbb Z)^2$, $\square=[-\pi,\pi]^2$ and $J(a,b)=(-b,a)$. Functions on $\mathbb T^2$ are identified with $2\pi$-periodic functions on
$\mathbb R^2$. We consider
\begin{equation}\label{ou:eq}
\theta_t+u\cdot\nabla\theta=0,\qquad u=\mathcal U\theta:=J\nabla(-\Delta)^{-1+\alpha/2}\theta\qquad\text{on }\mathbb T^2.
\end{equation}
In this section the Fourier coefficients are
\[
\widehat f(\xi)=(2\pi)^{-2}\int_\square f(z)e^{-i\xi\cdot z}\,dz,\qquad
\widehat{\mathcal Uf}(\xi)=
\begin{cases}
 iJ\xi\,|\xi|^{-2+\alpha}\widehat f(\xi), & \xi\in\mathbb Z^2\setminus\{0\},\\
 0,&\xi=0 .
\end{cases}
\]
The potential also has zero multiplier at zero. We use Lebesgue measure, without a normalising factor, for convolution.
For $\theta_0\in C^\infty(\mathbb T^2)$ let $T_*(\theta_0)\in(0,\infty]$ be the supremum of all $T'>0$ for which there is a solution
$\theta\in C^\infty([0,T']\times\mathbb T^2)$ with $\theta(0)=\theta_0$, see Lemma \ref{ou:local}.

\begin{theorem}\label{ou:main}
Let $0<\alpha<1$ and suppose that Hypothesis S and Hypothesis S$_1$ of Section \ref{ou:s:hyp} hold for this $\alpha$. Then there is an even function $\theta_0\in C^\infty(\mathbb T^2)$ with mean zero and
\[
0<T_*(\theta_0)<\infty .
\]
More precisely, for the choices below and every sufficiently large $L_1$ there exists $x\in\mathcal X$ of Section \ref{ou:s:X} such that, writing $f=\theta_0(x)$ as in \eqref{ou:theta0} and $\langle f\rangle=(2\pi)^{-2}\int_\square f$, we may take
\[
\theta_0=f-\langle f\rangle,\qquad 0<T_*(\theta_0)=T_*(f)\le T=L_1^{40}.
\]
\end{theorem}

Hypotheses S and S$_1$ are statements about a single strip. They are proved in Section \ref{st:sec}, see Propositions \ref{st:S}, \ref{st:S1} and Lemma \ref{co:hyp}. Nothing else is used about the approximate solutions for single strips.

\emph{Plan.} Before subtracting the mean the initial value is a sum $\theta_0(x)=\sum_{j\ge1}a_jq^0_j$, where $a_jq_j^0$ is a very thin strip of width $w_j$ and amplitude $a_j$, and all the functions $q_j$ are transported by the same flow. The first $j-1$
strips deform the strip $j$ linearly, because it is much thinner than all of them. After this deformation its own velocity gradient is of size $H_j\to\infty$. Hypothesis S provides an approximate solution $W_j$ for the strip $j$ which
carries a slowly growing wave, and this wave stretches the next strip. The initial values $q_j^0$ given by Hypothesis S depend on the velocity of all the other strips, and so they have to be found by a fixed point argument on a compact convex set $\mathcal X$. This is possible under the
assumption that all the solutions with initial values in $\mathcal X$ are smooth on $[0,T]$. At the fixed point, the velocity gradient at the origin which is due to the first $j$ strips is of size $H_j$ at the time $T$. This contradicts the smoothness of the flow, since
$\sum_{i\le j}a_iq_i^0$ is bounded in $C^2$ uniformly in $j$.

\subsection{Kernels}\label{ou:s:ker}
Let $G(z)=c_\alpha|z|^{-\alpha}$ be the kernel of $(-\Delta)^{-1+\alpha/2}$ on $\mathbb R^2$ and $k=J\nabla G$. Let $\varrho:\mathbb R\to[0,1]$ be an even function of Gevrey class $2$, that is $|\varrho^{(n)}|\le C^{n+1}(n!)^2$ for all $n$, with
$\varrho=1$ on $[-\frac12,\frac12]$ and $\varrho=0$ outside $(-1,1)$. For $0<\ell\le\infty$ and $O\in SO(2)$ put
\[
\begin{gathered}
G_\ell(X,Y)=\varrho(X/\ell)\varrho(Y/\ell)G(X,Y),\qquad k_\ell=J\nabla G_\ell,\qquad K_\ell f=k_\ell*f,\\
k^O_\ell(z)=O\,k_\ell(O^tz),\qquad K_\ell^Of=k_\ell^O*f,
\end{gathered}
\]
where $G_\infty=G$. For $\zeta=(X,Y)$ let $|\zeta|=(X^2+Y^2)^{1/2}$ and $|\zeta|_\infty=\max\{|X|,|Y|\}$. In this subsection $C$ depends only on $\alpha$ and $\varrho$, and $n=|\beta|$ is the order of the multi-index $\beta$.

\begin{lemma}\label{ou:ker}\leavevmode
\begin{itemize}
\item[(a)] There is an odd, divergence free, $2\pi$-periodic function $k_{\mathbb T}\in C^\infty(\mathbb R^2\setminus2\pi\mathbb Z^2)$ with $\mathcal Uf(z)=\int_{\mathbb T^2}k_{\mathbb T}(z-z')f(z')\,dz'$ for $f\in L^\infty(\mathbb T^2)$. For
$0<|z|_\infty\le\frac{3\pi}2$ we have $k_{\mathbb T}=k+k_r$, where $k_r$ is odd and smooth on $\{|z|_\infty\le\frac{3\pi}2\}$, and
\[
|\partial^\beta k_r(z)|\le C^{n+1}n!,\qquad|\partial^\beta k(z)|+|\partial^\beta k_{\mathbb T}(z)|\le C^{n+1}n!\,|z|^{-1-\alpha-n}.
\]
\item[(b)] $|k_\ell(z)|\le C|z|^{-1-\alpha}$ and $|\nabla k_\ell(z)|\le C|z|^{-2-\alpha}$ for $0<\ell\le\infty$. If $0<\ell\le1$ and $|z|_\infty\le\frac{3\pi}2$, then $k_{\mathbb T}-k_\ell^O$ is smooth near $z$ and
$|\partial^\beta(k_{\mathbb T}-k_\ell^O)(z)|\le C^{n+1}(n!)^2(\ell+|z|)^{-1-\alpha-n}$.
\item[(c)] $|\mathcal Uf|_\infty\le C|f|_\infty^{(1+\alpha)/2}|f|_{L^1}^{(1-\alpha)/2}$ for $f\in L^\infty(\mathbb T^2)$, and the same holds for $K_\ell f$, $0<\ell\le\infty$, $f\in L^1\cap L^\infty(\mathbb R^2)$.
\item[(d)] If $f\in L^\infty(\mathbb T^2)$ is even, then $\mathcal Uf$ is odd and $|\mathcal Uf(z)|\le C|f|_\infty|z|^{1-\alpha}$ for all $z\in\mathbb R^2$.
\item[(e)] $\int_{\{|Y-y_0|\le\rho\}}|(X,Y)|^{-1-\alpha}\,dX\,dY\le C\rho^{1-\alpha}$ for all $\rho>0$ and $y_0\in\mathbb R$.
\item[(f)] Let $0<\delta<\infty$ and let $\hat f(\zeta)=f(\delta O\zeta)$. For bounded measurable $f$ (also integrable if $\ell=\infty$), $\delta^{-1}O^t\,(K^O_{\delta\ell}f)(\delta O\zeta)=\delta^{-\alpha}(K_\ell\hat f)(\zeta)$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) Let $\Gamma_\alpha=\Gamma(1-\frac\alpha2)$ and $g_t(z)=(4\pi t)^{-1}e^{-|z|^2/4t}$. We have $(-\Delta)^{-1+\alpha/2}=\Gamma_\alpha^{-1}\int_0^\infty t^{-\alpha/2}e^{t\Delta}dt$ on functions with mean zero, and
$G=\Gamma_\alpha^{-1}\int_0^\infty t^{-\alpha/2}g_tdt$. Removing the constant Fourier coefficient of the torus heat kernel for every $t$ gives the zero-mean potential kernel $G_{\mathbb T}$ on all inputs. In detail, put $b_\alpha=(2\pi)^{-2}/(1-\alpha/2)$. Then
\[
\begin{aligned}
\Gamma_\alpha G_{\mathbb T}(z)
 &=\int_0^1t^{-\alpha/2}\sum_{m\in\mathbb Z^2}g_t(z-2\pi m)\,dt-b_\alpha\\
 &\quad+\int_1^\infty t^{-\alpha/2}\sum_{0\ne\xi\in\mathbb Z^2}(2\pi)^{-2}e^{-|\xi|^2t+i\xi\cdot z}\,dt,\\
\Gamma_\alpha(G_{\mathbb T}-G)(z)
 &=\int_0^1t^{-\alpha/2}\sum_{m\ne0}g_t(z-2\pi m)\,dt-b_\alpha-\int_1^\infty t^{-\alpha/2}g_t(z)\,dt\\
 &\quad+\int_1^\infty t^{-\alpha/2}\sum_{\xi\ne0}(2\pi)^{-2}e^{-|\xi|^2t+i\xi\cdot z}\,dt .
\end{aligned}
\]
Indeed the periodised Gaussian has Fourier coefficients $(2\pi)^{-2}e^{-|\xi|^2t}$. The small-time integral converges in $L^1$ since each Gaussian has unit mass, and the large-time nonzero modes converge absolutely. This also identifies the normalisation in Section \ref{st:s:first}.

The last expression extends holomorphically to $\{z\in\mathbb C^2:|\operatorname{Re}z|_\infty\le\frac{3\pi}2+\frac14,\ |\operatorname{Im}z|_\infty\le\frac14\}$, and it is bounded there by $C$. Indeed, if $z=x+iy$ is in this set and $m\ne0$, then
$|x-2\pi m|_\infty\ge2\pi|m|_\infty-\frac{3\pi}2-\frac14\ge\frac{13}{10}|m|_\infty$, so that $|g_t(z-2\pi m)|\le(4\pi t)^{-1}e^{-(|x-2\pi m|^2-|y|^2)/4t}\le(4\pi t)^{-1}e^{-|m|_\infty^2/4t}$. In the second integral $|g_t(z)|\le Ct^{-1}$ for $t\ge1$, and
$\int_1^\infty t^{-1-\alpha/2}dt<\infty$. In the third one $|e^{i\xi\cdot z}|\le e^{|\xi|^2/2}$. Put $k_{\mathbb T}=J\nabla G_{\mathbb T}$ and $k_r=J\nabla(G_{\mathbb T}-G)$. These are odd and divergence free in distributions. The classical gradient away from zero represents the distributional derivative, since the boundary term at radius $\epsilon$ is $O(\epsilon^{1-\alpha})$. In particular $k_{\mathbb T}\in L^1(\mathbb T^2)$, and its convolution with any bounded $f$ has exactly the velocity coefficients in Section \ref{ou:s:res}.
The bounds for $k_r$ are Cauchy's estimates. The function $(z_1^2+z_2^2)^{-\alpha/2}$ is holomorphic and bounded by $C|z|^{-\alpha}$ on the polydisc with radius $\frac14|z|$ around a real point $z\ne0$, because
$\operatorname{Re}\sum_i(z_i+h_i)^2\ge|z|^2-2|z||h|-|h|^2\ge\frac1{10}|z|^2$ if $|h_1|,|h_2|\le\frac14|z|$. So Cauchy's estimates give the bounds for $k$, and those for $k_{\mathbb T}$ follow.

(b) The derivatives of $\varrho(X/\ell)\varrho(Y/\ell)$ of order $m\ge1$ are supported in $\{|\zeta|_\infty\le\ell\}$ and bounded there by $C^{m+1}(m!)^2\ell^{-m}\le C_1^{m+1}(m!)^2|\zeta|^{-m}$. This gives the bounds for $k_\ell$. The function $G-G_\ell(O^t\cdot)$ vanishes for
$|O^tz|_\infty\le\ell/2$. So by the product rule its derivatives of order $n$ are at most $C^{n+1}(n!)^2|z|^{-\alpha-n}$, and they are supported in $\{|z|\ge\ell/2\}$, where $|z|\ge\frac13(\ell+|z|)$. Now $k_{\mathbb T}-k_\ell^O=k_r+J\nabla(G-G_\ell(O^t\cdot))$, and $\ell+|z|\le C$.

(c) We may suppose $f\ne0$ in $L^\infty$. Let $0<\rho\le1$ and use torus distance for the split on $\mathbb T^2$. The part of the integral over $|z-z'|<\rho$ is at most $C|f|_\infty\rho^{1-\alpha}$ and the other part at most $C\rho^{-1-\alpha}|f|_{L^1}$. Put $\rho=c(|f|_{L^1}/|f|_\infty)^{1/2}$ with a small constant $c$. On $\mathbb R^2$ every $\rho>0$ is allowed.

(d) $\mathcal Uf$ is odd because $k_{\mathbb T}$ is odd. By (c) we may assume $|z|\le\frac12$. Since $\mathcal Uf(0)=0$, we have $\mathcal Uf(z)=\int_\square(k_{\mathbb T}(z-z')-k_{\mathbb T}(-z'))f(z')dz'$. The part with $|z'|\le2|z|$ is at most $C|f|_\infty|z|^{1-\alpha}$. For $|z'|\ge2|z|$ the
difference is at most $C|z||z'|^{-2-\alpha}$ by the mean value theorem, and $\int_{|z'|\ge2|z|}|z'|^{-2-\alpha}dz'\le C|z|^{-\alpha}$.

(e) The integral over $X$ is $C|Y|^{-\alpha}$, and $\int_{|Y-y_0|\le\rho}|Y|^{-\alpha}dY\le\int_{|Y|\le\rho}|Y|^{-\alpha}dY$.

(f) Substitute $z'=\delta O\zeta'$ and use $k_{\delta\ell}(\delta\zeta)=\delta^{-1-\alpha}k_\ell(\zeta)$.
\end{proof}

\subsection{Smooth solutions}
The local argument uses two bounds on $\mathcal U$, one in Sobolev norms and one in the uniform norm. Both follow from the multiplier and the integrability of the kernel for $0<\alpha<1$.

\begin{lemma}\label{ou:local}\leavevmode
\begin{itemize}
\item[(i)] For every $\theta_0\in C^\infty(\mathbb T^2)$ equation \eqref{ou:eq} has a unique maximal smooth solution on $[0,T_*)$ with $T_*=T_*(\theta_0)>0$. If $T_*<\infty$, then $\int_0^{T_*}|\nabla\theta|_\infty dt=\infty$. In particular $T_*(\theta_0)>T$ if there is a smooth solution on $[0,T]$.
\item[(ii)] Let $T\ge0$. If $T_*(\theta_0)>T$, let $\Phi_t$ be the flow of $u=\mathcal U\theta$, and for $q^0\in C^\infty(\mathbb T^2)$ let $q(t)=q^0\circ\Phi_t^{-1}$, which is the solution of $q_t+u\cdot\nabla q=0$ with $q(0)=q^0$. The set $\{\theta_0:T_*(\theta_0)>T\}$ is open in $C^\infty(\mathbb T^2)$, and
$(\theta_0,q^0)\mapsto(\theta,q)$ is a continuous map from $\{T_*(\theta_0)>T\}\times C^\infty(\mathbb T^2)$ into $C([0,T];C^\infty(\mathbb T^2))^2$.
\item[(iii)] If $\theta_0$ and $q^0$ are even, then $\theta(t)$ and $q(t)$ are even, $u(t)$ is odd and $\Phi_t(0)=0$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) We give a construction whose existence time depends only on a bound for the initial gradient, at fixed $\alpha$. Write $\|\cdot\|_p$ for spatial $L^p$ norms and use Euclidean length for $\nabla f$ and in the vector $L^2$ norm. We use
$\|g\|_{H^m}^2=(2\pi)^2\sum_{k\in\mathbb Z^2}(1+|k|^2)^m|\widehat g(k)|^2$,
so $H^0$ has the Lebesgue $L^2$ norm. In Lipschitz estimates $\|Dg\|_\infty$ uses the operator norm for the maximum norm on the plane. The symbol in \eqref{ou:eq} gives
\[
 \operatorname{div}\mathcal U f=0,\qquad
 \|\mathcal U f\|_{H^m}\le\|f\|_{H^m}\qquad(m\ge0)
\]
by Parseval, since $|\xi|^{-1+\alpha}\le1$ off the zero mode. Fix $C\ge0$ such that $\|(\mathcal U f)_i\|_\infty\le C\|f\|_\infty$ for either component, by Lemma \ref{ou:ker}(c). This bound also follows directly by integrating $J\nabla e^{s\Delta}f$ against $s^{-\alpha/2}\,ds/\Gamma(1-\alpha/2)$. For $s\le1$ the spatial $L^1$ norm of the differentiated periodised Gaussian is at most a constant times $s^{-1/2}$ by scaling on the plane. For $s\ge1$ use $\sum_{\xi\ne0}|\xi|e^{-s|\xi|^2}=O(e^{-s/2})$. Both bounds are integrable against this weight and integration of each coefficient gives exactly the stated symbol. Spatial differentiation commutes with $\mathcal U$. The component bound passes time difference quotients to the limit uniformly, so on smooth families all mixed derivatives commute with $\mathcal U$ as well.

For a smooth periodic velocity $v$ on a closed time interval, characteristics of its lift exist throughout the interval, since $v$ is bounded and uniformly Lipschitz in space. Uniqueness gives the inverse by interchanging the two times, and integer period translations commute with the flow. To recall smooth dependence up to the time faces, reparametrise a segment from $a$ to $d$ by $a+r(d-a)$, $0\le r\le1$. For initial point $z$ its path is the fixed point of
\[
 X\longmapsto \left[r\mapsto z+(d-a)\int_0^r v(a+s(d-a),X(s))\,ds\right]
\]
on continuous paths. On any segment with $|d-a|\sup\|D v\|<1/2$ this is a contraction. Its derivatives in the parameters and the path are given by differentiation under the integral, uniformly on a neighbourhood of each path by compactness of its graph. Subtracting two fixed point equations first gives local Lipschitz dependence, then differentiability by Taylor expansion and inversion of the identity minus the path derivative by a Neumann series. Repeated differentiation gives all higher derivatives. The expansions use segments inside the closed time interval, so the argument includes one-sided derivatives there. Subdivision into a fixed number of equal short segments and composition give the assertion for all pairs of times.

In the maximum norm on points, suppose the spatial Lipschitz constant at time $r$ is bounded by a continuous $b(r)\ge0$. The inverse map from $t$ to zero has Lipschitz constant at most $\sqrt{2}\exp(2\int_0^t b(r)\,dr)$. Indeed the Euclidean squared distance of two trajectories has absolute derivative bounded by $4b$ times itself. Apply Gronwall backwards and compare the two norms.

Set $\theta^{(0)}(t)=\theta_0$ and obtain $\theta^{(n+1)}$ by transporting $\theta_0$ with $v^{(n)}=\mathcal U\theta^{(n)}$, that is, composing with the inverse flow. Each iterate is smooth and periodic, and the chain rule gives its transport equation. For $\|\nabla\theta_0\|_\infty\le M$ put
\[
 R=2M\sqrt{2e},\qquad B=4CR,\qquad \tau_0=(1+4B)^{-1}.
\]
All iterates have spatial Lipschitz constant at most $R$ in the maximum norm on $[0,\tau_0]$. The initial constant is at most $2M$. If the preceding iterate has bound $R$, each coordinate derivative has bound $R$, so $v^{(n)}$ has Lipschitz constant at most $2CR\le B$. The next iterate therefore has bound $2M\sqrt{2}\exp(2B\tau_0)\le R$.

For smooth periodic $a,g$ and an integer $m\ge1$ write $|g|_{[m]}=\max_{|\beta|\le m}\|D^\beta g\|_\infty$. If $|a|_{[m]},|g|_{[m]}\le A$, then for $|\beta|\le m+1$,
\begin{equation}\label{ou:moser}
 \|[D^\beta,\mathcal U a\cdot\nabla]g\|_\infty
 \le 2^{m+2}CA\max\{|a|_{[m+1]},|g|_{[m+1]}\}.
\end{equation}
Every term in the commutator has positive derivative orders on both factors, adding to at most $m+2$, so one order is at most $m$. The sum of the Leibniz coefficients for the two components is at most $2^{m+2}$. This proves the bound.

The preceding Lipschitz estimate and preservation of scalar values give a common bound at order one. Given a common bound $A$ through order $m$, set $\lambda=1+2^{m+2}CA$. Induction in $n$ gives
\[
 \sup_{0\le t\le\tau_0} e^{-\lambda t}|\theta^{(n)}(t)|_{[m+1]}
 \le |\theta_0|_{[m+1]} .
\]
Indeed, if the next iterate violates the bound, take a positive maximum of a signed weighted derivative over all orders up to $m+1$, points and times, with both signs allowed. At that time $t>0$, the previous iterate's derivatives through order $m+1$ are bounded by the absolute value of the maximising unweighted derivative. By periodicity, even at an edge of the cell the maximising derivative of the current iterate has zero spatial gradient, and the left time derivative of the signed weighted quantity is nonnegative. The differentiated equation and \eqref{ou:moser} then give $\lambda\le 2^{m+2}CA$, impossible. Thus every order is bounded on the same interval.

Write $E_{ij}(t)=\|\theta^{(i)}(t)-\theta^{(j)}(t)\|_2^2$ and $L=2R$. Subtraction of two transport equations, integration by parts using incompressibility, the $L^2$ multiplier bound and $2ab\le a^2+b^2$ give
\[
 E'_{i+1,j+1}\le L(E_{i+1,j+1}+E_{ij}).
\]
If $E_{ij}\le D e^{3Lt}$, comparison with $(D/2)e^{3Lt}$ gives the same estimate for $E_{i+1,j+1}$ with $D$ halved, since its initial value is zero. All iterates have $L^2$ norm $\|\theta_0\|_2$ by incompressibility. Starting with $D=4\|\theta_0\|_2^2$ therefore gives uniform convergence in $L^2$, with squared differences bounded by $D\,2^{-\min(i,j)}e^{3Lt}$. Likewise for two actual solutions $\theta,\psi$,
\[
 \frac{d}{dt}\|\theta-\psi\|_2^2
 \le 2\|D\theta\|_\infty\|\theta-\psi\|_2^2 ,
\]
which implies uniqueness on every common closed interval.

Interpolation between $L^2$ and the common $H^{2m}$ bound gives uniform convergence in every $H^m$. The same holds for the velocities, hence all spatial derivatives converge uniformly by Sobolev embedding. To check time regularity, write the right hand side of the iteration as the bilinear expression $-(\mathcal U\theta^{(n)})\cdot\nabla\theta^{(n+1)}$. When time derivatives through order $k$ converge uniformly with all spatial derivatives, the $k$-th time derivative of this expression converges in the same sense by Leibniz' rule and the multiplier bounds. Thus time derivatives of order $k+1$ converge as well, since deleting the first iterate does not affect convergence. Integration on closed subintervals identifies the limiting derivatives, including the one-sided endpoint values. The limit is smooth, has the prescribed initial value and satisfies \eqref{ou:eq}.

Uniqueness unites all such solutions on $[0,T_*)$. For the actual velocity the spatial Lipschitz bound above can be taken to be $b(t)=2C\|\nabla\theta(t)\|_\infty$. If $T_*<\infty$ and $\int_0^{T_*}\|\nabla\theta(t)\|_\infty\,dt<\infty$, the inverse flow estimate gives a common gradient bound up to $T_*$ by composition with $\theta_0$. Restarting at a regular time less than $\tau_0$ before $T_*$ now extends the solution past $T_*$, since $\tau_0$ depends only on this bound and $\alpha$. The solutions agree on the overlap. This contradiction proves divergence. A smooth solution through a closed endpoint $T$ has finite gradient integral there and thus $T_*>T$.

(ii) For $T=0$ the domain consists of all smooth data and evaluation at the only time gives the identity on the initial pair. Let $T>0$. On a closed interval of smooth existence, $q(t)=q^0\circ\Phi_t^{-1}$ is smooth and solves the passive equation by differentiation along trajectories. Conversely the equation forces this formula, including both time endpoints.

We first give bounds uniform over a family of solutions on possibly different intervals $[0,R]$, $0<R\le T$. Assume the initial fields are bounded in each $|\cdot|_{[m]}$ and $\int_0^R\|\nabla\theta(t)\|_\infty\,dt\le B$ throughout the family. The inverse flow estimate in (i) bounds both $|\theta|_{[1]}$ and $|q|_{[1]}$ uniformly, since both fields are transported by this flow. Suppose the two norms of order $m\ge1$ are bounded by $A$. Put $K=2^{m+2}CA+1$. Take the maximum of $e^{-Kt}|D^\beta g(t,x)|$ over the closed cylinder, $|\beta|\le m+1$ and $g=\theta,q$, for each member of the family. At a positive maximum attained at $t>0$, the spatial gradient of the maximizing signed derivative vanishes and its time derivative from the left is at least $K|D^\beta g(t,x)|$. But the differentiated transport equation and \eqref{ou:moser} bound this derivative by $(K-1)|D^\beta g(t,x)|$. Thus the weighted maximum is bounded by the initial one. Removing the weight costs at most $e^{KT}$. This proves uniform bounds at every order, also in $H^m$, independently of $R$.

Fix a reference solution on $[0,T]$ and take $\theta_0^n\to\theta_0$ in $C^\infty$. Write $L=\sup_{[0,T]}\|D\theta\|_\infty$, using the operator norm for the maximum norm on the plane, and choose $B=2(L+1)T+1$. If infinitely many solutions fail to exist through $T$ or exceed this integral bound, pass to that subsequence. For each such solution there is $0<R_n\le T$ in its smooth lifespan at which the gradient integral equals $B$, by continuity of the primitive and the divergence criterion in (i). On $[0,R_n]$, $D_n=\theta^n-\theta$ has uniformly bounded $H^6$ norm by the preceding paragraph. The active difference estimate in (i) gives $\sup_{[0,R_n]}\|D_n\|_2\to0$. Since $\|D_n\|_{H^3}^2\le\|D_n\|_2\|D_n\|_{H^6}$ by Fourier Cauchy--Schwarz and $H^3\hookrightarrow C^1$, we have $\|D\theta^n\|_\infty\le L+1$ on these intervals for large $n$. Thus $\|\nabla\theta^n\|_\infty\le2(L+1)$, contradicting the value $B$ of the integral. The smooth topology is metrizable by the countable family of coordinate derivative seminorms on a period cell. This sequence argument proves openness and supplies a common gradient integral bound for all sufficiently large $n$.

Now let $(\theta_0^n,q_n^0)\to(\theta_0,q^0)$ in this topology. On the common interval for all sufficiently large $n$, set $D_n=\theta^n-\theta$, $P_n=q^n-q$, $u^n=\mathcal U\theta^n$ and $E_n=\|D_n\|_2^2+\|P_n\|_2^2$. The passive difference satisfies
\[
 (\partial_t+u^n\cdot\nabla)P_n=-(\mathcal U D_n)\cdot\nabla q .
\]
Choose $H$ bounding $\|D\theta\|_\infty$ and $\|Dq\|_\infty$ on $[0,T]$. Incompressibility, $\|\mathcal U D_n\|_2\le\|D_n\|_2$ and $2ab\le a^2+b^2$ give $\frac d{dt}\|P_n\|_2^2\le H E_n$ and hence $E_n'\le3H E_n$. Gronwall yields uniform convergence in $L^2$. Interpolating with the uniform bounds of order $2m$ gives convergence in $C([0,T];H^m)$ for every $m$. These norms induce the stated topology since $H^{m+2}\hookrightarrow C^m$ and the $H^m$ norm is controlled by $|\cdot|_{[m]}$ on the torus. This proves the joint continuity.

(iii) $\theta(t,-z)$ is a solution with the same initial value. Indeed its velocity is $-u(t,-z)$ by oddness of the kernel. Uniqueness gives evenness of $\theta$ and oddness of $u$. The odd flow then fixes $0$, preserves evenness of $q$, and has Jacobian one by incompressibility.
\end{proof}

\subsection{Parameters}\label{ou:s:par}
Let $L_1$ be large and set
\begin{equation}\label{ou:seq}
L_j=L_{j-1}^{5/4},\qquad Q_j=\exp\bigl((\log L_j)^2\bigr),\qquad H_1=1,\quad H_j=Q_jH_{j-1}\quad(j\ge2),\qquad T=L_1^{40}.
\end{equation}
For $j\ge2$ let $w_j=\exp(-\sqrt{L_{j-1}})$. When the index $j\ge2$ is fixed we omit it and write
\[
l=L_{j-1},\quad L=L_j=l^{5/4},\quad Q=Q_j,\quad H=H_j,\quad H_p=H_{j-1}=H/Q,\quad w=w_j .
\]
For every $j\ge1$ set $L=L_j$ and $\mu=L^{-40}$, and let $\lambda_f=\lambda_f(\mu)$ be the frequency from the theory of the linearised operator (Lemma \ref{fr:lambda}). We take $L_1^{-40}\le\mu_0$ so that every $\mu$ lies in its range. Since $\kappa_2\le\lambda_f<\kappa_0$, we have $c_\lambda\le\lambda_f\le C_\lambda$ with constants depending only on $\alpha$. Let
\begin{equation}\label{ou:par1}
h=\lambda_f\mu,\qquad r_0=L^{-78},\qquad r(s)=r_0e^{hs},\qquad S=c_0L/h,\qquad s_e=-S .
\end{equation}
For $j\ge2$ let
\begin{equation}\label{ou:par2}
D_*=\exp(\tfrac1{10}\sqrt l),\quad\rho_{\max}=D_*^{3/4},\quad D=\exp(\tfrac\alpha{100}\sqrt l),\quad M_a=Q^{C_M},\quad d=\frac D{100M_a},\quad R_b=DQ^{1000}.
\end{equation}
In expressions like $D^iq$, $DV$ and $D(K_dW)$ the letter $D$ denotes derivatives and not this number; $DV$ is the matrix $(\partial_kV_i)_{i,k}$.

\emph{Order of the constants.} They are chosen in the following order. Each constant depends only on $\alpha$, $\varrho$ and on constants which precede it, and $L_1$ is chosen after all of them.
\begin{itemize}
\item[1.] $\varrho$ and the constants of Lemma \ref{ou:ker}. They are finite for $0<\alpha<1$. We use no uniform estimate as $\alpha$ approaches an endpoint.
\item[2.] The profile of the strips, $c_\lambda,C_\lambda$, the constants $\beta_0>0$, $0<c_A\le C_A$ in (S4) below, and the exponent $C_N\ge1$ in Hypothesis S$_1$. They depend only on $\alpha$.
\item[3.] $\gamma=\frac1{16}$ and $\tau=\min\{\frac12,\frac1{4C_\lambda}\}$.
\item[4.] $c_H\le1\le C_H$, see Lemma \ref{ou:stretch}. They depend only on item 2.
\item[5.] $c_a=\frac12\alpha c_H$, $C_a=2\alpha C_H$ (bounds for the amplitudes $a_j$) and $c_1=\frac12c_a$ (bound for the later strips).
\item[6.] $C_V\ge1$, see Lemma \ref{ou:V0}. It depends only on the constants of Lemma \ref{ou:ker} and on $\gamma$.
\item[7.] $c_0\in(0,1]$ and $C_W\ge1$ (enlarge the exponent if necessary). They are given by Hypothesis S for the constants in items 3--6.
\item[8.] $C_M=C_W+6$.
\item[9.] $n_\alpha=\min\{n\in\mathbb N:(1-\alpha)^n\le\frac\alpha4\}$ and $C_Y=\frac{10}\alpha+8n_\alpha$. They depend only on $\alpha$, and $n_\alpha\approx\alpha^{-1}\log(4/\alpha)$ as $\alpha\to0$.
\item[10.] The constants $\mathsf C_i$, $\mathsf C_{i,L}$, the numbers $L(m)$ in (S3) and the constants $C_n$ in (S4), which are given by Hypotheses S and S$_1$ for the constants in items 3--8.
\item[11.] $L_1\ge L_*$, where $L_*$ depends on the preceding choices. Among the order-dependent bounds from item 10 only finitely many enter this threshold. In particular we never require $L_1$ to dominate $L(m)$ for all $m$.
\end{itemize}
Except where a dependence on the order of differentiation is explicitly indicated, from now on $C,c>0$ denote constants which depend only on $\alpha,\varrho$ and on the constants in items 1--9. They may change from line to line. They \emph{do not depend} on $L_1$, on $j$, on $t$, on the order $n$ of differentiation, or on the point $x$ of the compact set $\mathcal X$ below.

\emph{Sizes.} Since $(\log L_i)^2=(\frac{16}{25})^{j-i}(\log L_j)^2$, we have $\log H_j\le\frac{25}9\log Q_j$ and $\log H_{j-1}\le\frac{25}9\log Q_{j-1}=\frac{16}9\log Q_j$. Therefore, for $j\ge2$,
\begin{equation}\label{ou:H}
Q\le H\le Q^{25/9},\qquad 1\le H_p\le Q^{16/9},\qquad T\le l^{40}.
\end{equation}
We call the following inequalities \emph{comparison of scales}: for fixed numbers $N_0,\eta>0$ there is $L_*(N_0,\eta)$ such that for $L_1\ge L_*(N_0,\eta)$ and all $j\ge2$
\begin{equation}\label{ou:scales}
L^{N_0}\le Q^{\eta},\qquad Q^{N_0}\le\exp(\eta\,l^{1/10}),\qquad N_0\,l\le\eta\,L,\qquad N_0\,L^{N_0}\le\eta\,M_a .
\end{equation}
They hold because $l\ge L_1$ and $C_M>0$. In particular every fixed power of $Q$ is smaller than every fixed positive power of $D$, and $D\le D_*\le e^{\sqrt l/10}$. The numbers $N_0,\eta$ for which \eqref{ou:scales} is used depend only on the constants in items 1--9. We also require $C_1,C_{500}\le Q_2$ for the constants $C_n$ of (S4).

\subsection{The two hypotheses}\label{ou:s:hyp}

\emph{The frame of a matrix function.} Let $M\in C([0,T];\mathbb R^{2\times2})$ with $\operatorname{tr}M=0$. We denote by $F$ the solution of $F'=MF$, $F(0)=\mathrm{Id}$, and put
\begin{equation}\label{ou:fr}
\begin{gathered}
g=|Fe_1|,\qquad R=g(T),\qquad\mathbf e=g^{-1}Fe_1,\qquad O=(\mathbf e,J\mathbf e)\in SO(2),\\
\chi=\mathbf e\cdot M\mathbf e,\qquad\omega=J\mathbf e\cdot M\mathbf e,\qquad b_*=\mathbf e\cdot MJ\mathbf e+J\mathbf e\cdot M\mathbf e .
\end{gathered}
\end{equation}
These are \emph{the quantities which belong to $M$}. We have $g(0)=1$, $O(0)=\mathrm{Id}$ and
\begin{equation}\label{ou:fr2}
\dot g=\chi g,\qquad\dot{\mathbf e}=\omega J\mathbf e,\qquad\dot O=\omega JO,\qquad O^tMO=\begin{pmatrix}\chi&b_*-\omega\\\omega&-\chi\end{pmatrix}.
\end{equation}
Given $M=M_{j-1}$ with $j\ge2$, the \emph{strip variables} $\zeta=(X,Y)$, the width $\delta$, the size $\nu$ of the velocity gradient of the strip and the time $s$ are defined by
\begin{equation}\label{ou:strip}
\delta=\frac wg,\qquad z=\delta O\zeta,\qquad\nu=H\Bigl(\frac gR\Bigr)^\alpha,\qquad s(t)=-\int_t^T\nu\,dt',\qquad\mathcal A=\partial_t+(2\chi X+b_*Y)\partial_X .
\end{equation}

\begin{lemma}\label{ou:frame}
Let $u=u(t,z)$ be a vector field and $\mathsf V(t,\zeta)=\delta^{-1}O^t\bigl(u(t,\delta O\zeta)-M\delta O\zeta\bigr)$. If $\dot z=u(t,z)$, then $\zeta=\delta^{-1}O^tz$ satisfies
\[
\dot X=2\chi X+b_*Y+\mathsf V_1,\qquad\dot Y=\mathsf V_2 .
\]
If $f$ is a $C^1$ function of $(t,z)$ and $\hat f(t,\zeta)=f(t,\delta O\zeta)$, then $(\mathcal A\hat f+\mathsf V\cdot\nabla\hat f)(t,\zeta)=(f_t+u\cdot\nabla f)(t,\delta O\zeta)$.
\end{lemma}
\begin{proof}
By \eqref{ou:fr2} $\dot\delta=-\chi\delta$ and $(\delta^{-1}O^t)^{\boldsymbol\cdot}=\delta^{-1}O^t(\chi-\omega J)$. Hence $\dot\zeta=(\chi-\omega J+O^tMO)\zeta+\mathsf V$, and
$\chi-\omega J+O^tMO=\begin{pmatrix}2\chi&b_*\\0&0\end{pmatrix}$. The second statement is the chain rule.
\end{proof}

\begin{definition}\label{ou:adm}
Let $j\ge2$. An \emph{admissible datum} for the strip $j$ is a quadruple $(M,b_0,V_0,\vartheta)$ with the following properties, where $g,R,\chi,b_*$ belong to $M$ and $I_p=[T-\tau l^{40}/H_p,\,T]$.
\begin{itemize}
\item[(H1)] $M\in C([0,T];\mathbb R^{2\times2})$, $\operatorname{tr}M=0$, $|M|\le C_HH_p$, $e^{c_Hl}\le R\le e^{C_Hl}$, and $g(u)\le l\,g(t)$ for $0\le u\le t\le T$.
\item[(H2)] On $I_p$ we have $c_HH_pl^{-39}\le\chi\le C_HH_pl^{-39}$ and $c_HH_p\le b_*\le C_HH_p$, and $b_0:I_p\to\mathbb R$ is Lipschitz continuous with $|b_*-b_0|\le2\exp(-l^{1/10})$ and $|\dot b_0|\le C_HH_p^2l^{-78}$ almost everywhere.
\item[(H3)] $V_0:[0,T]\to C^\infty(\mathsf B;\mathbb R^2)$ is continuous, where $\mathsf B=\{|X|,|Y|\le2R_b\}$, and $V_0(t)$ is odd, divergence free, and $|\partial^\beta V_0|\le D^{-\alpha/2}C_V^{n+1}(n!)^2d^{-n}$ on $\mathsf B$ for all $\beta$, $n=|\beta|$.
\item[(H4)] $\vartheta:[0,T]\to L^1(\mathbb R^2)$ is continuous, $\vartheta(t)$ is even and vanishes outside $N=\{|X|\le2R_b,\ |Y|\le2\gamma\}$, and $|\vartheta|\le e^{-c_1L}$.
\end{itemize}
\end{definition}

\noindent To a datum belongs the field $V_1=J\nabla(G*\vartheta)=K_\infty\vartheta$ on all of $\mathbb R^2$. This is the continuous representative of the convolution. In fact Lemma \ref{ou:ker}(c) applied to differences and the common $L^\infty$ bound give uniform continuity in time into the supremum norm. Applying the same estimate to spatial translates, using translation continuity in $L^1$, gives continuity in space. Its spatial derivatives of all orders can be taken under the integral away from $N$. No such assertion about derivatives on $N$ is needed. The velocity $K_dW$ below is taken in the strip variables. The numbers $H_p,H,T$ satisfy \eqref{ou:H}, in particular $1\le H_p\le H\le Q^3$ and $T\le L^{40}$. Moreover
$\tau l^{40}/H_p\le\tau T\le T$, since $l^{40}/H_p=T\prod_{i=2}^{j-1}(L_i^{40}L_{i-1}^{-40}Q_i^{-1})\le T$ by \eqref{ou:seq}.

\medskip
\noindent\textbf{Hypothesis S.} \emph{There are $\beta_0>0$ and $0<c_A\le C_A$, depending only on $\alpha$, such that the following holds. For all $0<c_H\le1\le C_H$, $\tau\in(0,1]$, $\gamma\in(0,\frac1{16}]$, $C_V\ge1$, $c_1\in(0,1]$ there are $c_0\in(0,1]$ and $C_W\ge1$, and for every $C_M\ge1$ there are
$L_*$ and constants $\mathsf C_i$, $\mathsf C_{i,L}$, $L(m)$, $C_n$, such that for $L_1\ge L_*$ and every $j\ge2$ there is a map which assigns to each admissible datum $(M,b_0,V_0,\vartheta)$ a triple $(W,q^0,A)$ with the properties }(S1)--(S5).
\begin{itemize}
\item[(S1)] $W=W(t,X,Y)$ is continuous on $[0,T]\times\mathbb R^2$ and even in $(X,Y)$, $0\le W\le1$, $W=1$ for $|Y|\le\frac34$, $W=0$ for $|Y|\ge\frac54$. There is $t_0$ such that $W$ is $C^1$ on $[0,t_0]\times\mathbb R^2$ and on $[t_0,T]\times\mathbb R^2$. We have $|\nabla W|\le Q^{C_W}$ and
\[
\bigl|\mathcal AW+(\nu K_dW+V_0+V_1)\cdot\nabla W\bigr|\le e^{-2M_a}\qquad\text{for }|X|\le\tfrac12R_b .
\]
At a joining time the inequality is understood on each side. In this inequality $V_0\cdot\nabla W$ is defined as zero outside $\mathsf B$ on the indicated horizontal range. This agrees with the product wherever $5/4\le |Y|\le2R_b$. On $\operatorname{supp}\nabla W$ in that range, $V_0$ is defined and $V_1$ is evaluated at positive distance from $N$.
\item[(S2)] $\displaystyle\int_0^T\sup\bigl\{|(\nu K_dW)_2(t,X,Y)|:|X|\le\tfrac12R_b,\ |Y|\le\tfrac12\bigr\}\,dt\le\frac\gamma8$.
\item[(S3)] $q^0\in C_c^\infty(\mathbb R^2)$ is even, $0\le q^0\le1$, $q^0=0$ outside $\{|z_1|\le R_bw,|z_2|\le\frac54w\}$, $q^0=1$ on $\{|z_1|\le\frac12R_bw,|z_2|\le\frac34w\}$, and $|q^0(z)-W(0,z/w)|\le e^{-2M_a}$ if $|z_1|\le\frac12R_bw$. Moreover
$w^i|D^iq^0|\le\mathsf C_i$ for $0\le i\le m$ if $L\ge L(m)$, and $w^i|D^iq^0|\le\mathsf C_{i,L}$ for all $i\geq 0$.
\item[(S4)] $A\in C([0,T];\mathbb R^{2\times2})$, $A(t)=D_{X,Y}(K_dW)(t,0)$, $\operatorname{tr}A=0$. For all $t$ with $s(t)\le s_e$ and all $n$ we have $\bigl|A-\begin{pmatrix}0&\beta_0\\0&0\end{pmatrix}\bigr|\le C_nQ^{-n}$. If $s=s(t)\in[s_e,0]$, then
\begin{equation}\label{ou:S4}
c_A\le A_{12}\le C_A,\qquad|A_{11}|\le C_Ar(s)+L^{-400},\qquad c_Ar(s)-L^{-400}\le A_{21}\le C_Ar(s)+L^{-400}.
\end{equation}
As a function of $s$, $A$ is Lipschitz continuous on $[-2\tau L^{40},0]$ with $|\partial_sA|\le C_AL^{-78}$ almost everywhere. This interval lies in the range of $s$ for large $L_1$. Indeed the argument in Step 2 of Lemma \ref{ou:stretch} uses only (H1)--(H2) on $I_p$ to obtain $[-S,0]$ in that range, and $S\ge c_0 L^{41}/C_\lambda$.
\item[(S5)] $(M,b_0,V_0,\vartheta)\mapsto(q^0,A)\in C^\infty(\mathbb R^2)\times C([0,T])$ is continuous, if the set of admissible data carries the topology of $C([0,T])\times C(I_p)\times C([0,T];C^\infty(\mathsf B))\times C([0,T];L^1(\mathbb R^2))$.
\end{itemize}
Here $\mathsf C_i$ and $L(m)$ do not depend on $j$, and $\mathsf C_{i,L}$ depends on $j$ only through $L=L_j$. In (S4), $r(s)$, $s_e$ are as in \eqref{ou:par1}. It is essential that $c_A,C_A$ do not depend on the constants which are chosen later, and that $C_W$ does not depend on $C_M$.

\medskip
\noindent\textbf{Hypothesis S$_1$.} \emph{Let $c_A,C_A$ be the constants of Hypothesis \textup{S}, which depend only on $\alpha$, and let $\tau,\gamma,c_1$ be as above. There is $C_N\geq1$, depending only on $\alpha$, and for $L_1\ge L_*$ there is an integer $N_1$ with $L_1\le N_1\le L_1^{C_N}$, such that with
\[
\delta_1=\lambda_f(L_1^{-40})/N_1,\qquad a_1=\delta_1^\alpha,\qquad s=t-T
\]
the following holds. There is a map which assigns to each $\vartheta\in C([0,T];L^1(\mathbb T^2))$ which is even, vanishes for $2\gamma\delta_1<|z_2|\le\pi$ and satisfies $|\vartheta|\le e^{-c_1L_1}$, a triple $(W_1,q_1^0,A_1)$ such that}
\begin{itemize}
\item[(i)] \emph{$W_1$ and $\nabla W_1$ are continuous on $[0,T]\times\mathbb T^2$, $W_1$ is $C^1$, $W_1(t)$ is smooth and even, $0\le W_1\le1$, $W_1=1$ for $|z_2|\le\frac34\delta_1$, $W_1=0$ for $\frac54\delta_1\le|z_2|\le\pi$, and
\begin{equation}\label{ou:W1}
\partial_tW_1+(a_1\mathcal UW_1+\mathcal U\vartheta)\cdot\nabla W_1=0\qquad\text{on }[0,T]\times\mathbb T^2;
\end{equation}}
\item[(ii)] \emph{$q_1^0=W_1(0)$ satisfies $|D^iq_1^0|\le\mathsf C_{i,L_1}$ for all $i\geq0$, where $\mathsf C_{i,L_1}$ does not depend on $\vartheta$, and
\[
\int_0^T\sup_{|z_2|\le\delta_1/2}|(a_1\mathcal UW_1)_2|\,dt\le\tfrac18\gamma\delta_1;
\]}
\item[(iii)] \emph{$A_1(t)=a_1D(\mathcal UW_1)(t,0)$ belongs to $C([0,T];\mathbb R^{2\times2})$, is trace free, satisfies \eqref{ou:S4} with $L=L_1$ for all $s\in[-T,0]$, and is Lipschitz with $|\partial_sA_1|\le C_AL_1^{-78}$ almost everywhere on $[-2\tau T,0]\cap[-T,0]$;}
\item[(iv)] \emph{$\vartheta\mapsto(q_1^0,A_1)\in C^\infty(\mathbb T^2)\times C([0,T])$ is continuous.}
\end{itemize}

\begin{remark}\label{ou:quant}
In Hypothesis S$_1$ the supremum in (ii) is over all $z_1$, and $\nabla W_1$ is continuous on $[0,T]\times\mathbb T^2$; both are needed in Lemma \ref{ou:first}. In the application (Lemma \ref{co:hyp}) one can take $C_W=2$, $c_0=\frac1{16}c_1$, $N_1=\lceil L_1^{200/\alpha}\rceil$ and $C_N=1+200/\alpha$. The size of $N_1$ is not important here: every power of $L_1$ is allowed. The cutoff function $\varrho$ in $K_d$ is the one of Section \ref{ou:s:ker}. The order of the constants is used in the following places. The constants $c_A,C_A$ determine $c_H,C_H$, hence $c_a,C_a,c_1$, and therefore they must not depend on any of them. The exponent $C_W$ may first be increased to $\max(C_W,1)$ since $Q\ge1$, and then determines $C_M$. Finally $\mathsf C_i,L(m)$ enter the definition of the compact set
$\mathcal X$, and they are the same for all $j$. The argument does not need any lower bound for $\gamma$, $c_0$, or upper bound for $C_W$, $\mathsf C_i$, $\mathsf C_{i,L}$, $L(m)$.
\end{remark}

\subsection{Stretching}\label{ou:s:stretch}
For $j\ge1$ let
\[
I_j=[T-\tau L_j^{40}/H_j,\,T],\qquad p_j=\prod_{i=1}^j(1+L_i^{-10})\le2,\qquad\rho_j=\tfrac12\exp(-L_j^{1/10}),\qquad\Lambda_j=H_j^2L_j .
\]
Here $\log p_j\le\sum_{i\ge1}L_i^{-10}\le2L_1^{-10}$ since $L_{i+1}^{-10}/L_i^{-10}\le L_1^{-5/2}$. We have $I_1=[(1-\tau)T,T]$ and $I_j\subset I_{j-1}$, because $L_j^{40}\le Q_jL_{j-1}^{40}$.

For the frame estimates and (M1)--(M3) below, use Euclidean operator
norms for matrices. In particular these bounds imply the entrywise
bounds in (H1). Errors entering the retractions are bounded entry by
entry. Fixed norm equivalence factors in (S4) are absorbed in its
constants before the choice of $c_H,C_H$.

\begin{definition}\label{ou:class}
Let $\mathfrak M_j$ be the set of all pairs $(M,b_0)$, $M\in C([0,T];\mathbb R^{2\times2})$, $\operatorname{tr}M=0$, $b_0\in C(I_j)$, such that the quantities which belong to $M$ satisfy
\begin{itemize}
\item[(M1)] $|M|\le C_HH_j$ on $[0,T]$,\quad$e^{c_HL_j}\le R\le e^{C_HL_j}$,\quad$g(u)\le p_j\,g(t)$ for $0\le u\le t\le T$;
\item[(M2)] on $I_j$:\quad$c_HH_jL_j^{-39}\le\chi\le C_HH_jL_j^{-39}$,\quad$c_HH_j\le b_*\le C_HH_j$,\quad$|b_*-b_0|\le2\exp(-L_j^{1/10})$, and $M,b_0$ are Lipschitz continuous with $|\dot M|\le C_HH_j^2L_j$, $|\dot b_0|\le C_HH_j^2L_j^{-78}$ almost everywhere;
\item[(M3)] $|M(T)|\ge c_HH_j$.
\end{itemize}
\end{definition}
\noindent Since $p_{j-1}\le2\le l$, every $(M,b_0)\in\mathfrak M_{j-1}$, $j\ge2$, satisfies (H1) and (H2).

\begin{lemma}[stretching]\label{ou:stretch}
There are $0<c_H\le1\le C_H$, depending only on $c_A,C_A,\beta_0,c_\lambda,C_\lambda$, such that the following holds for each fixed $0<\tau\le\min\{\frac12,\frac1{4C_\lambda}\}$ and $c_0\in(0,1]$ once $L_1\ge L_*$. The threshold may depend on $\tau,c_0$ and the early-time constants $C_1,C_{500}$ in (S4), as well as on the preceding choices. It is independent of $j$ and of the datum.
\begin{itemize}
\item[(a)] Let $j\ge2$ and $(M_{j-1},b_{0,j-1})\in\mathfrak M_{j-1}$. Let $g,O,\delta,\nu,s,\dots$ belong to $M_{j-1}$ and to the strip $j$ as in \eqref{ou:fr}, \eqref{ou:strip}. Let $A$ satisfy (S4), and let $\mathcal R\in C([0,T];\mathbb R^{2\times2})$ be trace free, with entries which are bounded by $\rho_j$ on
$[0,T]$ and Lipschitz continuous with constant $\Lambda_j$ on $I_j$. Put
\begin{equation}\label{ou:Mj}
\widehat M_j=M_{j-1}+\nu\,OAO^t,\qquad M_j=\widehat M_j+\mathcal R,\qquad b_{0,j}=\mathbf e_j\cdot\widehat M_jJ\mathbf e_j+J\mathbf e_j\cdot\widehat M_j\mathbf e_j ,
\end{equation}
where $\mathbf e_j$ is the unit vector which belongs to $M_j$. Then $(M_j,b_{0,j}|_{I_j})\in\mathfrak M_j$. If $g_{j-1},g_j$ belong to $M_{j-1},M_j$, then $g_j\ge\frac12g_{j-1}$ on $[0,T]$.
\item[(b)] Let $A=A_1$ satisfy (iii) of Hypothesis S$_1$ and let $\mathcal R$ be as in (a) with $j=1$. Put $\widehat M_1=A_1$, $M_1=\widehat M_1+\mathcal R$ and define $b_{0,1}$ by \eqref{ou:Mj}. Then $(M_1,b_{0,1}|_{I_1})\in\mathfrak M_1$.
\end{itemize}
\end{lemma}

\begin{proof}
In this proof $C,c$ denote constants which depend only on $c_A,C_A,\beta_0,c_\lambda,C_\lambda$, and $C'$ denotes constants which may depend on $C_H$ as well. The numbers $c_H,C_H$ are determined at the end of the proof by these constants $C,c$.

\emph{Step 1: the equation.} Let $F_j$ belong to $M_j$ and $v=g^{-1}O^tF_je_1$. Then $v(0)=e_1$, and $g_j=|F_je_1|=g|v|$. By \eqref{ou:fr2}, $\dot v=(-\chi-\omega J+O^tM_jO)v$, that is
\begin{equation}\label{ou:v}
\dot v=\Bigl[\begin{pmatrix}0&b_*\\0&-2\chi\end{pmatrix}+\nu A+O^t\mathcal RO\Bigr]v,\qquad v(0)=e_1 .
\end{equation}
From (M1) we have $\nu\le2^\alpha H\le2H$ on $[0,T]$. On $I_{j-1}$ we have $\chi>0$, so that $g$ is increasing there and $\nu\le H$.

\emph{Step 2: the interval $J=\{s_e\le s\le0\}$.} Let $T-t\le2S/H$. Since $S\le CL^{41}$ and $H=QH_p$, this implies $t\in I_{j-1}$, and by (M2) $1\ge\nu(t)/H\ge\exp(-\alpha C_HH_pl^{-39}\cdot2S/H)\ge1-L^{42}/Q$. Hence $\int_{T-2S/H}^T\nu\,dt\ge S$. So there is $t_e\ge T-2S/H$ with $s(t_e)=s_e$, the set $J$
corresponds to $[t_e,T]\subset I_{j-1}$, and $\nu\ge\frac12H$ on it.

\emph{Step 3: the times $t\le t_e$.} Here $A=\begin{pmatrix}0&\beta_0\\0&0\end{pmatrix}+E$ with $|E|\le C_{500}Q^{-500}$. The equation $\dot v=\begin{pmatrix}0&b_*+\beta_0\nu\\0&-2\chi\end{pmatrix}v$ has the propagator $\begin{pmatrix}1&\mathsf p\\0&\mathsf q\end{pmatrix}$ from the time $u$ to the time $t\ge u$, where
$\mathsf q=(g(u)/g(t))^2\le4$ and $|\mathsf p|=|\int_u^t(b_*+\beta_0\nu)(g(u)/g(t'))^2dt'|\le4T(2C_HH_p+2\beta_0H)\le Q^3$. It leaves $e_1$ fixed. By Duhamel's formula
\[
\sup_{[0,t_e]}|v-e_1|\le T\cdot2Q^3\cdot\bigl(2H\,C_{500}Q^{-500}+2\rho_j\bigr)\sup_{[0,t_e]}|v|\le Q^{-480}\bigl(1+\sup_{[0,t_e]}|v-e_1|\bigr),
\]
where we used \eqref{ou:scales}. Therefore $|v-e_1|\le2Q^{-480}$ on $[0,t_e]$.

\emph{Step 4: the slope of $v$ on $J$.} We use the variable $s$ and write $r=r(s)$. By \eqref{ou:v}, $v_s=\mathcal Cv$ with $\mathcal C=A+\nu^{-1}[\dots]$. By Step 2 the entries of $\mathcal C-A$ are at most $C'H_p/H+4\rho_j/H\le L^{-400}$. So \eqref{ou:S4} gives on $J$
\begin{equation}\label{ou:cC}
\tfrac12c_A\le\mathcal C_{12}\le2C_A,\qquad|\mathcal C_{11}|+|\mathcal C_{22}|\le2C_Ar+4L^{-400},\qquad c_Ar-2L^{-400}\le\mathcal C_{21}\le C_Ar+2L^{-400}.
\end{equation}
Let $\mathsf z=v_2/v_1$, which is defined as long as $v_1>0$. Then
\begin{equation}\label{ou:z}
\mathsf z_s=\mathcal C_{21}+(\mathcal C_{22}-\mathcal C_{11})\mathsf z-\mathcal C_{12}\mathsf z^2,\qquad|\mathsf z(s_e)|\le4Q^{-480}.
\end{equation}

\emph{Upper bound.} There is $K=K(c_A,C_A)\ge1$ such that $\mathsf z\le\mathsf z^+:=K(\sqrt r+L^{-150})$ on $J$. Indeed $\mathsf z^+$ is nondecreasing in $s$, $\mathsf z(s_e)<\mathsf z^+(s_e)$, and at a point where $\mathsf z=\mathsf z^+\le1$ the right hand side of \eqref{ou:z} is at most
$3C_Ar+6L^{-400}-\frac12c_AK^2(r+L^{-300})<0$ if $c_AK^2>6C_A+12$.

\emph{Lower bound.} If $-L^{-200}\le\mathsf z<0$, then $\mathsf z_s\ge c_Ar-2L^{-400}-(2C_Ar+4L^{-400})|\mathsf z|-2C_A\mathsf z^2\ge-CL^{-400}$. Since $S\le CL^{41}$, we conclude that $\mathsf z\ge-4Q^{-480}-CL^{-359}\ge-L^{-350}$ on $J$.

\emph{Size at the end.} On $[-1/h,0]$, which is contained in $J$ because $c_0L\ge1$, we have $r\ge\frac13r_0$. By \eqref{ou:cC} and $|\mathsf z|\le2K\sqrt{r_0}=2KL^{-39}$ there
\[
\mathsf z_s\ge\tfrac14c_Ar_0-CL^{-39}r_0-2C_A\mathsf z^2\ge\tfrac18c_Ar_0-2C_A\mathsf z^2 .
\]
Let $c_z=\frac18(c_A/C_A)^{1/2}$. If $|\mathsf z|\le c_z\sqrt{r_0}$, then $\mathsf z_s\ge(\frac18-\frac1{32})c_Ar_0>0$. So $\mathsf z$ reaches the value $c_z\sqrt{r_0}$ after a time $\le C r_0^{-1/2}=CL^{39}\le(2h)^{-1}$ and it cannot become smaller afterwards. Altogether, as $\sqrt{r_0}=L^{-39}$,
\begin{equation}\label{ou:zz}
c_zL^{-39}\le\mathsf z\le2KL^{-39}\qquad\text{on }[-(2h)^{-1},0].
\end{equation}

\emph{Step 5: the length of $v$, and (M1).} We have $(\log v_1)_s=\mathcal C_{11}+\mathcal C_{12}\mathsf z$. So $v_1$ stays positive. Since $\int_J\sqrt r\,ds\le2\sqrt{r_0}/h=2L/\lambda_f$, $\int_Jr\,ds\le r_0/h\leq CL^{-38}$ and $S\le CL^{41}$, the bounds for $\mathsf z$ imply
\[
\int_J|\mathcal C_{11}|ds\le CL^{-38},\qquad cL\le\int_J\mathcal C_{12}\mathsf z\,ds\le CL,\qquad\int_J\mathcal C_{12}\max\{-\mathsf z,0\}ds\le CL^{41-350}.
\]
The lower bound in the middle comes from $[-(2h)^{-1},0]$, where the integral is at least $\frac12c_A\cdot c_zL^{-39}\cdot L^{40}/(2\lambda_f)$. With $\log|v|=\log v_1+\frac12\log(1+\mathsf z^2)$ we obtain
\begin{equation}\label{ou:vT}
c_RL\le\log|v(T)|\le C_RL,\qquad|v(u)|\le(1+L^{-10})|v(t)|\quad(0\le u\le t\le T),
\end{equation}
where $c_R,C_R$ are constants of the type $c,C$; for the second inequality note that $|v|=1+O(Q^{-480})$ on $[0,t_e]$. In particular $|v(t)|\ge(1+L^{-10})^{-1}\ge\frac12$, which proves $g_j\ge\frac12g_{j-1}$. Since $g_j=g_{j-1}|v|$, we get $g_j(u)\le p_{j-1}(1+L^{-10})g_j(t)=p_jg_j(t)$ for
$u\le t$. Moreover $R_j=R_{j-1}|v(T)|$ satisfies $e^{c_RL}\le R_j\le e^{C_Hl+C_RL}\le e^{2C_RL}$. Finally $|M_j|\le C_HH_p+2H\sup|A|+2\rho_j\le CH$, because $|A|\le C$ on $[0,T]$ by (S4) and $C_HH_p\le H$.

\emph{Step 6: (M2) and (M3).} On $I_j$ we have $\nu\le H$ and hence $s(t)\ge-\tau L^{40}\ge-L^{40}/(4\lambda_f)=-(4h)^{-1}$. So \eqref{ou:zz} holds on $I_j$, and also $|\partial_sA|\le C_AL^{-78}$, $r\le r_0=L^{-78}$, $\nu\ge\frac12H$. By \eqref{ou:z}, $|\mathsf z_s|\le CL^{-78}$. With $g_j=g|v|$,
\[
\chi_j=\frac{\dot g_j}{g_j}=\chi+\nu\Bigl(\mathcal C_{11}+\mathcal C_{12}\mathsf z+\frac{\mathsf z\mathsf z_s}{1+\mathsf z^2}\Bigr),\qquad\text{where }0<\chi\le C_HH_pl^{-39}\le L^{-100}H .
\]
The term $\nu\mathcal C_{12}\mathsf z$ is between $cHL^{-39}$ and $CHL^{-39}$, and the other ones are at most $CHL^{-78}$. This proves the bounds for $\chi_j$.

Let $\theta=\arctan\mathsf z$, so that $\mathbf e_j=O(\cos\theta,\sin\theta)^t$. If $B$ is a trace free matrix and $B'=O^tBO$, then
\begin{equation}\label{ou:rot}
\mathbf e_j\cdot BJ\mathbf e_j+J\mathbf e_j\cdot B\mathbf e_j=-2B'_{11}\sin2\theta+(B'_{12}+B'_{21})\cos2\theta .
\end{equation}
We denote this number by $[B]$. For $B=\nu OAO^t$ and $\theta=O(L^{-39})$ it is $\nu(A_{12}+O(L^{-78}))$, which is between $cH$ and $CH$. Since $|[M_{j-1}]|\le2C_HH_p\le L^{-100}H$ and $|[\mathcal R]|\le2\sqrt2\rho_j\le2\exp(-L^{1/10})$, we get the bounds for $b_{*,j}=[M_j]$ and for $b_{*,j}-b_{0,j}=[\mathcal R]$.

For the derivatives, taken almost everywhere on $I_j$, we use $|\dot{\mathbf e}_j|\le|M_j|\le CH$, $|\dot O|=|\omega|\le C_HH_p$, $\dot\nu=\alpha\chi\nu$, $\dot A=\nu\partial_sA$ and $\dot\theta=\nu\mathsf z_s/(1+\mathsf z^2)$. First,
\[
|\dot M_j|\le|\dot M_{j-1}|+|\dot\nu||A|+2\nu|\dot O||A|+\nu^2|\partial_sA|+2\Lambda_j\le C_HH_p^2l+C'HH_p+CH^2L^{-78}+2H^2L\le3H^2L .
\]
Secondly, $b_{0,j}=[M_{j-1}]+[\nu OAO^t]$, where
\[
\bigl|[M_{j-1}]^{\boldsymbol\cdot}\bigr|\le2|\dot M_{j-1}|+4|M_{j-1}||\dot{\mathbf e}_j|\le C'(H_p^2l+H_pH)\le H^2L^{-78},
\]
\[
\bigl|[\nu OAO^t]^{\boldsymbol\cdot}\bigr|\le C\bigl(|\dot\nu|+\nu^2|\partial_sA|+\nu|\dot\theta|\bigr)\le C'HH_p+CH^2L^{-78}\le(C+1)H^2L^{-78},
\]
by \eqref{ou:rot} for the second term. Here $H_p=H/Q$ was used. This proves the Lipschitz bounds. For $t=T$ we have $|M_j(T)|\ge H\,A_{12}-C_HH_p-2\rho_j\ge\frac12c_AH$.

\emph{Step 7: choice of $c_H,C_H$.} All the bounds proved in Steps 5 and 6 are of the form required in Definition \ref{ou:class} with constants $c,C$ in place of $c_H,C_H$. We take for $c_H$ the minimum of $1$ and of these constants $c$ including those for the first strip obtained in Step 8, and for $C_H$ the maximum of $1$ and of the corresponding constants $C$ for both cases. In Step 2 the factor $C_H$ is likewise absorbed by $L^{42}/Q$ after increasing $L_1$. The constants $C'$ occur only in terms which are small by \eqref{ou:scales} if $L_1$ is large in terms of $C_H$. So there is no circularity.

\emph{Step 8: the first strip.} The proof of (b) is a simplified version. Now \eqref{ou:v} is replaced by $v_s=(A_1+\mathcal R)v$, $v(-T)=e_1$, with $v=F_1e_1$, $s=t-T$, and we use the notation above with $O=\mathrm{Id}$, $g=\nu=H_1=1$, $M_0=0$, $L=L_1$, $J=[-T,0]$. We have $hT=\lambda_f$, so that
$e^{-C_\lambda}r_0\le r\le r_0$ on $J$, and \eqref{ou:cC} holds because $2\rho_1\le L^{-400}$. In \eqref{ou:z} the initial value is $\mathsf z(-T)=0$. The upper and the lower bound for $\mathsf z$ follow as before. The argument for \eqref{ou:zz} can now be started at $s=-T$, with other constants $c$, and it gives
$cL^{-39}\le\mathsf z\le CL^{-39}$ for $s\ge-T+CL^{39}$, in particular on $s(I_1)=[-\tau T,0]\subset[-\frac12T,0]$. This is also within the derivative interval in (iii) of Hypothesis S$_1$. The integral of $\mathcal C_{12}\mathsf z$ over $J$ is between $cL$ and $CL$ because $T=L^{40}$. Steps 5 and 6 are unchanged, without the terms which contain $M_{j-1}$, $\dot O$ and $\dot\nu$.
\end{proof}

For a sequence of matrix functions $M_j$ with $(M_j,b_{0,j})\in\mathfrak M_j$ which are constructed successively by Lemma \ref{ou:stretch}, let $g_j,R_j,O_{j+1}=(\mathbf e_j,J\mathbf e_j),\dots$ belong to $M_j$, and let $\delta_1$ be as in Hypothesis S$_1$, $\nu_1=1$, and
\[
\delta_j=w_j/g_{j-1},\qquad\nu_j=H_j(g_{j-1}/R_{j-1})^\alpha\quad(j\ge2),\qquad r_j=\gamma\delta_j\quad(j\ge1).
\]

\begin{lemma}\label{ou:widths}
For $j\ge2$, $l=L_{j-1}$ and all $t\in[0,T]$
\begin{equation}\label{ou:w}
e^{-2C_Hl}\le\delta_j\le2e^{-\sqrt l},\qquad\delta_j\le e^{-\frac9{10}\sqrt l}\,r_{j-1}\le\delta_{j-1},\qquad0<\nu_j\le2H_j .
\end{equation}
\end{lemma}
\begin{proof}
By (M1), $\frac12=\frac12g_{j-1}(0)\le g_{j-1}\le2R_{j-1}\le2e^{C_Hl}$. This gives the first and the last statement. For $j=2$ we have $\delta_2/r_1\le CL_1^{C_N}e^{-\sqrt{L_1}}$. For $j\ge3$ Lemma \ref{ou:stretch}(a) yields
\[
\frac{\delta_j}{\delta_{j-1}}=\frac{w_j}{w_{j-1}}\,\frac{g_{j-2}}{g_{j-1}}\le2\exp\bigl(-\sqrt l+\sqrt{L_{j-2}}\bigr),\qquad\sqrt{L_{j-2}}=l^{2/5}. \qedhere
\]
\end{proof}

\subsection{The compact convex set}\label{ou:s:X}
Let $L_1$ be fixed. For $j\ge2$ we write $R_{b,j}$ for the number $R_b$ of \eqref{ou:par2}. Since $R_{b,j}w_j\le e^{-\frac9{10}\sqrt l}$, a function on $\mathbb R^2$ which vanishes outside $\{|z_1|\le R_{b,j}w_j,|z_2|\le\frac54w_j\}$ is
identified with a function on $\mathbb T^2$ by restricting to $\square$ and periodising. This identification agrees pointwise on $\square$ only with the chosen central copy. The support lies strictly inside $\square$ and no boundary term arises from periodising. By taking finite maxima and using $0\le q^0\le1$ at order zero, we may assume that $L(m)$ is nondecreasing in $m$, $\mathsf C_0\ge1$ and $L(0)=0$, and we put
\[
m_j=\max\{0\le m\le j:\ L(m)\le L_j\}.
\]
Then $m_j\to\infty$, because $L_j\to\infty$. Let $\mathcal Q_1$ be the set of all even functions $q\in C^\infty(\mathbb T^2)$ with
\[
0\le q\le1,\quad q=1\text{ for }|z_2|\le\tfrac34\delta_1,\quad q=0\text{ for }\tfrac54\delta_1\le|z_2|\le\pi,\quad|D^iq|\le\mathsf C_{i,L_1}\ (i\ge0).
\]
For $j\ge2$ let $\mathcal Q_j$ be the set of all even functions $q\in C^\infty(\mathbb T^2)$ with $0\le q\le1$, $q=0$ on $\square$ outside $\{|z_1|\le R_{b,j}w_j,|z_2|\le\frac54w_j\}$, $q=1$ on $\{|z_1|\le\frac12R_{b,j}w_j,|z_2|\le\frac34w_j\}$, and
\begin{equation}\label{ou:Cbounds}
w_j^i|D^iq|\le\mathsf C_i\quad(0\le i\le m_j),\qquad w_j^i|D^iq|\le\mathsf C_{i,L_j}\quad(\text{all }i\ge0).
\end{equation}
Here is one simultaneous choice of cutoffs. Fix an even smooth $\eta$ with $0\le\eta\le1$, equal to one on $[-3/4,3/4]$ and zero for $|s|\ge9/10$. Put $b_w(t)=\eta(2\sin(t/2)/w)$ for $0<w\le1$. Evenness gives period $2\pi$. For $|t|\le3w/4$ the value is one. For $w\le|t|\le\pi$ the chord length is at least $2\sin(w/2)\ge w-w^3/24>9w/10$, so the value is zero. The chain rule gives $\|D^ib_w\|_\infty\le C_iw^{-i}$. Use $b_{\delta_1}(z_2)$ for the first profile and $b_{R_{b,j}w_j}(z_1)b_{w_j}(z_2)$ for each later one. The widths are at most one and $R_{b,j}\ge1$ at the chosen scales. Increasing $\mathsf C_i,\mathsf C_{i,L}$ to include these bounds therefore proves nonemptiness. Let
\[
\mathcal X=\mathcal Q_1\times\prod_{j\ge2}\bigl([e^{-C_aL_{j-1}},e^{-c_aL_{j-1}}]\times\mathcal Q_j\bigr)\ \subset\ \mathsf E:=C^\infty(\mathbb T^2)\times\prod_{j\ge2}\bigl(\mathbb R\times C^\infty(\mathbb T^2)\bigr).
\]
The elements of $\mathcal X$ are denoted by $x=(q_1^0,(a_j,q_j^0)_{j\ge2})$. We recall that $a_1=\delta_1^\alpha$ is fixed, and put
\begin{equation}\label{ou:theta0}
\theta_0(x)=\sum_{j\ge1}a_jq_j^0 .
\end{equation}

\begin{lemma}\label{ou:X}\leavevmode
\begin{itemize}
\item[(i)] $\mathcal X$ is a nonempty, compact, convex and metrizable subset of the locally convex space $\mathsf E$.
\item[(ii)] For $x\in\mathcal X$ the series \eqref{ou:theta0} converges in $C^\infty(\mathbb T^2)$, and so do the series $\sum_{i>j}a_iq_i^0$. These sums are even and depend continuously on $x\in\mathcal X$ as elements of $C^\infty(\mathbb T^2)$. For every $i$ we have
$\sup_{x\in\mathcal X}\sum_{j\ge1}a_j|q_j^0|_{C^i(\mathbb T^2)}<\infty$.
\item[(iii)] For all $x\in\mathcal X$ and $j\ge1$ we have $\bar a_j:=\sum_{i>j}a_i\le2e^{-c_aL_j}$. For $j\ge2$ also $\bar a_j\le e^{-\frac12c_aL_j}a_j$, and $\sum_{i\ge j}a_i\le2a_j$ holds for all $j\geq1$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) The cutoffs above show nonemptiness. Every condition in the definition of $\mathcal Q_j$ is convex and closed under convergence in $C^\infty$. Because of the bounds for \emph{all} derivatives in \eqref{ou:Cbounds}, $\mathcal Q_j$ is compact in $C^\infty(\mathbb T^2)$ by Arzel\`a--Ascoli applied to each derivative and a diagonal subsequence. For $j=1$ the bounds are in the definition of $\mathcal Q_1$. A countable product of
compact metrizable spaces is compact and metrizable.

(ii) Let $i\ge0$. For $j=1$ we have $a_1|D^iq_1^0|\le\mathsf C_{i,L_1}$, and for the finitely many $j\ge2$ with $m_j<i$ we have $a_j|D^iq_j^0|\le\mathsf C_{i,L_j}w_j^{-i}$. For the other $j\ge2$ we have $a_j|D^iq_j^0|\le\mathsf C_i\exp(-c_aL_{j-1}+i\sqrt{L_{j-1}})$. The sum of these bounds is finite. So the
series converges in $C^i$, uniformly in $x\in\mathcal X$, and the partial sums depend continuously on $x$.

(iii) $\sum_{i>j}e^{-c_aL_{i-1}}\le2e^{-c_aL_j}$ if $L_1$ is large, and for $j\ge2$ we have $2e^{-c_aL_j}\le e^{-\frac12c_aL_j}e^{-C_aL_{j-1}}$ by \eqref{ou:scales}. For $j=1$ use $a_1=\delta_1^\alpha\ge cL_1^{-\alpha C_N}$.
\end{proof}

\begin{remark}\label{ou:D6}
Retain the requirement that every profile be smooth, but suppose the
bounds in \eqref{ou:Cbounds} stop at $m_j$. For a \emph{fixed} $x$ the
series still defines a smooth function. At each order $i$ the tail
satisfies the same summable estimate as above, and each of the finitely
many remaining profiles has bounded derivatives on the compact torus.
These last bounds can depend on $x$.

Finite-order control alone does not ensure compactness of a factor in
$C^\infty$. For example, choose an even product cutoff satisfying the
plateau and support requirements with a margin inside the outer edges,
and let $m=m_j$. In a pair of opposite vertical gaps insert smooth bumps
of width $\eta$ and height $\eta^m$, multiplied by the same horizontal
cutoff. Take reflected copies to preserve evenness and periodise.
Their supports miss the original cutoff, so the range is still $[0,1]$.
At fixed $j$ derivatives through order $m$ stay bounded independently of
$\eta$, with constants that may be enlarged once. A vertical derivative
of order $m+1$ has supremum at least $c/\eta$ for a fixed nonzero bump.
This precludes compactness as $\eta\downarrow0$.
The all-order bounds $\mathsf C_{i,L_j}$ secure compactness and control
the finitely many exceptional terms uniformly in $x$. Their growth with
$j$ is unrestricted.
\end{remark}

\subsection{The map}\label{ou:s:map}
The proof of Theorem \ref{ou:main} is by contradiction. From here to the end of Section \ref{ou:s:end} we assume that
\begin{equation}\label{ou:abs}
T_*(\theta_0(x))>T\qquad\text{for every }x\in\mathcal X .
\end{equation}
For $x\in\mathcal X$ let $\theta$ be the solution with $\theta(0)=\theta_0(x)$, $u=\mathcal U\theta$, let $\Phi_t$ be the flow of $u$, and
\[
q_j(t)=q_j^0\circ\Phi_t^{-1},\qquad\theta_{>j}=\sum_{i>j}a_iq_i,\qquad P_j=\sum_{i\le j}a_i(q_i-1)\qquad(j\ge1),\qquad P_0=0 .
\]
All these functions are even in $z$, $0\le q_j\le1$, $0\le\theta_{>j}\le\bar a_j$, $\theta_{>j}$ is the solution of the transport equation with the initial value $\sum_{i>j}a_iq_i^0$, and $\theta=\sum_{i\le j}a_iq_i+\theta_{>j}$. Since $\mathcal U1=0$,
\begin{equation}\label{ou:u}
u=\mathcal UP_j+\mathcal U\theta_{>j}=\mathcal UP_{j-1}+a_j\mathcal Uq_j+\mathcal U\theta_{>j} .
\end{equation}
By Lemmas \ref{ou:local} and \ref{ou:X}, $\theta,q_j,\theta_{>j},P_j$ depend continuously on $x\in\mathcal X$ in $C([0,T];C^\infty(\mathbb T^2))$.

\emph{The matrices $M_j$.} Let $\psi\in C^\infty(\mathbb R^2)$ be radial, $0\le\psi\le1$, $\psi(z)=0$ for $|z|\le\frac12$ and $\psi(z)=1$ for $|z|\ge1$. For $r_j\in C([0,T];(0,1])$ we put $\psi_j(t,z)=\psi(z/r_j(t))$ for $z\in\square$ and
\begin{equation}\label{ou:Mo}
M_j^o(t)=D\bigl[\mathcal U(P_j\psi_j)\bigr](t,0)=\int_\square Dk_{\mathbb T}(z)\,\psi(z/r_j(t))\,P_j(t,z)\,dz .
\end{equation}
Here $Dk_{\mathbb T}$ is even, and $\operatorname{tr}M_j^o=0$. We shall also need a retraction. For $f\in C([0,T])$ let $f_1=\min\{\rho_j,\max\{-\rho_j,f\}\}$, let $t_j^\sharp$ be the left end point of $I_j$, and
\[
\begin{aligned}
(\Pi_jf)(t)&=\min_{u\in I_j}\bigl(f_1(u)+\Lambda_j|t-u|\bigr)&&(t\in I_j),\\
(\Pi_jf)(t)&=\min\bigl\{\rho_j,\max\{-\rho_j,\,f_1(t)+(\Pi_jf)(t_j^\sharp)-f_1(t_j^\sharp)\}\bigr\}&&(t<t_j^\sharp).
\end{aligned}
\]
Clipping is nonexpansive. On $I_j$ the minimum is $\Lambda_j$-Lipschitz in $t$, takes values in $[-\rho_j,\rho_j]$ by comparison with $u=t$, and changes by at most $\|f-g\|_\infty$ if $f$ is replaced by $g$. The left piece matches the right piece at $t_j^\sharp$ and changes by at most $3\|f-g\|_\infty$. If clipping does nothing and $f$ already has the indicated Lipschitz bound then the minimum equals $f(t)$ and the correction on the left is zero. Thus $\Pi_j:C([0,T])\to C([0,T])$ is continuous for the supremum norm, $|\Pi_jf|\le\rho_j$, $\Pi_jf$ has Lipschitz constant $\Lambda_j$ on $I_j$, and
\begin{equation}\label{ou:Pi}
\Pi_jf=f\quad\text{if }|f|\le\rho_j\text{ on }[0,T]\text{ and }f\text{ has the Lipschitz constant }\Lambda_j\text{ on }I_j .
\end{equation}
For a trace free matrix function $\mathcal R$ let $\Pi_j\mathcal R$ be the trace free matrix function whose entries $(1,1),(1,2),(2,1)$ are obtained by applying $\Pi_j$ to those of $\mathcal R$.

\emph{Definition of $\mathfrak F(x)$, step $1$.} Let $\vartheta_1=\theta_{>1}1_{\{|z_2|\le2\gamma\delta_1\}}$ on $\square$. By Lemma \ref{ou:X}(iii) $|\vartheta_1|\le2e^{-c_aL_1}\le e^{-c_1L_1}$, so that Hypothesis S$_1$ gives a triple $(W_1,\tilde q_1^0,A_1)$. Let $r_1=\gamma\delta_1$ and
\[
\widehat M_1=A_1,\qquad M_1=\widehat M_1+\Pi_1(M_1^o-\widehat M_1),\qquad b_{0,1}\text{ as in \eqref{ou:Mj}}.
\]
By Lemma \ref{ou:stretch}(b) $(M_1,b_{0,1})\in\mathfrak M_1$.

\emph{Step $j\ge2$.} Let $(M_{j-1},b_{0,j-1})\in\mathfrak M_{j-1}$ be already defined. The frame, $\delta=\delta_j,\nu=\nu_j$, etc.\ belong to $M_{j-1}$ as in \eqref{ou:fr}, \eqref{ou:strip}, and we put $r_j=\gamma\delta_j$ and
\begin{equation}\label{ou:amp}
\tilde a_j=H_j\Bigl(\frac{w_j}{R_{j-1}}\Bigr)^\alpha,\qquad\text{so that}\qquad\nu_j=\tilde a_j\,\delta_j^{-\alpha}.
\end{equation}
Let $B_*$ be the solution of
\begin{equation}\label{ou:Bstar}
\dot B_*=2\chi B_*-Q^3,\quad B_*(T)=1,\qquad\text{and}\qquad\Omega_\xi(t)=\{\zeta:|X|\le\xi B_*(t),\ |Y|\le\xi\}\quad(\xi>0).
\end{equation}
By Lemma \ref{ou:Blem} below $1\le B_*\le Q^4$. Let $N=\{|X|\le2R_b,|Y|\le2\gamma\}$ and, for each local integration region $\Omega\subset\{|\zeta|\le Q^5 D_*\}$, let $\delta O\Omega=\{\delta O\zeta:\zeta\in\Omega\}\subset\square$. Indeed $\delta Q^5D_*\le2Q^5e^{-9\sqrt l/10}<\pi/2$ by \eqref{ou:w}. For $\zeta\in\mathsf B$ the same inclusion holds for the closed $d$-neighbourhood in the maximum norm, since $\sqrt2(2R_b+d)\le Q^5D_*$. Thus every local convolution with $k_{\delta d}^O$ in \eqref{ou:V0o} uses only the central period cell. We define
\begin{equation}\label{ou:vt}
\vartheta_j(t,\zeta)=\delta^{-\alpha}\,\theta_{>j}(t,\delta O\zeta)\,1_N(\zeta)
\end{equation}
and, for $\zeta\in\mathsf B=\{|X|,|Y|\le2R_b\}$ and $z=\delta O\zeta$,
\begin{equation}\label{ou:V0o}
\begin{aligned}
V_0^o(t,\zeta)=\delta^{-1}O^t\Bigl[&\mathcal U\bigl(P_{j-1}1_{\square\setminus\delta O\Omega_{D_*}}\bigr)(z)-M_{j-1}z+a_j\bigl(\mathcal U-K^O_{\delta d}\bigr)q_j(z)\\
&+\bigl(\mathcal U-K^O_{\delta d}\bigr)\bigl(\theta_{>j}1_{\square\setminus\delta ON}\bigr)(z)+\int_{\delta ON}k_r(z-z')\theta_{>j}(z')\,dz'\Bigr].
\end{aligned}
\end{equation}
Here $V_0^o$ contains the velocity from the older strips outside $\delta O\Omega_{D_*}$ minus the assigned linear field, plus the velocity of the strips $i\ge j$ without the local parts $a_jK^O_{\delta d}q_j$ and $K^O_{\delta d}(\theta_{>j}1_{\square\setminus\delta ON})$ and without the field $V_1=J\nabla(G*\vartheta_j)$; see Lemma \ref{ou:split}. Let $\mathcal V_j$ be the set of all $V\in C^\infty(\mathsf B;\mathbb R^2)$ which are odd, divergence free and satisfy the
bounds in (H3). It is convex, contains $0$, and it is compact in $C^\infty(\mathsf B)$ and in $L^2(\mathsf B)$. Let $V_0(t)$ be the point of $\mathcal V_j$ with the smallest distance to $V_0^o(t)$ in $L^2(\mathsf B)$. Then
\begin{equation}\label{ou:proj}
V_0(t)=V_0^o(t)\quad\text{if}\quad V_0^o(t)\in\mathcal V_j .
\end{equation}
Hypothesis S gives for the datum $(M_{j-1},b_{0,j-1},V_0,\vartheta_j)$ a triple $(W_j,\tilde q_j^0,A_j)$. Finally let
\begin{equation}\label{ou:Mjdef}
\widehat M_j=M_{j-1}+\nu_jO_jA_jO_j^t,\qquad M_j=\widehat M_j+\Pi_j(M_j^o-\widehat M_j),\qquad b_{0,j}\text{ as in \eqref{ou:Mj}}.
\end{equation}
By Lemma \ref{ou:stretch}(a) $(M_j,b_{0,j})\in\mathfrak M_j$, and the construction can be continued. We put $\mathfrak F(x)=(\tilde q_1^0,(\tilde a_j,\tilde q_j^0)_{j\ge2})$.

\begin{lemma}\label{ou:Blem}
Let $j\ge2$ and let $(M_{j-1},b_{0,j-1})\in\mathfrak M_{j-1}$. Then $1\le B_*\le Q^4$ on $[0,T]$.
\end{lemma}
\begin{proof}
By \eqref{ou:fr2} $(g^{-2}B_*)^{\boldsymbol\cdot}=-Q^3g^{-2}$, so that $B_*(t)=(g(t)/R)^2+Q^3\int_t^T(g(t)/g(t'))^2dt'$. Since $g(t)\le2g(t')$ for $t\le t'$, we get $B_*\le4+4TQ^3\le Q^4$. For the lower bound, use $|\chi|\le C_HH_p$, $H_p\le Q^{16/9}$ and take $L_1$ large. Then
\[
 \frac{d}{dt}\frac{B_*-1}{g^2}=\frac{2\chi-Q^3}{g^2}\le0.
\]
The quotient vanishes at $T$, so it is nonnegative at all earlier times.
\end{proof}

\begin{proposition}\label{ou:map}
Assume \eqref{ou:abs}. The map $\mathfrak F$ is well defined, $\mathfrak F(\mathcal X)\subset\mathcal X$, and $\mathfrak F:\mathcal X\to\mathcal X$ is continuous. Hence $\mathfrak F$ has a fixed point.
\end{proposition}
\begin{proof}
\emph{The data are admissible.} Let $j\ge2$. (H1) and (H2) follow from $(M_{j-1},b_{0,j-1})\in\mathfrak M_{j-1}$. We check (H4). The function $\vartheta_j(t)$ is even and vanishes outside $N$. By \eqref{ou:w} and Lemma \ref{ou:X}(iii) $|\vartheta_j|\le\delta^{-\alpha}\bar a_j\le2e^{2C_Hl-c_aL}\le e^{-c_1L}$. As
$\delta,O$ and $\theta_{>j}$ are continuous in $t$ (the latter uniformly in $z$, and uniformly continuous in $z$), $t\mapsto\vartheta_j(t)\in L^1(\mathbb R^2)$ is continuous. We check (H3). In \eqref{ou:V0o} we have $|z-z'|\geq c>0$ in the first term (for fixed $j$; note that $2R_b\leq\frac12D_*$), and the other kernels
$k_{\mathbb T}-k^O_{\delta d}$ and $k_r$ are smooth. The functions $\delta,O,B_*$ are continuous in $t$, and $P_{j-1},q_j,\theta_{>j}$ are bounded and continuous in $t$ uniformly in $z$. Since the measure of the symmetric difference of the sets $\delta O\Omega_{D_*}$ at two times tends to zero if the times approach each
other, and the same is true for $\delta ON$, it follows that $V_0^o\in C([0,T];C^\infty(\mathsf B))$. All the functions to which the operators are applied are even and the sets are symmetric, so $V_0^o(t)$ is odd by the oddness of the kernels. It is divergence free, since $\operatorname{tr}M_{j-1}=0$, the kernels are divergence free and
$\zeta\mapsto\delta O\zeta$ is a similarity. The projection $\Pi_{\mathcal V}$ onto the nearest point of the compact convex set $\mathcal V_j$ is a nonexpansive map from $L^2(\mathsf B)$ into $\mathcal V_j$ by the Hilbert projection theorem \cite[Thm.~5.2 and Prop.~5.3]{Brezis}. Since $\mathcal V_j$ is compact in $C^\infty(\mathsf B)$, the topologies of $C^\infty(\mathsf B)$ and of $L^2(\mathsf B)$
coincide on $\mathcal V_j$, and the identity map $(\mathcal V_j,L^2)\to(\mathcal V_j,C^\infty)$ is uniformly continuous. Hence $V_0=\Pi_{\mathcal V}V_0^o\in C([0,T];C^\infty(\mathsf B))$, and (H3) holds.

\emph{$\mathfrak F(x)\in\mathcal X$.} By (i)--(ii) of Hypothesis S$_1$ and (S3) we have $\tilde q_1^0\in\mathcal Q_1$, $\tilde q_j^0\in\mathcal Q_j$. Indeed, for $i\le m_j$ we have $L_j\ge L(m_j)$, so that (S3) can be applied with $m=m_j$. By (M1) and \eqref{ou:H}
\[
e^{-2\alpha C_Hl}\le e^{-\alpha\sqrt l-\alpha C_Hl}\le\tilde a_j\le Q^{25/9}e^{-\alpha\sqrt l-\alpha c_Hl}\le e^{-\frac12\alpha c_Hl},
\]
that is $e^{-C_al}\le\tilde a_j\le e^{-c_al}$.

\emph{Continuity.} Let $x^n\to x$ in $\mathcal X$. We show by induction on $j$ that $M_j,\widehat M_j,b_{0,j},A_j,\tilde q_j^0$ and (for $j\ge2$) $\tilde a_j$ converge, where matrix functions are considered in $C([0,T])$ and $\tilde q_j^0$ in $C^\infty$. We know that $\theta_{>j},q_j,P_j$ converge in $C([0,T];C^\infty(\mathbb T^2))$. For $j=1$ the functions
$\vartheta_1$ converge in $C([0,T];L^1)$, and (iv) of Hypothesis S$_1$ gives the convergence of $\tilde q_1^0$ and $A_1$. The kernel in \eqref{ou:Mo} is bounded for fixed $j$, since $r_j$ has a positive lower bound, so $M_1^o$ converges, and hence $M_1$ and its frame and $b_{0,1}$. Let $j\ge2$. If $M_{j-1}$ and $b_{0,j-1}$ converge, then so do
$F,g,R,O,\delta,\nu,B_*,r_j$, uniformly on $[0,T]$, and $\tilde a_j$. As in the first part of the proof it follows that $\vartheta_j$ converges in $C([0,T];L^1(\mathbb R^2))$ and that $V_0^o$ converges in $C([0,T];C^\infty(\mathsf B))$. By the uniform continuity noted above, $V_0=\Pi_{\mathcal V}V_0^o$ converges in
$C([0,T];C^\infty(\mathsf B))$. So (S5) implies the convergence of $\tilde q_j^0$ and $A_j$. Then $\widehat M_j,M_j^o,M_j$, the frame of $M_j$ and $b_{0,j}$ converge. This proves the continuity of $\mathfrak F$ for the product topology.

By Lemma \ref{ou:X}(i) the Schauder--Tychonoff fixed point theorem applies \cite[Thm.~3.2 and Lemma~2.4]{Bonsall}. To spell out the compactness argument, choose increasing continuous seminorms $\mathfrak p_n$ defining the topology of $\mathsf E$ by using the first $n$ coordinates and derivatives through order $n$. For each $n\ge1$ cover $\mathcal X$ by finitely many sets $\mathfrak p_n(x-x_i)<1/n$ centred at $x_i\in\mathcal X$. Normalise the weights $(1/n-\mathfrak p_n(x-x_i))_+$ by their positive sum. The resulting convex combination $\mathcal P_n(x)$ of the $x_i$ satisfies $\mathfrak p_n(\mathcal P_n(x)-x)<1/n$. Brouwer's theorem on the convex hull of the centres gives $x_n=\mathcal P_n(\mathfrak F(x_n))$. Along a convergent subsequence, $x_n-\mathfrak F(x_n)\to0$ in every fixed seminorm, so continuity gives a fixed point in $\mathcal X$.
\end{proof}

\begin{remark}\label{ou:trunc}
$\mathsf B$ is simply connected and $V_0$ is divergence free, so $V_0=J\nabla\Psi_0$ with an even function $\Psi_0$, unique if $\Psi_0(0)=0$. Indeed the one-form associated to $-JV_0$ is closed and the straight segment integral from $0$ gives this normalisation and parity. Its magnitude is at most $3R_b C_V D^{-\alpha/2}$. For $n=|\beta|\ge1$, differentiating $\nabla\Psi_0=-JV_0$ gives
\[
 |\partial^\beta\Psi_0|\le C_V^{n}((n-1)!)^2d^{1-n}D^{-\alpha/2}.
\]
As $d\le R_b$, a factor $R_b$ in the bound of type (H3) suffices at \emph{all} orders, as used in \eqref{st:gev}. To obtain a divergence-free field on a larger set one may truncate the stream function before applying $J\nabla$.
No truncation of $V_0$ or $V_1$ is used in this section.
\end{remark}

\subsection{The fixed point: statement of the induction, and the first strip}\label{ou:s:fix}
From now on $x=(q_1^0,(a_j,q_j^0)_{j\ge2})$ is a fixed point of $\mathfrak F$, and all the notation of Section \ref{ou:s:map} refers to this $x$. So $q_1^0=W_1(0)$, and for $j\ge2$ $q_j^0$ is the function $q^0$ which belongs to $W_j$ by (S3), and
\begin{equation}\label{ou:fixa}
a_j=H_j(w_j/R_{j-1})^\alpha,\qquad\nu_j=a_j\delta_j^{-\alpha}\quad(j\ge2),\qquad\nu_1=a_1\delta_1^{-\alpha}=1 .
\end{equation}
Let $B(r)=\{|z|\leq r\}$. We prove by induction for all $j\ge1$:
\begin{itemize}
\item[$(\mathrm I_j)$] For $1\le i\le j$ and all $t\in[0,T]$: \quad $q_i(t,z)=1$ for $|z|\le2r_i(t)$,\quad and\quad $M_i(t)=M_i^o(t)$.
\end{itemize}
If $(\mathrm I_j)$ holds, then $P_j(t)=0$ on $B(2r_j(t))$, because $r_i\ge r_j$ for $i\le j$ by \eqref{ou:w}. Then the factor $\psi$ in \eqref{ou:Mo} can be omitted, and
\begin{equation}\label{ou:MjDU}
M_j(t)=D\mathcal U(P_j)(t,0) .
\end{equation}

\begin{lemma}\label{ou:first}
$q_1=W_1$ on $[0,T]\times\mathbb T^2$, $M_1=M_1^o=A_1$, and $(\mathrm I_1)$ holds.
\end{lemma}
\begin{proof}
The support of $\theta_{>1}(0)$ is contained in $\{|z|\le2\sup_{i\ge2}R_{b,i}w_i\}$ and hence in $\{|z_2|\le\frac14\gamma\delta_1\}$. Let $T'$ be the supremum of all $t\le T$ such that the support of $\theta_{>1}(t')$ is contained in $\{|z_2|<2\gamma\delta_1\}$ for $0\le t'\le t$.
Then $T'>0$, and $\vartheta_1=\theta_{>1}$ on $[0,T')$. Therefore $q_1$ and $W_1$ satisfy on $[0,T')$ the same equation
\[
f_t+(a_1\mathcal Uf+\mathcal U\theta_{>1})\cdot\nabla f=0,\qquad f(0)=q_1^0 .
\]
Its solution is unique: the difference $E=q_1-W_1$ satisfies $E_t+u\cdot\nabla E=-a_1\mathcal UE\cdot\nabla W_1$, and thus $\frac d{dt}|E|_{L^2}\le a_1|\nabla W_1|_\infty|E|_{L^2}$, where $\nabla W_1$ is bounded. So $q_1=W_1$ on $[0,T']$, and $u=a_1\mathcal UW_1+\mathcal U\theta_{>1}$ there. Let $z(t)$ be a trajectory of $u$
which starts in the support of $\theta_{>1}(0)$. As long as $|z_2(t)|\le\frac12\delta_1$ and $t\le T'$, (ii) of Hypothesis S$_1$ and Lemma \ref{ou:ker}(c) give
\[
|z_2(t)|\le\tfrac14\gamma\delta_1+\tfrac18\gamma\delta_1+T\cdot C\bar a_1\le\tfrac12\gamma\delta_1 ,
\]
since $\bar a_1\le2e^{-c_aL_1}$ and $T/\delta_1\le CL_1^{40+C_N}$. So the support of $\theta_{>1}(t)$ is contained in $\{|z_2|\le\frac12\gamma\delta_1\}$ for $t\le T'$. It follows that $T'=T$ and $q_1=W_1$ on $[0,T]$. Since $W_1=1$ for $|z_2|\le\frac34\delta_1$ and $2\gamma\le\frac34$, we have $q_1=1$ on $B(2r_1)$ and
$P_1=a_1(W_1-1)$. Therefore $M_1^o=a_1D\mathcal U(W_1)(\cdot,0)=A_1=\widehat M_1$, and $M_1=\widehat M_1+\Pi_1(0)=M_1^o$.
\end{proof}

In the rest of this section we fix $j\ge2$, assume $(\mathrm I_{j-1})$ and prove $(\mathrm I_j)$. We omit the index $j$ where possible and write
\[
\hat q(t,\zeta)=q_j(t,\delta O\zeta),\qquad\hat p(t,\zeta)=\bar a_j^{-1}\theta_{>j}(t,\delta O\zeta),\qquad\varepsilon=\bar a_j/a_j,\qquad M=M_{j-1},
\]
\begin{equation}\label{ou:Vrel}
\mathsf V(t,\zeta)=\delta^{-1}O^t\bigl(u(t,\delta O\zeta)-M\delta O\zeta\bigr).
\end{equation}
So $0\le\hat q\le1$, $0\le\hat p\le1$, $\varepsilon\le e^{-\frac12c_aL}$, and by Lemma \ref{ou:frame}
\begin{equation}\label{ou:hatq}
\mathcal A\hat q+\mathsf V\cdot\nabla\hat q=0,\qquad\mathcal A\hat p+\mathsf V\cdot\nabla\hat p=0 .
\end{equation}

\subsection{The older strips}
\begin{lemma}\label{ou:old}
Assume $(\mathrm I_{j-1})$. Let $1\le i\le j-1$, $t\in[0,T]$ and $|z|\le r_i(t)$. Then
\begin{equation}\label{ou:old1}
|\partial^\beta\mathcal U(P_i)(t,z)|\le C^{n+1}n!\,H_i\,r_i^{1-n}\quad(n=|\beta|\ge1),\qquad|\mathcal U(P_i)(t,z)|\le CH_i|z| .
\end{equation}
Moreover, with $\zeta\in\mathbb R^2$, $|\zeta|\le Q^5D_*$ and $z=\delta O\zeta$,
\begin{equation}\label{ou:C1}
P_{j-1}(t)=0\ \text{ on }\ \delta O\Omega_{2D_*}(t),\qquad\delta^{-1}|\mathcal U(P_{j-1})(t,z)-Mz|\le e^{-\frac12\sqrt l}.
\end{equation}
\end{lemma}
\begin{proof}
Let $m\le i$. By $(\mathrm I_{j-1})$ $q_m-1$ vanishes on $B(2r_m)$. For $|z|\le r_m$ and $|z'|\ge2r_m$ we have $|z-z'|\ge\frac12|z'|$, and so for $n\ge1$ by Lemma \ref{ou:ker}(a)
\begin{equation}\label{ou:old0}
\begin{aligned}
|\partial^\beta\mathcal U(a_m(q_m-1))(z)|&\le a_m\int_{|z'|\ge2r_m}C^{n+1}n!\,|z'|^{-1-\alpha-n}dz'\\
&\le C^{n+1}n!\,a_mr_m^{1-\alpha-n}=C^{n+1}n!\,\gamma^{-\alpha}\nu_m\,r_m^{1-n},
\end{aligned}
\end{equation}
where $a_m\delta_m^{-\alpha}=\nu_m\le2H_m$. We sum over $m\le i$ and use $r_m\ge r_i$ and $\sum_{m\le i}H_m\le2H_i$. This is the first estimate, and the second one follows since $\mathcal U(P_i)(t,0)=0$.

By Lemma \ref{ou:Blem} $\delta O\Omega_{2D_*}\subset B(4D_*Q^4\delta)$, and by \eqref{ou:w} $4D_*Q^4\delta\le4Q^4e^{(\frac1{10}-\frac9{10})\sqrt l}r_{j-1}\le r_{j-1}$. So $P_{j-1}=0$ there by $(\mathrm I_{j-1})$. In the same way $|z|\le r_{j-1}$ if $|\zeta|\le Q^5D_*$. By \eqref{ou:MjDU} $M=D\mathcal U(P_{j-1})(0)$, and Taylor's
formula with \eqref{ou:old1}, $n=2$, gives
\begin{equation}\label{ou:old2}
\delta^{-1}|\mathcal U(P_{j-1})(z)-Mz|\le C\delta^{-1}H_pr_{j-1}^{-1}|z|^2=CH_p\frac\delta{r_{j-1}}|\zeta|^2\le CQ^{12}e^{-\frac9{10}\sqrt l}D_*^2\le e^{-\frac12\sqrt l}. \qedhere
\end{equation}
\end{proof}

\noindent By the first statement in \eqref{ou:C1} the contribution of the older strips to the velocity on $\Omega_{D_*}$ comes entirely from the outside of $\Omega_{2D_*}$. The estimate for the older strips is not derived from the smallness of $a_j$, but from the result $(\mathrm I_{j-1})$ of the
previous step.

\begin{lemma}[splitting of the velocity]\label{ou:split}
Assume $(\mathrm I_{j-1})$. For $t\in[0,T]$ and $\zeta\in\mathsf B$
\begin{equation}\label{ou:splitE}
\mathsf V=V_0^o+V_1+\nu K_d\hat q+\nu\varepsilon K_d(\hat p1_{N^c}),\qquad V_1=J\nabla(G*\vartheta_j).
\end{equation}
Moreover $|\mathsf V(t,\zeta)|\le1+C\nu|\zeta|^{1-\alpha}$ if $|\zeta|\le Q^5D_*$.
\end{lemma}
\begin{proof}
By \eqref{ou:C1} the characteristic function in the first term of \eqref{ou:V0o} can be omitted. By \eqref{ou:u}, with $z=\delta O\zeta$,
\[
\begin{aligned}
u-Mz={}&\bigl[\mathcal U(P_{j-1})-Mz\bigr]+a_j(\mathcal U-K^O_{\delta d})q_j+a_jK^O_{\delta d}q_j\\
&+(\mathcal U-K^O_{\delta d})(\theta_{>j}1_{\square\setminus\delta ON})+K^O_{\delta d}(\theta_{>j}1_{\square\setminus\delta ON})+\mathcal U(\theta_{>j}1_{\delta ON}),
\end{aligned}
\]
and $\mathcal U(\theta_{>j}1_{\delta ON})(z)=\int_{\delta ON}(k+k_r)(z-z')\theta_{>j}(z')dz'$. The definition \eqref{ou:V0o} contains all terms except for
$\delta^{-1}O^ta_jK^O_{\delta d}q_j=a_j\delta^{-\alpha}K_d\hat q=\nu K_d\hat q$, $\delta^{-1}O^tK^O_{\delta d}(\theta_{>j}1_{\square\setminus\delta ON})=\bar a_j\delta^{-\alpha}K_d(\hat p1_{N^c})=\nu\varepsilon K_d(\hat p1_{N^c})$, and the term with $k$, which is $K_\infty\vartheta_j=V_1$. For the second identity, all source points within the support of the local kernel are in the central cell, as observed before \eqref{ou:vt}. Here Lemma \ref{ou:ker}(f)
was used. This proves \eqref{ou:splitE}. By \eqref{ou:u}, \eqref{ou:C1} and Lemma \ref{ou:ker}(d) for the even functions $q_j$ and $\theta_{>j}$,
$|\mathsf V|\le e^{-\frac12\sqrt l}+C\delta^{-1}(a_j+\bar a_j)|\delta\zeta|^{1-\alpha}\le1+2C\nu|\zeta|^{1-\alpha}$.
\end{proof}

\subsection{Trajectories}
A trajectory is a solution $\zeta(\cdot)$ of the equations in Lemma \ref{ou:frame} on $[0,t]$ with the field \eqref{ou:Vrel}. It is the image of a trajectory of $u$ and exists for all times. The sets $\Omega_\xi(t)$ are defined in \eqref{ou:Bstar}.

\begin{lemma}\label{ou:traj}
Let $\xi\ge1$, $0<\kappa<\xi$ and $t\in[0,T]$, and suppose that $T\,|\mathsf V(u,\zeta')|\le\kappa$ for all $u\in[0,t]$ and $\zeta'\in\Omega_{2\xi}(u)$. If $\zeta(t)\in\Omega_\xi(t)$, then $\zeta(u)\in\Omega_{\xi+\kappa}(u)$ and $|Y(u)-Y(t)|\le\kappa$ for all $u\in[0,t]$. If $(\mathrm I_{j-1})$ holds, then the assumption on $\mathsf V$ is satisfied for
\begin{equation}\label{ou:kappa}
Q^{10/\alpha}\le\xi\le D_*,\qquad\kappa=\kappa(\xi)=Q^8\xi^{1-\alpha}\le Q^{-2}\xi .
\end{equation}
\end{lemma}
\begin{proof}
Let $\xi(u)=\xi+(t-u)\kappa/T$, so that $\xi\le\xi(u)\le\xi+\kappa<2\xi$, and let $u_1$ be the smallest number in $[0,t]$ with $\zeta(u)\in\Omega_{2\xi}(u)$ for $u\in[u_1,t]$. On $[u_1,t]$ we have $|\dot Y|\le\kappa/T$ and so $|Y(u)|\le\xi(u)$. Let $\mathsf m=X/B_*$. By \eqref{ou:Bstar}
\[
\dot{\mathsf m}=B_*^{-1}\bigl(b_*Y+\mathsf V_1+Q^3\mathsf m\bigr).
\]
If $|\mathsf m(u)|=\xi(u)$ at some $u\in[u_1,t]$, then $|b_*Y+\mathsf V_1|\le2C_HH_p\xi(u)+\kappa<Q^3\xi(u)$ by \eqref{ou:H}, so that $|\mathsf m|$ is strictly increasing in time near $u$, whereas $\xi(\cdot)$ is decreasing in time. Since $|\mathsf m(t)|\le\xi=\xi(t)$, it follows that $|\mathsf m|\leq\xi(\cdot)$ on
$[u_1,t]$: otherwise let $u_2$ be the infimum of all $u'\ge u_1$ with $|\mathsf m|\le\xi(\cdot)$ on $[u',t]$; then $u_2>u_1$, $|\mathsf m(u_2)|=\xi(u_2)$ and $|\mathsf m|<\xi(\cdot)$ on an interval to the left of $u_2$, a contradiction. Hence $\zeta(u)\in\Omega_{\xi(u)}(u)\subset\Omega_{\xi+\kappa}(u)$ on $[u_1,t]$, and since
$\xi+\kappa<2\xi$ we get $u_1=0$.

If $\xi$ is as in \eqref{ou:kappa} and $\zeta'\in\Omega_{2\xi}(u)$, then $|\zeta'|\le4Q^4\xi\leq Q^5D_*$, and Lemma \ref{ou:split} gives $T|\mathsf V|\le T(1+C\cdot2H(4Q^4\xi)^{1-\alpha})\le Q^8\xi^{1-\alpha}$, because $H\le Q^{25/9}$ and $T\le Q^{1/10}$. Finally $Q^8\xi^{-\alpha}\le Q^{-2}$.
\end{proof}

\subsection{Vertical spreading of the strip}
For $\rho\ge1$ let
\[
Y(\rho)=\sup\bigl\{|Y|:\ \zeta=(X,Y)\in\operatorname{supp}\hat q(t,\cdot),\ |\zeta|_\infty\le\rho,\ t\in[0,T]\bigr\}\le\rho .
\]
The next lemma shows, for the whole range $1\le\rho\le\rho_{\max}=D_*^{3/4}$, that the strip remains flat.

\begin{lemma}\label{ou:spread}
Assume $(\mathrm I_{j-1})$. With $n_\alpha$ and $C_Y$ from item 9 of Section \ref{ou:s:par},
\begin{equation}\label{ou:Y}
Y(\rho)\le Q^{C_Y}\bigl(\rho^{\alpha/4}+\rho\,\rho_{\max}^{-\alpha}\bigr)\qquad(1\le\rho\le\rho_{\max}).
\end{equation}
\end{lemma}
\begin{proof}
\emph{Step 1: a recursive inequality.} Let $Q^{10/\alpha}\le\rho\le\rho_{\max}$ and $\rho_1=2Q^4\rho$. We claim that
\begin{equation}\label{ou:rec}
Y(\rho)\le Q^3\Bigl[1+Y(4\rho_1)^{1-\alpha}+\rho_1\sum_{\rho'}\rho'^{-1-\alpha}Y(2\rho')+\rho_1\rho_{\max}^{-\alpha}\Bigr],
\end{equation}
where $\rho'$ runs over the numbers $2^i\rho_1$, $i\ge2$, with $2\rho'\le\rho_{\max}$, and where the second and the third term are absent if $4\rho_1>\rho_{\max}$.

Let $\zeta\in\operatorname{supp}\hat q(t)$, $|\zeta|_\infty\le\rho$, and let $\zeta(u)$ be the trajectory with $\zeta(t)=\zeta$. Then $\zeta(u)\in\operatorname{supp}\hat q(u)$. Since $B_*\ge1$, we have $\zeta\in\Omega_\rho(t)$, and Lemma \ref{ou:traj} with $\xi=\rho$ yields $\zeta(u)\in\Omega_{2\rho}(u)$ and hence $|\zeta(u)|_\infty\le\rho_1$. At
the time $0$ we have $\delta=w$ and $O=\mathrm{Id}$, and $|w\zeta(0)|_\infty\le w\rho_1<\pi$, so that $|Y(0)|\le\frac54$ by (S3). Therefore
\begin{equation}\label{ou:Yint}
|Y(t)|\le\tfrac54+\int_0^t|\mathsf V_2(u,\zeta(u))|\,du .
\end{equation}
Let $\bar\zeta=\zeta(u)$. By \eqref{ou:u}, \eqref{ou:C1} and Lemma \ref{ou:ker}(d) the older and the later strips contribute to $|\mathsf V_2(u,\bar\zeta)|$ at most $e^{-\frac12\sqrt l}+C\nu\varepsilon|\bar\zeta|^{1-\alpha}\le1$. The contribution of the strip $j$ is $\nu\,\mathsf W$, where
\[
\mathsf W=\int\mathsf k(\bar\zeta-\zeta')\hat q(u,\zeta')\,d\zeta',\qquad\mathsf k(\zeta)=\delta^{1+\alpha}O^tk_{\mathbb T}(\delta O\zeta),
\]
and where the integral is over the set $\delta^{-1}O^t\square$, which is symmetric. By Lemma \ref{ou:ker}(a) $|\mathsf k(\zeta)|\le C|\zeta|^{-1-\alpha}$ and $|\nabla\mathsf k(\zeta)|\le C|\zeta|^{-2-\alpha}$ if $|\delta O\zeta|_\infty\le\frac{3\pi}2$. If $4\rho_1>\rho_{\max}$, then
Lemma \ref{ou:ker}(d) gives $|\mathsf W|\le C\rho_1^{1-\alpha}\le4C\rho_1\rho_{\max}^{-\alpha}$. Now let $4\rho_1\le\rho_{\max}$. In the part of the integral with $|\zeta'|_\infty\le4\rho_1$ we have $|Y'|\le Y(4\rho_1)$ if $\hat q(u,\zeta')\ne0$. By Lemma \ref{ou:ker}(e) this part is at most $CY(4\rho_1)^{1-\alpha}$. Since $\hat q$ is even and $\mathsf k$ is odd,
the remaining part is equal to
\[
\int_{|\zeta'|_\infty>4\rho_1}\bigl(\mathsf k(\bar\zeta-\zeta')-\mathsf k(-\zeta')\bigr)\hat q(u,\zeta')\,d\zeta',\qquad\text{where}\quad\bigl|\mathsf k(\bar\zeta-\zeta')-\mathsf k(-\zeta')\bigr|\le C\rho_1|\zeta'|_\infty^{-2-\alpha}.
\]
On the shell $\rho'<|\zeta'|_\infty\le2\rho'$ the function $\hat q(u)$ vanishes outside $\{|X'|\le2\rho',|Y'|\le Y(2\rho')\}$, a set of area $8\rho'Y(2\rho')$. So the shells with $\rho'=2^i\rho_1$, $i\ge2$, $2\rho'\le\rho_{\max}$, contribute at most $C\rho_1\sum\rho'^{-1-\alpha}Y(2\rho')$. The rest of the integral is over a subset of $\{|\zeta'|_\infty>\frac12\rho_{\max}\}$
and is at most $C\rho_1\rho_{\max}^{-\alpha}$. We insert this in \eqref{ou:Yint}. As $\nu\le2H\leq 2Q^{25/9}$ and $T\le Q^{1/10}$, \eqref{ou:rec} follows.

\emph{Step 2: iteration.} Let $y_n=(1-\alpha)^n$. We prove by induction on $n\ge0$ that
\begin{equation}\label{ou:Yn}
Y(\rho)\le Q^{\mathsf c_n}\bigl(\rho^{y_n}+\rho\rho_{\max}^{-\alpha}\bigr)\quad(1\le\rho\le\rho_{\max}),\qquad\mathsf c_n=\tfrac{10}\alpha+8n .
\end{equation}
For $n=0$ this follows from $Y(\rho)\le\rho$. Suppose that it holds for $n$, and write $y=y_n\in(0,1]$. If $\rho\le Q^{10/\alpha}$, then $Y(\rho)\le\rho\le Q^{10/\alpha}$. Let $\rho\ge Q^{10/\alpha}$. If $4\rho_1\le\rho_{\max}$, then, since $(a+b)^{1-\alpha}\le a^{1-\alpha}+b^{1-\alpha}$ and $b^{1-\alpha}\le1+b$,
\[
Y(4\rho_1)^{1-\alpha}\le Q^{\mathsf c_n}\bigl((4\rho_1)^{(1-\alpha)y}+1+4\rho_1\rho_{\max}^{-\alpha}\bigr).
\]
Since $y\le1$, the exponents $y-1-\alpha$ and $-\alpha$ are at most $-\alpha<0$, so that the sums over $\rho'\ge4\rho_1$ are geometric and
\[
\rho_1\sum_{\rho'}\rho'^{-1-\alpha}Y(2\rho')\le2Q^{\mathsf c_n}\rho_1\sum_{\rho'}\bigl(\rho'^{\,y-1-\alpha}+\rho'^{-\alpha}\rho_{\max}^{-\alpha}\bigr)\le CQ^{\mathsf c_n}\bigl(\rho_1^{\,y-\alpha}+\rho_1\rho_{\max}^{-\alpha}\bigr).
\]
Here $y-\alpha\le(1-\alpha)y$, because $\alpha y\le\alpha$. So $\rho_1^{y-\alpha}\le\rho_1^{(1-\alpha)y}$. By \eqref{ou:rec}, in both cases,
\[
Y(\rho)\le Q^3\cdot CQ^{\mathsf c_n}\bigl(\rho_1^{(1-\alpha)y}+\rho_1\rho_{\max}^{-\alpha}\bigr)\le Q^{\mathsf c_n+8}\bigl(\rho^{(1-\alpha)y}+\rho\rho_{\max}^{-\alpha}\bigr),
\]
because $\rho_1=2Q^4\rho$. This is \eqref{ou:Yn} for $n+1$. With $n=n_\alpha$ we have $y_n\le\frac\alpha4$ and $\mathsf c_n=C_Y$.
\end{proof}

\subsection{The field \texorpdfstring{$V_0$}{V0} is admissible without projection}
\begin{lemma}\label{ou:V0}
Assume $(\mathrm I_{j-1})$. If $C_V$ is chosen large enough, depending only on the constants of Lemma \ref{ou:ker} and on $\gamma$, and if $L_1\ge L_*$, then $V_0^o(t)\in\mathcal V_j$ and hence $V_0(t)=V_0^o(t)$ for all $t\in[0,T]$.
\end{lemma}
\begin{proof}
We know from the proof of Proposition \ref{ou:map} that $V_0^o(t)$ is smooth, odd and divergence free on $\mathsf B$. By \eqref{ou:C1} $V_0^o=V_{\rm old}+V_{\rm self}+V_{\rm late}$, where for $\zeta\in\mathsf B$ and $z=\delta O\zeta$
\[
V_{\rm old}=\delta^{-1}O^t\bigl(\mathcal U(P_{j-1})(z)-Mz\bigr),\qquad V_{\rm self}=\nu\int\mathsf k_d(\zeta-\zeta')\hat q(\zeta')d\zeta',
\]
\[
\mathsf k_d(\zeta)=\delta^{1+\alpha}O^t(k_{\mathbb T}-k_{\delta d}^O)(\delta O\zeta),
\]
\[
V_{\rm late}=\nu\varepsilon\int_{N^c}\mathsf k_d(\zeta-\zeta')\hat p(\zeta')d\zeta'+\bar a_j\delta\int_NO^tk_r(\delta O(\zeta-\zeta'))\hat p(\zeta')d\zeta' .
\]
The integrals are over $\delta^{-1}O^t\square$, over the part $N^c$ of this set, and over $N$. By Lemma \ref{ou:ker}(b), scaled with $\delta$, for $|\delta O\zeta|_\infty\le\frac{3\pi}2$
\begin{equation}\label{ou:kd}
|\partial^\beta\mathsf k_d(\zeta)|\le C_\sharp^{n+1}(n!)^2(d+|\zeta|)^{-1-\alpha-n}.
\end{equation}
\emph{In this proof $C_\sharp$ denotes constants which depend only on the constants of Lemma \ref{ou:ker} and on $\gamma$.} In particular they do not depend on $C_V,C_W,C_M$, whereas the exponents of $Q$ may depend on them; there we write $C$ as usual. We have \eqref{ou:kd} with $C_\sharp$, and also
\eqref{ou:old1}. It suffices to prove that for each of the three fields and every $\eta>0$ there is $L_*(\eta)$ such that for $L_1\ge L_*(\eta)$
\begin{equation}\label{ou:Vgoal}
|\partial^\beta V_{\bullet}|\le\eta\,D^{-\alpha/2}\,C_\sharp^{n+1}(n!)^2d^{-n}\quad\text{on }\mathsf B\text{ for all }n=|\beta|\ge0 .
\end{equation}
Then we take for $C_V$ the maximum of $1$ and of these three constants $C_\sharp$, and $\eta=\frac13$.

\emph{Older strips.} Let $\vartheta_0=\delta/r_{j-1}\le e^{-\frac9{10}\sqrt l}$. For $n\ge2$ \eqref{ou:old1} gives $|\partial^\beta V_{\rm old}|\le C_\sharp^{n+1}n!\,H_p\vartheta_0^{n-1}$. By Taylor's formula $|\nabla V_{\rm old}|\le C_\sharp H_p\vartheta_0|\zeta|$ and $|V_{\rm old}|\le C_\sharp H_p\vartheta_0|\zeta|^2$, as in \eqref{ou:old2}. Since $|\zeta|\le4R_b$ and
$H_pR_b^2D^{\alpha/2}\le e^{\frac1{20}\sqrt l}$, all these numbers are at most $C_\sharp^{n+1}n!\,D^{-\alpha/2}e^{\frac1{20}\sqrt l}\vartheta_0^{\max\{1,n-1\}}$, and here $e^{\frac1{20}\sqrt l}\vartheta_0^{\max\{1,n-1\}}\le e^{-\frac14(n+1)\sqrt l}\le\eta d^{-n}$ because $d\le D\le e^{\frac1{100}\sqrt l}$.

\emph{The strip itself, $n\ge1$.} Let $\zeta\in\mathsf B$, so that $|\zeta|_\infty\le2R_b$. We have $4R_b\le\rho_{\max}$. In the part of the integral with $|\zeta'|_\infty\le4R_b$ we have $|Y'|\le Y(4R_b)$ where $\hat q\ne0$. As $\int_{\mathbb R}(d+|X|)^{-1-\alpha-n}dX\le\frac2\alpha d^{-\alpha-n}$, this part of $\partial^\beta V_{\rm self}$ is at most
\[
\nu\,C_\sharp^{n+1}(n!)^2d^{-\alpha-n}\,Y(4R_b)\le C_\sharp^{n+1}(n!)^2d^{-n}\,Q^{C_Y+3}d^{-\alpha}\bigl(R_b^{\alpha/4}+R_b\rho_{\max}^{-\alpha}\bigr).
\]
If $|\zeta'|_\infty\ge4R_b$, then $|\zeta-\zeta'|\ge\frac12|\zeta'|_\infty$. We decompose into the shells $\rho'<|\zeta'|_\infty\le2\rho'$, $\rho'=2^i\cdot4R_b$, $i\ge0$, $2\rho'\le\rho_{\max}$, and a remaining subset of $\{|\zeta'|_\infty>\frac12\rho_{\max}\}$. As in Step 1 of the proof of Lemma \ref{ou:spread}, this part is at most
\[
\begin{aligned}
&\nu\,C_\sharp^{n+1}(n!)^2\Bigl[\sum_{\rho'}\rho'^{-1-\alpha-n}\rho'Y(2\rho')+\rho_{\max}^{1-\alpha-n}\Bigr]\\
&\qquad\le C_\sharp^{n+1}(n!)^2R_b^{-n}\,Q^{C_Y+3}\bigl[R_b^{-\frac34\alpha}+R_b^{1-\alpha}\rho_{\max}^{-\alpha}+R_b\rho_{\max}^{-\alpha}\bigr].
\end{aligned}
\]
Here the sums are geometric, because the exponents $-\alpha-n+\frac\alpha4$ and $1-\alpha-n$ are at most $-\frac34\alpha$, and $\rho_{\max}^{1-\alpha-n}\le R_b^{1-n}\rho_{\max}^{-\alpha}$. Now
\[
d^{-\alpha}R_b^{\alpha/4}\le Q^{C}D^{-\frac34\alpha},\qquad R_b^{-\frac34\alpha}\le D^{-\frac34\alpha},\qquad(d^{-\alpha}+1)R_b\rho_{\max}^{-\alpha}\le2Q^{1000}D\,e^{-\frac{3\alpha}{40}\sqrt l}=2Q^{1000}D^{-\frac{13}2}.
\]
Since $R_b^{-n}\le d^{-n}$, we get $|\partial^\beta V_{\rm self}|\le C_\sharp^{n+1}(n!)^2d^{-n}Q^CD^{-\frac34\alpha}$ for $n\ge1$. By \eqref{ou:scales} $Q^CD^{-\frac14\alpha}\le\eta$ if $L_1$ is large, and \eqref{ou:Vgoal} follows.

\emph{The strip itself, $n=0$.} $V_{\rm self}$ is odd, so $V_{\rm self}(t,0)=0$, and $|V_{\rm self}|\le4R_b\sup|\nabla V_{\rm self}|\le C_\sharp R_bd^{-1}Q^CD^{-\frac34\alpha}$ with $R_bd^{-1}=100Q^{1000+C_M}$. So \eqref{ou:Vgoal} holds as before.

\emph{Later strips.} For $n\ge1$ the first term of $V_{\rm late}$ has derivatives $\le\nu\varepsilon C_\sharp^{n+1}(n!)^2\int_{\mathbb R^2}(d+|\zeta|)^{-1-\alpha-n}d\zeta\le C_\sharp^{n+1}(n!)^2d^{-n}\cdot\nu\varepsilon d^{1-\alpha}$, and for $n=0$ we use the oddness as before. Since $\nu\varepsilon\le2He^{-\frac12c_aL}$, \eqref{ou:Vgoal} is clear. The derivatives of order $n$ of the second term are at most
$\bar a_j\delta^{1+n}C_\sharp^{n+1}n!\cdot16R_b\gamma$, where $\delta\le d^{-1}$ and $\bar a_j\le2e^{-c_aL}$.
\end{proof}

\subsection{Comparison of \texorpdfstring{$q_j$ and $W_j$}{qj and Wj}}\label{ou:s:C3}
By Lemmas \ref{ou:split} and \ref{ou:V0} we have on $\mathsf B$ the exact identity
\begin{equation}\label{ou:G}
\mathsf V=V_0+V_1+\nu K_dW+\mathsf G,\qquad\mathsf G=\nu K_d(\hat q-W)+\nu\varepsilon K_d(\hat p1_{N^c}),
\end{equation}
where $W=W_j$ is the function which belongs to the datum $(M_{j-1},b_{0,j-1},V_0,\vartheta_j)$. The next lemma shows that $\hat q$ is very close to $W$.

\begin{lemma}\label{ou:C3}
Assume $(\mathrm I_{j-1})$. For all $t\in[0,T]$
\[
\delta^2\int_{\Omega_D(t)}|\hat q-W|\,d\zeta\le e^{-M_a},\qquad\varepsilon\,\delta^2\int_{\Omega_D(t)\cap\{|Y|>2\gamma\}}\hat p\,d\zeta\le e^{-M_a}.
\]
\end{lemma}
\begin{proof}
Let $n=\lceil M_a\rceil$ and $\xi_i=2D-iD/n$ for $0\le i\le n$. Let
\[
f(t)=\sup\bigl\{|(\nu K_dW+V_0+V_1)_2(t,X,Y)|:|X|\le\tfrac12R_b,|Y|\le\tfrac12\bigr\},\qquad y_i(t)=\gamma\bigl(1+\tfrac i{2n}\bigr)+\int_0^tf(u)\,du .
\]
The field $V_1$ is used here also on $N$, via its continuous representative above. The compactly supported kernel $k_d$ is integrable, so continuity of $W$ gives continuity of $K_dW$ by dominated convergence. Thus the supremum defining $f$ is continuous. By (S2), (H3) and Lemma \ref{ou:ker}(c) for $V_1=K_\infty\vartheta_j$, where $|\vartheta_j|\le e^{-c_1L}1_N$,
\begin{equation}\label{ou:fint}
\int_0^Tf\,dt\le\tfrac\gamma8+T\bigl(C_VD^{-\alpha/2}+CR_be^{-c_1L}\bigr)\le\tfrac\gamma4,\qquad\text{so that }\ \gamma\le y_i(t)\le\tfrac74\gamma .
\end{equation}
We define
\[
E_i(t)=\delta^2\int_{\Omega_{\xi_i}(t)}|\hat q-W|\,d\zeta,\qquad m_i(t)=\delta^2\int_{\Omega_{\xi_i}(t)\cap\{|Y|\ge y_i(t)\}}\hat p\,d\zeta,\qquad A_i=E_i+\varepsilon m_i ,
\]
and claim that for $1\le i\le n$ and $t\in[0,T]$
\begin{equation}\label{ou:Arec}
A_i(t)\le e^{-2M_a}+\Lambda\int_0^tA_{i-1}(u)\,du,\qquad\Lambda=Q^{C_W+3}.
\end{equation}

\emph{Geometry.} For $1\le i\le n$, $Q^{10/\alpha}\le D\le\xi_i\le2D\le D_*$. Set $\kappa=Q^8(2D)^{1-\alpha}$. By \eqref{ou:scales}, $D^\alpha\ge Q^{C_M+10}$, hence $\kappa\le2Q^{-2}D/M_a$ and
\[
 \kappa+d\le(2Q^{-2}+1/100)D/M_a\le D/(2M_a)\le D/n .
\]
Lemma \ref{ou:traj} at $\xi_i$, with $\kappa(\xi_i)\le\kappa$, puts every inverse trajectory from $\Omega_{\xi_i}(t)$ inside $\Omega_{\xi_i+\kappa}(u)$ for $0\le u\le t$. Since $1\le B_*(u)\le Q^4$ and $\xi_i+D/n=\xi_{i-1}$,
\begin{equation}\label{ou:nbhd}
\zeta\in\Omega_{\xi_i+\kappa}(u),\ |\zeta'-\zeta|_\infty\le d\quad\Longrightarrow\quad\zeta'\in\Omega_{\xi_{i-1}}(u)\subset\{|\zeta|_\infty\le2DQ^4\}\subset\{|\zeta|_\infty\le\tfrac12R_b\}.
\end{equation}
In the physical variable $z$ the lifted flow between these times preserves area. The two changes of variables have determinants $\delta(t)^2$ and $\delta(u)^2$ since $O$ is a rotation. The backwards map from $\zeta(t)$ to $\zeta(u)$ therefore carries $\delta(t)^2\,d\zeta(t)$ to $\delta(u)^2\,d\zeta(u)$ on its image. In particular, for nonnegative integrands the image can be enlarged to $\Omega_{\xi_i+\kappa}(u)$ in upper bounds.

At $u=0$, the trajectory lies in $\Omega_{2D}(0)$ and the original coordinates are $z=w\zeta(0)$. Throughout this rectangle $|\zeta|_\infty\le2DQ^4\le R_b/2$ and $wR_b<\pi$. Thus $w\zeta$ lies in the central period cell. The initial value of $\hat q$ here is the plane datum from (S3) evaluated at $w\zeta$, so
\[
 |\hat q(0,\zeta)-W(0,\zeta)|\le e^{-2M_a}\qquad(\zeta\in\Omega_{2D}(0)).
\]
The vertical restriction matters. At $X=0$, $Y=2\pi/w$ the periodic extension has $\hat q(0,X,Y)=q_j^0(0,0)=1$, while $W(0,X,Y)=0$ by (S1).

\emph{The basic estimate.} The kernel $k_d$ vanishes for $|\zeta|_\infty\ge d$, and $|k_d(\zeta)|\le C|\zeta|^{-1-\alpha}$. We have $\Omega_{\xi_{i-1}}(u)\cap N^c=\Omega_{\xi_{i-1}}(u)\cap\{|Y|>2\gamma\}\subset\{|Y|\ge y_{i-1}(u)\}$ by \eqref{ou:fint}. So Lemma \ref{ou:ker}(e) with $\rho=\frac54$ and \eqref{ou:nbhd} give
\begin{equation}\label{ou:L1}
\begin{aligned}
\delta^2\int_{\Omega_{\xi_i+\kappa}(u)\cap\{|Y|\le\frac54\}}|\mathsf G|\,d\zeta&\le\nu\,\delta^2\int_{\Omega_{\xi_{i-1}}(u)}\bigl(|\hat q-W|+\varepsilon\hat p1_{N^c}\bigr)(\zeta')\Bigl(\int_{\{|Y|\le\frac54\}}|k_d(\zeta-\zeta')|\,d\zeta\Bigr)d\zeta'\\
&\le C\nu A_{i-1}(u).
\end{aligned}
\end{equation}

\emph{Estimate of $E_i$.} By \eqref{ou:hatq}, \eqref{ou:G} and (S1) we have for $|\zeta|_\infty\le\frac12R_b$
\[
\bigl|(\mathcal A+\mathsf V\cdot\nabla)(\hat q-W)\bigr|=\bigl|\mathcal AW+(\nu K_dW+V_0+V_1)\cdot\nabla W+\mathsf G\cdot\nabla W\bigr|\le e^{-2M_a}+|\mathsf G||\nabla W| .
\]
Here $\nabla W$ is supported in $|Y|\le5/4$ and bounded by $Q^{C_W}$. We integrate first along each trajectory, splitting at the joining time of (S1) if necessary, then over $\Omega_{\xi_i}(t)$ with measure $\delta(t)^2\,d\zeta$. Using the initial estimate just proved, the area identity and \eqref{ou:L1}, we obtain
\[
\begin{aligned}
 E_i(t)&\le(1+T)\sup_{0\le u\le T}|\delta(u)O(u)\Omega_{2D}(u)|\,e^{-2M_a}
           +Q^{C_W}\int_0^tC\nu(u) A_{i-1}(u)\,du\\
       &\le e^{-2M_a}+CHQ^{C_W}\int_0^tA_{i-1}(u)\,du .
\end{aligned}
\]
Indeed $|\delta O\Omega_{2D}|=16\delta^2D^2B_*\le64e^{-2\sqrt l}D^2Q^4$ by \eqref{ou:w}. Even after multiplication by $1+T\le1+l^{40}$ this is bounded by $1$ since $D^2=\exp(\alpha\sqrt l/50)$ and $\log Q=o(\sqrt l)$.

\emph{Estimate of $m_i$.} Let $\zeta(t)\in\Omega_{\xi_i}(t)$ with $|Y(t)|\ge y_i(t)$ and $\hat p(t,\zeta(t))\ne0$. Transport gives $\hat p(0,\zeta(0))=\hat p(t,\zeta(t))\ne0$. On the central copy $w\Omega_{2D}(0)$ the function $\theta_{>j}(0)$ vanishes for $|z_2|>\frac54w_{j+1}$. Hence
\[
 |Y(0)|\le\tfrac54 w_{j+1}/w_j\le\tfrac12\gamma\le\gamma\bigl(1+\tfrac{i-1}{2n}\bigr).
\]
Let $u_*$ be the first time when $|Y(u_*)|=y_i(t)$, keeping the final threshold fixed. Up to this time $|Y(u)|\le y_i(t)\le\frac74\gamma<\frac12$. Since \eqref{ou:nbhd} also ensures $|X(u)|\le R_b/2$, the definition of $f$ and \eqref{ou:G} give
\[
 \frac{\gamma}{2n}+\int_0^t f
 \le |Y(u_*)|-|Y(0)|\le\int_0^{u_*}|\mathsf V_2(u,\zeta(u))|\,du
 \le\int_0^t \bigl(f(u)+|\mathsf G(u,\zeta(u))|\,1_{\{|Y(u)|\le1/2\}}\bigr)\,du .
\]
Subtract the common integral of $f$.
We multiply by $\frac{2n}\gamma\hat p(t,\zeta(t))$ and integrate over the indicated endpoints with measure $\delta(t)^2\,d\zeta(t)$. The last integral is over the full interval $[0,t]$, so no measurable choice of the first hitting time is required. Applying the area identity, $0\le\hat p\le1$ and \eqref{ou:L1}, we obtain
\[
 m_i(t)\le\frac{2n}\gamma\int_0^t C\nu(u) A_{i-1}(u)\,du .
\]
Since $n\le2Q^{C_M}$ and $\varepsilon\le e^{-c_a L/2}$, we have $\varepsilon n\le1$ for large $L_1$. Consequently the coefficient of $\int_0^t A_{i-1}$ in the sum of the two estimates is at most
\[
 CH\bigl(Q^{C_W}+\gamma^{-1}\varepsilon n\bigr)
 \le C' Q^{25/9+C_W}\le Q^{C_W+3}.
\]
Here $C'$ is independent of $j$. This proves \eqref{ou:Arec}.

\emph{Conclusion.} The functions $A_i$ are continuous by dominated convergence at fixed scale, since the moving boundary lines are null sets and all the regions lie in a fixed bounded rectangle. In particular they are integrable. We have $0\le A_0\le2|\delta O\Omega_{2D}|\le1$. To iterate \eqref{ou:Arec}, set $b=e^2\Lambda$, $\sigma_i=2\min(i,M_a)$ and $B_i(t)=\exp(bt-\sigma_i)$. Then $B_0(t)\ge1$. Since $\sigma_i-\sigma_{i-1}\le2$, for $1\le i\le n$,
\[
 B_i(0)\ge e^{-2M_a},\qquad B_i'(t)=e^2\Lambda B_i(t)\ge\Lambda B_{i-1}(t).
\]
Integration and induction give $A_i(t)\le B_i(t)$. Since $C_M=C_W+6$ and $T\le Q$, we have $\Lambda T\le Q^{-2}M_a$ and $bT\le M_a$ for $Q\ge e$. Thus $A_n(t)\le\exp(bT-2M_a)\le e^{-M_a}$. As $\xi_n=D$ and $\{|Y|>2\gamma\}\subset\{|Y|\ge y_n\}$, this proves the assertion.
\end{proof}

\begin{lemma}\label{ou:end}
Assume $(\mathrm I_{j-1})$. Then $(\mathrm I_j)$ holds.
\end{lemma}
\begin{proof}
\emph{Step 1: $\mathsf G$ is small.} Let $\zeta\in\Omega_{D/2}(t)$. In \eqref{ou:G} the operators $K_d$ act on functions which may be replaced by zero outside $\Omega_D(t)$, because $d\le\frac12D$ and $B_*\geq1$. Since $DQ^4\le2R_b$, on $\Omega_D$ the complement of $N$ is exactly $|Y|>2\gamma$. The functions $(\hat q-W)1_{\Omega_D}$ and $\varepsilon\hat p1_{\Omega_D\cap N^c}$ are bounded by $1$, and by Lemma \ref{ou:C3} their norms in
$L^1(d\zeta)$ are at most $\delta^{-2}e^{-M_a}\le e^{4C_Hl-M_a}$. So Lemma \ref{ou:ker}(c) and \eqref{ou:scales} give
\begin{equation}\label{ou:Gsmall}
|\mathsf G(t,\zeta)|\le CH\,e^{\frac{1-\alpha}2(4C_Hl-M_a)}\le e^{-\frac{1-\alpha}3M_a}\qquad(\zeta\in\Omega_{D/2}(t)).
\end{equation}
Indeed $\log(CH)+2(1-\alpha)C_Hl\le(1-\alpha)M_a/6$ for all sufficiently large $L_1$ at fixed $\alpha$.

\emph{Step 2: $q_j=1$ on $B(2r_j)$.} Let $|\zeta|_\infty\le2\gamma$ and let $\zeta(u)$ be the trajectory with $\zeta(t)=\zeta$. By Lemma \ref{ou:traj} with $\xi=\frac14D$, $\zeta(u)\in\Omega_{D/2}(u)$ for $u\le t$. As long as $|Y(u)|\le\frac12$ we have $|\dot Y|\le f(u)+|\mathsf G|$, and so by \eqref{ou:fint} and \eqref{ou:Gsmall}
$|Y(u)|\le2\gamma+\frac14\gamma+Te^{-\frac{1-\alpha}3M_a}\le\frac52\gamma<\frac12$. Hence this holds for all $u\in[0,t]$. In particular $|X(0)|\le\frac12DQ^4\le\frac12R_b$ and $|Y(0)|\le\frac34$. As in Lemma \ref{ou:C3}, $w\zeta(0)$ is in the central cell. At these points $q_j^0(w\zeta(0))=1$ by (S3). Therefore $\hat q(t,\zeta)=1$. We have shown that
\begin{equation}\label{ou:one}
\hat q(t,\zeta)=1\qquad\text{for }|\zeta|_\infty\le2\gamma,\ t\in[0,T],
\end{equation}
which contains $q_j(t,z)=1$ for $|z|\le2\gamma\delta_j=2r_j$. So $P_j=0$ on $B(2r_j)$ and
\begin{equation}\label{ou:Mjo2}
M_j^o=D\mathcal U(P_j)(\cdot,0)=M_{j-1}+a_jD\mathcal U(q_j)(\cdot,0),
\end{equation}
by $(\mathrm I_{j-1})$ and \eqref{ou:MjDU}.

\emph{Step 3: $M_j^o-\widehat M_j$ is small.} With the notation of the proof of Lemma \ref{ou:V0}, $a_j\delta^{-1}O^t\mathcal U(q_j)(\delta O\zeta)=V_{\rm self}+\nu K_d\hat q$ near $\zeta=0$. We differentiate this at $\zeta=0$ and use $A_j=D(K_dW)(t,0)$:
\[
O^t\bigl(M_j^o-\widehat M_j\bigr)O=DV_{\rm self}(t,0)+\nu\,D\bigl(K_d(\hat q-W)\bigr)(t,0).
\]
By \eqref{ou:Vgoal} with $n=1$ and $d\to\infty$ uniformly as $L_1\to\infty$, $\|DV_{\rm self}\|_{\infty\to\infty}\le\tfrac12 D^{-\alpha/2}$ after increasing the initial threshold. The function $\hat q-W$ vanishes for $|\zeta|_\infty\le2\gamma$ by \eqref{ou:one} and (S1), and the integration region $|\zeta|_\infty\le d$ is contained in $\Omega_D(t)$. Thus differentiation under the integral encounters no singularity. By Lemma \ref{ou:ker}(b) and Lemma \ref{ou:C3}, the second term is at most
\[
2H\int_{2\gamma\le|\zeta|_\infty\le d}|\nabla k_d||\hat q-W|\,d\zeta\le CH\gamma^{-2-\alpha}\delta^{-2}e^{-M_a}\le e^{-\frac12M_a}.
\]
The last bound is at most $\tfrac12D^{-\alpha/2}$, absorbing fixed norm equivalence constants before the last inequality. For the operator norm induced by the maximum norm both $O$ and $O^t$ have norm at most $\sqrt2$, by Cauchy--Schwarz on each row. Thus each entry after conjugation is bounded by twice the preceding sum of norms. We conclude that the entries of $M_j^o-\widehat M_j$ are bounded by $2D^{-\alpha/2}=2\exp(-\frac{\alpha^2}{200}l^{1/2})\le\frac12\exp(-l^{1/8})=\rho_j$ on $[0,T]$.

\emph{Step 4: Lipschitz bound.} We claim that $|\dot M_j^o|\le CH_j^2$ on $[0,T]$. We have $\partial_tP_j=-u\cdot\nabla P_j=-\operatorname{div}(uP_j)$. At fixed $j$, $\inf_{[0,T]}r_j>0$. By \eqref{ou:Mjo2} we may differentiate the untruncated expression for $M_j^o$, since $P_j$ vanishes on a fixed neighbourhood of $0$ throughout this interval. Integration by parts on the torus, using the vanishing on $B(2r_j(t))$ at the time under consideration, gives
\begin{equation}\label{ou:Mdot}
|\dot M_j^o(t)|=|D\mathcal U(\operatorname{div}(uP_j))(t,0)|\le C\int_{\square\setminus B(2r_j)}|z|^{-3-\alpha}\,|u(t,z)|\,|P_j(t,z)|\,dz .
\end{equation}
Let $1\le i\le j-1$ and $2r_{i+1}\le|z|\le2r_i$. By the first statement of $(\mathrm I_j)$, which is already proved, the terms with $m\le i$ in $P_j$ vanish at $z$, so that $|P_j(z)|\le\sum_{m>i}a_m\le2a_{i+1}$. Next we claim $|u(z)|\le CH_{i+1}|z|$. Indeed, $u=\mathcal UP_{i-1}+a_i\mathcal Uq_i+\mathcal U\theta_{>i}$. Here
$|\mathcal UP_{i-1}(z)|\le CH_{i-1}|z|$ by \eqref{ou:old1}, since $|z|\le2r_i\le r_{i-1}$ (for $i=1$ this term is absent). By Lemma \ref{ou:ker}(d) $a_i|\mathcal Uq_i(z)|\le Ca_i|z|^{1-\alpha}$. If $|z|\ge r_i$, this is at most $Ca_ir_i^{-\alpha}|z|\leq CH_i|z|$; if $|z|\le r_i$, the same bound follows from the estimate for $m=i$ in the proof of Lemma \ref{ou:old}.
Finally $|\mathcal U\theta_{>i}(z)|\le C\bar a_i|z|^{1-\alpha}\le Ca_{i+1}r_{i+1}^{-\alpha}|z|\le CH_{i+1}|z|$. So the part of the integral \eqref{ou:Mdot} over this annulus is at most
\[
CH_{i+1}a_{i+1}\int_{|z|\ge2r_{i+1}}|z|^{-2-\alpha}dz\le CH_{i+1}a_{i+1}r_{i+1}^{-\alpha}\le CH_{i+1}^2 .
\]
For $|z|\ge2r_1$ we use $|P_j|\le2a_1$ and $|u|\le Ca_1|z|^{1-\alpha}$ and get $Ca_1^2\int_{|z|\ge2r_1}|z|^{-2-2\alpha}dz\le Ca_1^2r_1^{-2\alpha}\le C$. The sum over $i$ is at most $C\sum_{m\le j}H_m^2\le CH_j^2$.

On $I_j\subset I_{j-1}$ the matrix $\widehat M_j$ is Lipschitz by construction. The bounds on $\dot M_{j-1},\dot O,\dot\nu$ and $\dot A$ in Step 6 of the proof of Lemma \ref{ou:stretch} give almost everywhere
\[
 |\dot{\widehat M_j}|\le C_H H_p^2l+C HH_p+CH^2L^{-78}\le CH_j^2.
\]
Thus $M_j^o-\widehat M_j$ has Lipschitz constant at most $C' H_j^2\le\Lambda_j=H_j^2L_j$ on $I_j$, with $C'$ independent of $j$. Together with the entry bounds on all of $[0,T]$ from Step 3, \eqref{ou:Pi} gives
$\Pi_j(M_j^o-\widehat M_j)=M_j^o-\widehat M_j$, that is, $M_j=M_j^o$.
\end{proof}

\subsection{End of the proof of Theorem \ref{ou:main}}\label{ou:s:end}
Assume \eqref{ou:abs}, and let $x$ be the fixed point of $\mathfrak F$ from Proposition \ref{ou:map}. By Lemmas \ref{ou:first} and \ref{ou:end}, $(\mathrm I_j)$ holds for all $j\ge1$. By \eqref{ou:MjDU} and (M3)
\begin{equation}\label{ou:big}
|D\mathcal U(P_j(T))(0)|=|M_j(T)|\ge c_HH_j\qquad\text{for all }j\ge1 .
\end{equation}
On the other hand let $\mathsf S_j=\sum_{i\le j}a_iq_i^0$. By Lemma \ref{ou:X}(ii) there is a constant $C(x)$ with $|\mathsf S_j|_{C^2(\mathbb T^2)}\le C(x)$ for all $j$. The function $\mathsf S_j$ is even, so $\nabla\mathsf S_j(0)=0$, and $q_i^0(0)=1$ for all $i$. All the functions $q_i$ are transported by the same flow $\Phi_t$, hence
\[
P_j(T)=\sum_{i\le j}a_i\bigl(q_i^0\circ\Phi_T^{-1}-1\bigr)=\bigl(\mathsf S_j-\mathsf S_j(0)\bigr)\circ\Phi_T^{-1}.
\]
By \eqref{ou:abs} the solution is smooth on $[0,T]\times\mathbb T^2$. Thus $\Phi_T^{-1}$ has Lipschitz constant at most $\exp(\int_0^T\|Du(t)\|_\infty\,dt)$ in the flat torus metric, and fixes $0$. Taylor's formula for $\mathsf S_j$ along a shortest segment from $0$ to $\Phi_T^{-1}(z)$ gives $|P_j(T,z)|\le C'(x)|z|^2$ for $z\in\square$, with $C'(x)$ independent of $j$. Since each $P_j(T)$ vanishes near $0$,
\[
|D\mathcal U(P_j(T))(0)|\le\int_\square|Dk_{\mathbb T}(z)||P_j(T,z)|\,dz\le C\,C'(x)\int_\square|z|^{-2-\alpha}|z|^2\,dz<\infty
\]
uniformly in $j$, since the radial integral near zero is $\int_0^1 r^{1-\alpha}\,dr=1/(2-\alpha)$. One can also bound $\|D\mathcal U(P_j(T))\|_\infty$ by $\|k_{\mathbb T}\|_1\|DP_j(T)\|_\infty$ and use the same composition formula. The uniform bound contradicts \eqref{ou:big}, because $H_j\to\infty$.

We have disproved \eqref{ou:abs}. Choose a witness $x_\star\in\mathcal X$ to its negation. Then $f=\theta_0(x_\star)$ is even and smooth by Lemma \ref{ou:X}(ii), with $0<T_*(f)\le T$ by Lemma \ref{ou:local}(i). Subtracting $\langle f\rangle$ from a solution at every time leaves its velocity and spatial gradient unchanged. Adding this same constant is the inverse operation, so the sets of admissible closed time intervals for $f$ and $f-\langle f\rangle$ coincide. Their maximal times are equal, proving the strengthened assertion of Theorem \ref{ou:main}. \qed

\begin{remark}\label{ou:witness}
The point $x_\star$ is obtained by negating the universal regularity assumption. A fixed point was constructed only under that assumption, and $\mathfrak F$ need not be defined on all of $\mathcal X$ once it is dropped. The proof gives no information on the location or form of the singularity, or its precise time. The case $\alpha=0$ (Euler) is outside the argument. At this endpoint the factor $(R_{j-1}/w_j)^\alpha$ in $H_j=a_j(R_{j-1}/w_j)^\alpha$ would be one. Also $n_\alpha$ and $C_Y$ tend to infinity as $\alpha\to0$, and the horizontal integral in Lemma \ref{ou:ker}(e) diverges at $\alpha=0$.
\end{remark}

\section{Proof of Theorem \ref{in:main}}\label{co:sec}

\emph{Common choices.} Fix $0<\alpha<1$. Use a single even cut-off $\varrho$ of Gevrey class $2$ as in Section \ref{ou:s:ker}.
For existence, put $f(t)=e^{-1/t}$ for $t>0$ and $f(t)=0$ otherwise.
For $m\ge0$ let $f_m(t)=t^{-m}f(t)$ for $t>0$ and zero otherwise.
All these functions vanish to infinite order at zero, since every power of $1/t$ times $e^{-1/t}$ tends to zero there.
We have $f_m'=f_{m+2}-m f_{m+1}$ and $|f_m|\le m!$ by the exponential series. Induction on $n$, simultaneously for every $m$, gives
$|f_m^{(n)}|\le 2^n(m+2n)!$.
In particular $|f^{(n)}|\le8^n(n!)^2$ since $\binom{2n}{n}\le4^n$.
The ratio $\int_{-\infty}^x f(t)f(1-t)\,dt/\int_0^1 f(t)f(1-t)\,dt$ gives a smooth step $F$ from $0$ to $1$ on $[0,1]$
with the same type of bounds by the product rule. Take $\varrho(t)=F(2-2|t|)$, which is constant near zero.
Choose $0<\varepsilon_0\le1/10$ small enough for the finitely many restrictions on $C_0\varepsilon_0^{1-\alpha}$ in Section \ref{fr:sec}.
Take $\varphi$ as in Section \ref{fr:setting}, for instance by rescaling $f(t)f(1-t)$ to $E_+$, normalizing in $L^2(E_+)$ and reflecting.
Thus $\phi=|p|^{1/2}=\varphi$, $p=j\varphi^2$ and $b(y)=\int_y^\infty p$. These choices depend at most on $\alpha$.

Use the heat kernel normalization of Section \ref{fr:setting} throughout. Substitution of $|z|^2/(4t)$ for the integration variable gives
\[
 G(z)=c_\alpha|z|^{-\alpha},\qquad
 c_\alpha=\frac{2^{\alpha-2}\Gamma(\alpha/2)}{\pi\Gamma(1-\alpha/2)} .
\]
For $\kappa\ne0$ the horizontal transform $\int e^{-i\kappa r}G(r,v)\,dr$ in the symmetric limit is $G_{|\kappa|}(v)$ of \eqref{fr:G}.
For the subtracted kernel, Tonelli's theorem applied to the nonnegative heat kernel difference gives
\[
 \int_{\mathbb R}\bigl(G(r,0)-G(r,v)\bigr)\,dr
 =A_\alpha\int_0^\infty t^{-(1+\alpha)/2}(1-e^{-v^2/(4t)})\,dt=-G_0(v).
\]
In particular $g_0=C_\alpha$ in \eqref{nl:Uform}, and the two definitions of $U$ agree.
In Sections \ref{sec:nl}, \ref{st:sec} and \ref{ou:sec} we take exactly
$G_d(X,Y)=\varrho(X/d)\varrho(Y/d)G(X,Y)$ and $K_dW=(J\nabla G_d)*W$ in the strip coordinates.
For finite $d$, $G_d$ and its weak gradient are integrable since $\alpha<1$.
The exterior field $V_1$ instead uses $G$ without a cut-off.
On the torus the Green function with zero mean has Fourier coefficients
$(2\pi)^{-2}|n|^{-2+\alpha}$ at $n\in\mathbb Z^2\setminus\{0\}$, for convolution against $dz$.
Thus the first strip and \eqref{in:eq} use the same velocity, with symbol
$iJn\,|n|^{-2+\alpha}$ at $n\ne0$ and zero at $n=0$.

\begin{lemma}\label{co:hyp}
Hypotheses S and S$_1$ of Section \ref{ou:s:hyp} hold for every $0<\alpha<1$, with
$\beta_0=U'(0)$, $C_W=2$, $c_0=c_1/16$, $N_1=\lceil L_1^{200/\alpha}\rceil$ and $C_N=1+200/\alpha$.
\end{lemma}
\begin{proof}
\emph{Constants fixed before the exterior data.}
By \eqref{nl:Uform},
$\beta_0=2(1-\alpha)C_\alpha\int_{E_+}p(y)y^{-\alpha}\,dy>0$.
For $\mu=L^{-40}$, with $L\ge L_1$ and $L_1^{-40}\le\mu_0$ of Lemma \ref{fr:lambda}, use the root in $[\kappa_2,\kappa_0)$.
By Lemmas \ref{fr:D}(iv), \ref{fr:rate}(iii) and \ref{fr:lambda},
\[
 0<c_\lambda\le\tfrac34\kappa_0\le\kappa_2\le\lambda_f<\kappa_0\le C_\lambda,\qquad
 h=\lambda_f L^{-40}.
\]
This is the same branch used to build both waves. In particular $|\lambda_f k|\ge3\kappa_0/2$ for integers $|k|\ge2$,
so Lemma \ref{fr:res}(ii) applies with $\delta=\min(1,\kappa_0/2)$.
For $k=\pm1$ use Lemma \ref{fr:res}(iii) for $n\ge2$ and the normalized growing mode of Section \ref{st:s:wave} for $n=1$,
with conjugation for negative frequencies. The factor $\sqrt2$ in \eqref{ev:graphf} cancels in operator norms.
The sign in \eqref{nl:Se} is fixed by $e_+=f_+/|f_+|_{C^0}$ with \eqref{fr:xieta}, as used for the positive lower bound in Lemma \ref{st:vel}.
Take $c_A$ to be the smaller lower constant and $C_A$ the larger upper constant, including the derivative bounds,
in Proposition \ref{st:S}(S4) and Proposition \ref{st:S1}(iv).
These and $C_N$ depend only on $\alpha$ after the common choices above.

\emph{Hypothesis S.}
Given $c_H,C_H,\tau,\gamma,C_V,c_1$ in the stated ranges, take $c_0=c_1/16$ and $C_W=2$.
Only now fix $C_M\ge1$.
For $j\ge2$ set $l=L_{j-1}$, $L=L_j$, $H_p=H_{j-1}$, $H=QH_p$ and $w=w_j$.
By \eqref{ou:H}, $1\le H_p\le H\le Q^{25/9}\le Q^3$ and $T\le l^{40}\le L^{40}$.
For $i\ge2$ one has $L_i^{40}/L_{i-1}^{40}=L_{i-1}^{10}\le Q_i$ once $L_1$ is large, so $\tau l^{40}/H_p\le T$, including $j=2$.
The definitions \eqref{ou:par1} and \eqref{ou:par2} reproduce the scales of Section \ref{st:data}.
In particular $d\ge8$ for large $L_1$, since $\log D=(\alpha/100)\sqrt l$ dominates $C_M\log Q$.
The frame \eqref{ou:fr} gives the same $g,R,\chi,b_*$ and hence the same $\mathcal A,\nu,s$ by \eqref{ou:strip}.
Thus (H1) and (H2) of Definition \ref{ou:adm} are exactly the exterior flow hypotheses, with $b_0$ needed only on $I_p$.
The box, parity, divergence and derivative bounds for $V_0$ in (H3), and the support, parity, size and $L^1$ continuity of $\vartheta$ in (H4), are unchanged.
The resulting data are in the domain of the map of Proposition \ref{st:S}.
Its lower threshold for $l$ is uniform in $j,H,H_p,T,w$ and in these data, so $l\ge L_1$ suffices once $L_1$ exceeds that threshold.

Take the triple $(W,q^0,A)$ supplied by this map.
\begin{itemize}
\item[(S1)] The symmetries, range and plateaux follow directly, and global $C^1$ regularity suffices at the joining time. Each partial derivative is bounded by $Q$, so the derivative as a linear functional in the maximum norm is bounded by $2Q\le Q^2$ for $Q\ge2$. This explains the choice of $C_W$ before $C_M$.
In the residual on $|X|\le R_b/2$, a nonzero gradient requires $3/4\le |Y|\le5/4$.
This lies inside $\mathsf B$ and away from $|Y|\le2\gamma$.
Both exterior fields therefore agree there with those used in Section \ref{st:data}.
The products with $\nabla W$ extend by zero wherever their local formulas are undefined.
\item[(S2)] The velocity, the box of the supremum and the time integral coincide, giving the bound $\gamma/8$.
\item[(S3)] The support, plateau and comparison hold in the plane with $w=w_j$.
For the torus identification used in Section \ref{ou:s:X}, the entire support lies inside $(-\pi,\pi)^2$
because $R_bw=\exp(-(1-\alpha/100)\sqrt l+1000(\log L)^2)\to0$.
The comparison with $W(0,z/w)$ concerns the plane representative before periodization.
Take $\mathsf C_i=\max(1,C_i)$ and $L(0)=0$ using $|q^0|\le1$, and $L(m)=(\max_{1\le a\le m}l(a))^{5/4}$ for $m\ge1$.
Then $L\ge L(m)$ implies $l\ge l(m)$.
The bounds $\mathsf C_{i,L}=C_{i,L}$ for all orders at fixed scale depend on the strip index only through $L$, and are uniform in the datum.
\item[(S4)] The continuous trace free matrix is $D(K_dW)(t,0)$, with the same early estimates $C_nQ^{-n}$ and the bounds \eqref{ou:S4} on $[s_e,0]$.
By Lemma \ref{st:t}(iii) the range of $s$ contains $[-2S,0]$, and
\[
 2\tau L^{40}\le (c_0/C_\lambda)L^{41}\le S\le(c_0/c_\lambda)L^{41}
\]
for large $L_1$. Thus the derivative bound on $[s_e,0]$ gives the required Lipschitz bound on $[-2\tau L^{40},0]$.
\item[(S5)] For each fixed scale the four input topologies agree.
The output $q^0$ has fixed compact support bound, so convergence with every derivative there gives convergence in $C^\infty(\mathbb R^2)$ and, after periodization, in $C^\infty(\mathbb T^2)$.
The matrix converges in $C([0,T])$.
\end{itemize}
The constants $C_n$ and $l(m)$ may depend on their respective orders and on the fixed parameters, independently of $j$ and of the input functions.
No single lower bound on $L_1$ for all derivative orders is needed.
Indeed the bounds for all orders at fixed scale and the order cut-off $m_j$ in Section \ref{ou:s:X} serve different purposes in Lemma \ref{ou:X}.

\emph{Hypothesis S$_1$.}
Take $L=L_1\ge2$, $N_1=\lceil L_1^{200/\alpha}\rceil$.
Then $L_1\le N_1\le 2L_1^{200/\alpha}\le L_1^{C_N}$.
With $\delta_1=\lambda_f/N_1$ and $a_1=\delta_1^\alpha$ the data in this hypothesis meet the assumptions of Proposition \ref{st:S1} exactly, with the same boundary convention at $|z_2|=2\gamma\delta_1$.
Here the period of $X$ is $2\pi/\delta_1$, and $x=\lambda_f X$ has period $2\pi N_1$, as required for its spectrum $N_1^{-1}\mathbb Z$.
Choose $W_1$ by the map of that proposition, $q_1^0=W_1(0,\cdot)$ and $A_1=a_1D(\mathcal UW_1)(\cdot,0)$.
Its part (i) gives (i) including \eqref{ou:W1}.
Parts (ii) and (iii) give (ii), with the supremum over all horizontal coordinates and with constants independent of $\vartheta$.
One can increase $\mathsf C_{i,L}$ to cover both constructions at scale $L$.
For (iii), $s=t-T$ gives $r(s)=r_0e^{h(t-T)}$ and $\partial_s=\partial_t$.
Part (iv) therefore gives \eqref{ou:S4} even without the errors $L_1^{-400}$, and the derivative bound on all of $[-T,0]$, hence on $[-2\tau T,0]\cap[-T,0]$.
Part (v) gives exactly the continuity in (iv).

Finally, for the application in Section \ref{ou:s:par}, take $\gamma=1/16$ and $\tau=\min(1/2,1/(4C_\lambda))$.
Lemma \ref{ou:stretch} fixes $c_H,C_H$ for both kinds of strip using only the earlier constants.
Then $c_a=\alpha c_H/2$, $C_a=2\alpha C_H$ and $c_1=c_a/2$ are fixed, and Lemma \ref{ou:V0} supplies $C_V$.
Our choices give $C_M=C_W+6=8$ in that application.
The integer $n_\alpha$ and the exponent $C_Y$ there depend on $\alpha$ alone, since $(1-\alpha)^n\to0$.
The bounds depending on orders are now fixed as families, before $L_1$ is chosen.
In particular $Q_2$ can be made larger than $C_1,C_{500}$ of (S4).
Increasing $L_1$ to meet both strip thresholds and the remaining finite scale restrictions in Section \ref{ou:sec} completes the choices.
\end{proof}

\begin{proof}[Proof of Theorem \ref{in:main}]
By Lemma \ref{co:hyp} and Theorem \ref{ou:main} there is $x\in\mathcal X$ for which
\[
 F_x=\theta_0(x)=\sum_{j\ge1}a_jq_j^0,\qquad 0<T_*(F_x)\le L_1^{40}.
\]
We use this same $x$ throughout. No fixed point property is needed for it.
By Lemma \ref{ou:X}(ii) the series converges in every $C^m$ on the torus.
It is real and even. Each $q_j^0$ is constant in a neighbourhood of zero, possibly depending on $j$.
For every multi-index $\beta$ of positive order, evaluation of $\partial^\beta$ at zero is continuous on $C^{|\beta|}$,
so $\partial^\beta F_x(0)=\sum_j a_j\partial^\beta q_j^0(0)=0$.
For $z\ne0$ on the torus choose a representative in $\square$. At least one coordinate has positive absolute value.
Both $R_{b,j}w_j$ and $5w_j/4$ tend to zero, hence $q_j^0(z)=0$ for all large $j$.
Since $0\le q_j^0\le1$, $q_j^0(0)=1$ and every amplitude is positive, any such $j$ gives
\[
 F_x(0)-F_x(z)=\sum_{i\ge1}a_i(1-q_i^0(z))\ge a_j>0 .
\]

Set $m_x=(2\pi)^{-2}\int_{\mathbb T^2}F_x(z)\,dz$ and $\theta_0=F_x-m_x$.
This real smooth function has mean zero and retains the symmetry, strict maximum and vanishing derivatives.
Because $\mathcal U1=0$, subtraction and addition of $m_x$ are inverse maps between the smooth solutions for these two data on each closed time interval.
Thus $T_*(\theta_0)=T_*(F_x)$.
By Lemma \ref{ou:local}(i) the smooth solution $\theta$ on $[0,T_*)$ is unique and maximal, and
\[
 \sup_{0<b<T_*}\int_0^b|\nabla\theta(t)|_{L^\infty}\,dt=\infty .
\]
This is the asserted divergence by monotone convergence.
\end{proof}

\paragraph{Prescribed positive lifetime.}
For any $A>0$, put $\theta_A(t,z)=A\theta(At,z)$.
Linearity of $\mathcal U$ and the chain rule multiply both terms of \eqref{in:eq} by $A^2$ at $(At,z)$.
On closed intervals this is a bijection from solutions on $[0,b]$ with datum $\theta_0$ to solutions on $[0,b/A]$ with datum $A\theta_0$, with inverse given by $1/A$.
Taking suprema of the admissible lengths and changing variables in the integral gives, for $0<b<T_*(\theta_0)$,
\begin{equation}\label{co:scaling}
 T_*(A\theta_0)=T_*(\theta_0)/A,\qquad
 \int_0^{b/A}|\nabla\theta_A(t)|_{L^\infty}\,dt
 =\int_0^b|\nabla\theta(t)|_{L^\infty}\,dt .
\end{equation}
For a prescribed $P>0$, take $A=T_*(\theta_0)/P$. The new datum retains all the additional properties of Theorem \ref{in:main} and its lifetime is $P$.

\begin{remark}\label{co:scope}
(i) The construction and the upper bound $T_*\le L_1^{40}$ before rescaling depend on $\alpha$. No uniformity at either endpoint is claimed.
(ii) As in \cite{Silvestre}, the proof gives no location or form of a singularity and singles out no particular initial value.
The fixed point in Section \ref{ou:s:fix} was obtained under the contrary assumption \eqref{ou:abs}.
Negating that assumption gives the existence of a witness $x\in\mathcal X$.
(iii) The proof uses $\alpha>0$ in \eqref{in:scales} and the local integrability of the velocity kernel for $\alpha<1$ in Sections \ref{sec:nl}--\ref{ou:sec}.
\end{remark}

\section{The equation on the plane and the insertion results}\label{pl:sec}

The first part of the paper gives two conclusions on a fixed torus. We now work on
$\mathbb R^2$ and return to the torus in Section~\ref{pt:sec}. We do not periodize a
plane solution or cut off a torus solution. We use the infinite strip wave of
Section~\ref{sec:nl} to start a new family of initial data.

For $0<\alpha<1$ we use
\begin{equation}\label{pl:eq}
 \theta_t+u\cdot\nabla\theta=0,\qquad u=K\theta,\qquad
 Kf=k*f,\qquad k(x)=-\alpha c_\alpha Jx\,|x|^{-2-\alpha},
 \quad c_\alpha=\frac{2^{\alpha-2}\Gamma(\alpha/2)}
                         {\pi\Gamma(1-\alpha/2)} .
\end{equation}
Here $J(x_1,x_2)=(-x_2,x_1)$, convolution uses Lebesgue measure and
\[
 \widehat f(\xi)=\int_{\mathbb R^2} e^{-ix\cdot\xi} f(x)\,dx,\quad
 f(x)=(2\pi)^{-2}\int_{\mathbb R^2}e^{ix\cdot\xi}\widehat f(\xi)\,d\xi,\quad
 \|f\|_{H^s}^2=(2\pi)^{-2}\int_{\mathbb R^2}(1+|\xi|^2)^s|\widehat f(\xi)|^2\,d\xi .
\]
The heat representation in Section~\ref{co:sec} gives $k=J\nabla(c_\alpha|x|^{-\alpha})$ and
$\widehat{Kf}=iJ\xi\,|\xi|^{\alpha-2}\widehat f$ in tempered distributions for $f\in\mathcal S$.
Indeed the integral of $t^{-\alpha/2}e^{-t|\xi|^2}/\Gamma(1-\alpha/2)$ is
$|\xi|^{\alpha-2}$ for $\xi\ne0$. It is locally integrable in two dimensions,
so integration against a Schwartz test function justifies the interchange.
The boundary term in differentiating the potential on the complement of a disk of radius $r$
is $O(r^{1-\alpha})$. The original velocity is fixed by the convolution, without
a free constant vector or a condition on $\widehat f(0)$.

All scalar data are real. A closed smooth solution on $[0,S]$, $S>0$, has
jointly smooth scalar and velocity, including one-sided derivatives at the time faces,
and $\theta\in C([0,S];\mathcal S(\mathbb R^2))$. The scalar solves \eqref{pl:eq}
also at the time faces. We write $T_*(f)$ for the supremum of all such $S$ for
initial datum $f$. Lemma~\ref{pl:local} justifies this convention.
Evenness means $f(-x)=f(x)$. For a center $x_0$ it means $f(x_0-x)=f(x_0+x)$.
The real space $H^s$ is the completion of the real Schwartz space in the displayed
norm. The real even subspace is the completion of the even test functions, as follows
also by averaging with the central reflection.

\subsection{Statements}

\begin{theorem}[A, compact data on the plane]\label{pl:A}
For every $0<\alpha<1$ and every $P>0$ there is a nonzero, nonnegative, even
$g\in C_c^\infty(\mathbb R^2)$ with $T_*(g)=P$. It satisfies
\[
 g(x)<g(0)\quad(x\ne0),\qquad D^j g(0)=0\quad(j\ge1).
\]
The unique maximal smooth solution has
$\int_0^P\|\nabla\theta(t)\|_\infty^q\,dt=\infty$ for every real $q\ge\alpha$.
For any $s<1+\alpha$, $0<\beta<\alpha$ and $\epsilon>0$ one can in addition
require $\|g\|_{H^s}+\|g\|_{C^\beta}<\epsilon$ and support in a prescribed
neighborhood of zero.
\end{theorem}

For the next three theorems fix $0<\alpha<1$, $s<1+\alpha$,
$0<\beta<\alpha$ and $\epsilon,\tau_0>0$. We use the uniform norm plus
the H\"older seminorm for the $C^\beta$ norm. All perturbations are
nonzero and satisfy
\begin{equation}\label{pl:short}
 \|b\|_{H^s}+\|b\|_{C^\beta}<\epsilon,\qquad
 0<T_*(f+b)<\min\{\tau_0,T_*(f)\}.
\end{equation}

\begin{theorem}[B, local moment constraints]\label{pl:B}
For every even Schwartz function $f$ on $\mathbb R^2$, every integer $m\ge0$
and every neighborhood of zero, there is an even $b\in C_c^\infty$ supported
in that neighborhood satisfying \eqref{pl:short} and
$\int x^\nu b(x)\,dx=0$ for all multi-indices $|\nu|\le m$.
\end{theorem}

\begin{theorem}[C, low frequencies]\label{pl:C}
For every even Schwartz function $f$ on $\mathbb R^2$ and every $K_0>0$ there
is an even Schwartz function $b$ satisfying \eqref{pl:short} and
$\widehat b(\xi)=0$ for every $|\xi|\le K_0$. In particular all moments
of $b$ vanish.
\end{theorem}

\begin{theorem}[D, arbitrary backgrounds]\label{pl:D}
Theorems~\ref{pl:B} and~\ref{pl:C} hold without the evenness requirements on $f$ and $b$.
In Theorem~\ref{pl:B} one may prescribe a neighborhood of any point $x_0\in\mathbb R^2$
and impose, in addition, $\int b\varphi=0$ for any given finite list of functions
real analytic near $x_0$, with the support of $b$ inside their common domain.
Alternatively one may keep the moment conditions and impose
$\widehat b=0$ on any finite union of complete lines through the frequency
origin, still with compact support in the prescribed neighborhood.
Each assertion holds also with evenness about $x_0$ when $f$ has that symmetry.
\end{theorem}

\begin{corollary}[Density]\label{pl:density}
For every $\tau_0>0$ and $s<1+\alpha$, Schwartz data of lifetime
less than $\tau_0$ are dense in real $H^s(\mathbb R^2)$, also in the even
subspace with even approximants. One can take compactly supported approximants.
Alternatively, fix $K_0>0$ and a real Schwartz function $f_0$, even in the
even case. In the affine subspace given by
$\widehat F=\widehat f_0$ almost everywhere on $|\xi|\le K_0$ the same
density holds with Schwartz approximants agreeing there pointwise.
\end{corollary}

\begin{corollary}[Local insertion on the torus]\label{pl:torus}
Let $0<\alpha<1$, $s<1+\alpha$, $0<\beta<\alpha$, $\epsilon,\tau_0>0$,
$f\in C^\infty(\mathbb T^2;\mathbb R)$, $x_0\in\mathbb T^2$ and
$U$ an open neighborhood of $x_0$. For any finite
$\mathcal E\subset\mathbb Z^2$ put
$\Gamma(\mathcal E)=\mathbb Z^2\cap\bigcup_{k\in\mathcal E}\mathbb R k$.
There is a real smooth $b$ supported in $U$ satisfying \eqref{pl:short}
for the periodic equation and $\widehat b(n)=0$ for $n\in\Gamma(\mathcal E)$.
If $f$ is even about $x_0$, $b$ can be taken even about $x_0$.

Every real periodic $H^s$ target can be approximated by smooth data
of lifetime less than $\tau_0$ with its coefficients on $\mathcal E$
kept fixed. For $\Lambda\subseteq\Gamma(\mathcal E)$ the same assertion
with all coefficients on $\Lambda$ fixed holds precisely when they satisfy
the rapid decay condition \eqref{pt:rapid}. These approximants can be
chosen even about $x_0$ for targets with this symmetry. In each case
one can confine the singular set to $U$.
\end{corollary}

Here and below the tolerance for the size and the upper bound on the lifetime
are independent. More precisely, in Theorems~\ref{pl:B}--\ref{pl:D}, for fixed
background, center, and finite constraints in the compact case, there are
$T,N_0,\lambda_0>0$ such that for every $N\ge N_0$, $0<\lambda\le\lambda_0$ one
can achieve
\begin{equation}\label{pl:family}
 b(x)=N\lambda^\alpha d_{N,\lambda}((x-x_0)/\lambda),\qquad
 0<T_*(f+b)\le T/N .
\end{equation}
The $d_{N,\lambda}$ are bounded in the Schwartz space. In the compact case
they have a common support bound and satisfy the rescaled constraints.
In the other case the closed frequency ball for $b$ can have radius
$\kappa/\lambda$ for some fixed $\kappa>0$. On the torus there is a
corresponding choice between local support with prescribed lattice
lines and a growing ball of preserved modes. The latter assertion carries
no support restriction. These estimates permit us to choose $N$ first
and then $\lambda$. No openness assertion in a stronger topology follows.

\paragraph{Where regularity fails.}
Call $x$ a singular point if $t_j\uparrow T_*$ and $x_j\to x$ for some
sequence with $|\nabla\theta(t_j,x_j)|\to\infty$.
For \emph{every} planar Schwartz datum with $T_*<\infty$ these points
form a nonempty compact set. At one such point, every open neighborhood
has infinite local gradient integral for all powers $q\ge\alpha$
simultaneously (Proposition~\ref{pl:singular}).

For any open neighborhood $U$ of the insertion point in
Theorems~\ref{pl:A}--\ref{pl:D} or Corollary~\ref{pl:torus}, the same
datum can be chosen with its entire singular set in $U$ and
\begin{equation}\label{pl:place}
 \sup_{0\le t<T_*}\ \sup_{x\notin U}|\nabla\theta(t,x)|<\infty,\qquad
 \lim_{t\uparrow T_*}\|\nabla\theta(t)\|_{L^\infty(U)}=\infty,\qquad
 \int_0^{T_*}\|\nabla\theta(t)\|_{L^\infty(U)}\,dt=\infty .
\end{equation}
Here $T_*$ is the lifetime of the constructed datum, and the exterior
bound is vacuous for an empty complement. In the plane one can take a
closed disk inside $U$ containing the singular set, centered at the
limiting position of the material point starting at $x_0$. On an open
neighborhood of $U^c$ the scalar and velocity and all their spatial
derivatives converge uniformly to smooth limits with error $O(T_*-t)$
at each order (Corollary~\ref{pl:terminal}). We do not claim that the
center of the disk is singular. The argument does not identify the
datum that breaks down with an auxiliary fixed point.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}llll@{}}
\hline
Result & Background and symmetry & Constraint on added data & Lifetime\\
\hline
Theorem~\ref{in:main}, \eqref{co:scaling} & zero, even on $\mathbb T^2$
 & mean zero, strict flat peak & finite, any $P$\\
A & zero, even on $\mathbb R^2$ & compact, nonnegative, strict flat peak & any $P$\\
B & every even $f\in\mathcal S$ & local, moments through $m$ & $<\tau_0$\\
C & every even $f\in\mathcal S$ & gap on $|\xi|\le K_0$ & $<\tau_0$\\
D & every real $f\in\mathcal S$ & B or C, any center & $<\tau_0$\\
Corollary~\ref{pl:torus} & every smooth periodic $f$ & local, prescribed lattice lines & $<\tau_0$\\
\hline
\end{tabular}
\end{center}
In the last four rows \eqref{pl:short} holds for all $s<1+\alpha$
and $0<\beta<\alpha$ fixed in advance. In B and its unrestricted
version one may add either finite analytic tests or finitely many
whole Fourier lines to the moment conditions. All even assertions concern the same center for the
background and the addition. A nonzero compactly supported smooth function
cannot satisfy the gap in C. Its Fourier transform extends to an entire
function, so vanishing on a real open ball implies vanishing everywhere by
restriction to complex lines. A gap, on the other hand, gives vanishing
of all moments by differentiation at zero.

\subsection{The centered kernel and local theory}

For a vector kernel $G$ write
\[
 [G]h(z)=\int_{\mathbb R^2}\big(G(z-y)-G(-y)\big)h(y)\,dy,\qquad
 \mathcal C h=[k]h .
\]
The subtraction is made inside the integral. We always evaluate the
original velocity $Kh$ in \eqref{pl:eq} before moving to relative coordinates.

\begin{lemma}\label{pl:kernel}
For $0<\alpha<1$ the field $\mathcal C h$ is defined by an absolutely
convergent integral for bounded measurable $h$, is divergence free, annihilates constants,
and satisfies
\begin{align}
 |D^n k(z)|&\le C^{n+1} n! |z|^{-1-\alpha-n}\quad(z\ne0),\label{pl:kder}\\
 |\mathcal C h(z)|&\le C\|h\|_\infty |z|^{1-\alpha},\qquad
 \|D\mathcal C h\|_\infty
 \le C\|h\|_\infty^{1-\alpha}\operatorname{Lip}(h)^\alpha
                 \quad\text{for Lipschitz } h .\label{pl:inc}
\end{align}
For a Schwartz function plus a constant,
\[
 D\mathcal C h(z)=\int Dk(y)(h(z-y)-h(z))\,dy .
\]
For $h\in\mathcal S$ we have $\mathcal C h=Kh-Kh(0)$ and
\begin{equation}\label{pl:vel}
 \|Kh\|_\infty\le C(\|h\|_\infty+\|h\|_1),\qquad
 \|D^n Kh\|_\infty\le C_n(\|D^n h\|_\infty+\|h\|_\infty)\quad(n\ge1).
\end{equation}
\end{lemma}

\begin{proof}
The homogeneous kernel is analytic away from zero. The complex extension
used in Lemma~\ref{ou:ker} on balls of radius comparable to $|z|$ gives
\eqref{pl:kder}. In the increment integral the part $|y|\le2|z|$ costs
$C\|h\|_\infty |z|^{1-\alpha}$ by local integrability. On the complement
use $C|z||y|^{-2-\alpha}$. For a constant one can integrate first on
$B_R$ and translate one of the two disks. The difference on the boundary
layer is $O(|z| R^{-\alpha})$. Divergence vanishes in distributions by
the rotated gradient formula, first for a bounded truncation of $h$ and
then by local uniform convergence of the increments.
For the derivative
subtract $h(z)$ and integrate by parts away from the origin. The inner
and outer boundary terms are $O(r^{1-\alpha}\operatorname{Lip}(h))$
and $O(R^{-\alpha}\|h\|_\infty)$ respectively. The derivative integral
is bounded by
\[
 C\int_0^\infty r^{-1-\alpha}\min(2\|h\|_\infty,r\operatorname{Lip}(h))\,dr .
\]
Splitting where the two arguments agree proves \eqref{pl:inc}, including
the trivial constant case by separate inspection. The argument applies
to bounded Lipschitz functions by mollification and dominated convergence.
For \eqref{pl:vel}, cut $k$ smoothly at distance one. The inner part is in
$L^1$ and the outer part is bounded with every derivative of positive
order in $L^1$. This also proves smoothness and continuity of $K$ from
$\mathcal S$ to the space of smooth fields with all derivatives bounded.
\end{proof}

\begin{lemma}[Local theory on the plane]\label{pl:local}
Each Schwartz datum $g$ has a unique maximal smooth solution on
$[0,T_*(g))$ with $T_*(g)>0$. A closed solution exists on $[0,S]$ exactly
when $0<S<T_*(g)$. On such intervals, nearby Schwartz data give solutions
converging in $C([0,S];\mathcal S)$ as the data converge to $g$.
Velocities and their space derivatives converge uniformly. The flows
and their inverses converge with all spatial derivatives on compact sets,
and passive Schwartz scalars depend continuously on both data in
$C([0,S];\mathcal S)$. Write $G(t)=\|\nabla\theta(t)\|_\infty$ and
$M=\|g\|_\infty$. If $T_*=T_*(g)<\infty$ then
\begin{equation}\label{pl:rate}
 1\le C_\alpha M^{1-\alpha} G(t)^\alpha (T_*-t)\quad(0\le t<T_*),
 \qquad
 \int_0^{T_*}G(t)^q\,dt=\infty\quad(q\ge\alpha).
\end{equation}
In particular $G(t)\to\infty$ as $t\uparrow T_*$.
\end{lemma}

\begin{proof}
Start with $\theta^0=g$ and transport $g$ by $u^j=K\theta^j$ to obtain
$\theta^{j+1}$. These flows are complete on each finite interval of the
iteration by \eqref{pl:vel}. They preserve area, so $M=\|g\|_\infty$ and
$\|g\|_1$ are conserved and displacement is uniformly bounded on bounded
intervals. The first derivative estimate along the flow gives
\[
 \|\nabla\theta^{j+1}(t)\|_\infty
 \le\|\nabla g\|_\infty
 \exp\left(C\int_0^t (M+\|\nabla\theta^j\|_\infty)\,dr\right).
\]
Consequently on $[0,c/(1+M+\|\nabla g\|_\infty)]$ all first derivative
norms are bounded by $2\|\nabla g\|_\infty$ for a sufficiently small
absolute $c$ depending on $\alpha$. For $n\ge2$ commute $D^n$ with
transport. The terms of highest order are bounded by
$C_n(\|Du^j\|_\infty\|D^n\theta^{j+1}\|_\infty+
\|D^n u^j\|_\infty\|D\theta^{j+1}\|_\infty)$.
By induction and \eqref{pl:vel}, the quantity $B_J(t)=\max_{0\le j\le J}\|D^n\theta^j(t)\|_\infty$ satisfies
$B_J(t)\le C_n(1+\int_0^t B_J(r)\,dr)$ with constants independent of $J$. Thus all derivatives are bounded on the
same interval. The equations of the flows, in both time directions,
give uniform bounds for their positive order spatial derivatives.
Composition of $g$ with the inverse flows now bounds every Schwartz
seminorm of the iterates. In particular the gradients are bounded in $L^1$.

For $Z=L^1\cap L^\infty$ with the sum norm, the difference equation has
right side $-(u^j-u^{j-1})\cdot\nabla\theta^j$. This gives
\[
 \|\theta^{j+1}(t)-\theta^j(t)\|_Z
 \le C\int_0^t\|\theta^j(r)-\theta^{j-1}(r)\|_Z\,dr .
\]
Its iteration gives a summable factorial bound. The equation bounds
the first time derivative in every Schwartz seminorm. Arzel\`a--Ascoli
on compact cylinders and one additional power of decay for the tails
give convergence in $C_t\mathcal S$ to the same limit. Passing to the
integrated equation shows that the limit is $C^1_t\mathcal S$. Successive
time differentiation gives $C^\infty_t\mathcal S$ up to the faces.
The same difference argument gives uniqueness, including in the stated
closed class because the transport equation gives a continuous
$\mathcal S$-valued time derivative by integration. It also gives convergence
for converging data on the common short interval, first in $Z$ and then
by the same compactness argument in $C_t\mathcal S$. The velocity and
passive transport claims follow from \eqref{pl:vel} and the flow equations.
Finitely many such intervals suffice along each fixed closed solution,
using a common bound larger than its $C^1$ bound and convergence at the
subdivision times.

Uniqueness permits gluing and restarting, including at every closed right
endpoint. If the gradient integral were finite at a finite maximal time,
\eqref{pl:vel} would give integrability of $\|Du\|_\infty$. The transported
gradient would stay bounded. Restarting near that time with the same positive
lower bound for the local interval gives a contradiction.

For the sharper assertion, \eqref{pl:inc} gives
$\|Du(t)\|_\infty\le H G(t)^\alpha$ with $H=C M^{1-\alpha}$.
For each $0\le s<t<T_*$ the gradient equation gives
\[
 G(t)\le G(s)\exp\left(H\int_s^t G(r)^\alpha\,dr\right).
\]
Consequently the integral in the exponent diverges at $T_*$, since
otherwise the gradient would stay bounded. Here $M>0$, as the zero
solution is global. The derivative with respect to $t$ of
$\exp(-\alpha H\int_s^t G(r)^\alpha\,dr)$ is bounded below by
$-\alpha H G(s)^\alpha$. Integrate from $s$ to $t$ and let $t\uparrow T_*$.
The exponential tends to zero, which proves the first bound in
\eqref{pl:rate}. Raising this bound to the power $q/\alpha$ gives the
integral assertion, including $q=1$.
\end{proof}

\begin{remark}[The strict upper range]\label{pl:upper}
For comparison with the local theory of \cite{YZ}, the lifetime of
smooth planar data is bounded away from zero on every bounded subset of
$H^s$ with $s>1+\alpha$. In fact, fix $\alpha<\gamma<1$ and write
$X(t)=\|\theta(t)\|_\infty+[\theta(t)]_{C^\gamma}$. The derivative formula
of Lemma~\ref{pl:kernel}, split at radius one, bounds $\|Du(t)\|_\infty$
by $C_{\alpha,\gamma}X(t)$. The inner radial integral is
$\int_0^1 r^{\gamma-\alpha-1}\,dr$. The inverse flow then gives
\[
 X(t)\le X(0)\exp\left(C_{\alpha,\gamma}\int_0^t X(r)\,dr\right)
 \quad\Longrightarrow\quad
 X(t)\le\frac{X(0)}{1-C_{\alpha,\gamma}tX(0)}
\]
while the denominator is positive. For the implication differentiate
the reciprocal exponential. The same flow bound controls the gradient
in terms of its finite initial supremum. Lemma~\ref{pl:local} therefore
gives $T_*(g)\ge 1/(C_{\alpha,\gamma}X(0))$ for $g\ne0$.
If $\gamma<s-1$, Fourier inversion, the inequality
$|e^{ih\cdot\xi}-1|\le 2|h|^\gamma|\xi|^\gamma$ and Cauchy--Schwarz
give $X(0)\le C_{s,\gamma}\|g\|_{H^s}$, since
$(1+|\xi|^\gamma)(1+|\xi|^2)^{-s/2}\in L^2(\mathbb R^2)$.
This argument gives no conclusion at either equality.
\end{remark}

\section{An ordinary strip without a symmetry assumption}\label{rs:sec}

In the construction by successive strips, introduced for SQG in \cite{Silvestre}, symmetry fixes the center of each strip. For the planar problem, compare also the SQG constructions in \cite{Wang,Xu}. Here we need to follow a point which can move relative to the wave. We first bound the velocity at the reference center. The error $L^{-75}r$ in \eqref{st:Zbd} is too large for this purpose. We will compare two solutions with the same time-dependent linear equation, including the same choice of endpoint conditions.

\begin{proposition}\label{rs:strip}
Use the scales and assumptions of Proposition \ref{st:S}, allowing real data $V_0,\vartheta$ without the parity conditions in (H3),(H4). There is an assignment satisfying (S1)--(S5) of that proposition with the evenness requirements in (S1),(S3) omitted. At fixed $M,b_0$ the change
\[
 (V_0(t,z),\vartheta(t,z))\longmapsto(-V_0(t,-z),\vartheta(t,-z))
\]
replaces $W(t,z),q^0(z)$ by $W(t,-z),q^0(-z)$ and leaves $A$ unchanged. In particular the original conclusions hold for the original symmetric data. Moreover,
\begin{equation}\label{rs:center}
 W=1\ \text{for }|Y|\le .85,\qquad W=0\ \text{for }|Y|\ge1.15,\qquad
 \sup_{0\le t\le T}|K_dW(t,0)|\le\varepsilon_*^{5/4}.
\end{equation}
At fixed scales $W,K_dW$ depend continuously on the data of (S5) for locally uniform convergence on $[0,T]\times\mathbb R^2$. On $|Y|\le1/2$ the same holds for all spatial derivatives of $K_dW$, which there satisfy uniform bounds $|\partial^\beta K_dW|\le C_\beta$ independent of the scales.

Let $\mathbf a:[0,T]\to\mathbb R^2$ satisfy $\|\mathbf a\|_\infty\le\varepsilon_*$ and $\operatorname{Lip}_t(\mathbf a)\le\sqrt{\varepsilon_*}$. Put
\begin{equation}\label{rs:sample}
 A^\sharp(t)=D(K_dW)(t,\mathbf a(t)),\qquad
 q^0_{\mathbf a}(z)=q^0(z+w\mathbf a(0)).
\end{equation}
Then $A^\sharp$ is trace free and satisfies the pointwise size estimates of (S4), with the same $\beta_0$ and the same additive $L^{-400}$. It is Lipschitz in $s$ on $J=[s_e,0]$ with $|\partial_sA^\sharp|\le CL^{-78}$ almost everywhere. The constants have the dependencies of Proposition \ref{st:S}. Also
\begin{equation}\label{rs:remainder}
 |K_dW(t,\mathbf a(t))-A^\sharp(t)\mathbf a(t)|
       \le\varepsilon_*^{5/4}+C|\mathbf a(t)|^2 .
\end{equation}
The function $q^0_{\mathbf a}$ satisfies the support, plateau, range and derivative conditions of (S3), and
\[
 |q^0_{\mathbf a}(z)-W(0,z/w+\mathbf a(0))|\le e^{-2M_a}
 \qquad (|z_1|\le R_bw/2).
\]
Both outputs in \eqref{rs:sample} are continuous in the topologies of (S5) with uniform convergence of the additional input $\mathbf a$.
\end{proposition}

\begin{proof}
\emph{Real graphs and reflection.}
Write $\mathcal R f(x,y)=f(-x,-y)$, $\Sigma f=-\mathcal R f$. Keep the original profile, in particular $p=j\phi^2$ odd and $b'=-p$. In the definition of admissibility preceding \eqref{st:W} require only reality and $|Z|_{(1,1),0}\le1/32$. On each band $y\mapsto y+Z(x,y)$ has derivative at least $31/32$, and the bands stay strictly ordered. The inverse formula, range, plateau and regularity in Lemma \ref{st:level} follow exactly as there. Indeed the integration in \eqref{st:W} uses $\int_E p=0$ and the gluing of derivatives uses flatness of $p$ at the edges. Changing $y'$ to $-y'$ in \eqref{st:W} reverses the indicator inequality. Its equality set has zero length. Taking the complement using $\int_Ep=0$ gives $W_{\Sigma Z}(X,Y)=W_Z(-X,-Y)$.

For finite $d$, replacing $(r,y')$ by $(-r,-y')$ in \eqref{nl:D} gives
$\mathcal D_d(\Sigma Z)=\mathcal R\mathcal D_d(Z)$, since $\Gamma_d$ is even in $r$ and odd in its second argument. In the form of degree $i$ in \eqref{nl:Dnx} the signs from the input differences, $p$ and the kernel derivative multiply to $(-1)^i(-1)(-1)^{i-1}=1$, also for $d=\infty$. The linear symbol \eqref{nl:symbol} has the corresponding property at each nonzero frequency. The shear potential and the composition with the reflected exterior potential obey the same flux identity. Since $\partial_x\mathcal R=\Sigma\partial_x$, the equation for the graph is equivariant.

\emph{The selected linear solutions.}
Reality requires $\hat f(-k,y)=\overline{\hat f(k,y)}$. Joint oddness imposes the further condition $f_k(y)=-\overline{f_k(-y)}$ on a positive-frequency coefficient $f_k=\hat f(k,\cdot)$. We check that the selection used in \eqref{st:fix} works without this further condition.

Lemma \ref{st:t} uses only (H1),(H2). For $\lambda=\lambda_f(R/g)^2$, $\nu=H(g/R)^\alpha$, $ds/dt=\nu$ it gives $-Q^2\le s_0<-2S$, $\lambda(0)=\lambda_f$ in the $s$ variable, and $\eta=-\lambda_s/\lambda=2\chi/\nu>0$ on $[s_0,0]$. Use $B=b_0/\nu$ in the generator. In fact
\[
 B_s/B=b_0'/(b_0\nu)-\alpha\eta/2\le-\alpha\eta/4,\qquad -B_s\ge Q^{-3}
 \quad\text{a.e.}
\]
Here $b_0\ge c_H H_p/2$ and $|b_0'/(b_0\nu)|\le C_Hc_H^{-2}l^{-39}\eta$. The other bounds of ($\Lambda$1),($\Lambda$2) in Section \ref{ev:setting} hold with $C_\Lambda=2A_1+3$, in particular $|\lambda-\lambda_f|+B\le Q^{-1/2}$ on $[-2S,0]$. The discrepancy with $\hat B=b_*/\nu$ stays in the source.

In \eqref{ev:graphf} both the odd and the even part in $y$ are kept. The identification $\iota f=(\phi f_{\rm odd},\phi f_{\rm even})|_{E_+}$ maps the full complex weighted space onto $\mathsf H$, with $|\phi f|_2=\sqrt2\|\iota f\|$. For $k>0$ write $\kappa=\lambda k$, $X=(P,\mathsf Q)$ and use $D=D_{\kappa,B}$, $K=K_{\kappa,B}$ in this paragraph. The generator is $(-i\kappa K\mathsf Q,-i\kappa DP)$. The bracket and energy are
\[
 [X,X']=\langle P,\mathsf Q'\rangle+\langle\mathsf Q,P'\rangle,\qquad
 \mathcal E_s(X)=\langle P,DP\rangle+\langle\mathsf Q,K\mathsf Q\rangle.
\]
Self-adjointness gives bracket conservation for two homogeneous solutions and cancels the cross terms in the energy derivative. Since $D_s=B_sy+\kappa_s\partial_\kappa D$, and likewise for $K$, Lemma \ref{fr:D}(i), $\kappa_s\le0$ and $y\ge3/4$ on $E_+$ give $\frac d{ds}\mathcal E_s(X)\le-\frac12 Q^{-3}\|X\|^2$. These are the identities of Lemma \ref{ev:mon} on the complex space.

Take $\mathfrak U,\mathfrak P$ from \eqref{ev:U} with $\kappa_f=\lambda_fk$ and $B_0=B(0)$. As in Section \ref{ev:select}, $\mathfrak U\subset(k_1,7/2)$ and $\mathfrak U\cap\mathfrak P=\emptyset$. Indeed Lemma \ref{fr:rate}(i) bounds the rate at the lowest frequencies, and a rate above $h$ leaves a gap at least $c\mu^2$ below $\kappa_c(B_0)$, while the changes of $\lambda$ and $\kappa_c(B)$ on $J$ are $O(Q^{-1/2})$. By Definition \ref{ev:sel}, for $k<k_1$, $k>7/2$ or $k\in\mathfrak P$ we take zero initial value. Among the remaining frequencies take
\[
 (s',Y')=
 \begin{cases}
 (0,n_-(\kappa_f,B_0)),&\sigma(\kappa_f,B_0)>h,\\
 (s_e,(0,i v_{\lambda(s_e)k,B(s_e)})),&\sigma(\kappa_f,B_0)\le h .
 \end{cases}
\]
In both cases $[Y',Y']=0$ and $\mathcal E_{s'}\ge0$ on $[Y',X]=0$. In the first case this condition sets the growing projection to zero by Lemma \ref{fr:group}. In the second it says $P\perp v$, so use Lemmas \ref{fr:D}(iii) and \ref{fr:K}(ii). In $\mathfrak P$ the energy at $s_e$ is nonnegative on the whole space. With $Y$ homogeneous and $Y(s')=Y'$, the initial value in the two displayed branches is
\[
 X(s_0)=-\frac{Y(s_0)^\flat}{\|Y(s_0)\|^2}
             \int_{s_0}^{s'}[Y(u),F(u)]\,du,\qquad F=i\lambda k\,\iota\hat N(k).
\]
This is complex linear in $F$, since the bracket is antilinear in the first slot. It imposes $[Y,X](s')=0$ by $[Y,Y^\flat]=\|Y\|^2$ and $[Y,X]_s=[Y,F]$. Thus Lemma \ref{ev:hyp} and Proposition \ref{ev:E} apply to general complex sources. The scalar $N^0$ of Lemma \ref{st:lin} is independent of $y$, hence $\iota N^0=(0,\phi N^0)|_{E_+}$. This preserves the factor $\min(1,|k|)$ in the low-frequency source bound from \eqref{ev:star}.

Negative frequencies are selected by conjugation. Thus paired source coefficients give real graphs. For equivariance, $\Sigma$ on a real graph acts at $k>0$ by the antilinear involution
$\mathcal I(P,\mathsf Q)=(\overline P,-\overline{\mathsf Q})$.
It commutes with the generator, fixes both choices of $Y'$, anticommutes with $\flat$, and satisfies $[\mathcal I X,\mathcal I X']=-\overline{[X,X']}$. The two minus signs cancel in the formula for the initial value, so $\mathcal V_k$ commutes with $\mathcal I$. The flux $\mathcal R N$ gives the source $\mathcal I F$. This proves the required transformation rule.

\emph{The background and wave.}
The straight-line primitive in Section \ref{st:s:ext} uses only $\operatorname{div}V_0=0$. Retain its affine part when $V_0(t,0)\ne0$. For the reflected $V_0$ the primitive is $\Psi_0(t,-X,-Y)$. The horizontal cutoff and Fourier multiplier are real and even, so the coefficient $g_q(X)$ of $Y^q$ in \eqref{st:Psisharp} changes to $(-1)^q g_q(-X)$. Thus the projected stream function transforms by central reflection, as does $G*\vartheta$ for the reflected $\vartheta$. The bounds of Lemma \ref{st:ext} hold with the evenness conclusions dropped. Indeed \eqref{st:gev}, the Taylor remainder and integration by parts use only absolute derivative bounds. For $\Psi_1$ the Gaussian integral uses the separation of the vertical bands from $|Y'|\le2\gamma$ and the bound on $\|\vartheta\|_1$. Reality follows from the real kernels.

Use the slow map $\mathcal K_b$ in the proof of Lemma \ref{st:slow} on real graphs with zero initial value. All its terms have Lebesgue densities. In particular the separate term with $\partial_X\Psi_0^\sharp$ has a density by \eqref{st:resc}, and a convolution with one density is absolutely continuous by Lemma \ref{nl:push}. The weight $w_b$ is even in frequency, and the map preserves the conjugate pairing. The continuous splitting at $|\kappa|=D^{-1/2}$, \eqref{st:duh} and Lemma \ref{nl:tame} give the same contraction factor $1/2$ on $\|f\|_{b,m}\le\varepsilon_*^3$. At the zero input $f=0$ only the separate forcing remains, of size $C_m Q^C D^{-\alpha/2}\le\varepsilon_*^3/4$ by Lemma \ref{st:ext}(b). This proves Lemma \ref{st:slow} with the new admissibility condition and with the joint oddness requirement removed. Uniqueness gives equivariance and gives $f_b=0$ when $V_0=0$.

Lemma \ref{st:wave} holds without change. The special homogeneous solution at $k=1$ has the separate normalization of Proposition \ref{ev:wave}. Here $\kappa_c(B(s_e))-\lambda(s_e)\ge c\mu^2$ and $\sigma(\lambda_f,B_0)<\sigma(\lambda_f,0)=h$ by Lemmas \ref{fr:lambda}, \ref{fr:D}(iv), \ref{fr:rate}(iii) and $B_0>0$. Thus $s'(1)=s_e$. The homogeneous solution starting at $iY(s_0)^\flat$ lies in $\mathsf H_{\rm r}$, the fixed space of $\mathcal I$. Its growing coefficient at time zero for $(\lambda_f,0)$ is real and nonzero by Proposition \ref{ev:wave}. The real multiple prescribing $c_+(\ell(0))=-r_0/|f_+|_{C^0}$ therefore gives a real, jointly odd wave after the negative mode is added.

For the frozen wave the hypotheses of Section \ref{nl:s:wave} still follow from Lemmas \ref{fr:spec}, \ref{fr:smooth} and \ref{fr:res}, since $\lambda_f |k|\ge3\kappa_0/2$ for $|k|\ge2$. The chosen $e_+$ satisfies \eqref{nl:Se}. At each degree $n\ge2$ the source of \eqref{nl:rec} uses only lower degrees. Conjugation in physical space and $\Sigma$ give the same recursion, by the flux identity above. Uniqueness at every $k\ne0$ and $\widehat Z_n(0)=0$ give reality and $\Sigma Z_n=Z_n$ at every degree. By \eqref{nl:N6c} with $2e^{\rho_0}r_0\le c_*\mu$, the whole series $\zeta_2=\sum_{n\ge2}r(s)^n Z_n$ has the bound of Lemma \ref{st:wave}(ii), using $r(s)^{n-2}\le r_0^{n-2}$ before summing. Thus $\ell,\zeta_2$ have the original symmetry and are independent of both exterior fields at fixed $M,b_0$.

\emph{The remainder.}
In $\mathcal Z$ of Section \ref{st:s:rem} keep reality, the zero atom at $k=0$ and constant extension for $s\le s_0$. Drop the joint oddness condition. This is still a closed real subspace in the same weighted norm. As in \eqref{nl:star}, Lebesgue densities are represented by zero at every integer. In \eqref{st:N} restrict the output to nonzero frequencies only after all products and compositions have been formed. No condition at low noninteger frequencies is added. We verify the estimates for \eqref{st:fix} on the enlarged ball $\mathfrak B$ of radius $Q^{-1/7}$.

Lemma \ref{st:lin} and \eqref{st:linn} hold by the full-space estimates above and Lemma \ref{ev:graph}. In particular the graph of $Y^\flat$ is $j$ times that of $Y$, and the bound at $s_0$ holds for complex multiples of that graph. The estimates \eqref{st:masses} and \eqref{st:zmass} use only the norms. The integrated time suprema of $e^{\rho|k|}\ell_1(z)$ for $z\in\mathfrak B$ are bounded by
$C(L^{130}+Q^C\omega_e)Q^{-1/7}=o(1)$ by \eqref{st:w1}. Including the background $Z_0=f_b+\ell+\zeta_2$ still gives total mass below $1/32$ for the three arguments in the nonlinear estimates of Section \ref{sec:nl}. The full-kernel linear symbol applied to $z$ is used separately at each $k\ne0$.
For the sum over frequencies we use the last, differentiated estimate
of Proposition~\ref{nl:N0}. We do not require absolute integrability of
the undifferentiated full-kernel linear flux at low frequency.

In the proof of Lemma \ref{st:src}(ii) the term of $T_1$ singled out in the energy estimate is $2\mathcal D_2(\ell,z_1-z_2)$. The two translates arise from the frequencies $1,-1$ of $\ell$ independently of the phases of the other factor. All remaining terms of $T_1$ use the convolution bounds of Proposition \ref{nl:N1}. In $T_2$ the sole possibly nonintegrable scalar is
\[
 N^0=(\gamma_d-\gamma)(\lambda k)\langle p,\widehat{z_1-z_2}(k)\rangle\qquad(k\ne0).
\]
The multiplier is $O(d^{-\alpha})$ after multiplication by $\min(1,|k|)$ on $J$ or by $\lambda|k|$ on $I$, by \eqref{nl:gdiff}. The remainder in \eqref{nl:N5lin} is $O(d^{-1-\alpha})$. For $T_3$ the two distinguished factors of Proposition \ref{nl:N2}(c) use $(1+\lambda)\mathsf w\Lambda_1$ each. Its square is bounded by $CL^{400}\mathsf w_2$ on $J$ and $Q^C\omega_e^2$ on $I$, so the small ball bound suffices. The product estimates for $T_4,T_5$ use $|B-\hat B|\le\varepsilon_*^2$, the bounds on $\hat B$ and \eqref{st:w1}. For $T_6$ the Taylor coefficients of the vertical derivative of the exterior potential are estimated in absolute value by \eqref{nl:cau}. Thus all six estimates apply without restricting the phases.

In part (i) of that lemma, $r_1,r_3,r_5$ use only the unchanged wave and coefficients. In particular the pure wave comparison in $r_5$ uses the entire frozen wave in Lemma \ref{nl:lam}(c), and its nonzero outputs have $|k|\ge1$. The product $r_2$ uses only the sizes in \eqref{st:masses}, and each term of $r_4$ has an $f_b$ factor and a wave factor. The terms $r_6,r_7$ use the same composition estimates as $T_6$, with the undifferentiated $\Psi_1$ in $r_7$. This proves both parts of Lemma \ref{st:src} with the original bounds. Its time-uniform majorants and Remark \ref{nl:param} give continuous coefficient paths at almost every nonzero frequency, including every nonzero atom. The singular scalar is continuous at each such frequency. Strong measurability of the selected graphs follows from Lemma \ref{ev:cont}(iii).

The map $\mathcal K$ preserves reality and is equivariant by the selection and flux identities. Since $k\in\mathfrak T$ implies $k\pm1\notin\mathfrak T$ and integer shifts preserve $\mathfrak m$, \eqref{st:linn} gives as in Proposition \ref{st:z}
\[
 \begin{aligned}
 \|\mathcal K(0)\|&\le C(Q^{-1/6}+Q^{C_8}\varepsilon_*^{2/3})\le\tfrac14 Q^{-1/7},\\
 \operatorname{Lip}_{\mathfrak B}\mathcal K
 &\le C\big(L^{-1}+L^{-17}L^5+L^{-71}+L^{-37}+Q^{C_8}\varepsilon_*^{1/2}\big)
 \le\tfrac14 .
 \end{aligned}
\]
This yields the unique fixed point in the enlarged ball. In differentiating the inverse transform, $\lambda|k|$ controls the singular scalar and the zero atom of the derivative vanishes. The proof of Proposition \ref{st:z} now gives \eqref{st:Zbd}, \eqref{st:Zs0} and \eqref{st:Wlate}. Equivariance of the solution follows by uniqueness.

\emph{Comparison with zero exterior fields.}
Denote by a superscript $\circ$ the solution and maps with $V_0=\vartheta=0$ at the same $M,b_0$. Thus $f_b^\circ=0$. We have the same $t_0,s_0,\lambda,\nu,B,\hat B$, the same $\ell,\zeta_2$, and the same linear selection at all frequencies. Put
\[
 F_*=\ell+\zeta_2+z^\circ,\qquad
 v_I=\omega_e,\quad v_J=\mathsf w,\qquad I=[s_0,s_e].
\]
For $\mathcal J=I,J$ and $v>0$ on $\mathcal J$ write
\[
 [f]_{\mathcal J,v}
 =\int\sup_{s\in\mathcal J}
       \frac{(1+\lambda(s)|k|)e^{\rho(s)|k|}}{v(s)}
       |\hat f(s,k)|_{C^1(E)}\,d\mathfrak m(k).
\]
This uses one polynomial weight, sufficient for $1+|k|$ in \eqref{st:linn} because $\lambda\ge\lambda_f\ge c$. At $s_e$ the two estimates with the respective interval weights apply up to an absolute factor. By \eqref{nl:weight}, Remark \ref{nl:param} and Lemma \ref{nl:tame}(a),
\[
 [fg]_{\mathcal J,uv}\le [f]_{\mathcal J,u}[g]_{\mathcal J,v},\qquad
 [\mathcal D_n(f_1,\ldots,f_n)]_{\mathcal J,\prod_i v_i}
 \le Cn^2 8^n\prod_i[f_i]_{\mathcal J,v_i}.
\]
Indeed the weights are distributed at a common time before taking suprema on each input. By \eqref{st:masses}, \eqref{st:zmass} and \eqref{st:w1},
\begin{equation}\label{rs:masses}
 [f_b]_{\mathcal J,1}\le C\varepsilon_*^3,\qquad
 [F_*]_{\mathcal J,v_{\mathcal J}}\le Q^C,\qquad
 [f_b]_{\mathcal J,1}+[F_*]_{\mathcal J,1}=o(1).
\end{equation}
For the second bound use $\Lambda_1\le Q^C$ on $J$. For the last one use the smaller bound $\mathsf w\Lambda_1\le L^{130}$ there, giving $CL^{130}Q^{-1/7}$ for the $z^\circ$ contribution. On $I$ that contribution is at most $Q^C\omega_e$.

Evaluate the difference of the two sources at the same remainder $z^\circ$. Suppressing the arguments $t,x/\lambda$ in the potentials, we obtain from \eqref{st:N}, at nonzero output frequencies,
\begin{equation}\label{rs:diff}
\begin{aligned}
 \Delta N&=N(z^\circ)-N^\circ(z^\circ)\\
 &=\mathcal Q_d(f_b+F_*)-\mathcal Q_d(f_b)-\mathcal Q_d(F_*)-\hat B f_b F_*\\
 &\quad +F_*\int_0^1\nu^{-1}\partial_Y\Psi_0^\sharp(y+f_b+\theta F_*)\,d\theta
             +\nu^{-1}\Psi_1(y+f_b+F_*).
\end{aligned}
\end{equation}
Set $\widehat{\Delta N}(0)=0$ at the atom. In deriving \eqref{rs:diff} the constant and linear terms cancel in
$\mathcal D_d(f_b+F_*)-\mathcal D_d(f_b)-\mathcal D_d(F_*)+\mathcal D_d(0)$.
The shear gives $-\hat B f_b F_*$ and the full-kernel linear term is the same in both sources. In particular the possibly singular scalar cancels before taking norms. We may use $(\Delta N)^0=0$ in Lemma \ref{st:lin}.

Every surviving internal term in \eqref{rs:diff} contains both $f_b$ and $F_*$. Choosing one position for each costs at most $n(n-1)$ at degree $n$. Thus in $[\cdot]_{\mathcal J,v_{\mathcal J}}$ the mixed series is bounded by
\[
 C[f_b]_{\mathcal J,1}[F_*]_{\mathcal J,v_{\mathcal J}}
 \sum_{n\ge2}n^4 8^n
  \big([f_b]_{\mathcal J,1}+[F_*]_{\mathcal J,1}\big)^{n-2}
 \le Q^C\varepsilon_*^3 .
\]
The product with $\hat B$ satisfies the same bound since $|\hat B|\le Q^C$.

For a field $\Phi$ in the $x$ variable, holomorphic in $Y$ on the discs of Section \ref{nl:s:N4}, use
\[
 P(\Phi)=\int\sup_{s_0\le s\le0}(1+\lambda|k|)e^{\rho_0|k|}
                  \sup_{Y\in D_+\cup D_-}|\hat\Phi(s,k,Y)|\,dk .
\]
Let $\Phi_0=\nu^{-1}(\partial_Y\Psi_0^\sharp)(t,x/\lambda,Y)$ and
$\Phi_1=\nu^{-1}\Psi_1(t,x/\lambda,Y)$. Lemma \ref{st:ext}(b),(c) and \eqref{st:resc} give
\[
 P(\Phi_0)\le C\nu(t_0)^{-1}\int\psi_0(k)\,dk\le\varepsilon_*^2,\qquad
 P(\Phi_1)\le e^{-c_1L/2}.
\]
For the first estimate use $\lambda|k|\le2\Xi\le1$ on its support, $\lambda\ge16\rho_0$, and $\nu^{-1}\le Q^{A_1}$. Both fields are represented by densities vanishing at the integers. With $G_*=f_b+\theta F_*$, $0\le\theta\le1$, \eqref{nl:cau} gives the $C^1(E)$ bound
$C(q+1)(20/3)^q\sup_{D_+\cup D_-}|\hat\Phi|$ for the Taylor coefficient $\partial_Y^q\hat\Phi/q!$ at $y\in E$. Consequently
\[
 [\Phi(\cdot,y+G_*)]_{\mathcal J,1}
 \le CP(\Phi)\sum_{q\ge0}(q+1)(20/3)^q[G_*]_{\mathcal J,1}^q\le C'P(\Phi)
\]
uniformly in $\theta$, by \eqref{rs:masses}. The first exterior term in \eqref{rs:diff} therefore costs $Q^C\varepsilon_*^2$ after placing $v_{\mathcal J}$ on $F_*$. The second costs at most $Ce^{-c_1L/2}/\omega_e$, since $v_{\mathcal J}\ge\omega_e=Q^{C_6}L^{-78}e^{-c_0L}$. Using $c_0\le c_1/16$ we get
\[
 [\Delta N]_{I,\omega_e}+[\Delta N]_{J,\mathsf w}\le Q^C\varepsilon_*^2.
\]

To pass to the four controls of Lemma \ref{st:lin}, on $I$ we already have the required denominator. On $J$ use
$\mathsf w_2=\mathsf w^2+\varepsilon_*^{1/2}\mathsf w\ge\varepsilon_*^{1/2}\mathsf w$,
$\Lambda_i\ge1$ and $|\phi f|_2\le\sqrt2|f|_{C^0}$. The controls, extended by zero at the zero atom, can therefore be taken with
\[
 \int(1+|k|)a_I\,d\mathfrak m\le Q^C\varepsilon_*^2,\qquad
 \int(1+|k|)(a+a^0+a^1)\,d\mathfrak m\le Q^C\varepsilon_*^{3/2}.
\]
By the common linear selection, \eqref{st:linn} and the contraction factor $1/4$,
\[
 \|z-z^\circ\|\le\tfrac43\|\mathcal K(z^\circ)-\mathcal K^\circ(z^\circ)\|
       \le Q^C\varepsilon_*^{3/2}.
\]
The norm on the left bounds the uniform norm up to $Q^C$ by \eqref{st:zmass}. Since $Z-Z^\circ=f_b+z-z^\circ$, the same estimate follows for $|Z-Z^\circ|_{C^0}$. Both graphs have the same horizontal argument $\lambda(t)X$. If their difference there is at most $\delta$ in supremum norm, the indicators in \eqref{st:W} differ on a set of labels of length at most $4(32/31)\delta$ by monotonicity on the two bands. Hence
\begin{equation}\label{rs:late}
 \sup_{t_0\le t\le T}\|W(t)-W^\circ(t)\|_\infty\le Q^C\varepsilon_*^{3/2}.
\end{equation}

\emph{Early times and the join.}
Use \eqref{st:Wearly} with the same even cutoff $\chi_1(Y)$. We detail why Lemma \ref{st:early} applies. At the join, \eqref{st:Zs0} and $\lambda(t_0)=Q^{A_1}$ give the comparison of the terminal graphs in $C_b^m$ with error $Q^{C_m}\omega_e$. The proof of \eqref{st:ut0} compares inverse labels separately on each closed band, using one extra derivative of the slow graph and flatness at the edges. The Picard iteration after the linear change of variables in Lemma \ref{st:early} is on real functions and gradients with the specified bounds and Lipschitz constants. Its contraction uses only the $L^1$ kernel bound at fixed $d$ and the spatial derivative bounds of the cutoff exterior field. The propagation of higher derivatives there uses approximation of the same kernels in $L^1$. Central reflection takes the transport equation to that for the reflected data since $J\nabla G_d$ is odd. Uniqueness gives equivariance.

The vertical displacement is at most $CQ^{-1000}+T\varepsilon_*<1/100$ by Lemma \ref{st:t}(ii) and the uniform band integral of $|\nabla G_d|$. As in Lemma \ref{st:early}, this improves the provisional support bound $|Y|\le5/4$ to $|Y|\le1.15$ and retains the plateau on $|Y|\le .85$. For $u=W-W_b$, \eqref{st:ueq} has the same source $-(\nu K_du+\chi_1V_1)\cdot\nabla W_b$. The commutators in \eqref{st:comm} use the weight bounds $1\le p_1\pi\le l^2$ and the uniform band integral with derivatives on the scalar. The source uses $m+1$ derivatives of $W_b$ and the bounds of Lemma \ref{st:ext}(c) away from the inner band. Thus the same continuation estimate gives
$\|W-W_b\|_{C_b^m}\le e^{-c_0L/2}$ in space throughout $[0,t_0]$, first for $m=2$ and then for every fixed $m$ at sufficiently large scales. Since $W_b^\circ=b$, Lemma \ref{st:slow}(ii) yields
\[
 \sup_{0\le t\le t_0}\|W(t)-W^\circ(t)\|_\infty
 \le 2e^{-c_0L/2}+\varepsilon_*^2 .
\]
The spatial derivatives agree at $t_0$ by equality of the traces, and the time derivatives agree by \eqref{st:Wearly} and \eqref{st:Wlate} because $\chi_1=1$ on the transition bands.

\emph{Velocity and initial profile.}
The joined profile has $|\nabla W|\le C\le Q$. The residual in (S1) is $(V_0-V_0^\sharp)\cdot\nabla W$ on the transition and zero elsewhere, giving the same bound by Lemma \ref{st:ext}(a). The proof of Lemma \ref{st:vel}(i) uses only the margins in \eqref{rs:center}. In particular
\[
 |\partial^\beta (J\nabla G_d)(z)|\le C_\beta|z|^{-1-\alpha-|\beta|}.
\]
The undifferentiated velocity kernel is uniformly integrable over vertical bands of bounded width since $\alpha<1$ locally and $\alpha>0$ at horizontal infinity. Also $K_db=(U_d(Y),0)$ on $|Y|\le1/2$. By \eqref{st:Zbd}, Lemma \ref{st:vel}(i) and $ds=\nu\,dt$, the integral in (S2) is bounded by
$C(Q^{-1000}+Q^2\varepsilon_*^2+r_0/h)\le L^{-37}$.

Both $W-b$ and $W-W^\circ$ vanish off $.85\le|Y|\le1.15$. On $|Y|\le1/2$ all kernel derivatives in the convolutions with these differences are evaluated at vertical distance at least $.35$. Their band integrals are bounded by $C_\beta$. The derivatives of $K_db$ there are also uniformly bounded, by transferring derivatives to $b$. This proves the asserted spatial bounds. The profile $W^\circ$ is centrally even on both time intervals by equivariance. Thus $K_dW^\circ(t,0)=0$, and \eqref{rs:late} with the early estimate gives
\[
 \sup_t |K_dW(t,0)|\le C\|W-W^\circ\|_\infty
       \le Q^C\varepsilon_*^{3/2}\le\varepsilon_*^{5/4}
\]
by \eqref{st:eps}. This proves \eqref{rs:center}.

Take $q^0$ from \eqref{st:q0}. Its horizontal cutoff is one up to $.6R_b$ and vanishes past $.9R_b$ in strip coordinates, and the averaging radius is $e^{-4M_a}$. As $\varepsilon_*+e^{-4M_a}<.1$, these margins and \eqref{rs:center} give the stated support and plateau also after the translation in \eqref{rs:sample}. In the comparison region the cutoff is one throughout the averaging disk, so the error is at most $e^{-4M_a}\|\nabla W\|_\infty\le e^{-2M_a}$. For the derivative bounds before averaging use $W_b(0)=b$ and the early estimates. At fixed scales all orders are bounded by differentiating the mollifier instead. This is the same assignment for all orders as in (S3) of Proposition \ref{st:S}. The cutoff and mollifier are even, hence $q^0$ has the claimed equivariance.

\emph{The matrix at the moving point.}
The gap just proved gives continuity of $A=D(K_dW)(t,0)$ and $A^\sharp$ in time. They are trace free because $K_dW$ is divergence free. By the bound on $D^2(K_dW)$, $|A^\sharp-A|\le C\varepsilon_*$. Integration of $D(K_dW)$ on the segment from zero to $\mathbf a(t)$ gives \eqref{rs:remainder}.

For $s\le s_e$ the difference of $A$ from the reference shear matrix in (S4) is $O(\varepsilon_*^2+d^{-1-\alpha})$ by the estimates on $W-b$ and Lemma \ref{nl:U}(b). For $s\in J$, the expansion in Lemma \ref{st:vel}(ii) follows for any admissible graph by integrating in its vertical displacement and Taylor expanding the separated kernel. The positive coefficient $\beta_1(\lambda,d)$ in the $21$ entry uses only the symmetry of $e_+$ and the sign of $\xi$ from Lemma \ref{fr:smooth}. Indeed the linear contribution of $rZ_1$ is
\[
 2\lambda^2 r\operatorname{Re}\int_E p\,G_{\lambda,d} e_+\,dy
  =\frac{4\lambda^2r}{|f_+|_{C^0}}\int_{E_+}G_{\lambda,d}\phi\xi\,dy
  =\beta_1(\lambda,d)r,\qquad c\le\beta_1(\lambda,d)\le C .
\]
The remaining graph enters in uniform norm. Thus \eqref{st:Zbd} gives
\[
 \left|A-\begin{pmatrix}0&\beta_0\\0&0\end{pmatrix}\right|
       \le C(r+\varepsilon_*^2+d^{-1-\alpha}),\qquad
 |A_{21}-\beta_1(\lambda,d)r|\le C(L^{-75}r+\varepsilon_*^2+r^2).
\]
Since $\varepsilon_*+d^{-1-\alpha}=o(L^{-400})$ and is $O_n(Q^{-n})$ for every fixed $n$, these estimates give the claimed bounds also for $A^\sharp$, with the original additive $L^{-400}$ in \eqref{ou:S4}.

For fixed $z=(X,Y)$ with $|X|,|Y|\le1/2$ and $s\in J$, we have
\[
 \partial_s D(K_dW)(s,z)=
     \int_{\mathbb R^2}D(J\nabla G_d)(z-z')\,\partial_sW(s,z')\,dz'.
\]
Indeed \eqref{st:Wlate} gives, on $.85\le|Y'|\le1.15$,
\[
 |\partial_sW(s,X',Y')|
 \le C\big((1+|X'|)\|\lambda\partial_x Z\|_\infty
                        +\|Z\|_\infty+\varepsilon_*\big).
\]
Here $\nu^{-1}\le2$, $|2\chi/\nu|+|\hat B|\le C$, $|\partial_XW|\le C\|\lambda\partial_xZ\|_\infty$, and $|(K_dW)_2|\le C\|Z\|_\infty$ by Lemma \ref{st:vel}. Off this band $\partial_sW=0$. The gap and integrability of $(1+|X'|)|z-z'|^{-2-\alpha}$ on the band justify differentiation and give the bound $CL^{-78}$ by \eqref{st:Zbd}. This proves the derivative bound for $A$. The spatial derivative of the matrix field is uniformly bounded. Consequently $A^\sharp$ is Lipschitz in $s$ on $J$ with
\[
 |\partial_s A^\sharp|\le C L^{-78}+C\nu^{-1}\operatorname{Lip}_t(\mathbf a)
                        \le C' L^{-78}\quad\text{a.e.}
\]
The constants in the late estimates depend only on $\alpha$ and the fixed profile and cutoff.

\emph{Continuous dependence.}
We give the details of the passage to the enlarged real spaces in Section \ref{st:s:cont}. Take a convergent sequence of data at fixed scales. By Step 1 there, $t_0^n,s_0^n$ converge, as do the coefficient paths and the inverse times after constant left extension. The truncated polynomial coefficients have common bounded frequency support. The estimate for differences of $\hat\Psi_1$ uses the $L^1$ difference of the inputs, and gives, after rescaling, a common integrable majorant of the form $C_L|k|^{\alpha-1}e^{-c|k|}$ on the late interval. These are estimates of Lebesgue densities.

In Step 2 use the real subspace of $\mathcal B$ with conjugate-paired coefficients and zero initial value. All coordinates $U_nf=w_b^n\hat f$ identify the slow spaces with this same subspace since the weights are even in $k$. At each fixed frequency the integration operators converge on continuous paths and \eqref{st:duh} bounds their norms uniformly. For a fixed degree the product of the input weights dominates the output weight. For the internal term one retains the polynomial factors and uses $1+\lambda^n|k|\le l^2(1+\bar\lambda^n|k|)$ in Lemma \ref{nl:tame}(a). Thus dominated convergence on frequency tuples and Lemma \ref{nl:push} give convergence at each degree. The tails are uniform on the half ball by $8l^2\varepsilon_*^3\le1/8$, so \eqref{st:gconv} and the common contraction give convergence of $f_b^n$ in the integral of the time supremum of the $C^1(E)$ coefficient norm.

For the remainders use the primed norm of Step 3, namely $\int\sup_s|\hat z|_{C^1(E)}\,d\mathfrak m$ with constant extension to $[-Q^2,0]$. The varying spaces differ only in the interval of constancy and have uniform embedding bounds at fixed scales. The special mode converges by Lemma \ref{ev:cont}(ii) at $k=1$, and the tail by the summable majorant in Lemma \ref{st:wave}(ii). For inputs converging in the primed norm in the respective balls, Step 3(b) gives, at every fixed $K>0$,
\[
 \begin{gathered}
 \int_{|k|\le K} R_n(k)\,d\mathfrak m\longrightarrow0,\qquad R_n(0)=0,\\
 R_n(k)=\sup_s\big(|N^{\prime,n}-N'|_{C^1}
                  +\min(1,|k|)|N^{0,n}-N^0|\big)\qquad(k\ne0).
 \end{gathered}
\]
In detail, replace the moving graphs first using Proposition \ref{nl:N2}(b) at zero background with the difference in a free slot. Each input has integrated $\ell_1$ mass at most $1/128$ for sufficiently large $l$. The limiting graph at the moving scale costs at most $2/128$ since $\lambda^n/\lambda\to1$ uniformly. Thus the combined mass is below $1/32$. With fixed graphs, dominated convergence applies to the multilinear terms and the Taylor series by the preceding majorants. For the linear discrepancy use \eqref{nl:N5lin} with the factor $\min(1,|k|)$ on the scalar part.

Every subsequence has a further subsequence with $R_n(k)\to0$ almost everywhere. The exceptional frequencies in Lemma \ref{ev:cont}(i) and their negatives form a finite set containing no integer, hence a null set for $\mathfrak m$. At each remaining nonzero frequency with convergence of the sources the endpoint branch is eventually fixed. Lemma \ref{ev:cont}(ii) and conjugation give convergence of the selected coefficients uniformly in time in $C^1(E)$. On $|k|\le K$ the difference is bounded by $C(L,K)(2\mathsf M+R_n)$ by Lemma \ref{st:lin}, where $\mathsf M$ is the integrable limit source size of Step 3(c). Taking the positive part after subtracting $C(L,K)R_n$ allows dominated convergence. The tail is bounded by $C(L)e^{-\rho_0K/2}$ from the ball bound. This proves convergence of the images in the primed norm, hence of the fixed points by Lemma \ref{st:abstract}.

The graphs now converge uniformly at a common horizontal argument. Replacing $\lambda^n(t)X$ by $\lambda(t)X$ costs $o(1)$ on bounded $X$-sets, so the indicator estimate used in \eqref{rs:late} gives locally uniform convergence of the late profiles. At the respective joins the arguments agree for every $X$ since $\lambda^n(t_0^n)=Q^{A_1}=\lambda(t_0)$. This gives global uniform convergence of the joining values. On the common early interval the weighted comparison in Step 5 of Section \ref{st:s:cont} applies directly. Indeed for $P(z)=1+X^2+Y^2$, $z=(X,Y)$ and $|y|_\infty\le d$ one has $P(z-y)\le(2+4d^2)P(z)$, and the exterior fields converge in the weighted supremum norm by the cutoff and the vertical separation. Backward Gronwall along characteristics gives convergence on compact sets. Between joins the time derivatives are uniformly bounded on each compact set and $|t_0^n-t_0|\to0$. This proves locally uniform convergence of $W$ on the full time interval.

Finally $J\nabla G_d$ is integrable and compactly supported at fixed scales. The same local convergence follows for $K_dW$, and for all its spatial derivatives on $|Y|\le1/2$ by the gap for differences of profiles. This gives continuity of $A$ and, by the spatial Lipschitz bound, of $A^\sharp$ jointly with the offset. In \eqref{st:q0} the cutoff has fixed compact support and every derivative can be placed on the fixed mollifier. This gives (S5) for $q^0$ and also for the translated $q^0_{\mathbf a}$ by uniform convergence of the offsets.
\end{proof}

\section{The first strip on the plane}\label{se:sec}

We use the nonlinear wave of Proposition \ref{nl:N6} on the entire horizontal line. We cut off its initial profile and contract the later strips by a common factor $\sigma$. A related choice of scales occurs in the insertion argument of \cite{Wang} at the SQG endpoint. Here the velocity kernel is locally integrable and absolutely integrable at infinity on every horizontal strip of finite width. These two properties give a direct comparison in coordinates centered at a material point.

Take the front and frequencies of Lemma \ref{co:hyp}. Set
\[
 \gamma=\tfrac1{16},\quad \tau=\min\{\tfrac12,1/(4C_\lambda)\},\quad
 \delta_1=a_1=H_1=1,\quad r_1=\gamma,\quad L=L_1,\quad T=L^{40},\quad s=t-T.
\]
Use \eqref{ou:par1} with $\mu=L^{-40}$ and abbreviate $\lambda_f(\mu)$ to $\lambda$ in this section. Thus
\begin{equation}\label{se:r}
 h=\lambda\mu,\qquad r(s)=L^{-78}e^{hs},\qquad
 e^{-C_\lambda}L^{-78}\le r(s)\le L^{-78}\qquad(-T\le s\le0).
\end{equation}
Fix an even $\chi\in C_c^\infty(\mathbb R)$, with $0\le\chi\le1$, equal to one on $[-1,1]$ and zero off $[-2,2]$. Let $\psi$ be the radial cutoff in \eqref{ou:Mo}.

\begin{proposition}\label{se:seed}
For all sufficiently large $L_1$ there is a smooth, centrally even profile $W_1$ on $[0,T]\times\mathbb R^2$, periodic in $X$ with period $2\pi/\lambda$, with
\[
 0\le W_1\le1,\qquad W_1=1\text{ for }|Y|\le .85,\qquad
 W_1=0\text{ for }|Y|\ge1.15.
\]
Writing $v_1=KW_1$ and $A_1(t)=Dv_1(t,0)$, we have
\begin{equation}\label{se:wave}
 \partial_tW_1+v_1\cdot\nabla W_1=0,\qquad
 \int_0^T\|(v_1)_2(t)\|_\infty\,dt\le\gamma/8 .
\end{equation}
The matrix $A_1$ is trace free, satisfies \eqref{ou:S4} throughout $[-T,0]$ in the variable $s$ and has $|\partial_s A_1|\le C_A L^{-78}$ there. The constants $c_A,C_A$ can be chosen in common with Proposition \ref{rs:strip} before the stretching constants in Lemma \ref{ou:stretch}.

For all sufficiently large $R_0$ depending on $L_1$, put
\begin{equation}\label{se:init}
 q_1^0(X,Y)=\chi(X/R_0)\,W_1(0,X,Y).
\end{equation}
Let $q_1$ be transported from $q_1^0$ by a smooth incompressible flow in relative coordinates on $[0,T]$ with velocity
\begin{equation}\label{se:v}
 v=\mathcal C q_1+w+V,\qquad w(t,0)=V(t,0)=0 .
\end{equation}
Suppose $V$ is divergence free, differentiable at zero and
\begin{equation}\label{se:small}
 \|w(t)\|_\infty\le\omega,\qquad |V(t,z)|\le\eta |z|,\qquad
 \operatorname{Lip}_t DV(\cdot,0)\le1 .
\end{equation}
For $\omega,\eta\ge0$ sufficiently small depending on $L_1,R_0$, we have $q_1(t,z)=1$ on $|z|\le3\gamma$ for all $t$. The trace free matrix
\begin{equation}\label{se:obs}
 M_1^o(t)=DV(t,0)+\int_{\mathbb R^2}Dk(-y)\psi(y/r_1)\bigl(q_1(t,y)-1\bigr)\,dy
\end{equation}
equals $DV(t,0)+D(Kq_1)(t,0)$ and satisfies
\begin{equation}\label{se:rec}
 \|M_1^o-A_1\|_\infty\le\rho_1=\tfrac12e^{-L^{1/10}},\qquad
 \operatorname{Lip}_{[0,T]}(M_1^o-A_1)\le\Lambda_1=L .
\end{equation}
All these choices are uniform over flows satisfying the stated bounds. No symmetry of $w$ or $V$ is required.
\end{proposition}

\begin{proof}
\emph{The reference profile.}
For $B>0$,
\begin{equation}\label{se:slab}
 \sup_{z\in\mathbb R^2}\int_{|y_2|\le B}|z-y|^{-1-\alpha}\,dy
 \le C B^{1-\alpha}.
\end{equation}
Indeed, horizontal integration gives a constant times $|z_2-y_2|^{-\alpha}$ away from the null line $z_2=y_2$, since $\alpha>0$. The integral of this function on a vertical interval of length $2B$ is largest on the centered interval and finite since $\alpha<1$.

Take $e_+=f_+/|f_+|_{C^0(E)}$ with the sign of \eqref{fr:xieta}, as in Section \ref{st:s:wave}. We recall why Proposition \ref{nl:N6} applies. Under \eqref{ev:graphf}, Lemmas \ref{fr:spec}(i), \ref{fr:smooth} and \ref{fr:lambda} give a simple growing eigenvalue $h$ and the smooth normalized mode satisfying \eqref{nl:Se}. Simplicity in the weighted space implies simplicity among continuous functions, since the weight is positive on each band interior. For integers $|k|\ge2$ we have $\lambda |k|\ge3\kappa_0/2$, so Lemma \ref{fr:res}(ii) applies with $\delta=\min(1,\kappa_0/2)$. At $|k|=1$ use part (iii) for orders $n\ge2$. The norm factor in \eqref{ev:graphf} cancels and negative frequencies follow by conjugation.

Write $r=r(t-T)$ and set
\[
 Z(t,x,y)=\sum_{n\ge1}r^n Z_n(x,y),\qquad
 Z_1(x,y)=-\bigl(e_+(y)e^{ix}+\overline{e_+(y)}e^{-ix}\bigr),
\]
using the coefficients of Proposition \ref{nl:N6}. The graph is real, odd under simultaneous reflection of $x,y$, and $|Z|_{(1,1),0}\le1/32$. For every pair of nonnegative integers $m,j$,
\begin{equation}\label{se:Z}
 \begin{aligned}
 \|Z-r Z_1\|_{C^m_{x,y}}
   &\le C_m(r^2+\mu^{-2}r^3)\le C_m L^{-76}r,\\
 \|\partial_t^j Z\|_{C^m_{x,y}}&\le C_{m,j}h^j r .
 \end{aligned}
\end{equation}
In fact $4r\le c_*\mu$ for large $L$ independently of $m,j$. Use \eqref{nl:N6c} at $r$ and $2r$ with horizontal and vertical orders at least $\max(m,1)$, using $\lambda\ge c_\lambda$. The factor $n^j$ produced by differentiating in time is bounded by $C_j2^n$. Lemma \ref{nl:res} bounds the derivatives of the first mode. This gives absolute convergence with all these derivatives up to both time endpoints.

Define
\[
 W_1(t,X,Y)=\int_E p(y')1_{\{Y<y'+Z(t,\lambda X,y')\}}\,dy'.
\]
As in \eqref{st:W}, the maps $y\mapsto y+Z(t,\lambda X,y)$ have derivative at least $31/32$ and disjoint images of the two bands. On each image $W_1$ is $b$ composed with the inverse map. The derivatives of positive order of $b$ vanish at the endpoints, so these formulas join smoothly to the constant regions. This proves the stated support, plateau, parity and periodicity. Each fixed derivative of $W_1$ is uniformly bounded, and \eqref{se:Z} gives
\begin{equation}\label{se:W}
 \|W_1(t)-b\|_\infty\le Cr,\qquad
 \|\partial_t W_1(t)\|_\infty\le Chr .
\end{equation}
For the first inequality the indicators for $Z$ and zero can differ only for $|Y-y'|\le\|Z\|_\infty$. For the second, differentiate the inverse map. By \eqref{se:slab}, $KW_1$ is absolutely convergent and its derivatives are bounded by transferring derivatives to the profile. It is odd, hence $\mathcal C W_1=v_1$.

\emph{The equation and the velocity gradient.}
Evaluate $G_d*W_1$ for $8\le d<\infty$ on $x=\lambda X$, $Y=y+Z(t,x,y)$. As in the proof of Lemma \ref{st:level}, Fubini's theorem gives
\[
 (G_d*W_1)(t,X,Y)=
 \int_{\mathbb R}du\int_E p(y')\int_{Y-y'-Z(t,x-\lambda u,y')}^\infty
      G_d(u,v')\,dv'\,dy'=\mathcal D_d(Z)(x,y).
\]
Differentiating along the graph yields
\[
 \lambda\partial_x\mathcal D_d(Z)
   =(K_dW_1)_2-\lambda\partial_xZ\,(K_dW_1)_1 .
\]
By Proposition \ref{nl:N5}(d) the left hand side tends to $\lambda\partial_x\mathcal D(Z)=\partial_tZ$ by Proposition \ref{nl:N6}(c). The right hand side converges by \eqref{se:slab} and $|\nabla G_d(z)|\le C|z|^{-1-\alpha}$. This passage uses only the differentiated potential, so the constant in \eqref{nl:Dreg} drops out. Differentiating $W_1(t,X,y+Z(t,\lambda X,y))=b(y)$ now proves the transport equation on both bands. It holds in the remaining regions by constancy.

By oddness in the horizontal variable, $(Kb)_2=0$ everywhere. For $u\ne0$ integrate $-\partial_Y G(u,Y-y')b(y')$ by parts in $y'$.
Using $b'=-p$ and $\int p=0$ gives
\[
 (Kb)_1(Y)=\int_{\mathbb R}du\int_E p(y')
       \bigl(G(u,Y-y')-G(u,0)\bigr)\,dy'=U(Y).
\]
The velocity integral converges absolutely by \eqref{se:slab} and the
subtracted integral by Lemma~\ref{nl:U}(a). Thus \eqref{se:slab} and \eqref{se:W} imply
\[
 \|(v_1)_2(t)\|_\infty\le Cr,\qquad
 \int_0^T\|(v_1)_2(t)\|_\infty\,dt\le CTL^{-78}=CL^{-38},
\]
which gives \eqref{se:wave} for $L$ large. Incompressibility gives $\operatorname{tr}A_1=0$. With $\beta_0=U'(0)>0$ from \eqref{nl:Uform}, we claim
\begin{equation}\label{se:A}
 \begin{aligned}
 A_1&=\begin{pmatrix}0&\beta_0\\0&0\end{pmatrix}+O(r),\qquad
 |\dot A_1|\le Chr,\\
 (A_1)_{21}&=\beta_1(\lambda,\infty)r+O(L^{-76}r),\qquad
 \beta_1(\lambda,\infty)=\frac{4\lambda^2}{|f_+|_{C^0(E)}}
                 \int_{E_+}G_\lambda(y)\varphi(y)\xi(y)\,dy .
 \end{aligned}
\end{equation}
Indeed $W_1-b$ vanishes off $.85\le |Y|\le1.15$, where $Dk$ and $D^2k$ are integrable. Thus the first line follows by differentiating under the integral and using \eqref{se:W}. Changing the upper endpoints of the vertical integrals by $Z$ gives
\[
 D(K(W_1-b))(t,0)
 =\int_{\mathbb R}du\int_E p(y')Dk(u,-y')Z(t,-\lambda u,y')\,dy'
       +O(\|Z\|_\infty^2).
\]
The remainder follows by integrating the bound $C(1+|u|)^{-3-\alpha}$ for $D^2k$ along the displaced endpoints. Substitute \eqref{se:Z}. For $Z_1$ the entry $(2,1)$ is the limit of the coefficient in Lemma \ref{st:vel}(ii), by domination on the bands and Lemma \ref{nl:Gk}(c). This proves the formula and gives $0<c\le\beta_1(\lambda,\infty)\le C$ uniformly in $L$. In particular \eqref{se:A} gives \eqref{ou:S4} and the required derivative estimate on the entire interval. Decrease the common $c_A$ and increase $C_A$ if needed before applying Lemma \ref{ou:stretch}(b).

\emph{The compact initial profile.}
The function in \eqref{se:init} is smooth, even, between zero and one, and supported in $|X|\le2R_0$, $|Y|\le1.15$. For $R_0\ge2$ its derivatives of each fixed order are bounded uniformly and $\|q_1^0\|_{H^m}\le C_m\sqrt{R_0}$ for each integer $m\ge0$. Only the initial profile is cut off.

For the comparison assume first $\omega\le1$, $\eta R_0\le1$. Denote by $C_T$ constants which may depend on the fixed $L_1$ and preceding choices, uniformly in $R_0,\omega,\eta$ and the flow. Write $\Phi(u;t,z)$ for the trajectory of $v$ taking the value $z$ at time $t$. Put
\[
 B(t)=2+\sup_{0\le u\le t,\ y\in\operatorname{supp}q_1^0}
               |\Phi(u;0,y)-y| .
\]
The supremum is finite and continuous by compactness. At time $u$ the support of $q_1$ lies in $|z_2|\le B(u)$, $|z|\le2R_0+B(u)$. By \eqref{se:slab} and $0\le q_1\le1$ we have $\|Kq_1(u)\|_\infty\le C B(u)^{1-\alpha}$. Consequently
\[
 B(t)\le2+\int_0^t\bigl(2C B(u)^{1-\alpha}+\omega+
              \eta(2R_0+B(u))\bigr)\,du\le C_T
\]
by Gronwall's inequality. In particular $|v(t,z)|\le C_T+\eta |z|$, and
\begin{equation}\label{se:flow}
 1+|\Phi(u;t,z)|\le C_T(1+|z|)\qquad(0\le u\le t\le T).
\end{equation}
The difference $e=q_1-W_1$ is supported in the fixed horizontal strip $|z_2|\le C_T$.

\emph{Comparison in a weighted supremum norm.}
For scalar or vector valued $f$ put $\|f\|_*=\sup_z |f(z)|/(1+|z|)$. For bounded $f$ supported in $|y_2|\le B$,
\begin{equation}\label{se:weighted}
 \|\mathcal C f\|_*\le C B^{1-\alpha}\|f\|_* .
\end{equation}
Indeed on $|y|\le2(1+|z|)$ we have $|f(y)|\le3(1+|z|)\|f\|_*$, and \eqref{se:slab} applies separately to the two kernels in $\mathcal C$. In the complement
\[
 |k(z-y)-k(-y)|\,(1+|y|)\le C|z|\,|y|^{-1-\alpha},
\]
so \eqref{se:slab} applies again. Subtracting the value at the material point is essential for this last estimate.

Write $E(t)=\|e(t)\|_*$ and $\epsilon=R_0^{-1}+\omega+\eta$. The initial error is supported in $|X|\ge R_0$, so $E(0)\le R_0^{-1}$. By \eqref{se:v} and \eqref{se:weighted},
\[
 \|v(t)-v_1(t)\|_*\le C_T E(t)+\omega+\eta .
\]
The transport equation gives $(\partial_t+v\cdot\nabla)e=-(v-v_1)\cdot\nabla W_1$. Integrate on the trajectory in \eqref{se:flow}, divide by $1+|z|$ and use the uniform gradient bound of $W_1$. Taking the supremum yields
\[
 E(t)\le C_T\left(\epsilon+\int_0^t E(u)\,du\right).
\]
Here $E$ is continuous by restricting the supremum to compact disks and using $|e|\le1$ on their complements. Gronwall's inequality proves
\begin{equation}\label{se:error}
 \sup_{0\le t\le T}\bigl(E(t)+\|v(t)-v_1(t)\|_*\bigr)\le C_T\epsilon .
\end{equation}
The estimate is independent of derivatives of $w$ and of the transported profiles.

\emph{The plateau and the observation.}
Every inverse trajectory with $|z|\le3\gamma$ stays in $|\Phi(u;t,z)|\le C_T$ by \eqref{se:flow}. By \eqref{se:wave} and \eqref{se:error}, its total vertical displacement is bounded by
\[
 \int_0^T\|(v_1)_2(u)\|_\infty\,du+C_T\epsilon\le\gamma/4
\]
once $\epsilon$ is sufficiently small. Take $R_0>C_T$ as well. Its initial horizontal coordinate then lies inside the cutoff plateau, and its initial vertical coordinate has absolute value at most $3\gamma+\gamma/4<.85$. Transport proves $q_1(t,z)=1$ there.

In \eqref{se:obs} the cutoff can now be removed. Since $\mathcal C$ kills constants, differentiation at zero gives $M_1^o=DV(t,0)+D(Kq_1)(t,0)$, with trace zero.
Indeed $a^{-1}V(t,a\,\cdot)$ is divergence free and converges locally
uniformly to $DV(t,0)\,\cdot$ as $a\downarrow0$, so this linear field
also has zero divergence. Both $q_1$ and $W_1$ equal one on the same disk. Using \eqref{se:error} and \eqref{se:slab} on the support of their difference gives
\begin{equation}\label{se:grad}
 |M_1^o(t)-A_1(t)|\le
 C\eta+C E(t)\int_{\substack{|y|\ge3\gamma\\ |y_2|\le C_T}}
     |y|^{-2-\alpha}(1+|y|)\,dy\le C_T\epsilon .
\end{equation}

For the time derivative we need a bound independent of $T$. By homogeneity in \eqref{pl:eq},
$\|k(y-\cdot)-k(-\cdot)\|_1\le C|y|^{1-\alpha}$.
Indeed for $|y|=1$ the two terms are locally integrable and their difference is $O(|z|^{-2-\alpha})$ at infinity, uniformly in the direction of $y$. Hence by \eqref{se:small}, on $|y|\ge3\gamma$ we have
\[
 |v(t,y)|\le C|y|^{1-\alpha}+1+\eta |y|\le C_\gamma |y| .
\]
Use $\partial_t(q_1-1)=-\operatorname{div}(v(q_1-1))$ in the integral for $D(Kq_1)(t,0)$ and integrate by parts. This gives
\[
 \operatorname{Lip}_{[0,T]} D(Kq_1)(\cdot,0)
 \le C\sup_t\int_{|y|\ge3\gamma}
       |y|^{-3-\alpha}|v(t,y)|\,|q_1(t,y)-1|\,dy
 \le C_\gamma\int_{3\gamma}^{\infty}u^{-1-\alpha}\,du .
\]
Indeed, one can integrate first between any two times with a smooth outer cutoff at radius $A$. The derivative of this cutoff costs $O_\gamma(A^{-\alpha})$ per unit time and the inner cutoff contributes zero. Sending $A$ to infinity justifies the bound.

Together with \eqref{se:small} and \eqref{se:A} this gives the second inequality of \eqref{se:rec} for large $L_1$, independently of $R_0,\omega,\eta$. Fix such an $L_1$, then take $R_0$ sufficiently large and finally $\omega,\eta$ sufficiently small, including $\eta R_0\le1$. This meets the conditions for the plateau and makes \eqref{se:grad} at most $\rho_1$. In particular the projection \eqref{ou:Pi} fixes the observed error.
\end{proof}

For use below, suppose that $w=\mathcal C P$, where $P$ is transported by the same flow and initially has magnitude at most $C\sigma^\alpha$ and support of area at most $C\sigma^2$. Incompressibility preserves these bounds. Integrating $|k|$ on a disk of radius $\sigma$ and using $|k|\le C\sigma^{-1-\alpha}$ outside gives
\[
 \|w(t)\|_\infty\le C\bigl(\sigma^{1-\alpha}\|P(t)\|_\infty+
              \sigma^{-1-\alpha}\|P(t)\|_1\bigr)\le C\sigma .
\]
Thus $\sigma$ can be chosen after $R_0$. The fixed choice \eqref{se:init} is common to the entire family of trial flows.

\section{A family of compactly supported initial data}\label{pl:cores}

We isolate the contradiction that will be used for all insertions. The
external field below may depend on the entire trial. In applications it
contains the velocity of the background and every correction made to the
datum.
We use an analytic bound on a disk and a growth bound on the full plane.

\begin{theorem}\label{pl:core}
Fix $0<\alpha<1$ and a constant $C_\alpha\ge1$. There are $T>0$, $R_0>2$,
$0<\eta\le1$, a nonempty compact convex metrizable subset $\mathcal X$
of a locally convex space and a continuous map
$x\mapsto F^0_x\in\mathcal S(\mathbb R^2)$, with
\[
 \operatorname{supp}F^0_x\subset B_{3R_0},\quad
 0\le F^0_x\le2,\quad F^0_x(0)\ge1,\quad
 F^0_x(z)<F^0_x(0)\ (z\ne0),\quad D^m F^0_x(0)=0\ (m\ge1),
\]
having the following property. There cannot exist, for all $x\in\mathcal X$,
smooth divergence free fields $v,V$ on $[0,T]\times\mathbb R^2$ such that
$v$ has a complete flow $\Phi_t$ from time zero,
\begin{equation}\label{pl:flow}
 F(t)=F^0_x\circ\Phi_t^{-1},\qquad v=\mathcal C F+V ,
\end{equation}
and
\begin{equation}\label{pl:bounds}
 \begin{gathered}
 |V(t,z)|\le\eta |z|\quad(z\in\mathbb R^2),\qquad
 \operatorname{Lip}_t DV(\cdot,0)\le\eta ,\\
 |D^n V(t,z)|\le C_\alpha^{n+1}n!\,\eta
                   \qquad (|z|\le2,\ n\ge1),
 \end{gathered}
\end{equation}
with $v,V,\Phi_t,\Phi_t^{-1}$ depending continuously on $x$, uniformly on
compact sets in time and space together with all spatial derivatives.
There is also a choice of the family with all $F^0_x$ even for which the
same impossibility holds for odd $v,V$.
\end{theorem}

\begin{proof}
\emph{Scales.}
Use the definitions \eqref{ou:seq}--\eqref{ou:par2}, the classes
$\mathfrak M_j$ of Definition~\ref{ou:class}, and the order of choices
from Section~\ref{ou:sec}, with the following specifications. Use the
common $\beta_0,c_A,C_A,c_\lambda,C_\lambda$ of
Propositions~\ref{rs:strip} and~\ref{se:seed} and take $\gamma,\tau$ as
in Section~\ref{se:sec}. Fix $c_H,C_H$ by Lemma~\ref{ou:stretch} and put
\[
 c_a=\tfrac12\alpha c_H,\quad C_a=2\alpha C_H,\quad
 c_1=c_a/2,\quad c_0=c_1/16,\quad C_W=2,\quad C_M=8 .
\]
Take $C_V$ sufficiently large for Proposition~\ref{rc:step}, depending
only on the kernel, $\gamma$ and the given $C_\alpha$. The choices
of $c_0,C_W$ work for every such $C_V$ by Proposition~\ref{rs:strip}
and Remark~\ref{ou:quant}. We take $L_1$ large enough for the preceding
results, the fixed comparisons in \eqref{ou:scales} and
Proposition~\ref{rc:step}. Set $T=L_1^{40}$ and use $q_1^0,A_1$ from
Proposition~\ref{se:seed}, with $R_0$ fixed sufficiently large for this
$L_1$. Recall $a_1=\delta_1=1$, $r_1=\gamma$.

For $j\ge2$ write $l=L_{j-1}$, $L=L_j$, $H=H_j$, $H_p=H_{j-1}$,
$w_j=e^{-\sqrt l}$. Use a common $0<\sigma\le1$, fixed below. All
applications of the ordinary strip theorem have width $\sigma w_j$.
Indeed Proposition~\ref{st:S} allows an arbitrary positive width, which
only enters the rescaling of the output at time zero. The frame bounds
and the clock in \eqref{ou:strip} are independent of this parameter.

\emph{The compact set.}
Let $\mathcal Q_j^\sigma$ consist of real smooth functions $q$ on the plane
with $0\le q\le1$, supported in
$\{|z_1|\le R_b\sigma w_j,\ |z_2|\le5\sigma w_j/4\}$, equal to one on
$\{|z_1|\le R_b\sigma w_j/2,\ |z_2|\le3\sigma w_j/4\}$, and satisfying
\eqref{ou:Cbounds} with $w_j$ there replaced by $\sigma w_j$.
Use the same definition of $m_j\to\infty$ as in that formula,
first increasing the order-dependent bounds and thresholds to cover
the real, possibly nonsymmetric, outputs of Proposition~\ref{rs:strip}. Enlarge the bounds
to include products of two fixed smooth cutoffs on these rectangles.
For the offsets put
\[
 \mathcal D_j=\{\mathbf a\in C([0,T];\mathbb R^2):
      \|\mathbf a\|_\infty\le\varepsilon_*,\
      \operatorname{Lip}\mathbf a\le\sqrt{\varepsilon_*}\},\qquad
 \varepsilon_*=\exp(-L^{1/15}).
\]
In the symmetric construction take just the even profiles and
$\mathcal D_j=\{0\}$. Use
\begin{equation}\label{pl:class}
 \begin{aligned}
 \mathcal X&=\prod_{j\ge2}
 \bigl([\sigma^\alpha e^{-C_a l},\sigma^\alpha e^{-c_a l}]
          \times\mathcal Q_j^\sigma\times\mathcal D_j\bigr),\\
 x&=(a_j,q_j^0,\mathbf a_j)_{j\ge2},\qquad
 F^0_x=\sum_{i\ge1}a_iq_i^0 .
 \end{aligned}
\end{equation}
Each factor is nonempty, convex and compact, using Arzel\`a--Ascoli
at every order for the profiles on their fixed supports. We take the
product topology, with the uniform norm for each offset and the
smooth topology for each profile.
For every fixed order $i$, all but finitely many summands have
$i$th derivative bounded by
$\mathsf C_i\sigma^{\alpha-i}\exp(-c_a l+i\sqrt l)$.
These bounds are summable at fixed $\sigma$. The exceptional terms have
uniform bounds by the second part of \eqref{ou:Cbounds}. Thus the
initial series is continuous in $\mathcal S$ with the stated fixed
support bound, since $R_bw_j\to0$. Each term is constant near zero,
so all positive order derivatives vanish there. Every nonzero point
lies outside all sufficiently late supports, and all amplitudes are
positive. This proves strictness. The sum of the amplitudes after the
first is at most $2\sigma^\alpha e^{-c_a L_1}$, giving the range bound.

\emph{Starting the induction.}
Suppose the forbidden family exists. Drop the parameter $x$ and put
\[
 q_i=q_i^0\circ\Phi_t^{-1},\quad
 P_j=\sum_{i\le j}a_i(q_i-1),\quad
 \theta_{>j}=\sum_{i>j}a_iq_i,\quad
 \bar a_j=\sum_{i>j}a_i .
\]
All profiles use the same flow. It fixes zero by \eqref{pl:flow}
and~\eqref{pl:bounds}. Its image of the common initial support stays
in a compact set by continuity and compactness of $\mathcal X\times[0,T]$.
The series for each transported tail converges with all spatial derivatives
and depends continuously on $x$. The first tail has supremum at most
$C\sigma^\alpha$ and $L^1$ norm at most $C\sigma^{2+\alpha}$ by area
preservation and the initial support bound $C\sigma$. Integrating $k$
on a disk of radius $\sigma$ and bounding it by $C\sigma^{-1-\alpha}$
off the disk give $\|\mathcal C\theta_{>1}\|_\infty\le C\sigma$.
Fix $\sigma$ and $\eta$ small enough that Proposition~\ref{se:seed}
applies with $w=\mathcal C\theta_{>1}$. This choice uses no information
about the postulated family.

For a radius $r_j(t)>0$ defined recursively below, take the observation
\begin{equation}\label{pl:obs}
 M_j^o(t)=DV(t,0)+\int_{\mathbb R^2}Dk(-y)\psi(y/r_j(t))P_j(t,y)\,dy .
\end{equation}
Here $\psi$ is as in \eqref{ou:Mo}. This is a continuous trace free
matrix. At each fixed scale the radius has a positive lower bound and
$Dk$ is integrable outside any disk about zero. In particular the
observation varies continuously when the radius and data do. The
first observation agrees with \eqref{se:obs}. Set
$\widehat M_1=A_1$, $M_1=M_1^o$. By \eqref{se:rec} and
Lemma~\ref{ou:stretch}(b), $(M_1,b_{0,1})\in\mathfrak M_1$, taking the
shear from \eqref{ou:Mj}. Here the only input from (iii) of Hypothesis
S$_1$ is the matrix bound, provided by Proposition~\ref{se:seed}.
In particular no periodic initial coordinate has to be selected.

\emph{One step of the map.}
Given $(M,b_0)=(M_{j-1},b_{0,j-1})\in\mathfrak M_{j-1}$, $j\ge2$,
use \eqref{ou:fr}, \eqref{ou:strip} with
\[
 \delta=\delta_j=\sigma w_j/g,\qquad r_j=\gamma\delta,\qquad
 \tilde a_j=H(\sigma w_j/R)^\alpha,\qquad
 \nu=\tilde a_j\delta^{-\alpha}=H(g/R)^\alpha .
\]
By (M1) and \eqref{ou:H} the displayed amplitude belongs to its interval
in \eqref{pl:class}, since the term $-\alpha\log R$ dominates
$\log H-\alpha\sqrt l$. Use $B_*,\Omega_\xi$ of \eqref{ou:Bstar}, with
$1\le B_*\le Q^4$ by Lemma~\ref{ou:Blem}.
The point $\zeta=0$ represents the material center. The wave uses the
translated variable $Z$. Write
\[
 \begin{gathered}
 \zeta=(X,Y)=(\delta O)^{-1}z,\quad Z=\zeta+\mathbf a(t),\quad
 \mathbf a=\mathbf a_j,\quad A_0=\begin{pmatrix}2\chi&b_*\\0&0\end{pmatrix},
 \qquad N_{\mathbf a}=N-\mathbf a,\\
 \hat q(t,\zeta)=q_j(t,\delta O\zeta),\qquad
 \hat p(t,\zeta)=\bar a_j^{-1}\theta_{>j}(t,\delta O\zeta).
 \end{gathered}
\]
Both scalar functions are between zero and one. With the rectangle
$N$ from (H4) let
\[
 \vartheta(t,Z)=\bar a_j\delta^{-\alpha}\hat p(t,Z-\mathbf a)1_N(Z),
 \qquad V_1=K\vartheta .
\]
Since $\bar a_j\le2\sigma^\alpha e^{-c_a L}$ and
$\delta/\sigma\ge e^{-2C_Hl}$ by (M1), we have
$|\vartheta|\le e^{-c_1L}$. Its continuity in time and in the trial
in $L^1$ follows on the fixed rectangle. Thus (H4) applies with the
chosen parity convention. In particular, $V_1$ depends continuously
in the uniform norm by Lemma~\ref{ou:ker}(c).

For $Z\in\mathsf B=[-2R_b,2R_b]^2$ put, with $z=\delta O\zeta$,
\begin{equation}\label{pl:ext}
 \begin{aligned}
 V_0^o(Z)&=V_{\rm old}(\zeta)+V_{\rm self}(\zeta)+V_{\rm late}(\zeta),\\
 V_{\rm old}(\zeta)&=\delta^{-1}O^t\bigl(
 \mathcal C(P_{j-1}1_{(\delta O\Omega_{D_*})^c})(z)+V(t,z)-Mz\bigr),
 \\
 V_{\rm self}(\zeta)&=a_j\delta^{-\alpha}[k-k_d]\hat q(\zeta),\\
 V_{\rm late}(\zeta)&=\bar a_j\delta^{-\alpha}[k-k_d]
                      (\hat p1_{N_{\mathbf a}^c})(\zeta).
 \end{aligned}
\end{equation}
Both $a_j$ and the tail in this field are the trial values, regardless
of $\tilde a_j$. The two centered far fields have smooth kernels near
both poles. The old cutoff excludes the poles since $3R_b<D_*$.
The field $V$ is always included in full. On each fixed scale all three
expressions are continuous in time and the trial in $C^\infty(\mathsf B)$.
Indeed, the cutoffs converge almost everywhere under convergent changes of
the parameters. At infinity the centered kernel differences and their
positive derivatives have integrable majorants $C_j|y|^{-2-\alpha}$
with constants allowed to depend on the scale. The same domination works
along converging sequences of evaluation points. Near the poles there is
a common positive separation for the old term or a smooth kernel for the
other two. This proves the claim by dominated convergence.

As in \eqref{ou:proj}, let $V_0(t)$ be the nearest point to $V_0^o(t)$
in $L^2(\mathsf B)$ in the class of divergence free fields with the bounds
of (H3). Require oddness only for the even construction. The class is
convex, contains zero and is compact in $C^\infty(\mathsf B)$ by its
derivative bounds, so the projection is single valued and continuous even
into that topology. In the even construction all input parities follow
from the oddness of the flow, the evenness of the scalar components and
$\mathbf a=0$. Thus we can apply Proposition~\ref{rs:strip} to
$(M,b_0,V_0,\vartheta)$.

Use the outputs $W,q^0$ and set
\begin{equation}\label{pl:shiftinit}
 \tilde q_j^0(z)=q^0(z+\sigma w_j\mathbf a(0)),\qquad
 A^\sharp(t)=D(K_dW)(t,\mathbf a(t)).
\end{equation}
By the proposition $\tilde q_j^0\in\mathcal Q_j^\sigma$ and it differs
from $W(0,\zeta+\mathbf a(0))$ at $z=\sigma w_j\zeta$ by at most
$e^{-2M_a}$ for $|X|\le R_b/2$. With $\Pi_j$ as in \eqref{ou:Pi} set
\[
 \widehat M_j=M+\nu O A^\sharp O^t,\qquad
 M_j=\widehat M_j+\Pi_j(M_j^o-\widehat M_j)
\]
and use $b_{0,j}$ as in \eqref{ou:Mj}. By (M1),(M2) the previous
matrix satisfies (H1),(H2). By the bounds for $A^\sharp$ and
Lemma~\ref{ou:stretch}(a) we have $(M_j,b_{0,j})\in\mathfrak M_j$.
Only the numerical and regularity bounds of (S4) enter that lemma.
The sampling in \eqref{pl:shiftinit} matters. An error of order
$\varepsilon_*$ from sampling at zero need not be smaller than
$\rho_j=\frac12\exp(-L^{1/10})$.

\emph{Selecting the relative position of the wave.}
There remains one output at this scale. The long interval and large
velocity gradient preclude a useful direct Gronwall bound for a
trajectory with an arbitrarily prescribed initial position. Use
the frame $\widehat O,\widehat g,\widehat\chi,\widehat b_*$ belonging
to $\widehat M_j$. Lemma~\ref{ou:stretch}(a) with zero error applies
to this matrix as well. Set
\[
 f_j=V_0(t,\mathbf a)+V_1(t,\mathbf a)
             +\nu\big(K_dW(t,\mathbf a)-A^\sharp\mathbf a\big).
\]
The continuity of $V_1$ at the sampled point suffices, including when
that point is in $N$. By (H3),(H4), \eqref{se:slab}, and
\eqref{rs:remainder},
\begin{equation}\label{pl:force}
 \|f_j\|_\infty\le C\big(D^{-\alpha/2}+e^{-c_1L}
                 +H(\varepsilon_*^{5/4}+\varepsilon_*^2)\big)
      =o(Q^{-m}\varepsilon_*)\qquad\text{for each fixed }m.
\end{equation}
Here $\sqrt l=L^{2/5}$ and $H\le Q^{25/9}$. We solve
\[
 \dot{\tilde{\mathbf a}}=(A_0+\nu A^\sharp)\tilde{\mathbf a}+f_j,
 \qquad \tilde{\mathbf a}=O^t\widehat O(\xi_1,\xi_2)^t ,
 \qquad \xi_2(0)=0,\quad \xi_1(T)=0.
\]
Indeed $y=\delta O\tilde{\mathbf a}$ satisfies
$\dot y=\widehat M_j y+\delta O f_j$ by \eqref{ou:fr2}. Thus for
$\tilde f=\widehat O^t O f_j$ the system is triangular,
\[
 \dot\xi_2=(\chi-\widehat\chi)\xi_2+\tilde f_2,\qquad
 \dot\xi_1=(\chi+\widehat\chi)\xi_1+\widehat b_*\xi_2+\tilde f_1 .
\]
The forward propagator of the first displayed equation is
$(\widehat g(u)/g(u))/(\widehat g(t)/g(t))\le2$ for $u\le t$ by
\eqref{ou:vT} applied to the zero-error step. The backward propagator
of the second is $g(t)\widehat g(t)/(g(u)\widehat g(u))\le4$ for
$u\ge t$ by (M1) at the two levels. Integrating in this order gives a
unique solution and
\[
 \|\tilde{\mathbf a}\|_\infty\le CT(1+HT)\|f_j\|_\infty,\qquad
 \operatorname{Lip}\tilde{\mathbf a}\le
 C H\|\tilde{\mathbf a}\|_\infty+\|f_j\|_\infty .
\]
By \eqref{pl:force} the output is in $\mathcal D_j$, uniformly in
$j$. In the symmetric case $f_j=0$ by oddness, so the output vanishes.

\emph{The fixed point and the contradiction.}
The map with coordinates $(\tilde a_j,\tilde q_j^0,\tilde{\mathbf a}_j)$
is a self-map of $\mathcal X$. It is continuous in every coordinate.
In fact in the preceding construction the frames, clock and moving
rectangles vary continuously by the linear differential equations.
Observations and projections are continuous by the arguments above.
Proposition~\ref{rs:strip} supplies continuity for the initial profile,
sampled matrix and sampled velocity, and the two scalar integrations
preserve continuity. Each output at a fixed level needs only finitely
many recursive steps, though its input includes the entire tail.
The Schauder--Tychonoff theorem as used in Proposition~\ref{ou:map}
gives a fixed point. At that point $\tilde a_j=a_j$ and
\begin{equation}\label{pl:ode}
 \dot{\mathbf a}=A_0\mathbf a+\nu K_d W(t,\mathbf a)
                          +V_0(t,\mathbf a)+V_1(t,\mathbf a).
\end{equation}

We claim at this fixed point that, for every $j\ge1$,
\begin{equation}\label{pl:claim}
 \text{for all }i\le j,\quad
 q_i(t,z)=1\quad(|z|\le2r_i(t)),\qquad M_i(t)=M_i^o(t)
                     \qquad(0\le t\le T).
\end{equation}
Proposition~\ref{se:seed} and the definition of $M_1$ give the base.
Proposition~\ref{rc:step} below proves the implication from $j-1$ to
$j$. In particular, by (M3) we have $|M_j^o(T)|\ge c_HH_j\to\infty$.

However the partial sums of the initial series in \eqref{pl:class}
are bounded in $C^1$. At the single fixed point they have been transported
by the same smooth flow. Its inverse at $T$ has bounded derivative on the
closed unit disk, and $q_i(T,0)=1$. Thus $|P_j(T,z)|\le C\min(|z|,1)$
with one constant for all $j$, using the amplitude sum off the disk.
The observation \eqref{pl:obs} is bounded uniformly in $j$ by
\[
 \eta+C\left(\int_0^1 r^{-\alpha}\,dr+
              \int_1^\infty r^{-1-\alpha}\,dr\right)<\infty .
\]
This contradiction proves the theorem once the induction step is proved.
\end{proof}

\section{Comparison at a moving center}\label{rc:sec}

We return to the successive strips of \cite{Silvestre}, using the moving
rectangles of \eqref{ou:Bstar}. For weighted comparisons on the plane at
the SQG endpoint see \cite{Wang,Xu}. Here the velocity error enters both
along each trajectory and at the material center. We estimate these two
evaluations in one weighted supremum, using integrability across a
horizontal strip for $0<\alpha<1$.

\begin{proposition}\label{rc:step}
At the fixed point in the proof of Theorem~\ref{pl:core}, suppose that
\eqref{pl:claim} holds through $j-1$, where $j\ge2$.
Then $V_0=V_0^o$ for strip $j$, and
\[
 q_j(t,z)=1\quad (|z|\le3r_j(t)),\qquad M_j(t)=M_j^o(t)
 \quad(0\le t\le T).
\]
In particular \eqref{pl:claim} holds through $j$. The choice of $C_V$
depends only on the kernel bounds, $\gamma$ and the constant $C_\alpha$
of \eqref{pl:bounds}. With the constants chosen in order, the threshold
for $L_1$ is independent of $j$, $R_0$, $0<\sigma\le1$ and $0\le\eta\le1$.
\end{proposition}

\begin{proof}
\emph{Velocity relative to the material point.}
Keep the scales \eqref{ou:seq}--\eqref{ou:par2} for index $j$.
Write $M=M_{j-1}$ and use its frame \eqref{ou:fr}, with
$\zeta=(X,Y)=\delta^{-1}O^tz$, $\delta=\sigma w_j/g$, $Z=\zeta+\mathbf a(t)$.
At the fixed point we have
\begin{equation}\label{rc:sizes}
 \nu=a_j\delta^{-\alpha}=H(g/R)^\alpha\le2H,\qquad
 \varepsilon=\bar a_j/a_j\le e^{-c_a L/2},\qquad
 \theta_*=\delta/r_{j-1}\le e^{-9\sqrt l/10}.
\end{equation}
In fact (M1) gives $1/2\le g\le2R$. The amplitude bounds give
$\bar a_j/a_j\le 2e^{-c_a L+C_a l}$ since $\sigma^\alpha$ cancels.
For $j=2$ use $\delta_2/r_1\le2e^{-\sqrt l}/\gamma$, and for $j\ge3$ use
$\delta_j/\delta_{j-1}\le2w_j/w_{j-1}=2\exp(-\sqrt l+l^{2/5})$
by Lemma~\ref{ou:stretch}(a).

Let $U_i=V+\mathcal C P_i$ for $i<j$. By the plateaus and \eqref{pl:obs},
$U_i(t,0)=0$ and $DU_i(t,0)=M_i^o(t)=M_i(t)$. On $|z|\le r_i$ we have
\begin{equation}\label{rc:old}
 |D^n U_i(t,z)|\le C_\sharp^{n+1}n!\,H_i r_i^{1-n}\qquad(n\ge1).
\end{equation}
Here and below $C_\sharp$ may increase by fixed factors and depends only on
the kernel bounds, $\gamma$ and $C_\alpha$, independently of $C_V,C_W,C_M$.
Indeed $q_m-1$ vanishes on $|y|\le2r_m$ for $m\le i$. By
Lemma~\ref{pl:kernel}, differentiation under the integral costs at most
\[
 C_\sharp^{n+1}n!\,a_m\int_{|y|\ge2r_m}|y|^{-1-\alpha-n}\,dy
 \le C_\sharp^{n+1}n!\,H_m r_i^{1-n}
\]
since $r_m\ge r_i$ and $a_m r_m^{-\alpha}\le 2\gamma^{-\alpha}H_m$,
including $m=1$. Sum using $\sum_{m\le i} H_m\le2H_i$ and apply
\eqref{pl:bounds} to $V$, since $r_i\le1$.

Since $1\le B_*\le Q^4$ by Lemma~\ref{ou:Blem} and
$Q^5D_*\theta_*<1$, $\delta O\Omega_{D_*}$ lies in $|z|\le r_{j-1}$.
Thus the cutoff on $P_{j-1}$ in \eqref{pl:ext} removes only zeros.
Taylor's formula and \eqref{rc:old} give
\begin{equation}\label{rc:tay}
 \delta^{-1}|U_{j-1}(t,\delta O\zeta)-M\delta O\zeta|
 \le C H_p\theta_*|\zeta|^2\le e^{-\sqrt l/2}\qquad(|\zeta|\le Q^5D_*).
\end{equation}
By Lemma~\ref{ou:frame}, on a true trajectory,
\[
 \dot\zeta=A_0\zeta+\mathsf V,\qquad
 A_0\zeta=(2\chi X+b_*Y,0),\qquad
 \mathsf V=\delta^{-1}O^t\big(v(t,\delta O\zeta)-M\delta O\zeta\big).
\]
We have $\|\sum_{m\ge j} a_m q_m\|_\infty\le 2a_j$ and $\mathcal C1=0$.
Thus the increment estimate of Lemma~\ref{pl:kernel} yields
\begin{equation}\label{rc:vel}
 |\mathsf V(t,\zeta)|\le 1+C\nu|\zeta|^{1-\alpha}
 \qquad (|\zeta|\le Q^5D_*).
\end{equation}

\emph{Backward trajectories.}
Put $m=X/B_*$ and $\mathfrak r(t,\zeta)=\max(|m|,|Y|)$, so
$\Omega_\xi=\{\mathfrak r\le\xi\}$. Along trajectories,
\begin{equation}\label{rc:radius}
 \dot m=B_*^{-1}(b_*Y+\mathsf V_1+Q^3m),\qquad
 \frac{d}{dt}\mathfrak r(t,\zeta(t))\ge-|\mathsf V|
 \quad\text{a.e.}
\end{equation}
Indeed \eqref{ou:Bstar} gives the first formula, and at a horizontal
maximum use $Q^3>2C_HH_p\ge|b_*|$, $|m|\ge|Y|$ and $B_*\ge1$. At a vertical maximum
use $\dot Y=\mathsf V_2$. The absolute values and maximum are absolutely
continuous, with equal derivatives of the two branches almost everywhere
on their coincidence set.

For $Q^{10/\alpha}\le\xi\le D_*$, \eqref{rc:vel} on $\Omega_{2\xi}$ gives
\[
 T|\mathsf V|\le T\big(1+CH(4Q^4\xi)^{1-\alpha}\big)
 \le\kappa(\xi)=Q^8\xi^{1-\alpha}\le Q^{-2}\xi
\]
by \eqref{ou:H} and $T\le Q^{1/10}$. Integrate \eqref{rc:radius} backwards
from $\Omega_\xi(t)$ up to a possible first exit from $\Omega_{2\xi}$.
Since $\xi+\kappa(\xi)<2\xi$, there is no exit. This recovers the inclusions
of Lemma~\ref{ou:traj},
\begin{equation}\label{rc:traj}
 \zeta(t)\in\Omega_\xi(t)\ \Longrightarrow\
 \zeta(u)\in\Omega_{\xi+\kappa(\xi)}(u)\qquad(0\le u\le t).
\end{equation}

\emph{Vertical spread.}
Let $\mathcal Y(\rho)$ be the supremum of $|Y|$ over all $t\in[0,T]$
and $\zeta\in\operatorname{supp}\hat q(t)$ with $|\zeta|_\infty\le\rho$,
taking zero for an empty set. For $Q^{10/\alpha}\le\rho\le\rho_{\max}$ set
$\rho_+=2Q^4\rho$. We verify the recursion \eqref{ou:rec} in these coordinates,
\begin{equation}\label{rc:rec}
 \mathcal Y(\rho)\le Q^3\left(1+\mathcal Y(4\rho_+)^{1-\alpha}
    +\rho_+\sum_{\rho'}(\rho')^{-1-\alpha}\mathcal Y(2\rho')
    +\rho_+\rho_{\max}^{-\alpha}\right).
\end{equation}
Here $\rho'=2^i\rho_+$, $i\ge2$, $2\rho'\le\rho_{\max}$, and the two
terms involving $\mathcal Y$ are omitted if $4\rho_+>\rho_{\max}$.

For such a support point, \eqref{rc:traj} keeps its backward path within
$|\zeta(u)|_\infty\le\rho_+$. Transport carries the initial support onto
the support at time $t$. Since $\delta(0)=\sigma w_j$ and $O(0)=\mathrm{Id}$,
we have $|Y(0)|\le5/4$ by (S3) and Proposition~\ref{rs:strip}.
By \eqref{rc:tay} and the increment estimate
the older and later fields together contribute at most
$e^{-\sqrt l/2}+C\nu\varepsilon\rho_+^{1-\alpha}\le1$ to $|\dot Y|$.
The contribution of the current strip to $\dot Y$ is the second component of
\[
 \nu\int_{\mathbb R^2}
 \big(k(\zeta(u)-\zeta')-k(-\zeta')\big)\hat q(u,\zeta')\,d\zeta'
\]
by homogeneity and rotation equivariance of the velocity law.
When $4\rho_+\le\rho_{\max}$, the two kernels on $|\zeta'|_\infty\le4\rho_+$
each cost $C\mathcal Y(4\rho_+)^{1-\alpha}$ before multiplication by $\nu$,
by Lemma~\ref{ou:ker}(e). On the shell
$\rho'<|\zeta'|_\infty\le2\rho'$ their difference is bounded by
$C\rho_+(\rho')^{-2-\alpha}$ and the support has area at most
$8\rho'\mathcal Y(2\rho')$. The remainder beyond the shells is at radii
larger than $\rho_{\max}/2$ and costs $C\rho_+\rho_{\max}^{-\alpha}$
by the same difference bound. If $4\rho_+>\rho_{\max}$, the increment
estimate gives $C\rho_+^{1-\alpha}\le C'\rho_+\rho_{\max}^{-\alpha}$
for the entire integral. Integrating in time proves \eqref{rc:rec},
since $HT\le Q^{25/9+1/10}$.

For a direct bound on the recursion put
\[
 B_Y=\max\left(1,\sup_{1\le\rho\le\rho_{\max}}
       \frac{\mathcal Y(\rho)}{1+\rho\rho_{\max}^{-\alpha}}\right)<\infty .
\]
In \eqref{rc:rec} the near term is bounded by
$B_Y^{1-\alpha}(1+4\rho_+\rho_{\max}^{-\alpha})$. Summing the two geometric
series with exponents $-1-\alpha$ and $-\alpha$ gives
\[
 \rho_+\sum_{\rho'}(\rho')^{-1-\alpha}\mathcal Y(2\rho')
 \le C B_Y \rho_+^{-\alpha}(1+\rho_+\rho_{\max}^{-\alpha}).
\]
Since $\rho_+^{-\alpha}\le Q^{-10}$ here and $\mathcal Y(\rho)\le\rho$
at smaller radii, division by $1+\rho\rho_{\max}^{-\alpha}$ gives
\[
 B_Y\le Q^{10/\alpha}+C Q^7(1+B_Y^{1-\alpha})+C Q^{-3} B_Y .
\]
If $B_Y>Q^{11/\alpha}$, division by $B_Y$ gives a contradiction for large
$L_1$. Thus
\begin{equation}\label{rc:spread}
 \mathcal Y(\rho)\le Q^{11/\alpha}(1+\rho\rho_{\max}^{-\alpha})
 \qquad(1\le\rho\le\rho_{\max}).
\end{equation}

\emph{The projection on the smooth field.}
The formulas for the three fields in \eqref{pl:ext} make sense on
$|\zeta|_\infty\le3R_b$, which contains the translated domain
$|Z|_\infty\le2R_b$. In this larger box we estimate the fields in
the variable $\zeta$, with
$V_{\rm self}=\nu[k-k_d]\hat q$ and
$V_{\rm late}=\nu\varepsilon[k-k_d](\hat p\,1_{N_{\mathbf a}^c})$.
For $n=|\beta|\ge2$, \eqref{rc:old} bounds
$|\partial^\beta V_{\rm old}|$ by
$C_\sharp^{n+1}n!\,H_p\theta_*^{n-1}$. At orders zero and one, Taylor's
formula gives $C_\sharp H_p\theta_* R_b^2$ and $C_\sharp H_p\theta_* R_b$,
respectively. Since $d\theta_*\le1$ and $d\le R_b$, at all orders we obtain
\[
 |\partial^\beta V_{\rm old}|\le C_\sharp^{n+1}n!\,d^{-n}
       H_p\theta_* R_b^2,\qquad H_p\theta_* R_b^2=o(D^{-\alpha/2}).
\]
All small quantities here are uniform as $L_1$ increases, by
\eqref{ou:par2}, \eqref{ou:scales} and \eqref{rc:sizes}.

The product rule as in Lemma~\ref{ou:ker}(b) gives
\begin{equation}\label{rc:far}
 |\partial^\beta(k-k_d)(\zeta)|
 \le C_\sharp^{n+1}(n!)^2(d+|\zeta|)^{-1-\alpha-n}.
\end{equation}
Indeed the difference vanishes for $|\zeta|_\infty\le d/2$ and
derivatives of the cutoff are supported at $|\zeta|$ comparable to $d$.
At $n\ge1$ the subtracted constant in the centered convolution drops out.
For $V_{\rm self}$, on $|\zeta'|_\infty\le8R_b$ integrate in $X'$ first,
using $\int_{\mathbb R}(d+|x|)^{-1-\alpha-n}dx\le C d^{-\alpha-n}$.
On shells starting at $\rho'=2^i\,8R_b$, $i\ge0$, $2\rho'\le\rho_{\max}$,
use $|\zeta'-\zeta|\ge\rho'/2$ and the previous area bound.
Integrating the remaining tail at $|\zeta'|_\infty>\rho_{\max}/2$ gives
\[
 \begin{aligned}
 |\partial^\beta V_{\rm self}|
 &\le C_\sharp^{n+1}(n!)^2\nu\left[
 d^{-\alpha-n}\mathcal Y(8R_b)+
 \sum_{\rho'}(\rho')^{-\alpha-n}\mathcal Y(2\rho')
 +\rho_{\max}^{1-\alpha-n}\right]\\
 &\le C_\sharp^{n+1}(n!)^2d^{-n} Q^C D^{-\alpha}.
 \end{aligned}
\]
Indeed $8R_b<\rho_{\max}$. By \eqref{rc:spread} the sum is bounded by
$C Q^{11/\alpha}R_b^{-\alpha-n}(1+R_b\rho_{\max}^{-\alpha})$
since $1-\alpha-n\le-\alpha$. Also
$\rho_{\max}^{1-\alpha-n}\le R_b^{1-n}\rho_{\max}^{-\alpha}$,
$R_b\rho_{\max}^{-\alpha}=Q^{1000}D^{-13/2}$ and
$d^{-\alpha}=(100M_a)^\alpha D^{-\alpha}$. The fixed exponent in $Q^C$
may depend on $C_M$.

For the later strips, integration of \eqref{rc:far} on the whole plane gives
\[
 |\partial^\beta V_{\rm late}|
 \le C_\sharp^{n+1}(n!)^2d^{-n}\nu\varepsilon d^{1-\alpha}\qquad(n\ge1).
\]
Both $V_{\rm self}$ and $V_{\rm late}$ vanish at $\zeta=0$ by centering.
Their zeroth order estimates thus follow by multiplying the first order
ones by $C R_b$. The loss $R_b/d=100Q^{1000+C_M}$ is absorbed by
$D^{-\alpha/2}$ in the self contribution and by the exponential in
\eqref{rc:sizes} in the later one. Consequently each term is bounded at
every order by
$\tfrac13 C_\sharp^{n+1}(n!)^2d^{-n}D^{-\alpha/2}$
for large $L_1$, with one threshold for all orders. Translation to $Z$
preserves these bounds. The field is divergence free, since $V$ and
the kernels are divergence free, the linear part is trace free and
the coordinate changes are similarities. This proves (H3) without the
parity condition for $V_0^o$ once $C_V\ge C_\sharp$. In the even family
$\mathbf a=0$ and the field is also odd, as all the scalar inputs are
even and $V$ is odd. Hence the projection fixes $V_0^o$.

\emph{Difference along the true flow.}
Use the reference field and the errors
\begin{equation}\label{rc:err}
 \begin{aligned}
 \mathcal B(t,Z)&=A_0Z+\nu K_dW(t,Z)+V_0(t,Z)+V_1(t,Z),\\
 e(t,\zeta)&=\hat q(t,\zeta)-W(t,\zeta+\mathbf a(t)),\qquad
 G=\nu K_d\big(e+\varepsilon\hat p\,1_{N_{\mathbf a}^c}\big).
 \end{aligned}
\end{equation}
In $|Z|_\infty\le2R_b$, split $k=(k-k_d)+k_d$ on the current strip and
on the part of the later strips outside $N_{\mathbf a}$. The other part
gives $V_1(t,Z)=\nu\varepsilon K(\hat p\,1_{N_{\mathbf a}})(t,\zeta)$
before centering. Using \eqref{pl:ext}, translation invariance of $K_d$
and subtracting values at $\zeta=0$ now gives
\[
 \dot\zeta=\mathcal B(t,Z)-\mathcal B(t,\mathbf a(t))+G(t,\zeta)-G(t,0).
\]
Since $\dot{\mathbf a}=\mathcal B(t,\mathbf a)$ by \eqref{pl:ode},
\begin{equation}\label{rc:Z}
 \dot Z=\mathcal B(t,Z)+G(t,\zeta)-G(t,0).
\end{equation}
Put $\mathcal G(t,\zeta)=|G(t,\zeta)|+|G(t,0)|$. The field $G$ is
continuous by dominated convergence in the convolution variable, since
$k_d$ is integrable and the moving boundary of $N_{\mathbf a}$ has measure zero.
By transport and (S1), on trajectories with $|Z_1|\le R_b/2$ in this box,
\begin{equation}\label{rc:de}
 \left|\frac{d}{dt}e(t,\zeta(t))\right|
 \le e^{-2M_a}+Q^{C_W}1_{\{|Z_2|\le5/4\}}\mathcal G(t,\zeta(t))
\end{equation}
on each side of the joining time. Since $(A_0 Z)_2=0$, (S2), (H3), (H4)
and Lemma~\ref{ou:ker}(b),(e) give
\begin{equation}\label{rc:drift}
 \begin{gathered}
 f(t)=\sup_{|Z_1|\le R_b/2,\ |Z_2|\le1/2}|\mathcal B_2(t,Z)|,\\
 \int_0^T f(t)\,dt\le\gamma/8+T(C_V D^{-\alpha/2}+Ce^{-c_1L})\le\gamma/4 .
 \end{gathered}
\end{equation}

\emph{Weighted supremum.}
Let $\ell:\mathbb R\to[0,1]$ be continuous, zero on $|y|\le3\gamma/2$
and one on $|y|\ge2\gamma$. Set
\[
 \Psi(t,\zeta)=\exp\big(-4M_a(\mathfrak r(t,\zeta)-D)_+/D\big),
 \qquad w_v(Y)=1+|Y|.
\]
Define the continuous function
\begin{equation}\label{rc:E}
 \mathcal E(t)=\sup_{\zeta\in\Omega_{2D}(t)}
 \Psi(t,\zeta)w_v(Y)
 \big(|e(t,\zeta)|+\varepsilon\hat p(t,\zeta)\ell(Z_2)\big).
\end{equation}
Continuity follows by parametrizing the rectangle by a fixed square.
On $\Omega_{3D}$ the expression under the supremum is at most
$\mathcal E(t)+b$, where $b=2(1+3D)e^{-4M_a}$, since $|e|,\hat p\le1$
and $\Psi\le e^{-4M_a}$ on the added part.

By \eqref{ou:scales}, $Q^{10/\alpha}\le D/4<2D\le D_*$. Thus
\eqref{rc:traj} keeps all backward paths from $\Omega_{2D}(t)$ in
$\Omega_{2D+\kappa}(u)$ for $\kappa=\kappa(2D)$. Their closed
$d$-neighborhoods in the maximum norm lie in $\Omega_{3D}(u)$, since
$\kappa+d<D$ and $B_*\ge1$. Throughout $\Omega_{3D}$ we have
$|Z|_\infty\le3DQ^4+1<R_b/2$ and $1_{N_{\mathbf a}^c}\le\ell(Z_2)$.
Along these paths \eqref{rc:radius} and \eqref{rc:vel} imply
\begin{equation}\label{rc:psi}
 \frac{d}{du}\log\Psi(u,\zeta(u))
 \le 4M_a|\mathsf V|/D
 \le C M_a D^{-1}\big(1+H(Q^4 D)^{1-\alpha}\big)=o(T^{-1})
 \quad\text{a.e.}
\end{equation}
Thus $\Psi(t,\zeta(t))\le2\Psi(u,\zeta(u))$ for $u\le t$.
At fixed time $\mathfrak r$ is $1$-Lipschitz in the maximum norm, whence
\[
 \Psi(t,\zeta)\le e^{4M_a d/D}\Psi(t,\zeta')=e^{1/25}\Psi(t,\zeta')
 \qquad (|\zeta-\zeta'|_\infty\le d).
\]

The reciprocal vertical weight satisfies
\begin{equation}\label{rc:vertical}
 \sup_{d\ge8,\ \zeta\in\mathbb R^2}
 \int_{\mathbb R^2}\frac{|k_d(\zeta-\zeta')|}{1+|Y'|}\,d\zeta'\le C .
\end{equation}
Indeed Lemma~\ref{ou:ker}(b),(e) gives a constant on $|Y'|\le1$ and
$C2^{-m}2^{(m+1)(1-\alpha)}$ on $2^m\le|Y'|\le2^{m+1}$ for $m\ge0$.
The series converges. The same strip estimate gives $|K_dW(t,Z)|\le C$
for every $Z$, since $W$ is supported on $|Z_2|\le5/4$.
For $\zeta\in\Omega_{2D+\kappa}$ the convolution in \eqref{rc:err}
uses only $\zeta'\in\Omega_{3D}$. The fixed-time weight comparison gives
\[
 \Psi(t,\zeta)|G(t,\zeta)|
 \le e^{1/25}\nu(t)(\mathcal E(t)+b)
       \int_{\mathbb R^2} \frac{|k_d(\zeta-\zeta')|}{1+|Y'|}\,d\zeta'
 \le C\nu(t)(\mathcal E(t)+b)
\]
by \eqref{rc:vertical}. This includes $\zeta=0$, where $\Psi=1$.
Since $\Psi\le1$,
\begin{equation}\label{rc:G}
 \Psi(t,\zeta)\mathcal G(t,\zeta)\le C\nu(t)(\mathcal E(t)+b)
 \qquad(\zeta\in\Omega_{2D+\kappa}(t)).
\end{equation}
This controls the subtracted error $G(t,0)$ before any plateau of
$\hat q$ at the current step has been established.

\emph{Integration along paths.}
For an endpoint in $\Omega_{2D}(t)$, the formula for $\dot\zeta$, the
uniform bound on $K_dW$ and (H3),(H4) show that
$|\dot Y|\le CH+\mathcal G$. Differentiate $\Psi w_v(Y)|e|$ along the
path. The term from $\Psi$ is at most $o(T^{-1})(\mathcal E+b)$ by
\eqref{rc:psi}. For the vertical weight we use $|e|\le1$ and
\eqref{rc:G} to get
\[
 \Psi|e|\,|\dot Y|\le CH(\mathcal E+b)+\Psi\mathcal G
 \le C'H(\mathcal E+b).
\]
In \eqref{rc:de} the factor $w_v(Y)$ is at most $3$ on $|Z_2|\le5/4$
since $|\mathbf a|_\infty\le\varepsilon_*\le\gamma/16$. It is at most $1+3D$
on the whole path. Thus almost everywhere
\[
 \frac{d}{du}[\Psi w_v(Y)|e|](u,\zeta(u))
 \le(1+3D)e^{-2M_a}+CH Q^{C_W}(\mathcal E(u)+b).
\]
All factors are absolutely continuous along the path, including across
the join in (S1). At time zero \eqref{pl:shiftinit} and
Proposition~\ref{rs:strip} give $|e(0,\cdot)|\le e^{-2M_a}$ on
$\Omega_{3D}(0)$, as $3DQ^4+1<R_b/2$. Therefore
\begin{equation}\label{rc:epath}
 [\Psi w_v(Y)|e|](t,\zeta(t))
 \le(1+T)(1+3D)e^{-2M_a}
       +CH Q^{C_W}\int_0^t(\mathcal E(u)+b)\,du .
\end{equation}

If the second summand in \eqref{rc:E} is positive at this endpoint,
then $|Z_2(t)|>3\gamma/2$. Since $\hat p$ is transported and the later
profiles start in $|z_2|\le(5/4)\sigma w_{j+1}$, we have
$|Z_2(0)|\le2w_{j+1}/w_j+\varepsilon_*\le\gamma/2$.
Up to the first time $|Z_2|$ reaches $3\gamma/2$, the reference field
in \eqref{rc:Z} contributes at most $\gamma/4$ to this change by
\eqref{rc:drift}. Thus $\int_0^t\mathcal G(u,\zeta(u))\,du\ge3\gamma/4$.
Multiply by $\Psi(t,\zeta(t))$ and apply \eqref{rc:psi} to move the
weight inside the integral. Since $\varepsilon(1+2D)\le1$,
\eqref{rc:G} gives
\[
 [\Psi w_v(Y)\varepsilon\hat p\,\ell(Z_2)](t,\zeta(t))
 \le C_\gamma H\int_0^t(\mathcal E(u)+b)\,du.
\]
This also holds if the summand vanishes. Adding to \eqref{rc:epath},
taking suprema and using Gronwall's inequality gives
\begin{equation}\label{rc:small}
 \mathcal E(t)+b\le
 \big((1+T)(1+3D)e^{-2M_a}+b\big)\exp(Q^{C_W+3}T)
 \le e^{-3M_a/2}.
\end{equation}
Here $H\le Q^{25/9}$, $T\le Q^{1/10}$, $M_a=Q^{C_W+6}$ and
$\log(1+D)=o(M_a)$. Since $\Psi=1$ on $\Omega_D$, \eqref{rc:G} and
\eqref{rc:small} imply
\begin{equation}\label{rc:inside}
 |e|\le e^{-3M_a/2},\qquad \mathcal G\le e^{-M_a}
 \qquad(\zeta\in\Omega_D(t)).
\end{equation}

\emph{The exact plateau.}
If $|\zeta(t)|\le3\gamma$, then \eqref{rc:traj} with $\xi=D/4$
keeps the backward path inside $\Omega_D$. While $|Z_2|\le1/2$,
\eqref{rc:Z}, \eqref{rc:drift} and \eqref{rc:inside} give
\[
 |Z_2(u)|\le3\gamma+\varepsilon_*+\gamma/4+T e^{-M_a}<1/2.
\]
By continuity this holds back to time zero. Hence $|Y(0)|\le2/3$
and $|X(0)|\le DQ^4<R_b/2$. The plateau in (S3) for the translated
initial datum gives $\hat q(0,\zeta(0))=1$. Transport proves
$q_j(t,z)=1$ for $|z|\le3r_j(t)$.

\emph{Recovery of the matrix.}
By the plateaus, the cutoff in \eqref{pl:obs} is now immaterial at
both levels. Subtracting $M_{j-1}^o=M_{j-1}$ leaves exactly the
derivative of $a_j\mathcal C q_j$ at zero. Scaling, splitting its kernel
and using \eqref{rs:sample} yield
\begin{equation}\label{rc:mat}
 O^t(M_j^o-\widehat M_j)O
   =D_\zeta V_{\rm self}(t,0)+\nu D(K_de)(t,0).
\end{equation}
In fact $D_\zeta(K_d(W(t,\cdot+\mathbf a)))(0)=A^\sharp(t)$, so
the translation introduces no error in \eqref{rc:mat}.
The error $e$ vanishes for $|\zeta|\le2\gamma$
by the two plateaus. The support of $k_d$ is contained in $\Omega_D$,
so Lemma~\ref{ou:ker}(b) and \eqref{rc:inside} imply
\[
 |D(K_de)(t,0)|\le C e^{-3M_a/2}
       \int_{|\zeta|\ge2\gamma}|\zeta|^{-2-\alpha}\,d\zeta
 \le C_\gamma e^{-3M_a/2}.
\]
The bound for $D_\zeta V_{\rm self}$ and \eqref{rc:mat} give
\[
 |M_j^o-\widehat M_j|
 \le C d^{-1}Q^C D^{-\alpha}+C_\gamma H e^{-3M_a/2}
 \le \rho_j=\tfrac12 e^{-L^{1/10}}
\]
by \eqref{ou:par2} and \eqref{ou:scales}.

It remains to check the Lipschitz bound for the matrix projection.
For each $i\le j$, the individual plateau and the argument of
\eqref{rc:old} give $a_i|\mathcal C q_i(t,z)|\le CH_i|z|$ on
$|z|\le r_i$. The increment estimate gives the same bound on the
complement. Consequently
\[
 |v(t,z)|\le C H_i |z|\qquad (|z|\ge r_i(t)).
\]
Indeed, sum the individual estimates through $i$ and apply
\eqref{pl:bounds} to $V$. The tail contributes at most
$C\bar a_i |z|^{1-\alpha}\le C a_i r_i^{-\alpha}|z|$ since
$\bar a_i\le a_i$ by \eqref{rc:sizes} for $i\ge2$ and
$\bar a_1\le 2\sigma^\alpha e^{-c_aL_1}\le1$.

For fixed $i$ the minimum of $r_i$ in time is positive.
Differentiate the $i$th contribution to $M_j^o$ with the observation
cutoff removed. Transport and integration by parts using
$\operatorname{div}v=0$ give
\[
 \left|\frac{d}{dt}a_i\int_{\mathbb R^2}
        Dk(-z)(q_i(t,z)-1)\,dz\right|
 \le C a_i H_i\int_{|z|\ge2r_i}|z|^{-2-\alpha}\,dz
 \le C H_i^2 .
\]
To justify this calculation insert a fixed inner cutoff inside the plateau
for all times and a cutoff at radius $R'$ at infinity. The inner derivative
contributes zero and
the outer derivative costs $O(a_i H_i (R')^{-\alpha})$, which tends to
zero. Thus $\operatorname{Lip}_t M_j^o\le C H^2$ by summation and the
bound on $DV(t,0)$ in \eqref{pl:bounds}.

Finally $I_j\subset I_{j-1}$ and $s(I_j)\subset[-2\tau L^{40},0]$
since $\nu\le2H$. Use (M2) for $M_{j-1}$, \eqref{ou:fr2},
$\dot\nu=\alpha\chi\nu$ and (S4) for $A^\sharp$ from
Proposition~\ref{rs:strip}. They give
\[
 \operatorname{Lip}_{I_j}\widehat M_j
 \le C(H_p^2 l+H H_p+H^2 L^{-78})\le C' H^2.
\]
Each entry of $M_j^o-\widehat M_j$ therefore has Lipschitz constant
at most $\Lambda_j=H^2 L$ on $I_j$. By \eqref{ou:Pi} the matrix
projection also acts as the identity, giving $M_j=M_j^o$.
\end{proof}

\section{Exterior transport and insertion on the plane}\label{ex:sec}

We adapt the background truncation, moment correction and low-frequency
inverse of Wang~\cite{Wang}. Here the exterior velocity is estimated along a
material trajectory. We use $0<\alpha<1$ to control its gradient by the
amplitude and the Lipschitz constant of each transported scalar separately.
In particular, the estimate allows a nonzero background gradient at the
insertion point.

\subsection{Separation of the transported scalars}

Consider a closed solution of \eqref{pl:eq} on $[0,S]$, $0<S\le T$, with
datum $F^0+\sum_{i=1}^p G_i^0$. All these functions are Schwartz. Suppose
\[
 R\ge1,\qquad \operatorname{supp} F^0\subset B_{R/8},\qquad
 \|F^0\|_\infty\le 2,\qquad G_i^0=\gamma_i\ \text{on }B_{5R}.
\]
Use $c'=u(t,c)$, $c(0)=0$, and let $F,G_i$ denote the transported
components in coordinates $z=x-c(t)$. Thus they solve transport by
$v(t,z)=u(t,c(t)+z)-u(t,c(t))$. Put
\begin{equation}\label{ex:split}
 g_i=G_i-\gamma_i,\qquad V=\sum_i\mathcal C g_i,\qquad v=\mathcal C F+V.
\end{equation}
This identity uses $\mathcal C1=0$ from Lemma~\ref{pl:kernel}.
The absolute velocity is always evaluated on the original Schwartz
components. In particular, we need no absolute convolution of $k$ with
a function tending to a nonzero constant at infinity. Write
\[
 m_i=\|g_i(0)\|_\infty=\|g_i(t)\|_\infty,\qquad
 \ell_i(t)=\|\nabla g_i(t)\|_\infty,\qquad
 B(t)=\sum_i m_i^{1-\alpha}\ell_i(t)^\alpha .
\]

\begin{lemma}\label{ex:separation}
There are constants $b_\alpha>0$ and $C_\alpha\ge1$ depending only on
$\alpha$ such that
\begin{equation}\label{ex:small}
 (1+T)(R^{-\alpha}+B(0))\le b_\alpha
\end{equation}
implies, on $[0,S]$,
\begin{equation}\label{ex:sep}
 \operatorname{supp} F(t)\subset B_{R/2},\qquad
 g_i(t)=0\ \text{on }B_{4R},\qquad
 \ell_i(t)\le 2\ell_i(0),\qquad B(t)\le 2B(0).
\end{equation}
The divergence-free field $V$ vanishes at zero and satisfies
$\|DV(t)\|_\infty\le C_\alpha B(t)$. For $n\ge1$ and $|z|\le 2R$,
\begin{equation}\label{ex:velocity}
 \begin{aligned}
 |D^n V(t,z)|&\le C_\alpha^{n+1}n!\,R^{1-n}B(t),\\
 |\partial_t D^n V(t,z)|&\le C_\alpha^{n+1}n!\,R^{1-n}B(t)
                                    (R^{-\alpha}+B(t)).
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{pl:kernel} applied separately to each $g_i$ gives the global
gradient estimate for $V$. Applying the increment bound to $F$ gives
\begin{equation}\label{ex:relative}
 |v(t,z)|\le C_\alpha\big(|z|^{1-\alpha}+B(t)|z|\big).
\end{equation}
The functions $\ell_i$ are continuous by Lemma~\ref{pl:local}. On an
interval starting at zero where $B(t)\le 2B(0)$, \eqref{ex:relative}
is at most $R/(16(1+T))$ on $B_{5R}$ for $b_\alpha$ small. Thus particles
from $B_{R/8}$ stay in $B_{R/4}$. A particle starting outside $B_{5R}$
cannot reach $B_{9R/2}$, as is seen by integrating from its last passage
at radius $5R$. This proves the two spatial assertions. On $|z|\ge4R$,
\[
 |D\mathcal C F(t,z)|\le C_\alpha\int_{|y|\ge3R}|y|^{-2-\alpha}\,dy
                      \le C_\alpha R^{-\alpha}.
\]
Along a trajectory the gradient of $g_i$ solves
$\frac d{dt}\nabla g_i=-(Dv)^t\nabla g_i$. Only trajectories starting
outside $B_{5R}$ can have nonzero gradient. Hence
\[
 \ell_i(t)\le \ell_i(0)\exp\big(C_\alpha T(R^{-\alpha}+2B(0))\big)
             \le \tfrac32\ell_i(0)
\]
after decreasing $b_\alpha$. This improves the assumed bound to
$B(t)\le\tfrac32 B(0)$ and gives \eqref{ex:sep} by continuity.
If $B(0)=0$ all $g_i$ vanish throughout and the spatial argument applies
directly.

For $|z|\le 2R$, the derivative of order $n\ge1$ of $\mathcal C g_i$
is the integral of $D^n k(z-y)g_i(t,y)$ over $|y|\ge4R$.
Use $|z-y|\ge |y|/2$, the kernel bounds of Lemma~\ref{pl:kernel} and
$|g_i(t,y)|\le\min(m_i,\ell_i(t)|y|)$. The radial integral is bounded by
\[
 \int_{4R}^\infty r^{1-n}r^{-1-\alpha}\min(m_i,\ell_i(t)r)\,dr
 \le C_\alpha R^{1-n}m_i^{1-\alpha}\ell_i(t)^\alpha
\]
by splitting at $m_i/\ell_i(t)$ in the nonzero case. For the time
derivative, transport and integration by parts give
\[
 \partial_tD^n\mathcal C g_i(t,z)=
 -\int D^{n+1}k(z-y)[v(t,y)]\,g_i(t,y)\,dy .
\]
Indeed one can first integrate in time on a fixed spatial truncation.
The boundary term at radius $L$ is $O_{n,i}(L^{1-\alpha-n})$ by
\eqref{ex:relative} and tends to zero. On the support of $g_i$,
$|v(t,y)|/|y|\le C_\alpha(R^{-\alpha}+B(t))$, giving the same integrable
majorant with this extra factor. Absorb $n+1$ from the kernel bound
into the exponential constant. This proves \eqref{ex:velocity}.
In particular the estimate for $\partial_t DV(t,0)$ accounts for the
motion of the observation point.
\end{proof}

\subsection{Corrections supported away from the core}

In the next three lemmas $R\ge1$, $d^\circ\in C_c^\infty(B_{6R})$ is real
and we seek $d=d^\circ+e$ with $e=0$ on $B_{5R}$. Fix a smooth radial
$0\le\chi\le1$ supported in $B_6$ and equal to one on $B_5$, and put
$\chi_R(z)=\chi(z/R)$. Integrals against locally defined tests are
taken over the support of the function being tested.

\begin{lemma}\label{ex:analytic}
Let $\mathcal E$ be a finite-dimensional real space of analytic germs
at zero. For $0<\lambda R\le t_{\mathcal E}$, with $t_{\mathcal E}>0$
sufficiently small, there is a real-linear choice of $e$ such that
\begin{equation}\label{ex:tests}
 \int \varphi(\lambda z)d(z)\,dz=0\quad(\varphi\in\mathcal E),\qquad
 \operatorname{supp}e\subset\{7R<|z|<8R\}.
\end{equation}
It preserves evenness and satisfies, for every $j\ge0$,
\begin{equation}\label{ex:compact}
 \|D^j e\|_\infty\le C_{\mathcal E,j} R^{-2-j}\|d^\circ\|_1 .
\end{equation}
\end{lemma}

\begin{proof}
Take representatives on a common ball, enlarging $\mathcal E$ to
include their reflections. Filter $\mathcal E$ by the subspaces
$\mathcal E_r$ of germs vanishing to order at least $r$.
Their intersection is zero by analyticity, so in finite dimension
$\mathcal E_r=0$ eventually. Lift bases of
$\mathcal E_r/\mathcal E_{r+1}$ to obtain a basis $\varphi_a$ with orders
$r_a$ and linearly independent leading homogeneous polynomials $P_a$.
Indeed the degree $r$ Taylor term is injective on the indicated quotient.
For $t=\lambda R$ the functions
\[
 \Psi_a^t(u)=t^{-r_a}\varphi_a(tu)
\]
converge to $P_a$ in $C^\infty(\overline B_8)$ as $t\downarrow0$,
by the convergent power series on a smaller ball. Choose a smooth
nonnegative radial $\phi$ supported in $7<|u|<8$, positive on an open set.
Then $H_{ab}(t)=\int\phi\Psi_a^t\Psi_b^t$ tends to a positive definite
matrix, since a polynomial vanishing on this open set vanishes identically.
In particular the inverses are uniformly bounded for $0<t\le t_{\mathcal E}$.

Solve for $c_b$ and set
\[
 \sum_b H_{ab}(t)c_b=-R^{-2}\int \Psi_a^t(z/R)d^\circ(z)\,dz,\qquad
 e(z)=\phi(z/R)\sum_b c_b\Psi_b^t(z/R).
\]
Changing variables $z=Ru$ proves \eqref{ex:tests}, and
$|c_b|\le C_{\mathcal E}R^{-2}\|d^\circ\|_1$ gives \eqref{ex:compact}.
Reflection preserves the space of corrections and the system of
constraints. Uniqueness in that space gives the parity assertion.
\end{proof}

For moments through degree $m$ take the monomials $u^\beta$,
$|\beta|\le m$, for which $\Psi_\beta^t(u)=u^\beta$.
The same matrix allows a prescribed change $\mu_\beta$ of these moments
by a correction on a distant annulus. Use the right-hand side
$R^{-2-|\beta|}\mu_\beta$ in the row indexed by $\beta$.
The resulting function has $\int z^\beta e(z)\,dz=\mu_\beta$ and
$\|D^j e\|_2\le C_{m,j}R^{-1-j}\max_\beta|\mu_\beta|$ by scaling.
If the odd total degrees have zero right-hand side the correction is even.
For finitely many prescribed Fourier values one can adjoin the real and
imaginary parts of the corresponding characters in Lemma~\ref{ex:analytic}.

\begin{lemma}[Fourier lines and moments]\label{ic:lines}
Let $D$ be a finite list of directions in $\mathbb R^2$ and let $m\ge0$.
For every $R\ge1$ and $\eta_1>0$ there are $S>8R$ and a continuous
real linear map $d^\circ\mapsto d=d^\circ+e$ on test functions supported
in $B_{6R}$, with values supported in $B_S$, such that
\[
 \widehat d(tv)=0\quad(v\in D,\ t\in\mathbb R),\qquad
 \int z^\nu d(z)\,dz=0\quad(|\nu|\le m).
\]
It preserves evenness. The correction vanishes on $B_{6R}$ and satisfies
$\|D^j e\|_\infty\le\eta_1\|D^j d^\circ\|_\infty$ for every $j\ge0$.
\end{lemma}

\begin{proof}
Append copies of a fixed direction until the list has length at least
$m+1$. For each entry $v$ choose a unit vector $w\perp v$, arbitrary
if $v=0$. Take an integer $M$ with $(2M)^{-1}\le\min(1,\eta_1)$.
Starting with $d^\circ$, apply successively, once for each entry, the map
\[
 h(z)\longmapsto h(z)-\frac1{2M}\sum_{l=1}^M
      \big(h(z-lLw)+h(z+lLw)\big).
\]
If the input is supported in $B_a$, choose $L>3a$ and take
$a+ML$ as the next support radius. All copies at this step are disjoint.
Thus no derivative supremum increases. All new copies are disjoint
from the entire previous support ball, and the coefficient of each is
at most $\eta_1$ in absolute value. This proves the bound on the sum of
the corrections, including those from earlier steps. The radii are fixed
before the input is chosen, so this finite combination of translations
is continuous in the Schwartz topology.

The factor in Fourier variables is
$1-M^{-1}\sum_{l=1}^M\cos(lLw\cdot\xi)$. It vanishes on the line
$\mathbb Rv$ and at the origin it vanishes to order at least two.
All derivatives of the product through order $m$ vanish at zero.
Differentiating the Fourier transform there proves the moment assertion.
\end{proof}

To impose a whole ball of frequencies we change the correction.
It will have rapid decay at infinity.

\begin{lemma}\label{ex:gap}
There is a constant $c_*>0$ and a real-linear choice of $e\in\mathcal S$
preserving evenness such that $e=0$ on $B_{5R}$,
$\widehat d(\xi)=0$ for $|\xi|\le c_*/R$, and
\begin{equation}\label{ex:decay}
 |D^j e(z)|\le C_{j,q}R^{-2-j}(1+|z|/R)^{-q}\|d^\circ\|_1
 \qquad(j,q\ge0\text{ integers}).
\end{equation}
\end{lemma}

\begin{proof}
Let $m$ be smooth, real, radial, supported in $B_2$ and equal to one on
$\overline B_1$. For $\rho=c_*/R$ use the multiplier $P$ with symbol
$m(\xi/\rho)$ and kernel $p_\rho(z)=\rho^2p(\rho z)$, where $\widehat p=m$.
Choose $c_*>0$ sufficiently small that
\[
 \|\chi_R P\|_{L^1\to L^1}
 \le \|\chi_R\|_1\|p_\rho\|_\infty
 =c_*^2\|\chi\|_1\|p\|_\infty\le \tfrac12.
\]
The Neumann series on $L^1$ gives
\[
 d_*=(I-\chi_R P)^{-1}d^\circ,\qquad
 \|d_*\|_1\le2\|d^\circ\|_1,\qquad e=-(1-\chi_R)P d_* .
\]
As $d_*=d^\circ+\chi_R P d_*$ it has a smooth representative supported
in $B_{6R}$. Now $d=(I-P)d_*$, giving the required vanishing.
For $|y|\le6R$ one has
$1+|z|/R\le C_{c_*}(1+\rho|z-y|)$.
Use this in the convolution with $D^j p_\rho$ and apply the product
rule to $e$ to get \eqref{ex:decay}. Reality and the parity assertion
follow from the real radial kernels and cutoffs.
\end{proof}

The corrections in Lemmas~\ref{ex:analytic} and~\ref{ex:gap} are continuous from $L^1(B_{6R})$ to the Schwartz
space at fixed parameters, by the estimates applied to differences.
A nonzero compactly supported smooth $d$ cannot satisfy the conclusion
of Lemma~\ref{ex:gap}, since its Fourier transform is real analytic.

\subsection{The scaled data}

\begin{lemma}\label{ex:insert}
Fix a real Schwartz function $f$, a point $x_0$ and $0<\alpha<1$.
Choose one of the following prescriptions.
\begin{itemize}
\item[(i)] Fix a finite list of real analytic functions near $x_0$,
possibly empty. Require $\operatorname{supp}d\subset B_{8R}$ and
$\int b\varphi=0$ for all functions in the list.
\item[(ii)] Require $\widehat d(\xi)=0$ on $|\xi|\le\kappa$, hence
$\widehat b(\xi)=0$ on $|\xi|\le\kappa/\lambda$.
\item[(iii)] Fix finitely many lines through zero and $m\ge0$.
Require $\widehat b=0$ on the lines, all moments of $b$ through order $m$
zero and $\operatorname{supp}d\subset B_S$ for a fixed $S$.
\end{itemize}
There are $T,R,S,\kappa>0$, $N_0\ge1$ and $0<\lambda_0\le1$ such that for
every $N\ge N_0$ and $0<\lambda\le\lambda_0$ there exists a real
$d=d_{N,\lambda}\in\mathcal S$, satisfying the prescription, with
\begin{equation}\label{ex:short}
 b(y)=N\lambda^\alpha d((y-x_0)/\lambda),\qquad
 0<T_*(f+b)\le T/N,\qquad d(0)>0 .
\end{equation}
All $d_{N,\lambda}$ lie in a bounded subset of $\mathcal S$.
In (i) the support of $b$ lies in the common domain of the tests.
For $f$ even about $x_0$ one can require $d$ even. For $f\ge0$ and the
empty list in (i) one can require $f+b\ge0$.
\end{lemma}

\begin{proof}
By translation take $x_0=0$, translating the tests as well.
The translation back multiplies Fourier transforms by a phase.
Use the entire family of cores $F^0$ of Theorem~\ref{pl:core},
taking the even family when required. In particular $T,\eta,R_0$ are
now fixed, $0\le F^0\le 2$, $F^0(0)>0$, and all cores are supported in
$B_{3R_0}$. Their dependence on the trial parameter is continuous in
$\mathcal S$ by the common support and continuity in every derivative.
Put $M_0=1+\sup\|F^0\|_1$, finite by compactness.

For $R>\max(1,24R_0)$, $N\ge1$ and $0<\lambda\le R^{-1}$ set
\[
 A=N\lambda^\alpha,\qquad w(z)=\frac{f(\lambda z)-f(0)}{A},
 \qquad d^\circ=F^0-\chi_R w .
\]
Choose $e$ by Lemma~\ref{ex:analytic} for the span $\mathcal E$ of the tests,
using $e=0$ for the empty list, or by Lemma~\ref{ex:gap} with
$\kappa=c_*/R$. For (iii) use Lemma~\ref{ic:lines} with
$\eta_1=R^{-3}$ and take its support radius $S$. In the other cases
set $S=8R$. The normalized initial scalar is
\begin{equation}\label{ex:datum}
 \begin{aligned}
 d&=d^\circ+e,\qquad
 G_1^0=f(0)/A+(1-\chi_R)w,\qquad G_2^0=e,\\
 \Theta_0&=F^0+G_1^0+G_2^0=A^{-1}f(\lambda\,\cdot)+d .
 \end{aligned}
\end{equation}
Both $G_i^0$ are Schwartz and constant on $B_{5R}$.
In particular $G_1^0=f(\lambda\,\cdot)/A$ outside $B_{6R}$.
We have $d(0)=F^0(0)>0$. The identities
\[
 \int b(y)\varphi(y)\,dy=A\lambda^2\int d(z)\varphi(\lambda z)\,dz,
 \qquad \widehat b(\xi)=A\lambda^2\widehat d(\lambda\xi)
\]
give the respective constraints. In (ii) differentiation at zero also
gives vanishing of every polynomial moment. In (iii) the lines are
invariant under dilation, and translation preserves the vanishing of
all moments up to a given order by the binomial theorem.
In (i) with the empty list,
\[
 (f+b)(\lambda z)=(1-\chi_R(z))f(\lambda z)+\chi_R(z)f(0)+A F^0(z)
\]
proves the sign assertion. Evenness is preserved in each construction
when imposed.

\emph{Uniform bounds and choices.}
The mean value estimate $|w(z)|\le C_f\lambda^{1-\alpha}|z|/N$ and
the product rule give
\begin{equation}\label{ex:background}
 \begin{aligned}
 m_1&\le 2\|f\|_\infty/A,\qquad
 \ell_1(0)\le C_f\lambda/A,\qquad
 m_1^{1-\alpha}\ell_1(0)^\alpha\le C_f/N,\\
 \|\chi_R w\|_1&\le C_fR^3\lambda^{1-\alpha}/N,\qquad
 \|D^j(\chi_R w)\|_\infty
       \le C_{f,j} R^{1-j}\lambda^{1-\alpha}/N\qquad(j\ge0).
 \end{aligned}
\end{equation}
Indeed $\|D^k w\|_\infty\le C_{f,k}\lambda^{k-\alpha}/N$ for
$k\ge1$ and $\lambda R\le1$. Provided $\|d^\circ\|_1\le M_0$,
we may bound the two correction norms using \eqref{ex:compact}
or \eqref{ex:decay}. In (iii), compactness of the core family and
\eqref{ex:background} give $\|d^\circ\|_{C^1}\le C$ independently of
$R,N,\lambda$, since $R\lambda^{1-\alpha}\le1$ under the final
smallness choice $R^3\lambda^{1-\alpha}\le1$. Hence
$\|e\|_{C^1}\le C R^{-3}$ by Lemma~\ref{ic:lines}. In all cases
\[
 m_2^{1-\alpha}\ell_2(0)^\alpha\le C M_0 R^{-2-\alpha},\qquad
 B(0)\le C_f/N+C M_0R^{-2-\alpha} .
\]
The constants in the correction bound are independent of $R,N,\lambda$.
It matters here that we take the products before summation. The bound
for $m_1$ can grow like $\lambda^{-\alpha}$, whereas the bound for
$\ell_2(0)$ need not vanish with $\lambda$.

Choose $R$ large and then $N_0$ large so the last bounds imply
\eqref{ex:small} and the requirements \eqref{pl:bounds} for $V$ by
Lemma~\ref{ex:separation}. More explicitly, we may make
$R^{-\alpha}+B(0)$ smaller than any fixed positive constant depending on
$T,\eta,\alpha$. We have $|V(t,z)|\le 2 C_\alpha B(0)|z|$ on the
whole plane. In \eqref{ex:velocity} the factors
$C_\alpha^{n+1}R^{1-n}$ are at most $C_\alpha^2$ once
$R\ge C_\alpha$, so the required derivative bounds hold simultaneously
for all orders, with the constant of \eqref{pl:bounds} fixed in advance.
The second line of \eqref{ex:velocity} with $n=1$ bounds the time
Lipschitz constant of $DV(\cdot,0)$ by $\eta$.

Finally choose $\lambda_0\le R^{-1}$ with
$(1+C_f)R^3\lambda_0^{1-\alpha}\le1$. In (i) also take
$\lambda_0R\le t_{\mathcal E}$ and keep $\overline B_{8R\lambda_0}$
in the common domain. This verifies $\|d^\circ\|_1\le M_0$
for the full range of parameters.
By \eqref{ex:background}, the common compact support of $d^\circ$
and the correction estimates we have, for every $j,q\ge0$,
\[
 \sup_{N\ge N_0,\ 0<\lambda\le\lambda_0}
 \ \sup_{\text{trials}}\ \sup_z (1+|z|)^q|D^j d(z)|<\infty.
\]
The choices of $N_0,\lambda_0$ are independent of the derivative orders.

\emph{Contradiction on a common interval.}
Fix an allowed pair $N,\lambda$. Suppose every $\Theta_0$ in
\eqref{ex:datum} admits a closed solution on $[0,T]$.
The data and each initial component depend continuously on the trial
in $\mathcal S$. By Lemma~\ref{pl:local} so do the solutions and their
passively transported components, uniformly in time. The velocity
and all its spatial derivatives depend continuously in the uniform norm,
by putting derivatives on the scalar and using local integrability and
boundedness of $k$ off the unit ball. Consequently the particle, the
translated components, the forward and inverse flows on compact sets
with their spatial derivatives, and the fields in \eqref{ex:split}
have the required continuity. The flows preserve area and transport
each core profile. In the even case the velocity is odd by uniqueness,
$c=0$, and $v,V$ are odd. We have thus obtained the family excluded
by Theorem~\ref{pl:core}.

It follows that some $\Theta_0$ satisfies $0<T_*(\Theta_0)\le T$.
For any closed solution $\Theta$ with this datum set
\[
 \theta(t,y)=A\Theta(Nt,y/\lambda),\qquad
 K\theta(t,y)=N\lambda(K\Theta)(Nt,y/\lambda).
\]
The velocity formula follows by changing variables in the absolutely
convergent convolution, since $A\lambda^{1-\alpha}=N\lambda$.
Both terms of \eqref{pl:eq} gain the factor $AN$. This is a bijection
of closed solutions, preserving the required regularity in both
directions and dividing interval lengths by $N$. Hence
$T_*(f+b)=T_*(\Theta_0)/N$. All the constraints were imposed before
applying Theorem~\ref{pl:core}, so they hold for this same datum.
\end{proof}

If $f\ge0$ and $f(x_0)>0$, the data of Lemma~\ref{ex:insert}(i)
with tests can also be kept nonnegative for each fixed $N$ and all
sufficiently small $\lambda$. On the correction annulus require
$f\ge f(x_0)/2$ and $A\|e\|_\infty\le f(x_0)/2$, possible by continuity
and \eqref{ex:compact}. Elsewhere the formula for the empty list applies.

\subsection{Confinement in physical coordinates}

\begin{corollary}\label{ex:locality}
In every prescription of Lemma~\ref{ex:insert}, given any open
neighborhood $\mathcal O$ of $x_0$, one can increase $N_0$ and
decrease $\lambda_0$ so that the selected solution satisfies, for
$T_*=T_*(f+b)$,
\[
 \int_0^{T_*}\|\nabla\theta(t)\|_{L^\infty(\mathcal O)}\,dt=\infty,
 \qquad
 \sup_{t<T_*}\|\nabla\theta(t)\|_{L^\infty(\mathcal O^c)}<\infty .
\]
The scalar and the velocity, with every spatial derivative, have
uniform limits on $\mathcal O^c$ as $t\uparrow T_*$.
\end{corollary}

\begin{proof}
We use the trial selected by failure of existence through $T$,
without any fixed point property. All estimates of
Lemma~\ref{ex:separation} apply on every shorter closed interval
in normalized time, with the same constants. Thus the transported
physical core is supported in $B_{\lambda R/2}(X(t))$, where
$X(t)=x_0+\lambda c(Nt)$ is the physical particle.

To bound the absolute speed, transport $f$ and $b$ separately by
the common physical flow. Each retains its $L^1$ and $L^\infty$
norms, and $\|b\|_1\le C A\lambda^2$, $\|b\|_\infty\le C A$,
where $A=N\lambda^\alpha$. By Lemma~\ref{ou:ker}(c) we have
\begin{equation}\label{ex:drift}
 \|u(t)\|_\infty\le C_f+C A\lambda^{1-\alpha}=C_f+C N\lambda,
 \qquad
 \sup_{t<T_*}|X(t)-x_0|\le C_f T/N+C T\lambda .
\end{equation}
These constants are independent of $N,\lambda$.
In particular $X(t)$ has a limit $X_*$ as $t\uparrow T_*$.
Choose $N_0$ large and then $\lambda_0$ small so the closed disk about
$x_0$ of radius $C_fT/N_0+C T\lambda_0+\lambda_0 R/2$ lies in
$\mathcal O$ with a positive margin. Returning to \eqref{ex:datum},
the physical gradient off the core is bounded by
$(A/\lambda)\sum_i\ell_i(Nt)$, uniformly for $t<T_*$ by \eqref{ex:sep}
at fixed $N,\lambda$. The divergence now follows from
Lemma~\ref{pl:local}. In fact every spatial limit point of unbounded
gradients as $t\uparrow T_*$ lies in
$\overline B_{\lambda R/2}(X_*)$. At least one such point exists
by compactness. This does not determine whether $X_*$ is singular.

We give the higher-order estimates at fixed parameters. In normalized
coordinates, for $j\ge1$,
\[
 \|D^j K G_i\|_\infty
 \le C_\alpha\|D^j G_i\|_\infty+C_{\alpha,j}\|G_i\|_\infty .
\]
Split $k$ by a fixed smooth cutoff near zero. In the near part put
the derivatives on $G_i$, and in the far part use integrability of
the positive-order derivatives of the cutoff kernel. On trajectories
starting in $B_{5R}$ all spatial derivatives of $G_i$ of positive
order vanish. The other trajectories stay in $|z|\ge4R$, where
$KF$ has bounded derivatives of every order by separation and the
conserved $L^1$ norm of $F$.

Starting with \eqref{ex:sep}, assume the derivatives of $G_i$ through
order $m-1$ are bounded, $m\ge2$. In the transport equation differentiated
$m$ times the commutators contain products of the form
$D^jv\,D^{m+1-j}G_i$, $1\le j\le m$. On the latter trajectories these
are bounded by $C_m(1+\sum_i\|D^mG_i\|_\infty)$ by the preceding
velocity estimates. Integrating on the trajectories, taking suprema
and applying Gronwall gives the next order uniformly up to $NT_*$.

In physical coordinates let $\widetilde G_i(t,y)=
A G_i(Nt,(y-X(t))/\lambda)$. The transport equation, the estimates
just proved and \eqref{ex:drift} bound $\partial_t D^m\widetilde G_i$
for every $m\ge0$. Indeed all positive-order derivatives of the
exterior scalars are supported away from the core, where derivatives
of $u$ are bounded. For $\partial_t D^m K\widetilde G_i$ use the same
kernel split. In the near part put the derivatives on $\widetilde G_i$.
In the far part use
$\partial_t\widetilde G_i=-\operatorname{div}(u\widetilde G_i)$
and put $m+1$ derivatives on the cutoff kernel, integrable even
when $m=0$. For the velocity of the transported core on $\mathcal O^c$
put all derivatives on the kernel in this last manner. The positive
distance to the core, its conserved $L^1$ norm and the speed bound
suffice there. Thus every indicated spatial derivative of the scalar
and velocity is uniformly Lipschitz in time on $\mathcal O^c$, proving
the asserted convergence.
\end{proof}

\section{Local insertion on the torus}\label{pt:sec}

We prove Corollary~\ref{pl:torus} using the angular Fourier coefficients
of Section~\ref{ou:s:res}. For a finite set $\mathcal E\subset\mathbb Z^2$
write
\[
 \Gamma(\mathcal E)=\mathbb Z^2\cap\bigcup_{k\in\mathcal E}\mathbb R k .
\]
In the localized construction we preserve every coefficient on
$\Gamma(\mathcal E)$. For example, the direction $(2,-4)$ preserves
all $(n,-2n)$, $n\in\mathbb Z$. The direction zero alone prescribes
just the mean. Allowing finitely many real directions gives the same
class of sets, since a line through zero either contains a nonzero
lattice vector or meets the lattice only at zero.

Fix $0<\alpha<1$, $s<1+\alpha$, $0<\beta<\alpha$, $\epsilon,\tau_0>0$,
a point $x_0$ and an open neighborhood $U$ of $x_0$ in $\mathbb T^2$.
For every real smooth background $f$ there exists a smooth real
perturbation $b\ne0$ satisfying
\[
 \begin{gathered}
 \operatorname{supp} b\subset U,\qquad
 \widehat{f+b}(n)=\widehat f(n)\quad(n\in\Gamma(\mathcal E)),\\
 \|b\|_{H^s}+\|b\|_{C^\beta}<\epsilon,\qquad
 0<T_*(f+b)<\min\{\tau_0,T_*(f)\}.
 \end{gathered}
\]
If $f$ is even about $x_0$, then $b$ can be chosen even about $x_0$.
The solution satisfies \eqref{pl:place} and its gradient norm in
$L^\infty(U)$ tends to infinity at the maximal time. All spatial
limits of diverging gradients as this time is approached form a
nonempty compact subset of $U$.

There is a corresponding density criterion. For
$H\in H^s(\mathbb T^2;\mathbb R)$ and $\Lambda\subseteq\Gamma(\mathcal E)$
there is a smooth real $g$ with the same spatial conclusions in $U$ and
\[
 \|g-H\|_{H^s}<\epsilon,\qquad 0<T_*(g)<\tau_0,\qquad
 \widehat g(n)=\widehat H(n)\quad(n\in\Lambda)
\]
if and only if
\begin{equation}\label{pt:rapid}
 \sum_{n\in\Lambda}(1+|n|)^q |\widehat H(n)|<\infty
 \qquad(q=0,1,2,\ldots).
\end{equation}
This condition is automatic for finite $\Lambda$. If $H$ is even about
$x_0$, the same criterion holds with $g$ required to be even about $x_0$.

\begin{proof}[Proof of Corollary~\ref{pl:torus} and the stronger assertions]
Replace $f$ by $f(x_0+\cdot)$ and translate the neighborhoods accordingly.
We use the full family of initial cores $F^0$ in Theorem~\ref{pl:core}
for a fixed $C_\alpha\ge1$, choosing the even family when symmetry
is requested. Thus $0\le F^0\le2$, $F^0(0)\ge1$, the supports lie
in a fixed disk, and the $C^j$ bounds are uniform for each $j$.
Fix the time $T$ and exterior tolerance $\eta$ of that theorem.
We give two constructions for all $N\ge N_0$ and $0<\lambda\le\lambda_0$.
The first uses the fixed directions $\mathcal E$ and has local support.
The second preserves a growing ball of modes and allows a correction
on the entire torus. The thresholds may depend on $f$ and, in the
first construction, on $\mathcal E$.

\emph{Change of period.}
Put $P=1/\lambda$ and let $\mathbb T_P^2=\mathbb R^2/(2\pi P\mathbb Z)^2$.
For $a$ on this torus use the Euclidean quotient distance $d_P$ and
the coefficients
\[
 a_n=(2\pi P)^{-2}\int_{[-\pi P,\pi P]^2}a(z)e^{-in\cdot z/P}\,dz
 \qquad(n\in\mathbb Z^2).
\]
Convolution and spatial $L^p$ norms use ordinary area. The velocity
$\mathcal U_P$ has symbol $iJ\xi\,|\xi|^{\alpha-2}$ at $\xi=n/P\ne0$
and zero at $n=0$. Its convolution kernel is
$\mathcal K_P(z)=P^{-1-\alpha}k_{\mathbb T}(z/P)$, since dilating the
integration cell multiplies the original symbol at $n$ by $P^{1-\alpha}$.
Lemma~\ref{ou:ker} gives
\begin{equation}\label{pt:kernel}
 \begin{aligned}
 |D^j\mathcal K_P(z)|&\le C^{j+1}j!\,d_P(z,0)^{-1-\alpha-j},\\
 \mathcal K_P&=k+\mathcal R_P,\qquad
 |D^j\mathcal R_P(z)|\le C^{j+1}j!\,P^{-1-\alpha-j}
       \quad (|z|_\infty\le3\pi P/2).
 \end{aligned}
\end{equation}
The first estimate excludes the lattice. The remainder in the second
extends smoothly across zero. All constants here are independent of
$P\ge1$. With $A=N\lambda^\alpha$, a solution $\Theta$ on the large torus
gives the solution
\[
 \theta(t,x)=A\Theta(Nt,x/\lambda),\qquad
 u(t,x)=N\lambda(\mathcal U_P\Theta)(Nt,x/\lambda)
\]
on the original torus. Indeed the velocity multiplier has degree
$\alpha-1$ away from zero, and both terms of the equation gain $AN$.
This is a bijection on closed solution intervals with their lengths
divided by $N$. No integrality condition on $P$ is needed.
Lemma~\ref{ou:local} applies on each fixed large torus by rescaling.

An equivalent formula explains how the periodic images enter the
relative velocity. For the periodic lift of any smooth $a$,
\begin{equation}\label{pt:increment}
 (\mathcal U_P a)(z)-(\mathcal U_P a)(0)
 =\int_{\mathbb R^2}\big(k(z-y)-k(-y)\big)a(y)\,dy .
\end{equation}
Indeed, let $H_t$ be the planar heat kernel. The $L^1(dy)$ norm of
$J\nabla H_t(z-y)-J\nabla H_t(-y)$ is at most
$C\min(t^{-1/2},|z|t^{-1})$, by scaling and the fundamental theorem
of calculus. This bound is integrable against
$t^{-\alpha/2}\,dt/\Gamma(1-\alpha/2)$ on $(0,\infty)$.
Integration first in $t$ gives the right side of \eqref{pt:increment}
by the heat representation of $k$ in Section~\ref{pl:sec}.
Integration first in $y$ gives the difference of periodic heat
derivatives. Each nonzero mode then acquires the multiplier
$iJ\xi\,|\xi|^{\alpha-2}$, and the constant mode contributes zero.
Termwise integration follows from
$\sum_{n\ne0}|a_n|\,|n/P|^{\alpha-1}<\infty$ for fixed $P$.
This proves the identity with absolute convergence after taking
the kernel difference.

\emph{Preparing the inner profile.}
Take $N_0\ge1$, $0<\lambda_0\le1$ and $R\ge2$ with $R$ large enough
that all initial cores and their individual profiles are supported in
$B_{R/8}$. Require $P\ge100R$.
Use the radial cutoff $\chi_R$ of
Section~\ref{ex:sec}, equal to one on $B_{5R}$ and supported in $B_{6R}$.
Writing compact profiles once in the central chart, set
\[
 w(z)=\frac{f(\lambda z)-f(0)}{A},\qquad
 d^\circ=F^0-\chi_R w,\qquad G_1^0=(1-\chi_R)w .
\]
For a correction $G_2^0$ vanishing on $B_{5R}$ put $d=d^\circ+G_2^0$.
For every trial, the perturbation $b(x)=A d(x/\lambda)$ then satisfies
\begin{equation}\label{pt:datum}
 A^{-1}(f+b)(\lambda z)=f(0)/A+F^0(z)+G_1^0(z)+G_2^0(z).
\end{equation}
Thus $b(0)=A F^0(0)>0$. The spatial constant in \eqref{pt:datum}
has zero velocity.
By the mean value theorem,
\[
 \|G_1^0\|_\infty\le C_f/A,\qquad
 \|\nabla G_1^0\|_\infty\le C_f\lambda/A,\qquad
 \|\chi_R w\|_1\le C_f R^3\lambda^{1-\alpha}/N.
\]
For fixed $R$, shrinking $\lambda_0$ bounds $\|d^\circ\|_1$ by
$M_0=1+\sup\|F^0\|_1$, independent of $R$.
Since $\|D^j w\|_\infty\le C_{f,j}\lambda^{j-\alpha}/N$ for $j\ge1$,
the product rule and $\lambda R\le1$ give
$\|D^j(\chi_R w)\|_\infty\le C_{f,j}R^{1-j}\lambda^{1-\alpha}/N$
for $j\ge0$, as in \eqref{ex:background}.
In particular $d^\circ$ and all its derivatives are bounded uniformly
in $N,\lambda$ and the trial for this fixed $R$.

\emph{Fixed lines and local support.}
We use a variant of Lemma~\ref{ic:lines} that averages complete
products of differences. Extend $d^\circ$ by zero from the central
chart to $\mathbb R^2$. Enumerate
$\mathcal E=\{k_1,\dots,k_m\}$. Write $\tau_a h(z)=h(z-a)$ and set
\[
 \mathsf D_a=I-\tfrac12(\tau_a+\tau_{-a}),\qquad
 Q_\nu=\mathsf D_{a_{\nu,m}}\cdots\mathsf D_{a_{\nu,1}},
 \qquad a_{\nu,j}\cdot k_j=0 .
\]
The multiplier of $\mathsf D_a$ is $1-\cos(a\cdot\xi)$, so the
plane Fourier transform of $Q_\nu d^\circ$ vanishes on every
$\mathbb R k_j$. Each factor preserves reality and evenness and has
operator norm at most two on both $L^1$ and $L^\infty$.

For each positive integer $M$ choose $M$ products so that the corrections
$(Q_\nu-I)d^\circ$, $1\le\nu\le M$, have disjoint supports outside
$B_{7R}$ for every trial. More precisely, start with $S_0=7R$.
For product $\nu$ start with the support bound $B_L$, $L=6R$.
At step $j$ choose $|a_{\nu,j}|>L+S_{\nu-1}$ in the indicated
perpendicular direction, using any direction for $k_j=0$.
Both translates of the current function are supported at distance at
least $|a_{\nu,j}|-L>S_{\nu-1}$ from zero. The new factor therefore
leaves the current function unchanged on a neighborhood of
$\overline B_{S_{\nu-1}}$. It still equals $d^\circ$ there after each
step. Increase $L$ to $L+|a_{\nu,j}|$ for the next step.
Take $S_\nu>\max(L,S_{\nu-1})$ at the end of the product.
The correction is supported in $S_{\nu-1}<|z|<S_\nu$.
This also works for $m=0$ with empty products equal to the identity.

Set
\[
 d=\frac1M\sum_{\nu=1}^M Q_\nu d^\circ,\qquad
 G_2^0=d-d^\circ .
\]
The $M$ copies of the central input in the sum have total coefficient
one. The $L^1$ operator bound gives $\|d\|_1\le 2^m M_0$.
The derivatives of the corrections have the same disjoint support
bounds, so at most one contributes at each point. Consequently
\[
 \|D^jG_2^0\|_\infty
 \le M^{-1}(2^m+1)\|D^jd^\circ\|_\infty \qquad(j\ge0).
\]
Choose $M$, for instance a power of two, large enough to give
$\|G_2^0\|_\infty\le R^{-2}$ and $\|\nabla G_2^0\|_\infty\le R^{-3}$.
The uniform bounds on $d^\circ$ allow us to fix this number of products
and all the displacements independently of the trial, $N$ and $\lambda$
for each $R,\mathcal E$. Decrease $\lambda_0$ so that $P\ge100 S_M$.
Periodization now puts the entire construction inside one chart
without overlaps between cells. The perturbation is supported in
$B_{\lambda S_M}$. In the centered coordinates its coefficients are
\[
 \widehat b(n)=\frac{A\lambda^2}{(2\pi)^2}
      \int_{\mathbb R^2}d(z)e^{-i\lambda n\cdot z}\,dz .
\]
They vanish on $\Gamma(\mathcal E)$, since $\lambda n$ lies on the same
real line as $n$ for $n\ne0$, and the mean vanishes if $m\ge1$.

If only the finite set $\mathcal E\subset\mathbb Z^2$ is prescribed,
one can alternatively apply Lemma~\ref{ex:analytic} to the real and
imaginary parts of its characters, taking $\lambda_0 R$ small.
This gives $G_2^0$ supported in $7R<|z|<8R$ with
$\|D^jG_2^0\|_\infty\le C_{j,\mathcal E}M_0R^{-2-j}$, and the same
coefficient formula gives the desired zeros on $\mathcal E$.
In this variant the support radius $S_M$ below may be replaced by $8R$.

\emph{Growing ball of modes.}
For the separate quantitative frequency bound we use a correction
on the whole torus. We adapt the inverse in Lemma~\ref{ex:gap},
following the cutoff method of Wang~\cite{Wang}.
Let $\mu$ be a real even smooth function of compact support, equal to
one on the closed unit ball, and let $\widehat p=\mu$ on the plane.
For $\kappa=c_*/R$ with $c_*>0$ small and $\kappa P\ge1$, let
$\mathcal P$ denote convolution on $\mathbb T_P^2$ with
\[
 p_{\kappa,P}(z)=\sum_{\ell\in\mathbb Z^2}
       \kappa^2 p\big(\kappa(z+2\pi P\ell)\big).
\]
The translates tile the plane under integration, and their phases
agree since $n\in\mathbb Z^2$. Thus
$(2\pi P)^2(p_{\kappa,P})_n=\mu(n/(P\kappa))$, the multiplier of
$\mathcal P$ for ordinary area.
For integers $j,q\ge0$,
\[
 |D^j p_{\kappa,P}(z)|\le C_{j,q}\kappa^{2+j}
                   (1+\kappa d_P(z,0))^{-q}.
\]
In the centered cell the finitely many neighboring translates have
distance at least $|z|$ from zero. For the rest,
$|z+2\pi P\ell|\ge c(|z|+P|\ell|)$, so the estimate follows by
summing the decay bound of order $q+3$. In particular
$\|\chi_R\mathcal P\|_{L^1\to L^1}\le C R^2\kappa^2\le1/2$.
Define
\[
 h=(I-\chi_R\mathcal P)^{-1}d^\circ,\qquad
 G_2^0=-(1-\chi_R)\mathcal P h,\qquad d=(I-\mathcal P)h .
\]
The Neumann series gives $\|h\|_1\le2M_0$, and
$h=d^\circ+\chi_R\mathcal P h$ is smooth and supported in $B_{6R}$.
Substituting this identity shows $d=d^\circ+G_2^0$.
For $|y|\le6R$, the triangle inequality gives
$1+d_P(z,0)/R\le C_{c_*}(1+\kappa d_P(z,y))$.
The kernel bounds and the product rule then imply
\[
 |D^jG_2^0(z)|\le C_{j,q,c_*} M_0 R^{-2-j}(1+d_P(z,0)/R)^{-q}.
\]
Since $d_n=(1-\mu(n/(P\kappa)))h_n$ and $\widehat b(n)=A d_n$,
we have $\widehat b(n)=0$ for all $|n|\le\kappa/\lambda$.
Here $\kappa>0$ is fixed before $\lambda$. This construction makes
no support assertion for $b$.

In each construction the correction depends continuously and linearly
on $d^\circ$ in $C^\infty$ at fixed parameters. In the growing-ball
case apply the same estimates to differences. All operations preserve
reality and commute with central reflection. For fixed $R$ we have
\[
 \sup_{z\in\mathbb T_P^2}(1+d_P(z,0))^q |D^j d(z)|\le C_{j,q,R}
 \qquad(j,q\ge0\text{ integers})
\]
uniformly in the trial, $N$ and $P$. In the first construction the
constants can also depend on $\mathcal E$ through $S_M$. Taking $q>2$
and integrating on the centered cell bounds the norms of $d$ in $L^1$, $L^\infty$ and
each integer $H^j(\mathbb T_P^2)$, using Lebesgue measure.

\emph{Uniform Sobolev bounds.}
In either case $\widehat b(n)=A d_n$ by the change $x=\lambda z$.
For $s_+=\max(s,0)$ and any integer $j\ge s_+$ we have
$(1+|n|^2)^s\le\lambda^{-2s_+}(1+|n/P|^2)^j$.
Parseval with the normalized coefficients and ordinary area gives
\[
 \begin{aligned}
 \|b\|_{H^s}^2
 &=(2\pi)^2 A^2\sum_n(1+|n|^2)^s|d_n|^2\\
 &\le A^2\lambda^{2-2s_+}(2\pi P)^2
        \sum_n(1+|n/P|^2)^j|d_n|^2
 \le C_j N^2\lambda^{2+2\alpha-2s_+}.
 \end{aligned}
\]
This estimate holds for every trial. For $s<0$ take $j=0$,
using only the $L^2$ bound. In the growing-ball construction the
negative-order bound improves to $\|b\|_{H^s}\le C_s N\lambda^{1+\alpha-s}$ since
$|n|>\kappa/\lambda$ whenever $d_n\ne0$. In both constructions,
for fixed $N$ the perturbations converge weakly to zero in $H^{1+\alpha}$
as $\lambda\downarrow0$, by boundedness in that space and convergence
to zero in $L^2$. For each $0<\beta<\alpha$ we also have
\[
 |b(x)-b(y)|\le C N\lambda^\alpha\min(1,d_1(x,y)/\lambda),\qquad
 \|b\|_{C^\beta}\le C N\lambda^{\alpha-\beta}
\]
by the uniform bounds on $d$ and its first derivatives and the
inequality $\min(1,a)\le a^\beta$ for $a\ge0$.
The norm includes both the supremum and the H\"older seminorm.

\emph{Uniform separation.}
Suppose a trial has a smooth solution $\Theta$ on $[0,S]$, $0<S\le T$,
in the large torus variables. Let $c'=(\mathcal U_P\Theta)(t,c)$,
$c(0)=0$. Transport the components in \eqref{pt:datum} by the common
flow and evaluate them at $c(t)+z$, obtaining $F,G_i$.
Set $G=G_1+G_2$ and $\Delta_0 a(z)=a(z)-a(0)$. Translation invariance
and \eqref{pt:datum} give
\[
 \Theta(t,c(t)+z)=f(0)/A+F(t,z)+G(t,z),\qquad
 v=\Delta_0\mathcal U_P(F+G).
\]
Each component $a=F,G_1,G_2$ solves
$\partial_t a+\operatorname{div}(va)=0$ in these coordinates with
the same divergence free field $v$. Put
\[
 m_i=\|G_i^0\|_\infty,\quad \ell_i(t)=\|\nabla G_i(t)\|_\infty,\quad
 B(t)=\sum_{i=1}^2 m_i^{1-\alpha}\ell_i(t)^\alpha .
\]
In particular $m_1^{1-\alpha}\ell_1(0)^\alpha\le C_f\lambda^\alpha/A$
even when $m_1$ is large. Keeping the terms separate gives
$B(0)\le C_f/N+C' M_0R^{-2-\alpha}$ with $C'$ independent of $R$.
Fix a small $\delta>0$ and take $R,N_0$
large enough that $B(0)\le\delta$ and
$(T+1)(R^{-\alpha}+2\delta)$ is sufficiently small.

The proof of Lemma~\ref{ex:separation} applies uniformly in $P$.
For smooth $a$ on the quotient and $r=d_P(z,0)$, \eqref{pt:kernel} gives
\[
 |\Delta_0\mathcal U_P a(z)|\le C\|a\|_\infty r^{1-\alpha},\qquad
 \|D\mathcal U_P a\|_\infty
 \le C\|a\|_\infty^{1-\alpha}\|\nabla a\|_\infty^\alpha .
\]
For the first inequality the integral over $d_P(y,0)\le 2r$ is
bounded by integrating each kernel separately up to distance $3r$
from its pole. On the complement the difference is bounded by
$Cr\,d_P(y,0)^{-2-\alpha}$ along a shortest segment from zero to $z$.
Both estimates give the asserted bound by radial integration in a
centered cell. For the second, integration by parts off a disk
of radius $h$ followed by $h\downarrow0$ gives
\[
 D\mathcal U_P a(x)=\int_{\mathbb T_P^2} D\mathcal K_P(y)
                    \big(a(x-y)-a(x)\big)\,dy .
\]
The period faces cancel, the inner boundary term is
$O(\|\nabla a\|_\infty h^{1-\alpha})$, and the integral is bounded by
$C\int_0^\infty r^{-1-\alpha}\min(2\|a\|_\infty,r\|\nabla a\|_\infty)\,dr$.
Splitting at $2\|a\|_\infty/\|\nabla a\|_\infty$ gives the claim,
and a constant scalar has zero velocity.

Use the first estimate on $F$ and the second separately on each
$G_i$. Thus $|v|\le C(r^{1-\alpha}+B(t)r)$. While $B(t)\le2\delta$,
a trajectory in $R/8\le r\le5R$ has
$|(\log r)'|\le C(R^{-\alpha}+2\delta)$.
Taking the time integral less than $\log(5/4)$ precludes both an exit
from $B_{R/2}$ by a particle starting in $B_{R/8}$ and an entrance
into $\overline B_{4R}$ by one starting outside $B_{5R}$.
On $r\ge4R$, $|D\mathcal U_P F|\le C R^{-\alpha}$ by separation and
\eqref{pt:kernel}. Where a transported exterior gradient can be
nonzero, this bound and the estimates for $\mathcal U_PG_i$ give
$|Dv|\le C(R^{-\alpha}+2\delta)$. Along those trajectories
$(\partial_t+v\cdot\nabla)\nabla G_i=-(Dv)^t\nabla G_i$.
Consequently
$\ell_i(t)\le \ell_i(0)\exp(CT(R^{-\alpha}+2\delta))\le(3/2)\ell_i(0)$.
Thus $B(t)\le(3/2)\delta$, closing the bootstrap on $[0,S]$.

\emph{The common exterior velocity.}
Lift $v$ periodically and take the single copy of $F$ in the moving
cell, extended by zero to the plane. This copy and all its profiles
are transported by the lifted smooth incompressible flow, since they
stay in $B_{R/2}$. On the whole plane write
\begin{equation}\label{pt:split}
 v=\mathcal C F+V,\qquad
 V=\Delta_0\mathcal U_P G+E,\qquad
 E=\Delta_0\mathcal U_P F-\mathcal C F .
\end{equation}
Here $\mathcal U_P$ uses the periodic extension of the single copy.
Equivalently, if $F_{\mathrm{per}}$ denotes that extension,
\eqref{pt:increment} gives
\[
 E(t,z)=\int_{\mathbb R^2}\big(k(z-y)-k(-y)\big)
                       (F_{\mathrm{per}}-F)(t,y)\,dy .
\]
In every observation \eqref{pl:obs}, the term $DV(t,0)$ therefore
includes the regular kernel contribution of \emph{all} strips. It
cancels on taking the difference of successive observations.

For $|z|\le P/2$ one has $E=\Delta_0(\mathcal R_P*F)$ with the
integral over the single copy. Hence for $j\ge1$
\[
 |D^jE|\le C^{j+1}j! R^2 P^{-1-\alpha-j}
          \le C^{j+1}j! R^{1-j}P^{-\alpha}.
\]
For $|z|\ge P/2$, the increment bounds on the plane and the torus give
$|E|\le C|z|^{1-\alpha}\le C'P^{-\alpha}|z|$. Since $E(0)=0$,
the same linear bound holds everywhere. For $|z|\le2R$, the source
of $\mathcal U_PG$ has $r=d_P(y,0)\ge4R$ and $d_P(y,z)\ge r/2$.
Both $G_i$ vanish near zero. Thus $|G_i(y)|\le\min(m_i,\ell_i(t)r)$,
and for $j\ge1$,
\[
 \begin{aligned}
 |D^j\mathcal U_PG(z)|
 &\le C^{j+1}j!\sum_i\int_{4R}^{\infty}
       r^{-\alpha-j}\min(m_i,\ell_i(t)r)\,dr\\
 &\le C^{j+1}j!\, R^{1-j} B(t).
 \end{aligned}
\]
The global first derivative bound also gives
$|\Delta_0\mathcal U_P G(z)|\le C B(t)|z|$ on the entire lift.

For the time derivative of $DV(t,0)$, integrate by parts using
$\partial_t a=-\operatorname{div}(va)$ on each translated component.
There is no boundary term for the compact copy, and opposite faces
cancel on the torus. Thus
\[
 \begin{aligned}
 |\partial_t D E(t,0)|&\le C P^{-3-\alpha}R^2
                   (R^{1-\alpha}+B(t)R),\\
 |\partial_t D\mathcal U_P G(t,0)|
 &\le C\sum_i\int_{r\ge4R}r^{-3-\alpha}|v(y)|\,|G_i(y)|\,dy\\
 &\le C(R^{-\alpha}+B(t))B(t).
 \end{aligned}
\]
In the last inequality use $|v(y)|\le C(R^{-\alpha}+B(t))r$
on the indicated region and the same radial integral with $j=1$.
The first bound is at most
$C(R/P)^3 P^{-\alpha}(R^{-\alpha}+B(t))$.
The field $V$ is divergence free, vanishes at zero, and satisfies
$|V(t,z)|\le C(2\delta+P^{-\alpha})|z|$ globally.
On $|z|\le2$, the factors $C^{j+1}R^{1-j}$ in the derivative bounds
are at most $C^2$ for $R\ge C$. We can therefore meet
\eqref{pl:bounds} for the previously fixed $C_\alpha,\eta$.
First choose $\delta$ small depending on $\alpha,T,\eta$, then take
$R,N_0$ large. For the localized construction now fix $M$ and the
translations. For the growing ball fix $\kappa=c_*/R$ with $c_*$
small as above. Finally take $\lambda_0$ small to meet all the period
and size requirements, including $P^{-\alpha}\le\delta$.
These choices work simultaneously for all the trials.

Fix any allowed pair $(N,\lambda)$. If every trial had a solution
through $T$ in the rescaled variables, Lemma~\ref{ou:local} and
continuous dependence of the particle would give a continuous family
of the flows and fields in \eqref{pt:split} at this fixed period.
The periodic lift of the relative velocity and all its spatial
derivatives depend continuously on the trial, uniformly in time and
space. Integrating the lifted equation forward and backward gives
complete flows and inverses with the continuity required in
Theorem~\ref{pl:core}, by differentiation of the flow equation and
Gronwall at each order. The single copy depends continuously on the
trial in every derivative norm by the common margin to the cell boundary.
So does $\mathcal C F$ on compact sets, by putting the derivatives
on $F$ in the convolution. In the even family uniqueness and reflection
symmetry imply that the particle is fixed and $v,V$ are odd.
Each family would contradict the corresponding assertion of
Theorem~\ref{pl:core}.
Consequently for each allowed $N,\lambda$ some trial satisfies
$0<T_*(f+b)\le T/N$, giving the periodic form of \eqref{pl:family}.

\emph{Confinement.}
For the selected datum the separation estimates apply on every
shorter closed interval of smoothness, independently of any fixed
point property. In physical variables transport $f$ and $b$ separately
by the common flow. Their sum is $\theta$, by the characteristic
formula, and each retains its $L^\infty$ and $L^1$ norms.
Since $\|b\|_\infty\le C A$ and $\|b\|_1\le C A\lambda^2$,
linearity and Lemma~\ref{ou:ker}(c) give
\[
 \|u(t)\|_\infty\le C_f+
    C A^{(1+\alpha)/2}(A\lambda^2)^{(1-\alpha)/2}
   = C_f+C N\lambda .
\]
Thus the physical particle $X(t)=\lambda c(Nt)$ has a limit $X_*$
at $T_*=T_*(f+b)$ and
\[
 \sup_{0\le t<T_*}d_1(X(t),0)\le C_f T/N+C T\lambda .
\]
The transported physical core lies in $B_{\lambda R/2}(X(t))$.
Take an open ball $\mathcal O$ about zero whose closure is contained
in $U$ and, in the localized case, in the prescribed support
neighborhood. Choose $\rho>0$ with $\overline B_{2\rho}\subset\mathcal O$.
By Lemma~\ref{ou:local}, we can first take $N$ large enough that
\[
 T/N<\min\{\tau_0,T_*(f)\},\qquad C_f T/N<\rho .
\]
Then take $\lambda$ small enough that
$C T\lambda+\lambda R/2<\rho$ and
$\|b\|_{H^s}+\|b\|_{C^\beta}<\epsilon$.
This is possible since $s_+<1+\alpha$ and $\beta<\alpha$.
In the localized case also require $B_{\lambda S_M}\subset\mathcal O$.
In the growing-ball case one can require any given finite set to lie
in $|n|\le\kappa/\lambda$. The bounds hold for the whole trial family
before the selection at these parameters.

At points outside $B_{\lambda R/2}(X(t))$ the scalar gradient is
bounded by $(A/\lambda)\sum_i \ell_i(Nt)$, uniformly up to $T_*$
for the fixed parameters. In particular this holds on $\mathcal O^c$.
The global gradient norm tends to infinity as $t\uparrow T_*$.
Indeed, by the proof of Lemma~\ref{ou:local}(i) a uniform gradient
bound along any sequence approaching $T_*$ would give a common
positive restart time and extend the solution past $T_*$.
The global supremum therefore equals the supremum on $\mathcal O$
for all sufficiently late times. For any open set on the torus the
supremum of a continuous gradient magnitude there equals its essential
supremum for cell area. In the closed cell $\square$, every point of
the lifted open set, including one on a cell face, lies in the closure
of its intersection with the cell interior. Every strict lower bound
at that point thus persists on a set of positive area inside the cell.
Consequently
\[
 \lim_{t\uparrow T_*}\|\nabla\theta(t)\|_{L^\infty(\mathcal O)}
   =\infty,\qquad
 \int_0^{T_*}\|\nabla\theta(t)\|_{L^\infty(\mathcal O)}\,dt=\infty .
\]
The integral assertion uses the global divergence in
Lemma~\ref{ou:local}(i) and boundedness on each shorter interval.
This proves \eqref{pl:place} and the local limit for $U$.

For precision, define $\Sigma$ to be the set of limits of $x_j$
on the torus with $t_j\to T_*$ from below and
$|\nabla\theta(t_j,x_j)|\to\infty$. Equivalently,
\[
 \Sigma=\bigcap_{j\ge1}\overline{\{x\mid \exists t\in[0,T_*),\quad
       T_*-1/j<t,\quad |\nabla\theta(t,x)|>j\}} .
\]
The equivalence follows by choosing points within $1/j$ of a proposed
limit. The sets in the intersection are nested, nonempty and compact,
so $\Sigma$ is compact and nonempty. The same holds for its full
preimage in the closed cell.
Points of a converging sequence on the torus can be lifted near any
representative of the limit by period translations. The exterior bound
forces every such sequence of diverging gradients eventually into the
moving core ball, whence
$\Sigma\subset\overline B_{\lambda R/2}(X_*)\subset\mathcal O$.
This does not identify $X_*$ as singular.

\emph{Further exterior regularity.}
At fixed parameters all spatial derivatives of the scalar and velocity
have uniform limits on $\mathcal O^c$. As in
Corollary~\ref{ex:locality}, use the trajectories carrying the exterior
profiles. Any trajectory from $B_{5R}$ carries zero exterior profiles
in a neighborhood. On the others the core velocity has bounded spatial
derivatives of every order by separation. Also
$\|D^j\mathcal U_P G\|_\infty\le\|\mathcal K_P\|_1\|D^jG\|_\infty$.
Inductively for $j\ge2$, the order-$j$ commutator in the differentiated
transport equation contains the products
$D^a v\,D^{j+1-a}G_i$, $1\le a\le j$.
The two endpoint terms are bounded by
$C_j(1+\sum_i\|D^jG_i\|_\infty)$ and the others by the lower-order
bounds. Gronwall bounds every order.

In the original frame put
$\widetilde G_i(t,x)=A G_i(Nt,(x-X(t))/\lambda)$.
The transport equation bounds $\partial_t D^j\widetilde G_i$ for
all $j\ge0$, since all positive-order spatial derivatives are supported
away from the core. Convolution bounds
$\partial_t D^j\mathcal U\widetilde G_i$ as well.
For the physical core velocity on $\mathcal O^c$ there is a fixed
positive separation from the transported core support. Transfer
spatial derivatives to the kernel and use the transport equation
and integration by parts for the time derivative. Bounded speed and
the conserved $L^1$ norm of the core give uniform bounds on these
time derivatives, proving the convergence.

Translating back to $x_0$ multiplies the coefficient at $n$ by
$e^{-in\cdot x_0}$ and preserves the norms and lifetime, since translation
commutes with the velocity multiplier and the equation. Thus if
$f(x_0-z)=f(x_0+z)$, the even construction gives
$b(x_0-z)=b(x_0+z)$ with the same support or frequency conclusions.

\emph{Density with prescribed coefficients.}
Condition \eqref{pt:rapid} is necessary even for a single smooth
representative with those coefficients. Indeed integration by parts
gives decay faster than any power, and
$\sum_{n\in\mathbb Z^2}(1+|n|)^{-3}<\infty$. The same summability
shows that \eqref{pt:rapid} is equivalent to rapid decay on $\Lambda$
in the supremum norm with every polynomial weight.

Conversely, assume \eqref{pt:rapid}. Replace $\Lambda$ by
$\Lambda\cup(-\Lambda)$, which still satisfies \eqref{pt:rapid}
by reality of $H$ and lies in $\Gamma(\mathcal E)$. Define $f_L$ by
\[
 \widehat f_L(n)=
 \begin{cases}
  \widehat H(n) & n\in\Lambda\ \text{or}\ |n|\le L,\\
  0 & \text{otherwise}.
 \end{cases}
\]
The Fourier series and all its derivatives converge absolutely and
uniformly by \eqref{pt:rapid}. The symmetric cutoff preserves reality.
It also preserves evenness about $x_0$, since this is equivalent to
the sequence $e^{in\cdot x_0}\widehat H(n)$ being even in $n$.
For every real $s$ the error satisfies
\[
 \|f_L-H\|_{H^s}^2\le(2\pi)^2\sum_{|n|>L}(1+|n|^2)^s|\widehat H(n)|^2 .
\]
Take $L$ large enough that $\|f_L-H\|_{H^s}<\epsilon/2$.
Apply the localized construction to this smooth $f_L$ with tolerance
$\epsilon/2$, lifetime bound $\tau_0$, center $x_0$, neighborhood $U$
and directions $\mathcal E$. The resulting $g=f_L+b$ agrees with $H$
on the prescribed modes, is within $\epsilon$ of $H$ in $H^s$ and has
lifetime in $(0,\tau_0)$. Its solution has the asserted confinement
in $U$. Thus in each nonempty real affine subspace with these rapidly
decreasing prescribed coefficients, such data are dense, also within
the even subspace about $x_0$ when imposed. For a finite set of modes
take $\Lambda=\mathcal E$ before symmetrization. Only those modes and
their negatives must be retained in the approximation of $H$ by $f_L$.
No extra decay on the remaining points of the lines is required.
\end{proof}

\emph{Scope of the periodic formalization.}
In the Lean namespace \texttt{Gsqg.Plane.Torus}, the propositions
\texttt{PlacedStatement} and \texttt{PlacedDensityStatement} cover
local support for the inserted perturbation, fixed lattice directions,
the joint norm bounds, the lifespan and the spatial conclusions through
confinement of the singular set, with or without the reflection condition.
The density statement treats every finite set of modes and the criterion
\eqref{pt:rapid} for sign-symmetric subsets of the selected lines.
It uses the equivalent weight $1+|n_1|+|n_2|$.
The formal proof uses \eqref{pt:increment} on the original torus
for the entire periodic lift and chooses the speed before the length
scale. In particular any fixed finite ball of modes is covered.
The uniform two-parameter estimates, preservation of the growing
ball $|n|\le\kappa/\lambda$ in the separate construction, and convergence
of every spatial derivative away from the insertion region are proved
analytically here and lie outside these formal statements.

\section{Lifetimes and approximation}\label{pl:finish}

\subsection{The singular set at a finite time}

For a Schwartz datum $g$ on the plane with $P=T_*(g)<\infty$, let
$\Sigma(g)$ be the set of points $x$ for which there are
$t_j\uparrow P$ and $y_j\to x$ with $|\nabla\theta(t_j,y_j)|\to\infty$.
Here and throughout this section we use the maximal solution.

\begin{proposition}[Concentration on the plane]\label{pl:singular}
For every such $g$ the set $\Sigma(g)$ is nonempty and compact.
There exists $z\in\Sigma(g)$ such that
\begin{equation}\label{pl:point}
 \int_0^P \|\nabla\theta(t)\|_{L^\infty(U)}^q\,dt=\infty
 \qquad\text{for every open }U\ni z\text{ and every real }q\ge\alpha .
\end{equation}
In addition, $\nabla\theta(t,x)\to0$ as $|x|\to\infty$ uniformly for
$0\le t<P$.
\end{proposition}

\begin{proof}
Choose $M>0$ bounding both $\|\theta(t)\|_\infty$ and $\|u(t)\|_\infty$
on $[0,P)$ by area preservation and \eqref{pl:vel}. We need a pointwise
form of \eqref{pl:inc}. If at a given $(t,x)$ we have
$|\theta(t,y)-\theta(t,x)|\le b|y-x|$ for all $y$, then
\[
 \|Du(t,x)\|\le C\int_0^\infty \rho^{-1-\alpha}\min(2M,b\rho)\,d\rho
              \le C_\alpha M^{1-\alpha}b^\alpha .
\]
Indeed the derivative formula in Lemma~\ref{pl:kernel} only uses
increments based at $x$. For $b>0$ split the integral at $2M/b$.

Write $p(h)=\sup_y |y|^2|\nabla h(y)|$ and put
\[
 H=C_\alpha M^{1-\alpha},\qquad L=4M+2,\qquad a=H+1,\qquad
 R_\infty=p(g)+M+HL+1 .
\]
We claim that
\[
 w(t,x)|\nabla\theta(t,x)|<1,\qquad
 w(t,x)=e^{-at}|x|-R_\infty .
\]
A product at least one forces $R_\infty<|x|\le p(\theta(t))$.
This excludes contact at time zero and confines all possible contacts
on each shorter closed interval to a compact disk, by continuity in
$\mathcal S$. If the claim fails, continuity therefore gives a first
contact $(t,x)$ with $t>0$, equality there and product at most one
everywhere through time $t$.

Write $w_0=w(t,x)>0$. Since $w(t,\cdot)$ is $1$-Lipschitz, the gradient at
time $t$ is bounded by $2/w_0$ in $B_{w_0/2}(x)$. Outside this ball the
increment from $x$ is bounded by $2M$. Thus we may take $b=L/w_0$
in the pointwise estimate. Using $s^\alpha\le1+s$ for $s\ge0$ gives
\[
 w_0\|Du(t,x)\|\le H w_0 (L/w_0)^\alpha\le H(w_0+L).
\]
Let $\Phi_s$ be the flow from time zero, $Y_s=\Phi_s\circ\Phi_t^{-1}$,
$X_s=Y_s(x)$ and $Q_s=DY_s(x)$. We have $Q_t=I$ and
$\partial_s Q_s|_{s=t}=Du(t,x)$. Differentiating
$\theta(t,\cdot)=\theta(s,Y_s(\cdot))$ in space gives
\[
 1/w_0\le |\nabla\theta(s,X_s)|\,\|Q_s\|,\qquad
 w(s,X_s)\le w_0\|Q_s\|\quad(0\le s\le t).
\]
The second inequality follows from the contact bound when its left
side is positive and holds trivially otherwise. Since
$|X_s-x|\le M(t-s)$, for $s<t$ we obtain
\[
 (e^{-as}-e^{-at})|x|
 \le w(s,X_s)-w_0+M(t-s)
 \le w_0\|Q_s-I\|+M(t-s).
\]
Divide by $t-s$ and let $s\uparrow t$ to find
$a(w_0+R_\infty)\le M+w_0\|Du(t,x)\|\le M+H(w_0+L)$, contradicting the
choices of $a,R_\infty$. This proves the claim. In particular,
\[
 |x|\ge (R_\infty+\epsilon^{-1})e^{aP}
 \quad\Longrightarrow\quad |\nabla\theta(t,x)|<\epsilon
 \qquad(0\le t<P,\ \epsilon>0).
\]

Take the closed disk given by this estimate at $\epsilon=1$.
It contains $\Sigma(g)$. If $x_j\in\Sigma(g)$ and $x_j\to x$, choose
$t_j\uparrow P$ and $y_j\in B_{1/j}(x_j)$ with
$|\nabla\theta(t_j,y_j)|>j$. Then $y_j\to x$, so $\Sigma(g)$ is closed.
On any nonempty open set the essential supremum of the gradient equals
the pointwise supremum by continuity. Taking the supremum over a
countable dense subset gives measurability in time.
If every point of the disk had an open neighborhood with finite
integral in \eqref{pl:point} at $q=\alpha$, a finite subcover and
the exterior bound would give a finite global integral, contradicting
\eqref{pl:rate}. At the resulting point $z$ every neighborhood has
infinite integral at $\alpha$, hence at each $q\ge\alpha$ by
$s^\alpha\le1+s^q$. Since the gradient is bounded on each shorter
closed interval, we can choose arbitrarily late times with arbitrarily
large gradients in every ball about $z$. Thus $z\in\Sigma(g)$.
\end{proof}

\subsection{Limits outside the terminal core}

\begin{corollary}\label{pl:terminal}
For each datum selected in Lemma~\ref{ex:insert}, put
$P=T_*(f+b)\le T/N$ and $r=\lambda R/2$. Let $X$ solve
$X'(t)=u(t,X(t))$, $X(0)=x_0$, in physical coordinates. Then
$X_*=\lim_{t\uparrow P}X(t)$ exists and
\[
 |X_*-x_0|\le C_fT/N+C T\lambda,\qquad
 \varnothing\ne\Sigma(f+b)\subset\overline B_r(X_*).
\]
There are smooth functions $\theta_*,u_*$ on
$\mathbb R^2\setminus\overline B_r(X_*)$ such that, for each $h>0$
and integer $m\ge0$,
\begin{equation}\label{pl:trace}
 \sup_{|y-X_*|\ge r+h}
 \left( |D^m\theta(t,y)-D^m\theta_*(y)|
       +|D^mu(t,y)-D^mu_*(y)|\right)
 \le C_{m,h}(P-t)\qquad(0\le t<P).
\end{equation}
Here $D$ acts in space and the constants in \eqref{pl:trace} may
depend on the selected datum and scales. For every open $U$ containing
$\overline B_r(X_*)$ the gradient is uniformly bounded on
$[0,P)\times U^c$, and for all $t$ sufficiently close to $P$,
\[
 \|\nabla\theta(t)\|_{L^\infty(U)}=\|\nabla\theta(t)\|_\infty .
\]
In particular \eqref{pl:point} holds at some point of the closed disk.
\end{corollary}

\begin{proof}
By \eqref{ex:drift} the physical path $X(t)=x_0+\lambda c(Nt)$
has speed at most $V_0=C_f+C N\lambda$. Thus $|X(t)-X_*|\le V_0(P-t)$
and $|X_*-x_0|\le V_0 T/N$. In the notation of \eqref{ex:datum}, write
$\theta=\widetilde F+\sum_i\widetilde G_i$, where for $H=F,G_i$ we set
\[
 \widetilde H(t,y)=N\lambda^\alpha H(Nt,(y-X(t))/\lambda).
\]
These functions are transported by the same physical velocity $u$.
By \eqref{ex:sep}, $\widetilde F(t)$ is supported in $B_r(X(t))$,
while $\widetilde G_i(t)$ is constant in $B_{4\lambda R}(X(t))$ and
its gradient is bounded by $2N\lambda^{\alpha-1}\ell_i(0)$.
If $|\nabla\theta(t_j,y_j)|\to\infty$ then $y_j\in B_r(X(t_j))$ for
all large $j$. Letting $t_j\uparrow P$ and using
Proposition~\ref{pl:singular} gives the assertions about $\Sigma(f+b)$
and \eqref{pl:point}.

We use the bounds for the exterior scalars in the proof of
Corollary~\ref{ex:locality}. For every $m\ge0$ they give
\[
 \sup_{0\le t<P}\big(\|\partial_t D^m\widetilde G_i(t)\|_\infty
      +\|\partial_t D^m K\widetilde G_i(t)\|_\infty\big)<\infty .
\]
These are global estimates. The derivatives of $\widetilde G_i$ of
positive spatial order stay separated from the moving core, and the
far part of the velocity estimate uses the conserved amplitude, bounded
speed and integrability of the kernel derivatives of positive order
at infinity.

It remains to treat the core on $E_h=\{y:|y-X_*|\ge r+h\}$.
Choose $0<t_0<P$ so that $|X(t)-X_*|<h/2$
for $t_0\le t<P$. There $\widetilde F$ vanishes on a neighborhood
of $E_h$. For the core velocity, area preservation of the physical
flow $\Phi_t$ gives
\[
 D^m K\widetilde F(t,y)
 =\int_{\operatorname{supp}\widetilde F(0)}
   D^mk(y-\Phi_t(z))\widetilde F(0,z)\,dz
 \qquad(y\in E_h,\ t_0\le t<P).
\]
For each label in this integral, $|y-\Phi_t(z)|\ge h/2$ throughout
the indicated time interval. By \eqref{pl:kder} the time derivative
of the integrand is bounded by $C_{m,h}V_0|\widetilde F(0,z)|$.
Hence all displayed spatial derivatives of the two fields are uniformly
Lipschitz in time on $E_h$ for $t_0\le t<P$.

The time Lipschitz bounds give uniform limits on $E_h$ with errors at
most $C_{m,h}(P-t)$. They agree for different $h$ on the overlaps.
On any closed ball in the open exterior choose $h>0$ small enough
that the ball lies in $E_h$. Passing to the limit in the fundamental
theorem of calculus along segments in the ball identifies the successive
derivatives of the limiting fields. The estimate extends to $[0,t_0]$
after increasing the constant. Indeed each derivative is bounded on
this shorter interval by Schwartz continuity and \eqref{pl:vel}.
The limit is bounded by the estimate at $t_0$, and $P-t\ge P-t_0>0$.
Finally, for the given $U$ choose $h>0$ with
$\overline B_{r+2h}(X_*)\subset U$. The region $E_h$ contains an open
neighborhood of $U^c$, so \eqref{pl:trace} gives the uniform exterior
gradient bound there. The global gradient tends to infinity by
\eqref{pl:rate}, which proves the eventual equality.
\end{proof}

The argument does not determine whether $X_*$ itself belongs to
$\Sigma(f+b)$ or whether \eqref{pl:point} holds at every singular point.

\subsection{Choice of the initial datum}

\begin{proof}[Proof of Theorem~\ref{pl:A}]
Take the even family of Theorem~\ref{pl:core}. If all its data gave
closed smooth solutions through $T$, Lemma~\ref{pl:local} would produce the
forbidden family with $V=0$. Since $k$ is odd, the pair
$(\theta(t,-z),-u(t,-z))$ solves the same problem. Uniqueness under this
central inversion makes $\theta$ even and $u$ odd. Hence zero is fixed, and $K\theta=\mathcal C\theta$ for these
solutions. Incompressibility and the stated continuous dependence give
all the flow requirements in \eqref{pl:flow}. It follows that for some
$x\in\mathcal X$ we have $0<T_*(F^0_x)\le T$. This conclusion uses no
fixed point property of $x$.

Set $a=T_*(F^0_x)/P$ and $g=aF^0_x$. The map
$\theta(t,z)\mapsto a\theta(at,z)$ is a bijection between the closed
solutions on the correspondingly scaled intervals by linearity of $K$.
Thus $T_*(g)=P$. Theorem~\ref{pl:core} gives the sign condition and
the properties at the maximum. The gradient integral diverges by
\eqref{pl:rate}, and Proposition~\ref{pl:singular} applies to the same
datum.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{pl:B}--\ref{pl:D}]
For the compact construction in Lemma~\ref{ex:insert}(i), include all
$x^\gamma$, $|\gamma|\le m$, in the finite list along with any prescribed
analytic tests near $x_0$. The alternative compact construction in
part (iii) uses Lemma~\ref{ic:lines} to impose the moments together
with vanishing on the specified complete Fourier lines through zero.
For the frequency ball use part (ii). Each choice gives
\eqref{pl:family} with $d=d_{N,\lambda}$, and $d$ may be taken even
when $f$ is even about $x_0$. In particular $b(x_0)=N\lambda^\alpha d(0)>0$.

Write $s_+=\max(s,0)$. By the angular Fourier convention,
for $0<\lambda\le1$,
\[
 \begin{aligned}
 \widehat b(\xi)&=N\lambda^{2+\alpha}e^{-ix_0\cdot\xi}\widehat d(\lambda\xi),\\
 \|b\|_{H^s}^2&=\frac{N^2\lambda^{2+2\alpha}}{(2\pi)^2}
     \int(1+|\zeta|^2/\lambda^2)^s|\widehat d(\zeta)|^2\,d\zeta\\
 &\le N^2\lambda^{2(1+\alpha-s_+)}\|d\|_{H^{s_+}}^2 .
 \end{aligned}
\]
The last norm is bounded uniformly by finitely many Schwartz seminorms.
In particular the negative orders use only the $L^2$ bound.
For any fixed $0<\beta<\alpha$, the uniform bounds on $d$ and its
first derivatives give $\|b\|_\infty\le C N\lambda^\alpha$ and
\[
 |b(x)-b(y)|\le C N\lambda^\alpha\min(1,|x-y|/\lambda)
 \le C N\lambda^{\alpha-\beta}|x-y|^\beta .
\]

For an open neighborhood $U$ of $x_0$, first use the thresholds of
Corollary~\ref{ex:locality} so that $\overline B_{\lambda R/2}(X_*)$
lies inside $U$ with positive margin. Choose $N\ge N_0$ with
$T/N<\min\{\tau_0,T_*(f)\}$, possible by Lemma~\ref{pl:local}.
Then choose $0<\lambda\le\lambda_0$ so small that
\[
 \|b\|_{H^s}+\|b\|_{C^\beta}
 \le C N\big(\lambda^{1+\alpha-s_+}+\lambda^\alpha+
                      \lambda^{\alpha-\beta}\big)<\epsilon .
\]
In the compact cases also require $B_{S\lambda}(x_0)$ to lie inside the
prescribed support neighborhood and, in (i), the common domain of the
tests. Here $S$ is the fixed support radius of Lemma~\ref{ex:insert}.
In (ii) require $\lambda K_0\le\kappa$. The norm and constraint bounds
hold for the entire family before a trial is selected. For the selected
datum we obtain \eqref{pl:short} with $b\ne0$ and
$0<T_*(f+b)<\min\{\tau_0,T_*(f)\}$. Corollary~\ref{pl:terminal}
gives \eqref{pl:place} and \eqref{pl:trace} for this same solution.

For $f\ge0$, part (i) with the empty list gives $f+b\ge0$ with the
same bounds. If $f(x_0)>0$ as well, we can retain nonnegativity with
the tests in (i) by decreasing $\lambda$ further for this fixed $N$,
as shown after Lemma~\ref{ex:insert}.

In the periodic construction of Section~\ref{pt:sec} we may likewise
take $T/N<\min\{\tau_0,T_*(f)\}$ by Lemma~\ref{ou:local}. This strict
inequality forces $b\ne0$. The same H\"older estimates use the shortest
distance and the uniform norms on the rescaled period cell. Together
with the periodic $H^s$ estimate they allow the same strict sum bound.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{pl:density}]
Given $F$ in the specified real space and an error $\epsilon>0$, first
choose a real $C_c^\infty$ function $f$ with error less than $\epsilon/2$
in $H^s$. Indeed one can approximate by Schwartz functions by definition,
then cut them off on expanding disks, with convergence in $\mathcal S$.
Central averaging preserves the bound for an even target. Apply the
compact version with tolerance $\epsilon/2$ and the prescribed upper bound
on the lifetime. The sum $f+b$ gives the required approximation.

For the affine assertion take $F$ in that subspace. The function
$\widehat F-\widehat f_0$ vanishes almost everywhere on the closed ball.
In $L^2((1+|\xi|^2)^s\,d\xi)$ it can be approximated by smooth functions
supported in compact subsets of $|\xi|>K_0$. First restrict to
$K_0+1/j<|\xi|<j$ and then mollify, using equivalence with unweighted
$L^2$ on each fixed compact neighborhood of this annulus.
Replace each approximant $a$ by
$(a(\xi)+\overline{a(-\xi)})/2$ and also average with reflection in
the even case. These operations preserve the support requirement and
do not increase the error. Adding the inverse transform to $f_0$ gives
a real Schwartz background $f$ within $\epsilon/2$ of $F$, agreeing with
$f_0$ pointwise in frequency on the closed ball. Now apply the gap version
with this $f$, the same $K_0$ and tolerance $\epsilon/2$. This order
does not require a general $H^s$ target to have smooth low frequencies.
\end{proof}

\subsection{Prescribing the lifetime}

\begin{corollary}[Prescribing time at zero background]\label{pl:time}
When $f=0$, in Theorems~\ref{pl:B}--\ref{pl:D} and
Corollary~\ref{pl:torus} one may replace the upper bound on the lifetime
by any prescribed value $P>0$, retaining \eqref{pl:place}.
In Theorem~\ref{pl:A} one may additionally require that the support lie
in any neighborhood of zero and $\|g\|_{H^s}+\|g\|_{C^\beta}<\epsilon$
for $s<1+\alpha$ and $0<\beta<\alpha$. In all these planar assertions
the closed disk containing the singular set may be taken inside any
prescribed open neighborhood of the insertion point, with
\eqref{pl:point} at some point of that disk and \eqref{pl:trace}
outside it.
\end{corollary}

\begin{proof}
For the insertion results first choose a datum of lifetime $P_0<P$ and set
$a=P_0/P$. The new scalar and velocity are $a\theta(at,\cdot)$ and
$au(at,\cdot)$, so the lifetime is exactly $P$ by the inverse time
change. The homogeneous constraints and the strict size bounds persist
since $0<a<1$. Particle paths undergo the same change of time, and
the spatial singular set is unchanged. The integral on $U$ with exponent
$q$ is multiplied by $a^{q-1}$. For the plane, the new limiting fields
are $a\theta_*,au_*$, with constants in \eqref{pl:trace} multiplied
by $a^2$.

For Theorem~\ref{pl:A} take the datum $g$ of lifetime $P$ and replace
it by $\lambda^\alpha g(\cdot/\lambda)$. Homogeneity of $k$ gives
velocity $\lambda u(t,\cdot/\lambda)$, hence the same lifetime by
inverse rescaling. The strict flat maximum, sign and symmetry persist.
The preceding norm estimates with $N=1$ and compact support give the
size and support requirements as $\lambda\downarrow0$.

The original transported support stays in a fixed disk about zero for
$0\le t<P$ by \eqref{pl:vel} and preservation of the $L^1$ and
$L^\infty$ norms. Rescaling contracts that disk into the prescribed
neighborhood. The point at zero is fixed by symmetry. The rescaled
scalar vanishes outside the contracted disk, and the velocity satisfies
\eqref{pl:trace} there by the integral over initial positions in the proof of
Corollary~\ref{pl:terminal}, with the entire scalar as core and $X_*=0$.
Proposition~\ref{pl:singular} gives the point in \eqref{pl:point}.
\end{proof}

If the symmetry center is free and the constraints are translation
invariant, one may also require unbounded gradients to accumulate at
a given point $p$ in these zero-background assertions. On the plane
one can make \eqref{pl:point} hold with $z=p$. First carry out the
construction in a disk about $p$ whose doubled radius still fits in the
desired neighborhood. In the compact cases require the initial support
to lie in this smaller disk too. On the plane take the point $z$ from
\eqref{pl:point}. On the torus, \eqref{pl:place} gives $t_j\uparrow P$
and points $z_j$ in the smaller disk with
$|\nabla\theta(t_j,z_j)|\to\infty$. Take a subsequential limit $z$ in
the closed disk. Translate the datum by $p-z$, moving the symmetry
center along with it. The equation and norms are translation invariant.
Vanishing moments through order $m$ are preserved by the binomial
formula, and frequency zeros by multiplication by a phase. This
argument gives neither uniqueness of the singular point nor equality
with the point of maximum.

\subsection{A periodic consequence of the first construction}

A direct covering argument uses only the result on the original torus.
It gives the following conclusion in the smaller range $s<\alpha$.

\begin{proposition}\label{pl:replica}
For $0<\alpha<1$, $s<\alpha$ and any $P,\epsilon,K_0>0$, there is a
smooth real even mean-zero function $g$ on $\mathbb T^2$ with
\[
 T_*(g)=P,\qquad \|g\|_\infty<\epsilon,\qquad
 \|g\|_{H^s}<\epsilon,\qquad \widehat g(k)=0\quad (|k|\le K_0).
\]
The maximizers are exactly the grid $2\pi n^{-1}\mathbb Z^2$ modulo the
periods for some integer $n>K_0$, and all derivatives of positive order
there vanish. The maximal solution has divergent time integral of the
gradient supremum.
\end{proposition}

\begin{proof}
Use the datum $f$ of Theorem~\ref{in:main} scaled by \eqref{co:scaling}
to lifetime $P$. For a positive integer $n$ set
\[
 g(x)=n^{-\alpha}f(nx),\qquad
 \theta_n(t,x)=n^{-\alpha}\theta(t,nx),\qquad
 u_n(t,x)=n^{-1}u(t,nx).
\]
The Fourier coefficients of $g$ are $n^{-\alpha}\widehat f(k)$ at
$nk$ and zero off $n\mathbb Z^2$. The multiplier is homogeneous of
degree $\alpha-1$ off zero and kills the mean. Thus
$u_n=\mathcal U\theta_n$ and the chain rule gives \eqref{in:eq}.
This gives existence up to $P$. The gradient supremum is multiplied
by $n^{1-\alpha}$, so its divergent integral and uniqueness rule out
a closed smooth solution through $P$. The maximum and flatness statements
follow by composition with the covering. The supremum norm tends to zero
and the coefficient at zero vanishes. Finally
\[
 \|g\|_{H^s}^2=(2\pi)^2 n^{-2\alpha}
   \sum_{k\in\mathbb Z^2}(1+n^2|k|^2)^s|\widehat f(k)|^2
 \le n^{-2(\alpha-s_+)}\|f\|_{H^{s_+}}^2 .
\]
Take one $n>K_0$ sufficiently large for both tolerances.
\end{proof}

For any fixed $0<\beta<\alpha$ one can also arrange
$\|g\|_{H^s}+\|g\|_{C^\beta}<\epsilon$ in this construction.
Indeed $x\mapsto nx$ is $n$-Lipschitz on the torus, so
$[g]_{C^\beta}\le n^{\beta-\alpha}[f]_{C^\beta}\to0$.

\section*{Formalization and scope}
\phantomsection
\addcontentsline{toc}{section}{Formalization and scope}
The Lean~4 development~\cite{Lean4} uses Mathlib~\cite{Mathlib} and
the Schauder fixed point theorem from Tau Ceti~\cite{TauCeti}.
Silvestre's formalization of the SQG endpoint~\cite{SqgLean} served
as a reference. The source and the reproduction instructions are in
\href{https://github.com/x-jn/gsqg-blowup}{the accompanying repository}.
To read the statements independently of the proofs, start with
\texttt{Challenge.lean}. The proofs are imported by \texttt{Solution.lean}.
The two files are built separately. Only the independent statement file
uses placeholders.

\paragraph{Main declarations.}
The original \texttt{Gsqg.main} and \texttt{Gsqg.prescribed} prove
Theorem~\ref{in:main} and its prescribed-time consequence. The strict
maximum condition on periodic lifts excludes precisely the lattice
$(2\pi\mathbb Z)^2$. The covering example in Proposition~\ref{pl:replica}
is \texttt{Gsqg.Replica.small}. The following names are relative to
\texttt{Gsqg.Plane}.

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.44\linewidth}@{\hspace{.025\linewidth}}>{\raggedright\arraybackslash}p{.52\linewidth}@{}}
\hline
Result & Lean declaration\\
\hline
Kernel and local theory, Section~\ref{pl:sec}
 & \texttt{law\_iff\_fourierLaw}, \texttt{regularity}\\
Theorems~\ref{pl:A}, \ref{pl:B} and \ref{pl:C}
 & \texttt{theoremA}, \texttt{theoremB}, \texttt{theoremC}\\
Theorem~\ref{pl:D}, including unrestricted density
 & \texttt{theoremD}, \texttt{unrestricted\_moments}, \texttt{unrestricted\_gap}\\
Analytic tests, entire Fourier lines or a ball, with localization
 & \texttt{placed\_peak}, \texttt{placed\_even}, \texttt{placed}\\
Corollary~\ref{pl:density}, including the affine assertion
 & \texttt{density\_even}, \texttt{density\_all}\\
Proposition~\ref{pl:singular}
 & \texttt{Local.gradient\_tail}, \texttt{singular\_point}\\
Corollary~\ref{pl:torus}, insertion and density
 & \texttt{Torus.even\_placed}, \texttt{Torus.placed}, \texttt{Torus.even\_placed\_density}, \texttt{Torus.density\_all}\\
Corollary~\ref{pl:time}, localized prescribed time
 & \texttt{prescribed\_placed\_even}, \texttt{prescribed\_placed} and their counterparts in \texttt{Torus}\\
\hline
\end{tabular}
\end{center}

\paragraph{Conventions.}
The Boolean parameter in the insertion statements requires central
symmetry when true and imposes no symmetry condition when false.
The three alternatives in \texttt{PlacementResult} have separate
existential quantifiers. In each alternative all conclusions concern
one perturbation. The positive slack $d$ in \texttt{JointSmall}
bounds the Sobolev norm, uniform norm and H\"older seminorm, with
$3d<\epsilon$. Maximality compares the solution with every smooth
solution on a closed subinterval. All fields are used only on the
specified time interval.

The continuous Fourier transform in Mathlib uses cycles. We evaluate
it at $\xi/(2\pi)$ for angular frequency $\xi$. For the Sobolev metric
we instead keep the cycle variable $\zeta$ and use the weight
$(1+|2\pi\zeta|^2)^{s/2}$, so the measure change accounts for the
normalization in Section~\ref{pl:sec}. A general target is an element
of the closure of the weighted spectra of real test functions.
The low-frequency condition on it is almost everywhere. For the smooth
approximant it is pointwise on the closed ball. The proof also verifies
the distributional Fourier identity and the obstruction to a nonzero
compactly supported perturbation with a frequency ball missing.

\paragraph{Proof organization.}
The proof on the plane uses a linear equivalence between product and
Euclidean coordinates. Bounds on intermediate rectangles use the
maximum norm. The support, Fourier ball and physical localization
assertions on the plane use Euclidean distance. For the moving strip
the formal argument compares with the symmetric solution at zero exterior
field, obtaining the center estimate needed in Section~\ref{rs:sec}.
It does not require equivariance for every pair of reflected exterior
fields. In Section~\ref{rc:sec} a continuous spatial weight implements
the comparison. Lean uses nested moving rectangles with a pointwise
bound on each rectangle. Both estimates retain the vertical weight and
track a single material point through all generations.
The compact fixed point argument in Lean uses continuous extension and
projection at successive finite stages. The obstruction to a common
smooth flow is a theorem, \texttt{Core.General.statement}. Its strip
input is proved in \texttt{RealStrip.GeneralStrip.proposition}.

The comparison targets quantify over the tolerance, time, radius and
finite choice of directions. The bounds in \eqref{pl:family} enter the
construction. Remark~\ref{pl:upper}, the sign observations for nonzero
backgrounds, the translation to a given singular point and the extra
estimates listed at the end of Section~\ref{pt:sec} are arguments in the
paper. Uniqueness of the singular point and the asymptotic profile
remain open here.

\paragraph{Contributions.}
Jianuo Xu directed the research. Claude Opus 5.6 developed the initial
arguments and text. OpenAI Codex revised the arguments and manuscript,
developed the new results, wrote and checked the Lean proofs and checked
references. The manuscript is primarily AI-generated. At submission no
part of the work has been checked and understood by a human.

\end{document}